\documentclass{amsart}
\usepackage[hmargin=1.25in,vmargin=1in]{geometry}
\usepackage{amssymb,mathtools}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\T}{{S^1}}\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\im}{\operatorname{im}}\newcommand{\tr}{\operatorname{tr}}

\newcommand{\La}{\Lambda}
\newcommand{\id}{\mathrm{id}}\newcommand{\supp}{\operatorname{supp}}
\numberwithin{equation}{section}
\usepackage{microtype}
\hypersetup{bookmarksdepth=2,pdftitle={The closed geodesic problem for non-aspherical manifolds},pdfauthor={Yi Wang}}
\newcommand{\Sph}{\mathbb S}
\DeclareMathOperator{\THH}{THH}
\DeclareMathOperator{\Tor}{Tor}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\ad}{ad}
\newcommand{\eps}{\varepsilon}

\newcommand{\R}{\mathbb R}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\colim}{\operatorname*{colim}}

\theoremstyle{definition}

\theoremstyle{plain}

\allowdisplaybreaks[2]
\title[The closed geodesic problem for non-aspherical manifolds]{The closed geodesic problem\\for non-aspherical manifolds}
\author{Yi Wang}
\address{Hetao Institute of Mathematics and Interdisciplinary Sciences, Shenzhen, China}
\email{\href{mailto:wangyi@himis-sz.cn}{wangyi@himis-sz.cn}}
\begin{document}
\begingroup\small\setbox0=\hbox{$2$}\endgroup
\begin{abstract}
We present an AI-assisted proof that every closed connected non-aspherical
Riemannian manifold $M$ of dimension at least two has infinitely many
geometrically distinct prime closed geodesics. Under the contrary
assumption, we first rule out the existence of elements of infinite
order in $\pi_1M$ by adapting a geometric argument from OpenAI's
proof of the Bass trace conjecture. In the remaining case where $\pi_1M$ is torsion,
necessarily infinite by the author's earlier work, we show that the universal
cover $\widetilde M$ has the $\F_2$-homology of an odd-dimensional sphere, using
in particular a computation in topological Hochschild homology.
Following the approach developed for simply connected manifolds
by OpenAI, Chen--Deng--Zhang and the author, we use the
Pontryagin algebra $H_*(\Omega\widetilde M;\F_2)$ to study the length filtration
under iteration. From the cochains on the component of contractible
loops in a connected finite cover of $M$, we construct a complex
whose equivariant cohomology under loop reversal is torsion over
$H^*(B(\Z/2);\F_2)$, whereas restriction
to a fiber of the evaluation map at time zero detects a nontorsion class.
\end{abstract}
\maketitle

\begingroup
\small
\noindent\textbf{Statement on AI use.}
The author initiated and directed this research. ChatGPT 6.2 Astra
assisted with the original proof for non-torsion fundamental groups.
ChatGPT 6.3 Astra later assisted with the shorter proof of
Proposition~\ref{prop:rankbound}. In the torsion case, 6.2 Astra
helped establish several results, including Proposition~\ref{prop:integral}
and Lemma~\ref{det:unit}, and 6.3 Astra helped complete the proof.
Both models contributed substantially
to the mathematical arguments and to drafting, checking and revising
the manuscript. The proofs underwent several rounds of AI-assisted
review. At the author's request, ChatGPT 6.3 Astra reconstructed
all the proofs.

The author's independent verification of this preliminary manuscript
is still in progress.\par
\endgroup

\tableofcontents

\section{Introduction}\label{sec:introduction}
\subsection{Background}
The closed geodesic problem asks whether every Riemannian metric
on a closed connected manifold of dimension at least two admits
infinitely many geometrically distinct prime closed geodesics
\cite[\S1]{OanceaSurvey}. Two closed geodesics are geometrically
distinct if they have different images. Throughout the paper
closed geodesics are understood to be nonconstant. Such a geodesic
is prime if it traverses its periodic trajectory once.

For a manifold with infinite fundamental group a simple observation
gives many cases of the problem. Each nontrivial free homotopy
class contains a closed geodesic of least length.
Thus if the conjugacy classes of the fundamental group cannot
all be represented by powers of finitely many elements, the
answer is affirmative. Another approach, due to Gromoll and
Meyer \cite[Theorem~4]{GM} for simply connected manifolds,
uses the rational Betti numbers of the free loop space. For an infinite
fundamental group one can study the components separately.
In particular Macarini and Mazzucchelli
\cite[Theorem~5.1]{redMM} give a criterion in terms of the
homotopy groups of infinitely many components in a fixed degree.

For finite fundamental group one can pass to the compact
simply connected cover. OpenAI \cite[Theorem~1.1]{OpenAI}
proved the result for the standard spheres, and Chen, Deng and
Zhang \cite[Theorem~1.1 and Corollary~1.2]{CDZ} for the underlying
smooth manifolds of compact rank-one symmetric spaces.
For an arbitrary closed manifold with finite fundamental group
we use Wang \cite[Corollary~B]{Wang}.
The arguments in \cite{OpenAI,CDZ,Wang} compare the length
filtration with its image under iteration. We will also use
such a comparison, on the component of contractible loops.

\subsection{Main result}
A connected manifold is aspherical if its universal cover is
contractible, equivalently if all its homotopy groups in degrees
at least two vanish.

\begin{maintheorem}\label{main}
Every closed connected non-aspherical Riemannian manifold of
dimension at least two admits infinitely many geometrically
distinct prime closed geodesics.
\end{maintheorem}

\begin{remark}
If $\pi_1M$ is a torsion group, then $M$ admits infinitely many
geometrically distinct contractible closed geodesics. Indeed,
every closed geodesic has a contractible iterate with the same image.
\end{remark}

The case of interest here is that of an infinite fundamental
group. The universal cover is then noncompact. Even if its
homology is finitely generated and each deck transformation
is homotopic to the identity, there need be no choice of
these homotopies compatible with multiplication in the group.
Several of the constructions below concern precisely this
difficulty.

\subsection{Outline of the proof}
Suppose that $M$ has only finitely many closed geodesic images.
Write $n=\dim M$, $\widetilde M$ for its universal cover and $G=\pi_1 M$ for the group
of deck transformations. We outline the proof for infinite $G$.

\subsubsection*{The case $\Z\subset\pi_1M$}
Fix $a\in G$ of infinite order.
In Section~\ref{sec:length} we show that the translation length
$\tau(a)=\lim_{k\to\infty}d(z,a^kz)/k$, $z\in\widetilde M$, is positive. In the proof of the Bass trace conjecture
\cite{Bass}, the finite support of the entries of an idempotent
matrix over $\mathbb C[G]$ controls the supports of certain
simplicial cycles. Here a length bound linear in the homological
degree plays the same role. By adapting the proof of
\cite[Theorem~2.1]{Bass}, we show that for any infinite-order
element $b$ the Euler class of the rotation
action on the component $[b]$ is nilpotent over $\Q$.
If $a$ had zero translation length, finiteness of the set of closed geodesic
images would give such a $b$ admitting a $p$th root for
infinitely many primes $p$. Restriction to the corresponding
cyclic subgroups would show that every positive power of the
integral Euler class has infinite order, contradicting rational
nilpotence by finite generation of homology in each degree.

The powers $a^l$, $l\ge1$, therefore determine pairwise distinct
components. In Section~\ref{sec:reduction} we use the theorem of
Macarini and Mazzucchelli \cite[Theorem~5.1]{redMM} to deduce that $a_*^l-1$ is invertible
on every higher homotopy group of $\widetilde M$ for every $l\ge1$.
Suppose $\pi_{s+1}\widetilde M$ is the first nonzero such group.
We bound the rank of the image of spheres in the relative
homology of the free loop space of $\widetilde M$ over each
prime field. The proof uses products of wedges of spheres of
bounded dimension with arbitrarily many summands.
In particular $(\pi_{s+1}\widetilde M)\otimes_{\Z}\F_p$
is finite dimensional for each prime $p$. Some power of $a_*$ must
then act as the identity modulo $p$, forcing this reduction to
vanish. Finite generation over $\Z G$ and the rational rank
bound rule out the remaining possibility of a nonzero divisible
group. Thus $\widetilde M$ would be contractible, contrary to
non-asphericity. Hence $G$ must be a torsion group.

\subsubsection*{The case where $\pi_1M$ is an infinite torsion group}
The rank bound of Proposition~\ref{prop:rankbound} leads to a finite
CW model of $\widetilde M$, trivial
deck action up to homotopy after a finite cover, and
$\chi(\widetilde M)=0$.

We next show that the $\F_2$-cohomology of $\widetilde M$ is singly
generated. By McCleary's mod $p$ theorem, as stated in \cite[Theorem~1]{rankSan},
it suffices to bound the Betti numbers of $\Omega \widetilde M$ over $\F_2$.
The bound from the length filtration, however, is for the
component $\La_{[1]}M$ of contractible loops in $M$. We use two
constructions to pass from this bound to the one for $\Omega \widetilde M$.
The first takes a representation of the
characteristic algebra of based loop chains, obtained by
setting the differentials of the free generators equal to
zero. Inserting finite-rank operators between segments of a
loop allows one to detect individual matrix entries by
traces. A cyclic power makes these tests available over the
fundamental class of $M$. The cyclic bar construction in the
trace map leads naturally to the topological Hochschild homology
of $\F_2$. A computation in Lemma~\ref{det:unit} shows that the
homology class used to detect the matrix entries retains its full
order under the unit map after passing to homotopy orbits under the cyclic subgroup $C_{2^q}\subset S^1$. This gives a dimension bound for
certain quotients of the Pontryagin algebra. The second
construction uses the complete resolution for the group
of order two to study successive images of the map dual
to squaring. Two independent generators in an appropriate
Hopf quotient would give polynomial-valued maps with
unbounded ranks in the first construction. The resulting
bound on generators and an argument with central elements
give bounded Betti numbers for the based loops themselves.
The single generator of $H^*(\widetilde M;\F_2)$ must have odd degree
since $\chi(\widetilde M)=0$. The Adem relations then force its square to vanish.
Thus $\widetilde M$ has the $\F_2$-homology of a sphere of odd dimension $d$.

\subsubsection*{Reversal and the length filtration}
We now compare reversal on the full contractible component
with reversal on a finite number of pairs of length sublevels.
On both sides we use
\[
  H_*(\Omega \widetilde M;k)=k[T],\qquad |T|=s=d-1,\qquad k=\F_2 .
\]

On a vector space with involution $\rho$ put
\[
           N=1+\rho,\qquad H_N=\ker N/\im N.
\]
Write $h_N=\dim H_N$. Two basis elements interchanged by
$\rho$ contribute zero. A fixed basis element in a
one-dimensional summand contributes one. The local groups
of an oriented closed geodesic and its reverse are interchanged.
The difficulty is that the image of a connecting map can be a
diagonal line in such a pair.

There are only finitely many ratios $\lambda$ of length to
positive mean index for the contributing primes. Choose $0<a<c$
with $c/a$ so close to one that the contributions for distinct
ratios in the interval $(2^j a,2^j c)$ are separated in degree
for large $j$. For this comparison we lift the contractible
loops, adjoin an additional point of $\widetilde M$ and divide by simultaneous
deck transformations. Write $\mathcal X^{<l}$ for the resulting
space below length $l$ and $b$ for projection of the additional
point to $M$. The point stays fixed under rotation and reversal.
In particular half rotation fixes only repetitions whose roots
close on $\widetilde M$, even if $G$ has elements of order two. With a
finite system $B$ of coefficients we prove
\[
   h_N\big(H^*(\mathcal X^{<2^jc},\mathcal X^{<2^ja};b^*B)\big)
                                      =o(2^j).
\]
To prove this, compare the two lengths $l$ and
$2l$ as in the sphere argument of \cite[Theorem~3.7(iv) and \S\S9--10]{OpenAI}.
In that argument, cup product with the evaluation class vanishes on the
reflection-equivariant relative cohomology across each positive critical level.
Here the corresponding class $z$ has degree $d$, the dimension
of the homology sphere, and still acts nontrivially on the
fiber of additional points even over one loop. We instead
use the fact that reversal exchanges the two oriented circles.
Inserting the based generator and rotating the loop give a
projection onto one of two summands related by multiplication
by $z$. This holds outside a set of $o(2^j)$ degrees. A
mapping cone bounds the total $h_N$ by the sum of the failures
of certain local subspaces to split according to orientation,
up to an error of the same order. By localization, almost
every such failure must already occur at half the length.
Here finiteness controls both the local dimensions and the
spacing of the critical lengths. Summing over the whole
interval gives Proposition~\ref{finish:vanishing}.

\subsubsection*{The global obstruction}
Finally, we choose a sequence of degrees $s j_l$ tending to infinity so
that $2^l$ divides $j_l$. In a fixed range about these degrees
all contributing lengths lie in disjoint intervals about the
$\lambda s j_l$, one interval for each ratio. The preceding
estimate lets us choose the degrees so that the groups for
each interval have $H_N=0$ in every fixed shift for large $l$.

A finite number of such intervals can still leave fixed
summands on the full space. To retain information across
the filtration we use the generator $w$ in degree one of
the cohomology of the group generated by reversal. If a complex has
$H_N=0$ on ordinary cohomology, $w$ acts by zero on its
homotopy fixed cohomology. For a filtration with $m$ such
quotients the same is true of $w^m$. We therefore seek a
class on the full space on which \emph{every} power of $w$
is nonzero.

To produce this class we remove the positive divided powers
in based loop cohomology. With the degree $s j_l$ shifted
to zero the class dual to $T^{j_l}$ will survive, whereas
the class dual to $T^{j_l+r}$ for any fixed $r\ne0$ eventually
becomes divisible by a fixed positive divided power. This
is the binary digit calculation of Section~\ref{sec:global}.
We implement the quotient by a derived tensor product so
that the triangles of the length filtration persist. We
include as a variable a pointed identification of the
localized cover with the localized sphere. This gives
the action of the same based loop cochain algebra on all
the pairs. Only finitely many degrees of the coefficients
of this additional variable are used at a time.

The point to check is that the quotient on each interval
still has $H_N=0$. Insert a family representing $T$, and
slide the insertion through a second loop while keeping
that loop as a separate variable. This gives a splitting
for multiplication by each successive binary generator,
compatible with reversal. On the full space, restriction
over a single point with one chosen identification detects
a trivial equivariant summand after tensoring. Thus every
power of $w$ survives, giving the contradiction.

\subsection{Organization of the paper}
Sections~\ref{sec:length} and \ref{sec:reduction} establish
Corollary~\ref{cor:reduction}. Sections~\ref{alg:conventions}
and \ref{sec:detect} concern the characteristic algebra and
prove Theorem~\ref{alg:detect}. The cyclic operations of
Sections~\ref{tr:core} and \ref{tr:bounds} are used in
Sections~\ref{rank:quotient}--\ref{rank:order} to prove
Theorem~\ref{rank:estimate}. Section~\ref{rank:after}
concludes the reduction to the homology of an odd sphere.
Readers interested in the argument under this last hypothesis
can proceed from Proposition~\ref{prop:local} to
Section~\ref{sec:sphere}.

Sections~\ref{ins:family}--\ref{ins:filtered} construct the
coefficients and the insertion operations. Sections~\ref{sec:circle}
and \ref{sec:restriction} compare restriction at two successive
scales, and Section~\ref{sec:finish} concludes the estimate
for reversal. Section~\ref{sec:limits} assembles the length
filtration in the chosen sequence of degrees.
Sections~\ref{sec:powers} and \ref{sec:global} compute the
effect of the derived tensor product on the relative groups
and on the full space, respectively.

\subsection{Notation and conventions}\label{sec:notation}
Throughout, $M$ is a closed connected Riemannian manifold of
dimension $n\ge 2$. All metrics are smooth. Put $\T=\R/\Z$, and let $\La M$
denote the space of $H^1$ loops $\gamma:\T\to M$. We write
$\operatorname{ev}_0\colon\La M\to M$ for evaluation at time zero and
$\Omega_x M=\operatorname{ev}_0^{-1}(x)$ for loops based at $x$.
For $b\in G=\pi_1 M$ write $\La_{[b]}M$ for the component
of free loops in the conjugacy class of $b$. In particular,
$\La_{[1]}M$ is the component of contractible loops. Write
\[
 L(\gamma)=\int_0^1|\dot\gamma(t)|\,dt,\quad
 E(\gamma)=\int_0^1|\dot\gamma(t)|^2\,dt,\quad F=\sqrt E .
\]
For $0<l\le\infty$, put
$\La_{[b]}^{<l}M=\{\gamma\in\La_{[b]}M:L(\gamma)<l\}$.
We call $l>0$ regular if $l$ is a regular value of $F$ in the
component under consideration.
The circle acts by translation of the parameter. We use
$\rho\gamma(t)=\gamma(-t)$ and $I_m\gamma(t)=\gamma(mt)$ for
reversal and iteration. We use the same notation on the universal cover $\widetilde M$,
equipped with the lifted metric. When the basepoint is understood,
we simply write $\Omega\widetilde M$. The covering projection induces
an identification $\La\widetilde M/G\cong\La_{[1]}M$.
The group $G$ acts diagonally on $\La\widetilde M\times\widetilde M$. Put
\[
 \mathcal X=(\La\widetilde M\times\widetilde M)/G,\qquad
 \mathcal X^{<l}=(\La^{<l}\widetilde M\times\widetilde M)/G.
\]
Rotation and reversal act on the first factor and fix the second.
A critical circle is the
circle of translates of a nonconstant critical loop of $E$.
Unless otherwise specified, homology is singular homology.
In the algebraic arguments all tensor products without a
subscript are over the indicated ground field. The definitions
of letters used locally in a section, in particular the
filtrations on chain complexes, will be given there.

\section{The length filtration and elements of infinite order}\label{sec:length}

\subsection{Ordinary local homology}
We first give two consequences of the assumption that the number of
closed geodesic images is finite. We use the first one also for
noncontractible loops.

\begin{proposition}\label{prop:local}
Suppose there are only finitely many closed geodesic images.
\begin{enumerate}
\item For each $b\in G$ there is a constant $C_b$ such that for
every $j\ge 0$ some regular $l\le C_b(j+1)$ gives an isomorphism
on integral homology in degrees $\le j$ from the sublevel $F<l$
in $\La_{[b]}M$ to the full component.
\item For each field $k$ there are a finite set $\mathcal R$ of
positive real numbers and a constant $C$ with the following property.
At any positive critical length $h$ in $\La_{[1]}M$, each oriented critical circle
with nonzero local homology contributes in total dimension at most
$C$, in degrees $i$ satisfying
\begin{equation}\label{eq:support}
                    |i-h/\lambda|\le C
\end{equation}
for some $\lambda\in\mathcal R$ depending only on the prime geodesic.
For $0<a<c\le\infty$ with $a$ regular and $c$ either regular or infinite,
the dimensions of
$H_i(\La_{[1]}^{<c}M,\La_{[1]}^{<a}M;k)$ are bounded independently of $i,a,c$. The same
holds for $H_i(\La_{[1]}^{<c}M;k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
The iterates of finitely many oriented primes give all the positive
critical circles. Indeed, if two prime geodesics have the same image,
subdivide each into finitely many embedded arcs. Some arc of one
contains an open subarc of the other, by the Baire category theorem
on a compact interval. Uniqueness of the geodesic with given initial
velocity identifies the unit-speed parametrizations up to translation
and reversal.

Write $O$ for the critical circle of an iterate $I_m\gamma$ of length
$h=mL(\gamma)$. We use the local homology of the whole circle,
\[
 H_*^{\mathrm{loc}}(O;R)=H_*(\{F<h\}\cup O,\{F<h\};R).
\]
The inclusion at a critical level gives the direct sum of these groups
as the relative homology between neighboring regular levels. The sum
restricts to any component. We use \cite[Lemmas~4.5--4.7]{Wang}
for this assertion and the iteration estimates. The splitting in
Lemma~4.6 there uses the inclusions of pairs, deformation and excision,
so it holds integrally as well. The estimates for a field give
\[
 H_i^{\mathrm{loc}}(O;k)\ne0\ \Longrightarrow\
 |i-m\alpha(\gamma)|\le n,\qquad
 \sum_i\dim_k H_i^{\mathrm{loc}}(O;k)\le B_\gamma(k),
\]
where $\alpha(\gamma)=\lim_{r\to\infty}\operatorname{ind}(I_r\gamma)/r$
and $B_\gamma(k)$ is independent of $m$.
The support estimate holds over $\Z$ since local homology is finitely
generated and the bound holds over $\Q$ and all prime fields. For
finite generation, the relative group across the level is the homology
of a pair of spaces of finite CW type. Indeed on a bounded energy
sublevel subdivide into enough equal intervals that each arc lies
in a strongly convex ball, and replace an increasing initial part of
each arc by the minimizing chord in its allotted time. This is an
energy nonincreasing deformation to short polygons. At a regular
cut the closed polygon sublevel is a compact manifold with boundary,
and its interior is homotopy equivalent to it.

If $\alpha(\gamma)=0$, every iterate has index zero. If the
index form were negative on a periodic vector field along one
iterate, we could repeat the field over $N$ periods and cut it off
on the first and last periods. At fixed speed the cutoff
changes the index form by a bounded amount, so it remains negative
for large $N$. Putting copies on disjoint blocks of
$N$ periods would give positive mean index. By Bangert--Klingenberg
\cite[Theorem~3]{BK} in the manifold case of
\cite[Theorem~3.1 and \S7.2]{Lange}, a closed geodesic with all
iterates of index zero which is not an absolute minimum in its
component has zero integral local homology under our finiteness
assumption. See \cite[Remark~1, (1)]{SZ} for the integral visibility
condition. Apply this assertion to the iterate itself. In a fixed
component this eliminates every such circle above the minimum, and
in $\La_{[1]}M$ it eliminates all of them. The local homology of
these circles also vanishes over every field by the universal
coefficient theorem.

For each prime with $\alpha(\gamma)>0$ put $\lambda=L(\gamma)/\alpha(\gamma)$.
The list of these numbers is finite. Above the minimum in a fixed
component and above $\max_\lambda\lambda(j+1+n)$ there is no
contribution in degrees through $j+1$. If the list is empty use zero
for this maximum. Choose a regular value $l$ within one unit above the larger
of these two bounds. The exact sequences of triples and passage to the increasing
union give (1). For a fixed $i$ and $\gamma$ only a bounded number
of positive integers $m$ satisfy $|i-m\alpha(\gamma)|\le n$ when
$\alpha(\gamma)>0$. Summing over the primes proves the dimension
bounds for $F$-sublevels, including the contribution of the
constant loops in the absolute case.

Here is the comparison with length sublevels we shall use. For a
nonconstant loop of length $l$ choose the nondecreasing lift $g$
of the arclength parameter with $g'=|\dot\gamma|/l$ and
$\int_0^1(g(t)-t)\,dt=0$. Define
\[
 g_r(t)=(1-r)t+rg(t),\qquad \gamma_r(g_r(t))=\gamma(t),
 \qquad 0\le r\le1 .
\]
At $r=1$ the definition is unambiguous on constant intervals and
the resulting loop has constant speed $l$. Fix constant loops.
This construction commutes with rotations, reversal and iteration.
It preserves length and does not increase energy, since for $r<1$
\[
 E(\gamma_r)=\int_0^1\frac{|\dot\gamma|^2}
                   {1-r+r|\dot\gamma|/l}\,dt
 \le (1-r)E(\gamma)+rl^2 .
\]
The inequality follows by convexity, assigning zero to the integrand
where $\dot\gamma=0$. Under convergence in $H^1$, the normalized lifts
converge uniformly at a nonconstant limiting loop. Passing to limits
of preimages gives uniform convergence of the reparametrizations
even at $r=1$. The integrals converge by uniform integrability away
from $r=1$ and by $l^2\le E(\gamma_r)\le l^2/r$ near $1$.
At constant limits use the energy bound. In an isometric embedding,
weak convergence of derivatives and convergence of their norms give
strong convergence. Thus the inclusion
$(\{F<c\},\{F<a\})\hookrightarrow(\{L<c\},\{L<a\})$
is an $O(2)$-equivariant homotopy equivalence. On
$\La\widetilde M\times\widetilde M$ the homotopy
$(\gamma,x)\mapsto(\gamma_r,x)$ commutes with the diagonal action of $G$.
\end{proof}

\subsection{A vanishing result for simplicial chains}
We next explain the link between length and the order of an
element of $G$. Suppose that an element of infinite order has zero
translation length. Finiteness of the set of closed geodesic images will
give an element of infinite order which is a $p$th power for
arbitrarily large primes $p$. In its component, iteration then
detects every power of the Euler class of the rotation action.
We shall obtain the opposite conclusion by recording, in a Schreier graph,
the vertices associated to a lift of the loop. By Proposition~\ref{prop:local}(1),
the number of vertices needed in degree $q$ grows at most linearly
in $q$. The next lemma gives the corresponding vanishing result
in high degrees.

We need a variation of \cite[Theorem~2.1]{Bass}. The vertices
selected by a chain can omit some vertices of a connected graph.
The following estimate accounts for the distances between the
remaining vertices.
Let $V$ be the vertex set of a countable connected graph of degree at most $D\ge2$,
with graph distance $d$. Suppose a countable group $H$ acts by graph automorphisms,
freely on $V$. Write $\Delta(V)$ for the full simplex on $V$. For $s\ge1$ let $K_s$ be
the simplicial subcomplex consisting of all finite vertex sets contained in a
connected set of at most $s$ vertices. All simplicial chains in the next lemma are
ordinary finite chains with complex coefficients, with the usual orientation signs.
The subscript $H$ denotes coinvariants.

\begin{lemma}\label{sp:sparse}
Fix $K\ge1$. For all sufficiently large $q$ depending only on $K,D$, inclusion induces the zero map
\[
 H_q\big(C_*(K_{\lfloor Kq\rfloor+1})_H\big)
 \longrightarrow H_q\big(C_*(\Delta(V))_H\big).
\]
\end{lemma}
\begin{proof}
Take a finite coinvariant $q$-cycle in the domain, and let $P$ be the subcomplex
generated by its top simplex representatives and their $H$-translates. It has finitely
many simplex orbits. The chain remains a cycle in $C_*(P)_H$, since the span on
simplices of $P$ is an $H$-invariant direct summand of oriented chains in each degree.
We verify the geometric hypotheses used in the proof of \cite[Theorem~2.1]{Bass} for
$P$.

Identify points of $|P|$ with finitely supported probability vectors on $V$ and use the transportation metric
\[
 \rho_q(x,y)=q^{-1/2}\sup_{\operatorname{Lip}(f)\le1}\sum_{v\in V} f(v)(x_v-y_v).
\]
Every top simplex has graph diameter at most $Kq$. Taking $f=-d(\,\cdot\,,\supp x)$
in the supremum shows that any simplex meeting the
$\rho_q$-ball of radius $R$ about $x$ has a vertex within graph distance $R\sqrt q$ of
$\operatorname{supp}x$. All its vertices are therefore in the graph neighborhood of
radius $R\sqrt q+Kq$ of that finite set. This gives the properness, finite stars and
finite neighborhoods of \cite[Lemma~3.1]{Bass}, with $Kq$ in the diameter bound.
Setwise stabilizers of nonempty simplices are finite by freeness on vertices. The
piecewise-affine description of $\rho_q(x,\cdot)$ on each simplex follows from the same finite
Lipschitz polytope as in \cite[Section~3.1]{Bass}.

For every top simplex $\sigma$, form the complete graph on its own $q+1$ vertices,
assigning edge $vw$ the weight $d(v,w)$. A tree connecting a containing connected set
has at most $Kq$ edges. Traversing this tree twice and recording the marked vertices
in order of first appearance gives a path on $V(\sigma)$ of total weight at most
$2Kq$. Hence each minimum-weight spanning tree on $V(\sigma)$ has edge lengths
$d_1,\ldots,d_q\ge1$ with sum at most $2Kq$. For each such tree put the Euclidean
structure on the affine span of $\sigma$ in which the edge vectors $\delta_v-\delta_w$
are orthogonal and have their respective lengths $d_i$. Average the resulting area
functionals over all its minimum trees, which makes the construction equivariant. A
linear branch of $\rho_q(x,\cdot)$ has derivative along a unit tree-edge vector of
absolute value at most $d_i/(d_i\sqrt q)=q^{-1/2}$. Its gradient and its tangential
gradients have norm at most one. The tree-edge basis has change-of-basis determinant
$\pm1$ from the usual simplex edge basis. The volume in each tree metric is
consequently bounded by
\[
 \frac{\prod_{i=1}^q d_i}{q!}\le \frac{(2K)^q}{q!}.
\]

Each vertex $v$ belongs to at most
$\sum_{j=0}^{\lfloor Kq\rfloor}D^{2j}2^{j+1}$ simplices of dimension $q$. Indeed, enumerate connected sets of
$j+1$ vertices containing $v$ by walks of length $2j$ from $v$ (double a spanning
tree), then take subsets. There are at most $(q+1)D^{\lfloor R\sqrt q\rfloor+1}$
choices of a vertex within distance $R\sqrt q$ of $\operatorname{supp}x$. Thus the sum
of the top-dimensional areas in any $\rho_q$-ball of radius $R$ is at most
\[
 \frac{(q+1)D^{\lfloor R\sqrt q\rfloor+1}(2K)^q}{q!}
 \sum_{j=0}^{\lfloor Kq\rfloor}D^{2j}2^{j+1}.
\]
The factor $(2K)^q\sum_j D^{2j}2^{j+1}$ is bounded by $C^q$ for a fixed $C=C(K,D)$ and
all sufficiently large $q$. Choose fixed $R>r>0$ with $R-r>C$. The bound is strictly
smaller than $(R-r)^q/q!$ for all sufficiently large $q$, since $D^{R\sqrt q}(q+1)$
has subexponential growth.

This gives \cite[(3.6)]{Bass}. The proof using separating filtrations
in \cite[Sections 4--6]{Bass} now applies. In detail,
Section~4 uses local finiteness, properness of the metric action on neighborhoods and
the piecewise-affine distance cuts. The slicing estimate (5.8) uses the tangential
gradient bound simplex by simplex before averaging. Proposition~5.1 uses the strict
inequality above to bound the expected number of points of the
zero-dimensional stratum in each $q$-simplex. In Lemma~6.1, the
supports of the vectors assigned to the barycenters in an original
simplex lie within graph distance $\lceil 2R\sqrt q+Kq\rceil$
of its vertices. The flag-counting estimate and equivariant chain
comparison of Lemmas~6.2--6.3 are unchanged. Thus each invariant global $q$-cocycle
evaluates to zero on our coinvariant cycle. Since cochains over $\mathbb C$ detect
homology over $\mathbb C$, the claimed image is zero.
\end{proof}

\subsection{The Euler class on a component of the loop space}
For $b\in G$ let $P_b\widetilde M$ be the space of locally $H^1$
paths $c:\mathbb R\to\widetilde M$ satisfying $c(t+1)=bc(t)$.
For a space $Z$ with an action of a group $K$ write $Z_{hK}=EK\times_K Z$.

Suppose $M$ has only finitely many closed geodesic images.
Fix $b\in G$ of infinite order and put $Z_b=(\La_{[b]}M)_{hS^1}$.
For each $q\ge1$ take $s_q$ as in
Proposition~\ref{prop:local}(1) for $j=q+1$. The relative Serre
spectral sequence over $BS^1$ gives a surjection
\[
 H_q\big((\La_{[b]}M\cap\{F<s_q\})_{hS^1};\Z\big)
       \longrightarrow H_q(Z_b;\Z).
\]
In particular $H_q(Z_b;\Z)$ is finitely generated, since the sublevel has
finite CW type and the Serre spectral sequence of its Borel fibration
has finitely generated terms in each bidegree.
Put $C=C_G(b)$ and $H=C/\langle b\rangle$. The group $C$ acts freely on
$P_b\widetilde M$, and $(P_b\widetilde M)/C=\La_{[b]}M$ by path lifting.
Write $W_b=(P_b\widetilde M)/\langle b\rangle$. The parameter
translations on $P_b\widetilde M$ descend to an $S^1$-action on $W_b$ commuting with its deck
group $H$. The map $W_b\to \La_{[b]}M$ and its Borel construction are principal
$H$-coverings. Denote the classifying map of the latter by $\kappa_b:Z_b\to BH$.

Let $u\in H^2(Z_b;\mathbb Z)$ be the pullback of a generator of
$H^2(BS^1;\Z)$, and let $e_b\in
H^2(BH;\mathbb Z)$ classify the central extension with kernel $\langle b\rangle$ and
middle group $C$, using $b$ as generator. Then
\begin{equation}\label{sp:euler}
 \kappa_b^*e_b=\pm u .
\end{equation}
To see this, use a classifying map $M\to BG$ of the universal cover and its
equivariant lift. It induces the corresponding morphism of Borel coverings after
passage to continuous loops. The inclusion $\La M\hookrightarrow C^0(S^1,M)$ is
rotation-equivariant and a weak equivalence
(see Section~\ref{sec:finite}). In the case of $BG$ the component is $BC$
up to homotopy, via the usual twisted-path model in the contractible universal cover.
In its Borel fibration over $BS^1$, the boundary $\pi_2(BS^1)\to C$ evaluates the
rotation orbit on the underlying based loop, taking $1$ to $b$. It is injective. Hence
the Borel total space is a $K(H,1)$ and the cover above it is universal since the
monodromy on $C=\pi_1(BC)$ is the quotient $C\to H$. The map to $BS^1=K(\mathbb Z,2)$
gives the displayed central extension in its homotopy-fiber sequence. Pulling back
proves \eqref{sp:euler}, with the sign set by orientation conventions.

\begin{proposition}\label{sp:vanish}
If $M$ has only finitely many closed geodesic images, then
\[
 (\kappa_b)_*:H_q(Z_b;\mathbb Q)\longrightarrow H_q(BH;\mathbb Q)
\]
vanishes for all sufficiently large $q$.
\end{proposition}
\begin{proof}
Choose $x_0\in \widetilde M$ and $a>0$ such that the $G$-translates of $B(x_0,a)$ cover $\widetilde M$.
Normalizing the translates of a nonnegative continuous bump which is positive on this
ball and supported in $B(x_0,a+1)$ gives a $G$-equivariant locally finite partition of
unity indexed by $G$. Project the indices to $V=\langle b\rangle\backslash G$. We
obtain a continuous $H$-equivariant map
$f:\langle b\rangle\backslash \widetilde M\to\Delta(V)$.
Use the Schreier graph with edges given by right multiplication on $V$ for a finite
symmetric generating set augmented by all elements moving $x_0$ by at most $2a+4$. The
augmentation is finite by properness. Left multiplication by $H$ gives graph
automorphisms and is free on vertices.
In \cite[\S7]{Bass}, the same action of $H=C_G(b)/\langle b\rangle$ on
$V=\langle b\rangle\backslash G$ is used to construct cycles
in $C_*(\Delta(V))_H$ from paths joining $g$ to $bg$ in a Cayley graph of $G$. Here we use paths in $\widetilde M$
joining $y$ to $by$. Each $c\in W_b$ determines a loop
$\bar c$ in $\langle b\rangle\backslash \widetilde M$. Set
\[
 v(c)=\int_0^1 f(\bar c(t))\,dt\in\Delta(V).
\]
We integrate each coordinate separately. Local finiteness and compactness of the arc
give finite support, locally uniformly in $c$. Thus $v$ is continuous, $H$-equivariant
and invariant under rotation.

For $c\in W_b$, choose a representative $\widetilde c\in P_b\widetilde M$.
If $L(\widetilde c|_{[0,1]})\le L$, subdivide this path into at most
$\lceil L\rceil+1$ arcs of length at most one. At the endpoints choose orbit centers
within distance $a$. Consecutive centers give adjacent or equal vertices in $V$. Each
bump that meets the lifted curve has center within $2a+2$ of one of the chosen
centers. The support of $v(c)$ therefore lies in a connected set of at most
$(D+1)(\lceil L\rceil+2)$ vertices, where $D$ bounds the graph degree. For $L=s_q$
from the choice above, this number is at most $\lfloor Kq\rfloor+1$ for a single $K$
independent of $q$.

Since $L\le F$, the map $v$ induces an $H$-equivariant map
from the principal $H$-cover over
$(\La_{[b]}M\cap\{F<s_q\})_{hS^1}$ to $K_{\lfloor Kq\rfloor+1}$.
Passing to homotopy orbits under $H$ gives a factorization of
$\kappa_b$ on this sublevel, up to homotopy, through
\[
 (K_{\lfloor Kq\rfloor+1})_{hH}\longrightarrow \Delta(V)_{hH}\simeq BH.
\]
Indeed, the $H$-homotopy quotient of the principal covering space is homotopy
equivalent to its quotient, and projection to $BH$ classifies that covering. Over
$\mathbb C$ the equivariant cellular spectral sequence for a simplicial $H$-complex
with finite simplex stabilizers identifies its Borel homology with the homology of its
oriented simplicial coinvariants. Inversions act with the orientation sign. Each
simplex orbit gives an induced module from its finite stabilizer, which is projective
in characteristic zero. This gives the identification naturally for the inclusion into
$\Delta(V)$. Lemma~\ref{sp:sparse} annihilates the indicated map in degree $q$ for
every large $q$. Surjectivity from the sublevel then proves the assertion over
$\mathbb C$, hence over $\mathbb Q$.
\end{proof}

\begin{proposition}\label{prop:stable}
If $M$ has finitely many closed geodesic images, every element
$a\in G$ of infinite order has positive translation length
$\tau(a)=\lim_{k\to\infty} d(z,a^kz)/k$ on $\widetilde M$. In particular
its distinct positive powers are pairwise nonconjugate.
\end{proposition}

\begin{proof}
Fix $b\in G$ of infinite order. Proposition~\ref{sp:vanish} and \eqref{sp:euler} imply
$u^j=0$ in $H^{2j}(Z_b;\mathbb Q)$ for all large $j$. If $x^p=b$ for a prime $p$, the
$p$th iterate of any smooth loop representing $x$ is a point of $\La_{[b]}M$ fixed by
$C_p\subset S^1$. The resulting map $BC_p\to Z_b$ pulls $u^j$ back to a generator of
$H^{2j}(BC_p;\mathbb Z)=\mathbb Z/p$ for every $j>0$. If there were infinitely many
such primes, every $u^j$ with $j>0$ would have infinite order and hence remain nonzero
rationally by finite generation of the integral homology of $Z_b$ and the universal
coefficient theorem. Thus $b$ has a $p$th root for only finitely many primes $p$.

The limit defining $\tau$ exists by subadditivity, is independent of
$z$, and is conjugacy invariant, with $\tau(a^k)=k\tau(a)$ for $k\ge1$.
It suffices to exclude $\tau(a)=0$ for $a$ of infinite order.
Suppose this equality holds. For $x\in G$ let $\ell([x])$ be the least length
in the free homotopy class $[x]$. Since
$k\tau(x)\le\ell([x^k])\le d(z,x^kz)$, we have $\ell([x^k])/k\to\tau(x)$.
For $x\ne1$ a constant-speed minimizer is an iterate $I_m c$ of an
oriented prime closed geodesic $c$. If $c$ represents $[g]$, then
$[x]=[g^m]$ and $\ell([x])=mL(c)$. If $\tau(x)=0$, then $\tau(g)=0$,
so $\ell([g^m])/m\to0$ as $m\to\infty$. Thus only finitely many
iterates of this $c$ minimize length in their classes.
Since there are only finitely many prime geodesic images, only finitely many conjugacy
classes have translation length zero. In particular $\{[a^j]:j\ge1\}$ is finite. Choose a
minimal nonempty subset $S\subseteq\{[a^j]:j\ge1\}$ invariant under the power maps
$P_m([x])=[x^m]$, $m\ge1$. Since the maps commute, $P_m(S)$ is
invariant under all of them, so $P_m(S)=S$. For any $[b]\in S$
and any prime $p$ we have $b=gx^pg^{-1}=(gxg^{-1})^p$ for some
$g,x\in G$. Thus $b$ has infinite order and a $p$th root for every prime $p$,
a contradiction.
\end{proof}

\section{The homotopy groups of the universal cover}\label{sec:reduction}

\subsection{Finite approximations}\label{sec:finite}
We continue to assume that there are only finitely many closed
geodesic images. In this section we prove that if $\widetilde M$ is
noncontractible, then $G$ is a torsion group. In the infinite torsion
case we prove that $\widetilde M$ has finite CW homotopy type and, after passing
to a finite cover of $M$, every deck transformation of $\widetilde M$ is
homotopic to the identity. See Corollary~\ref{cor:reduction}.

Recall that $\La_{[1]}M$ is the component of the contractible loops.
Lifting loops with a specified initial point gives a $G$-cover
$\La \widetilde M\to \La_{[1]}M$, the pullback of $\widetilde M\to M$ by $\operatorname{ev}_0$.
For homotopy calculations we can use continuous loops throughout.
Indeed, on compact families one can replace sufficiently short
successive arcs by minimizing geodesic segments. Replacing progressively
longer initial subarcs in each subdivision interval gives the homotopy,
continuous also in $H^1$ for families of $H^1$ loops.

\begin{lemma}\label{red:finite}
For every $D\ge 1$, a finite connected CW complex admits a
$D$-connected map to $\La_{[1]}M$.
\end{lemma}
\begin{proof}
Apply Macarini--Mazzucchelli \cite[Lemma~4.1]{redMM} to the identity
isometry, each of the finitely many oriented prime geodesics of period
one, and disk dimensions $1,\ldots,D$. All the iterates have isolated
critical circles. Take a regular energy value $a>0$ above the energies
of the finitely many exceptional iterates. We claim that
$\La_{[1]}M\cap\{E\le a\}\to \La_{[1]}M$ is $D$-connected.

Indeed, suppose that a map of a disk of one of these dimensions with
boundary in the sublevel cannot be deformed into it relative to the
boundary. The infimum of the maximum energies in this relative
homotopy class is a critical value $c>a$, by the deformation lemma for
the energy. Here we use regularity of $a$ and the Palais--Smale condition.
As in the proof of \cite[Theorem~5.1]{redMM}, take disjoint sufficiently
small neighborhoods of the critical circles at $c$. Choose smaller
neighborhoods so that a path from any of them to the outside of
the corresponding larger one has length at least $\delta>0$.
With respect to the complete $H^1$ metric of
\cite[\S4.2]{Wang}, use the bounded vector field $-\nabla E/(1+\|\nabla E\|^2)$,
cut off to zero near $\{E\le a\}$ and unchanged on a small
closed band about $c$ with no other critical values. Outside
the smaller neighborhoods the energy decreases there at a rate
bounded below by some $\epsilon_0>0$ by Palais--Smale. Flow for
time $0<t<\delta$ from a representative with maximum less than
$c+t\epsilon_0$ and below the upper end of the band. Every
point ending at or above $c$ must have entered a smaller
neighborhood, so it ends inside a larger one by the speed
bound. The disk boundary stays fixed.

To apply the cited lemma separately to each
circle, enclose the compact portion of the disk at or above $c$ for
this circle in the interior of a compact domain mapped to the
corresponding neighborhood. The domains may be taken disjoint and
away from the boundary of the disk. Their boundaries map strictly
below $c$. Intersect each neighborhood with $\{E>c-\epsilon\}$
for sufficiently small $\epsilon>0$ to miss these boundary images,
retaining every point of the disk image in that neighborhood at
or above $c$. The lemma lowers the maximum below
$c$, a contradiction. This argument includes paths with prescribed
endpoints. Since $\La_{[1]}M$ is connected, the sublevel is connected.

For a sufficiently fine uniform subdivision, the Cauchy--Schwarz
inequality puts each successive arc in a ball of radius less than the
convexity radius. The replacement above does not increase energy and
retracts the sublevel onto the corresponding broken geodesics. In the
vertex coordinates this is a compact smooth manifold with boundary,
since interior critical points of the broken geodesic energy are smooth
closed geodesics and $a$ is regular. This proves the lemma.
\end{proof}

\subsection{Spheres in the based loop space}
For $s\ge1$ and $k=\Q$ or $\F_p$, consider the map
\begin{equation}\label{red:spherical}
 \pi_{s+1}\widetilde M=\pi_s(\Omega \widetilde M)\longrightarrow
 H_s(\Omega \widetilde M;k)\longrightarrow H_s(\La \widetilde M,\widetilde M;k).
\end{equation}
The arrows are the Hurewicz map with coefficients in $k$ and the
map induced by inclusion, respectively.
\begin{proposition}\label{prop:rankbound}
If $M$ has only finitely many closed geodesic images, the image
of \eqref{red:spherical} spans a finite-dimensional $k$-vector space
for every $s\ge1$ and every prime field $k$.
\end{proposition}

We give the proof in several steps. We use $n+1$ families of based
loops, each parametrized by a wedge of spheres. The number of spheres
in each wedge will be chosen after applying Lemma~\ref{red:finite}.
The product of the wedges has dimension $s(n+1)$, independent of this number.
On an iterated mapping cone we construct $n+1$ operators whose
composite takes the class of a product cycle to the class of a
point up to sign. We cover the product by $n+1$ subcomplexes and
show that the $i$th operator is chain homotopic to a map that
vanishes over the $i$th subcomplex and preserves chains over the
others. The composite of these maps is zero on chains.

\subsubsection{A cover of the product}
Put $m=n+1$ and take $D=sm$ in Lemma~\ref{red:finite}. Write
$K\to \La_{[1]}M$ for the resulting map and $\widehat K\to\La \widetilde M$ for its
pullback to the covers, which is also $D$-connected. Let
\[
 W=H_s(\La \widetilde M,\widetilde M;k),\qquad h:\widehat K\longrightarrow\La \widetilde M
                  \xrightarrow{\operatorname{ev}_0}\widetilde M.
\]
Lift to $\widetilde M$ the open vertex stars in the barycentric subdivision of a
finite smooth triangulation of $M$. They form $m$ families of pairwise
disjoint open sets, by the dimension of the simplex corresponding to
each vertex. There is an integer $b$ such that for each such star $U$,
\begin{equation}\label{red:stars}
       \dim_k\im\big(H_s(h^{-1}U;k)\to W\big)\le b .
\end{equation}
Indeed $h$ is proper. The translates of a compact subset cover
$\widehat K$ and only finitely many translates of its image can meet
a given compact subset of $\widetilde M$. Thus $h^{-1}\overline U$ lies in a
finite subcomplex. Equivariance and the finite number of star orbits
give \eqref{red:stars}.

Suppose the assertion of Proposition~\ref{prop:rankbound} is false.
For $1\le i\le m$ choose $b+1$ based maps $S^s\to\Omega \widetilde M$ such that the
$m(b+1)$ images $v_{ia}$ in $W$, $1\le a\le b+1$, are linearly
independent. Write
\[
 V_i=\bigoplus_a k v_{ia},\qquad V=\bigoplus_i V_i,\qquad
 T_i=\bigvee_{a=1}^{b+1}S^s,\qquad T=\prod_i T_i.
\]
Concatenating the based loops in the order of the factors gives
$T\to\Omega \widetilde M\to\La \widetilde M$. Its restriction to each sphere is homotopic
to the original map into $\La \widetilde M$. Since $\dim T=sm$, it factors up
to homotopy through a map $f:T\to\widehat K$. Choose a linear
projection $W\to V$ which is the identity on $V$. The composite
\[
             H_s(T;k)\longrightarrow W\longrightarrow V
\]
defines a class $u\in H^s(T;V)$. It is the sum of the classes on
$T_i$ with values $v_{ia}$ on their respective spheres, by the
K\"unneth formula.

Triangulate each $T_i$ sufficiently finely, with an ordering of its
vertices. Use the product of the resulting simplicial sets for $T$,
so that every simplex lies in some $(hf)^{-1}U$. Taking all simplices
in the sets of a given family gives a cover of $T$ by $m$ subcomplexes
$A_1,\ldots,A_m$. On each connected component $B$ of any $A_j$,
the restriction of $u$ is zero after projection to $V/W_B$, where
\[
              W_B=\im\big(H_s(B;k)\to V\big),\qquad
              \dim_k W_B\le b.
\]
Indeed $hf$ maps $B$ into a single star, so \eqref{red:stars} applies.
The family of subspaces $W_B$ is finite.

\subsubsection{Lifting simplices}
Use normalized simplicial chains and cochains. Represent the class on
$T_i$ by an $s$-cocycle $u_i$ taking the value $v_{ia}$ on one
chosen top simplex of each sphere and zero on all other top simplices.
Choose the vertex orders so that these simplices occur with coefficient
one in the fundamental cycles. For $s=1$ choose the edges to end at
the wedge point, which we take last in the vertex order. Write
$\omega=\sum_i\operatorname{pr}_i^*u_i$.

For a vector space $L$ over $k$, put $e=s-1$ and let $S(L)$ be the
simplicial abelian group with $r$-simplices $Z^e(\Delta^r;L)$,
the simplicial cocycles of degree $e$. Form a simplicial set $P$
over $T$ by taking in dimension $r$ the pairs
\[
       (\sigma,\eta),\qquad
       \sigma\in T_r,\quad \eta\in C^e(\Delta^r;V),\quad
       \delta\eta=\sigma^*\omega .
\]
Faces and degeneracies use pullback of cochains. The group $S(V)$
acts by addition in the second coordinate. We have $P=\prod_i P_i$
where $P_i$ is the same construction on $(T_i,u_i)$ with coefficients
$V_i$. For a subcomplex $J\subset T$ let $P_J$ be its inverse image in $P$.
For each $B$ as above there is a map
\begin{equation}\label{red:equivariance}
             P_B\longrightarrow S(V/W_B)
\end{equation}
equivariant for $S(V)\to S(V/W_B)$. In fact the projected cocycle on
$B$ is $\delta\beta$ for some $\beta\in C^e(B;V/W_B)$. Send
$(\sigma,\eta)$ to the projection of $\eta$ minus $\sigma^*\beta$.

We use the shuffle product on normalized chains, followed by addition
or the action. Its naturality, associativity and symmetry with the
graded signs \cite[\S2.3]{redSS} make $C_*(S(V);k)$ a graded
commutative differential algebra and $C_*(P;k)$ a module over it.
For $v\in L$ let $z(v)\in C_e(S(L);k)$ be the $e$-simplex given
by the cochain with value $v$ on $[0,\ldots,e]$, minus
the simplex given by the zero cochain. This is a cycle, since all
corresponding faces agree. If $e=0$ this means $z(v)=[v]-[0]$ in
the group algebra $k[L]$.

Write $o_i\in P_i$ for the wedge point with zero cochain. We claim
\begin{equation}\label{red:orbit}
           z(v_{ia})[o_i]=0\quad\text{in }H_e(P_i;k).
\end{equation}
Lift the fundamental cycle of the $a$th sphere using zero cochains
except on the chosen simplex. There use the cochain taking the value
$v_{ia}$ on its zeroth face and zero on the other faces. The boundary
of the lifted chain is the difference of the two lifts of this
zeroth face, with cochains of values $v_{ia}$ and zero. For $s=1$
this is exactly the chain in \eqref{red:orbit}. For $s>1$ the bundle
over the face is the product of the face and $S(V_i)$. Projection to
the latter identifies the class of the difference with $[z(v_{ia})]$.
The zero section over the connected $(s-1)$-skeleton joins any vertex
of this face to $o_i$. Acting on the resulting path by the cycle
$z(v_{ia})$ proves \eqref{red:orbit}.

\subsubsection{Cycles acting on the lifts}
For each $B$ and $i$ choose a nonzero linear functional $\ell_{i,B}$
on $V$ vanishing on $W_B$ and on every $V_j$ with $j\ne i$. Indeed the projection of $W_B$ to $V_i$ has dimension at most
$b<\dim_k V_i$. In characteristic zero take $k'=\Q$ and
choose integers $c_{ia}$ so that
\[
            v_i'=\sum_a c_{ia}v_{ia}
\]
satisfies $\ell_{i,B}(v_i')\ne0$ for every $B$. This is possible since
the product of these finitely many linear forms is a nonzero
polynomial. In characteristic $p$ let
$k'=k(c_{ia})$ for algebraically independent $c_{ia}$ and use the
same formula for $v_i'$ in $V_i\otimes_k k'$. In either case
the images of the $v_i'$ in $(V/W_B)\otimes_k k'$ are linearly
independent for every $B$.

We now extend the chain coefficients to $k'$, keeping $V$ over $k$. Let
\[
  y_i=\sum_a c_{ia}z(v_{ia})\in C_e(S(V_i);k'),
\]
except that for $e=0$ in characteristic zero take
$y_i=[v_i']-[0]$. In this exception $v_i'$ is an integral combination
of the $v_{ia}$, so translating the boundaries in \eqref{red:orbit}
and adding them gives the same conclusion for $y_i$. In all cases
take $b_i\in C_s(P_i;k')$ satisfying
\begin{equation}\label{red:bounding}
                         d b_i=y_i[o_i].
\end{equation}
Use the inclusions $S(V_i)\to S(V)$ to let the cycles $y_i$ act on
$C_*(P;k')$ and on $C_*(P_J;k')$ for every subcomplex $J\subset T$.

Write $t_i$ for the action of $y_i$, a chain map of degree $e$.
The $t_i$ commute in the graded sense.

\subsubsection{A cap product over each component $B$}
For each $B$ we use \eqref{red:equivariance} and the functionals
$\ell_{i,B}$ to construct chain maps $D_i$ of degree $-e$ on
$C_*(P_B;k')$ satisfying
\begin{equation}\label{red:derivation}
                   D_it_j-(-1)^e t_j D_i=\delta_{ij}\id .
\end{equation}

Fix $B$ and put $\ell_i=\ell_{i,B}/\ell_{i,B}(v_i')$ for each $i$,
so that $\ell_i(v_j')=\delta_{ij}$. We regard $\ell_i$ as a
functional on $V/W_B$ with values in $k'$. On an $e$-simplex of $S(V/W_B)$ apply $\ell_i$ to
the value of the cocycle on the full simplex. This is an additive
$e$-cocycle, by definition of $S(V/W_B)$. Pull it back along
\eqref{red:equivariance} and take cap product on the front
$e$-face, leaving the back face. Denote the resulting map by $D_i^0$.
It commutes with the boundary with sign $(-1)^e$.

For $e>0$ take $D_i=D_i^0$. To verify \eqref{red:derivation} on a
simplex $\sigma$ of $P_B$, shuffle $y_j$ with $\sigma$, apply the
action and then cap with the cocycle above. By equivariance and
additivity, its value on the front $e$-face is the sum of the
contributions from the two factors. If steps from both factors occur
there, both projections are degenerate. The shuffles beginning with
all $e$ steps of the first factor contribute $\ell_i(v_j')\sigma$
in total, since each acting simplex has last vertex zero.
Those beginning with $e$ steps of the second factor contribute
$(-1)^{e^2}t_jD_i(\sigma)$ after summing over the remaining shuffles.

For $e=0$ let $T_v$ be translation by $v$. Then
$[D_i^0,T_v]=\ell_i(v)T_v$. Hence
$[D_i^0,t_j]=\delta_{ij}L_i$, where $L_i=T_{v_i'}$ in
characteristic zero and
\[
                  L_i=\sum_a c_{ia}\ell_i(v_{ia})T_{v_{ia}}
\]
in characteristic $p$. In the second case $L_i^p=1$ since
the translations commute, $pv_{ia}=0$ and the coefficients
sum to one. Thus $D_i=L_i^{-1}D_i^0$ works in either case.

\subsubsection{Proof of Proposition~\ref{prop:rankbound}}
We turn the local identities into a contradiction by taking the
successive mapping cones of the $t_i$. On any of the chain
complexes $C$ under consideration write the resulting complex as
\[
 \mathcal C(C)=\bigotimes_{i=1}^m (k'1\oplus k'\xi_i)\otimes C,
 \qquad |\xi_i|=s,\qquad
 d_{\mathcal C}=1\otimes d+\sum_i\partial_i\otimes t_i ,
\]
where $\partial_i$ sends $\xi_i$ to $1$ and $1$ to zero on
factor $i$. With the graded tensor signs, $d_{\mathcal C}^2=0$
and each $\partial_i\otimes 1$ is a chain map of degree $-s$.
On $\mathcal C(C_*(P_B;k'))$ this map is nullhomotopic. Indeed,
since $es$ is even, \eqref{red:derivation} gives
\[
 [1\otimes D_i,d_{\mathcal C}]
 =\sum_j\partial_j\otimes\big(D_it_j-(-1)^e t_jD_i\big)
 =\partial_i\otimes1.
\]
Abbreviate $\partial_i\otimes1$ to $\partial_i$.

For each $i$, define $\widetilde D_i$ on $C_*(P;k')$ by $D_i$ over
each component of $A_i$ and by zero on nondegenerate simplices whose
projections do not belong to $A_i$. Since $D_i^0$ sends each simplex
to zero or a scalar multiple of its back face and translations
preserve the projection to $T$, $\widetilde D_i$ preserves
$C_*(P_J;k')$ for every subcomplex $J\subset T$. So does each $t_j$,
since each shuffle projects to the original simplex or a degeneracy of it.
Put
\[
 H_i=1\otimes\widetilde D_i,\qquad
 R_i=\partial_i-[H_i,d_{\mathcal C}].
\]
Since $H_i$ has degree $1-s$, the graded commutator is
$[H_i,d_{\mathcal C}]=H_i d_{\mathcal C}+(-1)^s d_{\mathcal C}H_i$.
Thus $d_{\mathcal C}^2=0$ gives $d_{\mathcal C}R_i=(-1)^s R_i d_{\mathcal C}$,
and $R_i z-\partial_i z=(-1)^{s+1}d_{\mathcal C}H_i z$ for every cycle $z$.
Hence $R_i$ is a chain map inducing the same map as $\partial_i$ on
homology. It vanishes on $\mathcal C(C_*(P_{A_i};k'))$, which is
preserved by every $R_j$. For $x$ in this subcomplex,
$R_{i+1}\cdots R_m x$ still belongs to it, so $R_i\cdots R_m x=0$.
Since every simplex of $T$ belongs to some
$A_i$, these subcomplexes span $\mathcal C(C_*(P;k'))$. Thus
$R_1\cdots R_m=0$ on chains, and hence
\[
     \partial_1\cdots\partial_m=0
                  \quad\text{on } H_*(\mathcal C(C_*(P;k'))).
\]

On the other hand, for the single factor $P_i$, the chain
$\xi_i\otimes[o_i]-1\otimes b_i$ is a cycle by
\eqref{red:bounding}. Take the tensor product of these cycles,
bring the cone factors to the front with the graded signs and
apply the shuffle map to the chain factors to obtain a cycle in
$\mathcal C(C_*(P;k'))$. Since $S(V_i)$ acts only on the $i$th factor
of $P$, naturality, associativity and graded symmetry of the shuffle
map imply that it intertwines the actions of the $y_i$. Thus the
graded permutation followed by the shuffle defines a chain map from
the tensor product of the individual cones.
Applying $\partial_1\cdots\partial_m$ gives, up to sign, the
cycle $1\otimes[(o_1,\ldots,o_m)]$. Its class is nonzero,
since the ordinary chain augmentation, extended by zero on tensors
containing any $\xi_i$, is a chain map. Indeed, the only degree-one
tensors containing $\xi_i$ are of the form $\xi_i\otimes c$ with $s=1$ and
$c\in C_0(P;k')$. Then $d_{\mathcal C}(\xi_i\otimes c)=1\otimes(y_i\cdot c)$
and $\varepsilon(y_i\cdot c)=\varepsilon(y_i)\varepsilon(c)=0$,
where $\varepsilon$ denotes the ordinary
chain augmentation. This proves Proposition~\ref{prop:rankbound}.
\hfill$\square$

\subsection{Elements of infinite order}
For $s\ge1$ write
\[
 A_s=\pi_{s+1}\widetilde M,\qquad B_s=H_s(\La \widetilde M,\widetilde M;\Z),\qquad
 f_s:A_s\longrightarrow B_s
\]
for the integral version of \eqref{red:spherical}. Put
$B_0=H_0(\La\widetilde M,\widetilde M;\Z)=0$. The map $f_s$ is
$G$-equivariant, since $\widetilde M$ is simply connected and the change of
basepoint is independent of the path up to homotopy.

\begin{lemma}\label{red:hurewicz}
Suppose $\pi_i\widetilde M$ is finitely generated abelian for $2\le i\le s$.
Then $B_i$ for $i<s$ and the kernel and cokernel of $f_s$ are
finitely generated abelian. Moreover $A_s\otimes k$ is finite
dimensional for $k=\Q$ and for $k=\F_p$ at every prime.
If $\widetilde M$ is $s$-connected, $B_i=0$ for $i<s$ and $f_s$ is an
isomorphism.
\end{lemma}
\begin{proof}
The connected $H$-space $\Omega \widetilde M$ is simple. Apply the Hurewicz
theorem modulo the class of finitely generated abelian groups
\cite[Theorem~1.8]{redHatcher} to $\widetilde M$ and $\Omega \widetilde M$. The homology
of $\widetilde M$ through degree $s$ and that of $\Omega \widetilde M$ through degree
$s-1$ are finitely generated, and
$A_s\to H_s(\Omega \widetilde M;\Z)$ has finitely generated kernel and
cokernel. In degree one this last map is an isomorphism.

Use the homology Serre spectral sequence of the evaluation fibration
over $\widetilde M$ relative to the section of constant loops. Its second page is
\[
                 H_i\big(\widetilde M;H_j(\Omega \widetilde M,*;\Z)\big).
\]
Equivalently, split off the row of degree zero by the section and
projection. The terms in total degrees at most $s$ other than
$(0,s)$ are finitely generated. So are all possible sources of
differentials into $(0,s)$, since they have $2\le i\le s$ and
$1\le j<s$. This proves the first assertion by the edge homomorphism.
If $\widetilde M$ is $s$-connected the same argument with the ordinary Hurewicz
theorem gives the last assertion.

By the universal coefficient theorem $B_s\otimes k$ injects into
$H_s(\La \widetilde M,\widetilde M;k)$. Thus $f_s\otimes k$ has finite rank by
Proposition~\ref{prop:rankbound}. Its kernel is finite dimensional
by factoring $f_s$ through its image and using the finite dimensions
of $(\ker f_s)\otimes k$ and
$\operatorname{Tor}^{\Z}_1(\operatorname{coker} f_s,k)$.
\end{proof}

We shall also use the cellular chains of $(\La \widetilde M,\widetilde M)$ over $\Z G$.
Through any prescribed range they can be computed by a nonnegative
free complex with finitely many generators in each degree in that
range. Indeed Lemma~\ref{red:finite} and relative CW approximation
give a CW model of $\La_{[1]}M$ with finite $D$-skeleton for any given $D$,
by adjoining cells of dimension greater than $D$. Use the induced
$G$-cover of this model and take the cone of the lifted cellular map
given by the constant-loop inclusion from $M$.

\begin{proposition}\label{prop:infiniteorder}
If $M$ has only finitely many closed geodesic images and $G$
contains an element of infinite order, then $\widetilde M$ is contractible.
\end{proposition}
\begin{proof}
Take such an element $a$. By Proposition~\ref{prop:stable} the
positive powers of $a$ belong to pairwise distinct conjugacy classes.
For $b\in G$, restriction to $[0,1]$ and extension by
$\gamma(t+1)=b\gamma(t)$ give the identification
\[
 P_b\widetilde M\cong\{\gamma\in H^1([0,1],\widetilde M)\mid\gamma(1)=b\gamma(0)\}.
\]
Evaluation at zero $\operatorname{ev}_0\colon P_b\widetilde M\to\widetilde M$ is a fibration whose
fiber is homotopy equivalent to $\Omega\widetilde M$. Hence $P_b\widetilde M$
is connected. Lifting free loops gives a covering
$P_b\widetilde M\to\La_{[b]}M$ with deck group the centralizer $C_G(b)$,
acting transitively on the sheets.

For a fixed $j\ge2$, Macarini--Mazzucchelli
\cite[Theorem~5.1]{redMM}, with the identity isometry, implies that
$\pi_j(\La_{[a^l]}M)=0$ for all sufficiently large $l$. The same
theorem in degree one implies that $\pi_1(\La_{[a^l]}M)$ is
cyclic for all sufficiently large $l$. It surjects onto $C_G(a^l)$,
which contains the infinite cyclic subgroup $\langle a\rangle$,
so this surjection is an isomorphism. Its kernel
$\pi_1(P_{a^l}\widetilde M)$ is therefore trivial. Thus, for each
$j\ge2$, both $\pi_j(P_{a^l}\widetilde M)$ and
$\pi_{j-1}(P_{a^l}\widetilde M)$ vanish for all sufficiently large $l$.
The boundary homomorphism for evaluation is $a_*^l-1$ on $\pi_j\widetilde M$
up to sign, by pulling the two-endpoint path fibration back by
$(\id,a^l)$. Hence $a_*^l-1$ is invertible. For any $h\ge1$ use
such an $l$ divisible by $h$. As $a_*^h-1$ is a factor commuting
with the other factor, it too is invertible.

Suppose $\widetilde M$ is noncontractible. Take the least $s\ge1$ with
$A_s\ne0$. By Lemma~\ref{red:hurewicz} we have $A_s\cong B_s$ and
the relative complex above is exact in degrees below $s$. Splitting
its boundary surjections successively from degree zero shows that
the $s$-cycles are a summand of a finite free $\Z G$-module. In
particular $A_s$ is finitely generated over $\Z G$.

For each prime $p$, the action of $a$ on $A_s/pA_s$ has finite
order by Lemma~\ref{red:hurewicz}. Since every $a_*^h-1$ is
invertible, $A_s/pA_s=0$. Thus $A_s$ is divisible. Its quotient by
torsion is a finite-dimensional rational vector space by the same
lemma. Choose a rational basis. The coordinates of a finite module
generating set and the matrix entries of a finite symmetric
generating set of $G$ all lie in $\Z[1/N]$ for some $N$. Every
vector generated over $\Z G$ then has coordinates in $\Z[1/N]$,
which forces the dimension to be zero. Finally, a torsion abelian
group finitely generated over $\Z G$ has bounded exponent, by taking
a common multiple of the orders of its generators. Divisibility
gives $A_s=0$, a contradiction.
\end{proof}

\subsection{Integral finiteness in the torsion case}
Suppose now that $G$ is infinite torsion. Every nontrivial free
homotopy class has a length minimizer. Each of the finitely many
oriented prime closed geodesics represents a finite-order element,
so all its iterates belong to finitely many free homotopy classes.
It follows that $G$ has finitely many conjugacy classes and bounded
exponent.

We may pass to a finite cover and assume that $G$ has no nontrivial
finite quotient. Indeed every normal subgroup is a union
of conjugacy classes. There are only finitely many such unions.
The intersection of all normal subgroups of finite index therefore
has finite index. It has no proper subgroup of finite index,
since the core of such a subgroup in $G$ would be a normal
subgroup of finite index strictly smaller than the intersection.
Pass to the
corresponding cover with the lifted metric. Finiteness of the number
of closed geodesic images is preserved, since above any prime image
a prime lift must close on the first return to its initial sheet.
We continue to write $M,G$ for the new manifold and its group.

In particular $G$ is perfect, since it is finitely generated.
Its action on any finitely generated abelian group $U$ is trivial,
by considering the finite groups $U/lU$ for all $l>0$. Its
action on any finite-dimensional rational vector space is also
trivial. Indeed choose $\Z[1/N]$ as in the preceding proof and
reduce the matrices modulo all primes not dividing $N$.

\begin{proposition}\label{prop:integral}
If $M$ has only finitely many closed geodesic images and $G$
is torsion, then $\pi_i\widetilde M$ is finitely generated abelian for
every $i\ge2$, and $\widetilde M$ has the homotopy type of a finite CW complex.
\end{proposition}
\begin{proof}
For finite $G$ the assertion follows from compactness of $\widetilde M$ and
\cite[Theorem~1.7]{redHatcher}. In the infinite case use the finite
cover above. Write $\mathrm{FP}_h$ for the class of $\Z G$-modules
having a projective resolution finitely generated through degree
$h$. In a short exact sequence
$0\to U\to V\to W\to0$ we use the implications below for $h\ge0$.
Here $\mathrm{FP}_{-1}$ imposes no condition.
\[
 \begin{array}{rcl}
 U,W\in\mathrm{FP}_h &\Longrightarrow& V\in\mathrm{FP}_h,\\
 U\in\mathrm{FP}_{h-1},\ V\in\mathrm{FP}_h
                  &\Longrightarrow& W\in\mathrm{FP}_h,\\
 V\in\mathrm{FP}_h,\ W\in\mathrm{FP}_{h+1}
                  &\Longrightarrow& U\in\mathrm{FP}_h.
 \end{array}
\]
For the first use the direct sums of the terms of resolutions of
$U,W$ with the differential given by successive lifts. For the
second take the cone of a lifted map of resolutions. For the third
the cone of the map for $V\to W$ has homology $U$ in degree one
only. Split off its degree-zero term and shift down by one.
If $\Z\in\mathrm{FP}_h$, every finitely generated abelian group
with $G$-action is in $\mathrm{FP}_h$, by triviality of the action
and the second implication applied to multiplication by an integer.

Assume inductively that $\pi_i\widetilde M$ is finitely generated abelian for
$2\le i\le s$, starting with $s=1$. We first show
$\Z\in\mathrm{FP}_{s+1}$. We have $\Z\in\mathrm{FP}_1$ since $G$
is finitely generated. Suppose $\Z\in\mathrm{FP}_h$ for $1\le h\le s$.
For the cellular complex $C$ of $\widetilde M$ over $\Z G$, write $Z_i$ for
cycles and $D_i$ for boundaries. Use
\begin{equation}\label{red:cycles}
 0\to Z_i\to C_i\to D_{i-1}\to0,\qquad
 0\to D_i\to Z_i\to H_i(C)\to0 .
\end{equation}
Here $D_h$ is finitely generated, and $H_i(C)$ for $1\le i\le h$
is finitely generated abelian by the same Hurewicz argument as before,
hence lies in $\mathrm{FP}_h$. Descending from $i=h$ to $1$ gives
$D_{i-1}\in\mathrm{FP}_{h-i+1}$. Thus $\Z=C_0/D_0$ belongs to
$\mathrm{FP}_{h+1}$.

Next take for $C$ the relative complex of $(\La \widetilde M,\widetilde M)$, finite
through degree $s$. Its homology below degree $s$ lies in
$\mathrm{FP}_{s+1}$ by Lemma~\ref{red:hurewicz}. Starting with
$D_{-1}=0$ in \eqref{red:cycles}, we obtain
$Z_i,D_i\in\mathrm{FP}_{s-i}$ for $0\le i<s$ and
$Z_s\in\mathrm{FP}_0$. Hence $B_s$ is finitely generated over
$\Z G$. Since $\operatorname{coker} f_s$ is finitely generated
abelian and thus in $\mathrm{FP}_1$, the image of $f_s$ is finitely
generated over $\Z G$. Its kernel is finitely generated abelian,
so $A_s$ is finitely generated over $\Z G$.

Let $T$ be the torsion subgroup of $A_s$. The action on
$A_s/T\subset A_s\otimes\Q$ is trivial by Lemma~\ref{red:hurewicz}
and the finite quotient argument. Thus $A_s/T$ is finitely
generated free abelian and in $\mathrm{FP}_1$. It follows that
$T$ is finitely generated over $\Z G$ and has bounded exponent.
The extension splits as abelian groups. In particular each $T/pT$
is finite by Lemma~\ref{red:hurewicz}. The successive quotients
$p^j T/p^{j+1}T$ are quotients of $T/pT$, so each primary part
of $T$ is finite. This proves finite generation of $A_s$ as an
abelian group and completes the induction.

The integral homology of $\widetilde M$ is finitely generated in all degrees
and vanishes above degree $n$. Beginning with a point, construct an
$n$-connected map $K\to \widetilde M$ from a finite simply connected complex of
dimension at most $n$. At each step $i=2,\ldots,n$ attach finitely
many $i$-cells using generators of $H_i(\widetilde M,K)$ represented by relative
disks by the relative Hurewicz theorem, with relative groups taken
using the mapping cylinder. The remaining group $H_{n+1}(\widetilde M,K)$
embeds in $H_n(K)$ and hence is free of finite rank. Attach
$(n+1)$-cells using a basis. The resulting map is a homology
equivalence by the relative sequence and hence a homotopy equivalence
by simple connectivity.
\end{proof}

\subsection{Deck transformations and the Euler characteristic}
\begin{corollary}\label{cor:reduction}
Suppose $M$ is non-aspherical and has only finitely many closed
geodesic images. Then, after passing to a connected finite cover,
$G$ is infinite of bounded exponent, has finitely many conjugacy
classes and has no nontrivial finite quotient. Further, $\widetilde M$ has
the homotopy type of a finite CW complex, every deck transformation
is homotopic to the identity and $\chi(\widetilde M)=0$.
\end{corollary}
\begin{proof}
The finite group case is excluded by \cite[Corollary~B]{Wang}.
Propositions~\ref{prop:infiniteorder} and~\ref{prop:integral}
and the finite cover chosen above give the assertions about $G$
and finite CW homotopy type. In particular $G$ acts trivially on
all $\pi_i\widetilde M$ for $i\ge2$.

Let $K\to \widetilde M$ be the finite model just constructed. We show by
induction on $i$ that $G$ acts trivially by postcomposition on
$[K^{(i)},\widetilde M]$, the free homotopy classes of maps from the
$i$-skeleton. This holds through degree one by simple connectivity.
For $i\ge2$, the fiber of
$[K^{(i)},\widetilde M]\to[K^{(i-1)},\widetilde M]$ over any class admitting an extension
is a transitive set for the abelian group $\prod\pi_i\widetilde M$, with one
factor for each $i$-cell. Indeed, by homotopy extension we can make
two representatives agree on the lower skeleton. On each cell the
two fillings differ by the sphere obtained by gluing the disks along
their boundaries, with one orientation reversed. Pinching off an
interior disk to insert this sphere changes one filling to the other
up to homotopy relative to the boundary. The insertion is independent
of basepoint paths since $\widetilde M$ is simply connected. It respects homotopy
of the original map by transporting the inserted class along the
homotopy, and two successive insertions give addition. This gives
the stated action. The fiber is $G$-invariant by induction and the
actions commute by naturality and triviality on $\pi_i\widetilde M$. Permutations
commuting with a transitive abelian action form an abelian group,
since each agrees with a translation at one point and hence everywhere.
Perfectness of $G$ finishes the induction. Apply it to the homotopy
equivalence $K\to \widetilde M$.

Finally choose $a\in G$ of prime order $p$. We give the trace
argument since $\widetilde M$ need not be compact. Put
$R=\Z_{(p)}[\langle a\rangle]$, a commutative Noetherian local ring.
Indeed it is finite integral over $\Z_{(p)}$ and modulo $p$ is
$\F_p[t]/(t-1)^p$. The lifted cellular complex $C$ of $\widetilde M$ over
$\Z_{(p)}$ is bounded and free over $R$, and its homology modules
are finitely generated. It admits a bounded finite free model over
$R$. To see this, first map a nonnegative complex $P$ of degreewise
finite free modules quasi-isomorphically to $C$. Inductively take
generators of the first remaining relative homology of the map,
adding free generators in that degree with differential and image
given by the two coordinates of the cone cycles. The groups are
finitely generated at each step by the exact sequence and
Noetherianity. The cone of $P\to C$ is bounded below, free and
acyclic, hence contractible by successive splittings. Consequently
$H_{n+1}(N\otimes_R P)=0$ for every $R$-module $N$. Since $P$ is
exact above $n$, this group computes
$\operatorname{Tor}_1^R(N,P_n/dP_{n+1})$. The latter quotient
is finitely presented and flat, hence free over the local ring
(lift a basis modulo the maximal ideal and apply Nakayama's lemma
to the cokernel and then the kernel). Truncate at this quotient.

After tensoring with $\Q$, the trace of $a$ on each free term is
zero, by the regular representation. The alternating trace on
homology is therefore zero. Since $a$ acts as the identity on
homology, this is $\chi(\widetilde M)$.
\end{proof}

\section{The characteristic algebra of based loops}\label{alg:conventions}

We work over $k=\F_2$ until the end of the paper, except where
another coefficient ring is specified. By Corollary~\ref{cor:reduction}
we can assume that $\widetilde M$ has the homotopy type of a finite CW complex
and every deck transformation is homotopic to the identity. Let
\[
                      H=H_*(\Omega \widetilde M;k).
\]
The inclusion of based loops into free loops need not be injective
on homology. Instead we shall use representations of the based loop
algebra, evaluating the trace of a product at several prescribed
points on a free loop. We first describe the algebras and the
filtrations needed to construct these representations. Two
questions will matter. Can we extend a representation across
the generators of the chain algebra? Can a fixed finite quotient
of that algebra account for all the operators to be inserted?
Proposition~\ref{alg:presentation} reduces the first question to
linear equations. Lemma~\ref{alg:truncate} answers the second
for modules killed by high degrees of $H$. Both arguments use
a bound for the inverse of a derivation on its image.

\subsection{Choice of a tensor algebra}\label{alg:tensor}
Degrees of chains are homological. Write $s$ for suspension, with
$|sx|=|x|+1$. We shall use a quasi-isomorphism of augmented
differential graded algebras
\[
                \alpha\colon A=(T(E),d)\longrightarrow S ,
\]
where $S$ is a model for chains on $\Omega \widetilde M$, $E$ is finite
dimensional in strictly positive degrees, and $dE$ consists of sums
of words of length at least two. Fix a homogeneous basis of $E$.
We call the basis elements letters, and the degree of a word its
weight when a second grading is present.

We specify a geometric choice of $S$, since we shall use the
diagonal and the action interchanging two factors on a product.
For this choice alone take a minimal $2$-local CW model $Y$
of $\widetilde M_{(2)}$, as in \cite[Definition~3.1, Lemma~3.2 and Theorem~3.3]{BM}.
Localization induces an isomorphism on $\F_2$-homology and
hence also on based loop homology, as we verify below.
The cellular differential of the model over $k$ is zero.
Consequently there are finitely many positive-dimensional $2$-local cells,
and the $(i+1)$-skeleton $Y_i$ is obtained from $Y_{i-1}$ by adding
homology only in degree $i+1$. We start with $Y_0$ a point. Use
mapping cylinders to make the inclusions actual inclusions.

Take the Kan loop groups $\mathcal G_i$ of the reduced singular
complexes of $Y_i$, using singular simplices with all vertices at
the basepoint. These reduced complexes are Kan and their inclusions
into the singular complexes induce isomorphisms of based homotopy
groups. The loop groups are nested by the free group description.
Set $S_i=C_*(\mathcal G_i;k)$, with normalized chains and shuffle
multiplication, and use the last $S_i$ for $S$. We have natural
isomorphisms
\[
                   \Tor^{S_i}_*(k,k)\cong H_*(Y_i;k).
\]
Indeed the simplicial principal bundle for the loop group has
weakly contractible total space \cite[Chapter V, Theorem~5.10]{GJ}.
Its action bar construction compares the base with the classifying
space, using freeness in each simplicial degree in one direction
and contractibility in the other. The shuffle maps from tensor
powers of $S_i$ to chains of the corresponding products compare
the algebraic and simplicial bar constructions. They induce
isomorphisms after internal homology by Eilenberg--Zilber. Both
filtrations are first quadrant.

We can arrange that $A_i=T(E_{\le i})$ maps quasi-isomorphically to
$S_i$ and that all squares of inclusions commute. We include the
argument. For a nonnegative augmented algebra with homology $k$ in
degree zero, at step $r$ add generators in degree $r$ whose boundaries
represent a basis of the kernel on homology in degree $r-1$. Send them
to fillings and add closed generators mapping to a basis of the
cokernel in degree $r$. The boundaries can be chosen decomposable.
In a cycle of degree $r-1$ the coefficients of the letters previously
used to kill a kernel are zero by independence of their boundaries
in the earlier homology. In the kernel the coefficients of the new
closed letters also vanish by independence in the cokernel. This
constructs a minimal model by induction, bijective on homology below
$r$ and surjective through $r$ after step $r$.

For a minimal tensor model the positive part of $\Tor(k,k)$ is
the suspension of its letters. In fact the cone of the inclusion
of the augmentation ideal is a free resolution of $k$, with
generators $1,sv$, $v\in E$. The ideal is free as a graded right
module by splitting off the first letter, and on tensoring with $k$
the differential is zero by minimality. A map of models acts on this
positive part by its suspended linear part, as one sees by splitting
off the first letter of the image of each generator.

Now lift $A_{i-1}\to S_i$ through any minimal model $A'\to S_i$
up to algebra homotopy. On a letter, first fill the image of its
differential, then change the filling by a cycle so that the two
images of the letter, corrected by the homotopy on its differential,
differ by a boundary. A primitive of this boundary gives the next
homotopy value. Here $f$ is the composite through $A'$, $f'$ the
given map, and a homotopy from $f$ to $f'$ is a degree-one
map $H_0$ satisfying
\[
 dH_0+H_0d=f+f',\qquad H_0(xy)=f(x)H_0(y)+H_0(x)f'(y).
\]
The two maps agree on $\Tor$ by inserting $H_0$ successively
in the bar construction, with $f$ before the insertion and $f'$
after it. Thus the lift has invertible linear part through $i-1$,
and $A'$ has only additional letters of degree $i$. Triangular
substitution identifies the old algebra with its image. Extend
the homotopy on this subalgebra to the whole comparison by setting
$H_0(v)=0$ on each new letter and $f'(v)=f(v)+H_0(dv)$. This makes
the comparison strictly compatible and proves the assertion.

The same argument applies to the map of loop groups induced by
localization $\widetilde M\to \widetilde M_{(2)}$. Its map on $\Tor$ is an isomorphism
by the bar comparison, so the map lifted between the two minimal
models is an isomorphism by triangular substitution. This verifies
the assertion about based loops.

Let $f\colon S\to S'=C_*(\mathcal G\times\mathcal G;k)$ be
induced by the group diagonal, where $\mathcal G$ is the last
group. Write $\beta\colon A\otimes A\to S'$ for $\alpha^{\otimes2}$
followed by shuffle. This is an algebra quasi-isomorphism by
naturality, associativity and symmetry of shuffle. It restricts
to a quasi-isomorphism on the joint kernels of the two projections.
Indeed the unit and the two coordinate inclusions split off the
scalar and the two augmentation ideals on both sides.

We construct a counital algebra map $\Delta_A\colon A\to A\otimes A$
and a homotopy $P$ from $\beta\Delta_A$ to $f\alpha$ taking values
in the joint kernel. On a letter $v$ put $z=v\otimes1+1\otimes v$.
The elements
\[
   c=\Delta_A(dv)+dz,\qquad e=f\alpha(v)+\beta z+P(dv)
\]
lie in the respective joint kernels and satisfy $dc=0$, $de=\beta c$.
Thus we can solve $dw=c$, $dp=e+\beta w$ there. First fill $c$,
then change the filling by a cycle to make $e+\beta w$ a boundary.
Set $\Delta_A v=z+w$, $P(v)=p$ and extend by multiplication and
\[
   P(xy)=\beta\Delta_A(x)P(y)+P(x)f\alpha(y).
\]
This proves the assertion by induction. We use no coassociativity
or cocommutativity of this map on chains.

\subsection{The conormal module}\label{alg:conormal}
Let $I=(dE)$ be the two-sided ideal generated by the boundaries
of the letters. Put $J=A/I$, the characteristic algebra, with zero
differential, and let $\pi\colon A\to J$ be the projection. The map
$H\to J$ is injective by \cite[Theorem~1.1 and \S3, condition~(F)]{rankDR}. Indeed $A$ is
semifree on a finite set, and the positive degrees give an additive
action filtration strictly decreased by $d$. Use this injection to
regard $H$ as a subalgebra of $J$. Applying $\pi\otimes\pi$ to
$\Delta_A$ kills $I$ and gives a counital algebra map
$\Delta\colon J\to J\otimes J$. Its restriction to $H$ is the
coproduct of the connected cocommutative Hopf algebra $H$.
All Hopf subalgebras and Hopf quotients in the following arguments
are graded.

Let $P$ be a connected graded subalgebra of $J$ with
$\Delta P\subset P\otimes P$. Set $Q_P=J/P_+J$, where a subscript
$+$ denotes the positive part. Write $q_P$ for the projection.
Homogeneous lifts $b_i$ of a basis of $Q_P$ form a left $P$-basis
of $J$. They generate by degree induction. In a relation
$\sum p_i b_i=0$ apply $(1\otimes q_P)\Delta$. Only the term
$p_i\otimes1$ in $\Delta p_i$ contributes. In the greatest
occurring degree of $b_i$ in the second factor we therefore have
$\sum p_i\otimes q_P(b_i)=0$ over just those indices. Descending
in degree proves independence. There is a right-handed version.

Two consequences will be useful. For a second such subalgebra $B$,
choose the lifts in $B$ on a basis of its image. The same extraction
on $b\in B$ puts its coefficients in $B\cap P$, by descending from
the greatest degree in the second factor. Hence
\begin{equation}\label{eq:intersect}
 B\cap P_+J=(B\cap P)_+B,\qquad
 B\otimes_{B\cap P}B\longrightarrow J\otimes_P J
 \quad\text{is injective}.
\end{equation}
Also, for any exhaustive nonnegative multiplicative filtration by
graded spaces with $1$ in step zero, compatible with the coproduct
in total filtration, one can choose filtered free
bases, using the induced filtration on $P$. Indeed apply the
argument to the associated graded and lift its bigraded basis.
Multiplication gives an isomorphism on the associated graded and
hence a filtered isomorphism in each ordinary degree. This also
shows that any basis of $Q_P$ adapted to the quotient filtration
can be lifted at its specified filtration degrees.

Write $Q=Q_H$, $q=q_H$. For a word sum $a\in A_+$ write
$a=\sum_v v a_v$ with the first letter displayed. Define
\[
              \partial(\pi a)=\sum_v v\otimes\pi((da)_v)
              \quad\text{in }E\otimes J.
\]
This formula on $A_+$ is right linear via $\pi$ since in $a\,db$
the suffix after removal of the first letter lies in $I$. It
vanishes on $I$ by the product rule and $d^2=0$. It also vanishes
on $H_+J$. We extend it by zero on the unit.

\begin{lemma}\label{alg:first}
With $\mu$ multiplication there is an exact sequence
\[
 0\longrightarrow Q_+\xrightarrow{\partial}E\otimes J
           \xrightarrow{\mu}J_+\longrightarrow0 ,
\]
where $\partial$ lowers degree by one.
\end{lemma}
\begin{proof}
The map $\bigoplus_i A[|b_i|]\to J$ of left $A$-modules taking
the free generators to lifts of a basis of $Q$ is a quasi-isomorphism,
by freeness over $H$. Thus $H_*(k\otimes_A^{\mathbf L}J)=Q$
via the coefficient map from $J$. Using instead the resolution
by the augmentation ideal gives the cone of
$E\otimes J\to J$, where the source differential is
$\partial\mu$. Surjectivity of the coefficient map in homology
shows that $\mu$ on source homology is injective with image $H_+J$.
But $\mu(\ker\partial\mu)=\ker(\partial|_{J_+})$ and
$\ker\mu\subset\ker\partial\mu$. Hence the kernel of $\partial$
on $J_+$ is $H_+J$, and $\ker\mu=\im(\partial\mu)=\im\partial$.
\end{proof}

Write $\Omega^1_{J/H}=\ker(J\otimes_H J\to J)$. The universal
derivation is $x\mapsto1\otimes x+x\otimes1$ in our characteristic.
For a word sum $a$ put
\[
 \nabla a=\sum_{a'va''\text{ in }a}
             \pi a'\otimes sv\otimes\pi a'' .
\]
We sum over occurrences with their coefficients. Thus $\nabla$
has degree one. In particular
\[
                  D(\pi a)=\nabla(da)
\]
is well defined since $dI\subset I^2$ and $\nabla(I^2)=0$.

\begin{proposition}\label{alg:relative}
The derivation $D$ induces a bimodule injection
\[
 \Omega^1_{J/H}\hookrightarrow J\otimes sE\otimes J,\qquad
 1\otimes x+x\otimes1\longmapsto Dx.
\]
In particular $\ker D=H$.
\end{proposition}
\begin{proof}
Choose a homogeneous left $H$-basis $1,b_i$ of $J$. The differences
$1\otimes b_i+b_i\otimes1$ form a left $J$-basis of
$\Omega^1_{J/H}$, as one sees by expanding the second factor.
The component of $Db_i$ of degree zero on the left is precisely
$\partial b_i$ with the middle letter suspended. These components
are independent by Lemma~\ref{alg:first}. In a nonzero relation
$\sum a_i Db_i=0$ with homogeneous coefficients, taking the least
occurring degree of $a_i$ in the first factor would contradict this
independence. This proves injectivity. The same basis expansion
shows that $1\otimes x=x\otimes1$ forces $x\in H$.

We record two consequences needed below.
The map taking the universal difference of $\pi a$ to $da$ modulo
$I^2$ defines a surjection of degree $-1$ onto $I/I^2$. Indeed it is
a derivation vanishing on $H$ and its values generate. Composing
with $\nabla$ gives the injection just proved, so this surjection
is an isomorphism with the indicated shift. Further, with the
middle suspension omitted, the image of our injection is the kernel of
\[
 J\otimes E\otimes J\longrightarrow J\otimes J,\quad
 x\otimes v\otimes y\longmapsto x\pi(v)\otimes y+x\otimes\pi(v)y .
\]
Indeed quotienting by $\nabla I$ imposes precisely the relations
needed for a derivation of the tensor algebra to descend to $J$.
This identifies the quotient with the universal bimodule of
differentials $\ker(J\otimes J\to J)$ by the displayed map.
\end{proof}

For $B=D_j$, the subalgebra of $J$ generated by the letters of
degree at most $j$, put $K=H\cap B$. We have
$\Delta B\subset B\otimes B$ by degree, so $K$ is a Hopf subalgebra.
By \eqref{eq:intersect} the same injections hold for $B/K_+B$ in
positive degrees and $\Omega^1_{B/K}$, with coefficients in $B$.
They hold also for the subalgebra generated by $B$ and any Hopf
subalgebra of $H$, using its actual intersection with $H$.
This follows since $\partial$ and $D$ vanish on $H$ and on a
letter use only letters of lower degree.

\subsection{A uniform estimate for the inverse on the image}
Fix $B=D_j$, $K=H\cap B$, and give $B$ the filtration in which $K$
has filtration degree zero and the other generators have their
ordinary degrees. In other words, the $a$th step is the span of
products in which all letters outside the displayed $K$-factors
have total degree at most $a$. Denote this step by $F_aB$. Use the total filtration on tensors,
the induced filtration on subspaces, and the quotient filtration
on quotients. In the estimates of this section a separate middle letter
of a differential has filtration degree zero. Put $g=\max\{i:E_i\ne0\}$.
All bounds may depend on $A$ and $j$. A bound on filtration degree
will always be independent of ordinary degree.

\begin{lemma}\label{alg:bounded}
An upper bound on the filtration degree of $\partial x$ for
$x\in (B/K_+B)_+$ implies a uniform upper bound on that of $x$.
Likewise, if the image of $\omega\in\Omega^1_{B/K}$ under the
injection of Proposition~\ref{alg:relative} has filtration degree at
most $a$, then $\omega$ has bounded filtration degree in
$B\otimes_K B$. In particular, a bound on the filtration degree
of $Db$ gives one on that of $b\in B$.
\end{lemma}
\begin{proof}
We first bound the inverse of $\partial$ on subspaces preserved
by the diagonal. The resolution of $k$ will then place an individual
element in such a subspace, with a uniform increase in the bound.
Finally, a change of variables will reduce the bimodule assertion
to the one-sided one.

Write $Q'=B/K_+B$, and use $q'$ for projection. The diagonal
induces a counital linear map on $Q'$ compatible with the right
$B$-action. For $0\le i\le j$ put $B_i=\langle K,D_i\rangle$
and $Q_i=q'(B_i)$. By the filtered basis argument following
\eqref{eq:intersect}, $Q_i=B_i/K_+B_i$ with its quotient
filtration. Indeed take a filtered free left $B_i$-basis of $B$
beginning with $1$. The projection to the coefficient of $1$
is filtered and $K$-linear. We first prove the following statement
by induction on $i$.

If a graded subspace $S\subset Q_i$ satisfies
$\Delta S\subset S\otimes S$ and $\partial S$ has filtration degree
at most $a$, then $S$ has bounded filtration degree in terms of
$i,a$. We include $1$ in $S$. The assertion holds for $Q_0=k$.
Suppose $i>0$, write $P=B_{i-1}$, $W=E_i$ and let
\[
                 U=Q_{i-1}+q'(WP).
\]
The subspace $U$ is preserved by the diagonal, since
$\bar\Delta W\subset P\otimes P$ for the reduced diagonal.
Also $U_+$ is a right $P$-module and
$\partial U_+\subset E\otimes P$. Multiplication gives
\begin{equation}\label{eq:U}
                     U_+\otimes_P B_i\cong (Q_i)_+ .
\end{equation}
It is onto by reading the first factor in a product. Applying
$\partial$ gives extension of the injection on $U_+$ along
the free left $P$-module $B_i$, proving injectivity.

Let $e_\nu$ be a homogeneous filtered left $P$-basis of $B_i$,
with $e_0=1$ and filtration degrees $c_\nu$. For homogeneous
$x\in S_+$ write $x=\sum u_\nu e_\nu$ by \eqref{eq:U}. By right
linearity the coefficient $\partial u_\nu$ has filtration degree
at most $a-c_\nu$, so $u_\nu=0$ for $c_\nu>a$. We claim that
$u_\nu$ belongs to a graded subspace $U'\subset U$ preserved by
the diagonal with $\partial U'$ of filtration degree at most $a$.

Extend the coefficient projections in \eqref{eq:U} to $Q_i$
by sending $1$ to $1$ for $\nu=0$ and to zero otherwise.
To prove the claim take all iterated diagonals, with all choices
of binary trees. In each tensor factor of such a diagonal of
$u_\nu$ we may require that $\partial$ have filtration degree at
most $a-c_\nu$. We verify this by descending induction on the
ordinary degree of $e_\nu$. Components with a unit factor reduce
to a smaller tree by the counit identities. For a component with every
factor in positive degree choose one slot, say the first. Expand the iterated
diagonal of $x$, extracting the coefficient at $e_\nu$ in that
slot and at $e_0$ in the others by \eqref{eq:U}. The result has
the required first-slot bound since every slot before extraction
lies in $S$. In the expansion of each $u_\eta e_\eta$, if the first
slot of $u_\eta$ is positive the multiplier on it after extraction
belongs to $P$ and has filtration degree at most $c_\eta-c_\nu$.
For $|e_\eta|>|e_\nu|$ the induction and right linearity give the
bound. When that slot of $u_\eta$ is $1$, project the corresponding
slot of $e_\eta$ by $q'$. Its derivative has filtration degree
at most $c_\eta$ since $\partial$ preserves the filtration, so
the same extraction gives a bound $c_\eta-c_\nu\le a-c_\nu$.
Smaller ordinary degrees of $e_\eta$ cannot contribute. At equal
ordinary degrees with the first slot of $u_\eta$ positive the
only contribution is $e_\eta=e_\nu$ in that slot with units in
all others. We have thus isolated the desired component of the
diagonal of $u_\nu$. Applying this argument in every slot gives
the assertion, since the intersection of these tensor subspaces
is the tensor power of their common single-factor subspace.
Now take $U'$ spanned by $1$ and the contractions of all but
one factor against homogeneous linear functionals, for all these
trees, including the tree of one leaf. Splitting the remaining
factor gives another such tree. This proves stability and the claim.

It suffices to bound any such $U'$. The induction gives a bound
$b$ on $U'\cap Q_{i-1}$. Choose a homogeneous filtered section
$\sigma\colon Q_{i-1}\to P$ with $\sigma(1)=1$. Choose in $q'(WK)$
lifts $v_l$ of a basis of its image modulo $Q_{i-1}$. Their
filtration degrees are at most $i$ and their reduced diagonals
lie in $Q_{i-1}\otimes Q_{i-1}$, since a positive element of
$K$ in either slot with no preceding letter maps to zero.
As the images of a basis under $\sigma$ form a left $K$-basis,
write
\[
         u=u_0+\sum_l v_l\sigma(w_l),\qquad
         u_0,w_l\in Q_{i-1},\quad u\in U'.
\]
Project $\Delta u$ modulo $Q_{i-1}$ in the first factor. It becomes
\[
  \sum_l\sum_{(\sigma(w_l))}
   (v_l\,\sigma(w_l)_{(1)}\bmod Q_{i-1})\otimes
                      q'(\sigma(w_l)_{(2)}).
\]
Its second slot belongs to $U'\cap Q_{i-1}$. At the smallest
occurring degree $|v_l|$ in the first factor we obtain just the
independent residue classes of these $v_l$ tensored with $w_l$.
Thus the corresponding $w_l$ have filtration degree at most $b$.
Subtracting their full contributions preserves this bound on the
second slot, by filteredness of $\sigma,\Delta,q'$. Proceeding
in increasing degree proves the bound for all $w_l$.

The remaining term $u_0$ belongs to
$(U'+F_{i+b}Q_i)\cap Q_{i-1}$. This subspace is preserved by the
diagonal and its derivative has filtration degree at most
$\max(a,i+b)$. A second use of the induction bounds $u_0$. This
bounds $U'$ and hence $x$ since only $c_\nu\le a$ occur.

We pass from this statement to one element $x\in Q'_+$, with
$\partial x$ of filtration degree at most $a$. Use the cone
resolution of Lemma~\ref{alg:first} over the full $A$. After
tensoring with $J$, the differential on $J\oplus s(E\otimes J)$ is
\[
                 d(b+s\eta)=\mu\eta+s\partial\mu\eta.
\]
For a cycle, the derivative of its class in $Q$ is
$\partial b+\eta$, since $\eta=\partial b'$ for some $b'$ by
Lemma~\ref{alg:first} and $s\eta$ represents $q(b')$.
In particular $s\partial x$ represents $x$. Lift each iterated
diagonal on $A$ to the corresponding tensor power of the resolution,
preserving $1$. Do this first on the cone for $A_j$ and then extend
over the remaining generators. Such lifts exist by induction on
letters, since each prescribed boundary has positive degree in a
complex resolving $k$. After tensoring with the corresponding
diagonal on $J$ we obtain the required diagonal on $Q$, as is seen
on representatives in $J$. In the image of $s\partial x$ the
coefficients belong to $B$ and have filtration degree at most
$a+g+1$ in total. Indeed the lift on a resolution generator uses
at most its ordinary degree $g+1$, independently of the tree.
Contract all but one slot with arbitrary homogeneous cocycles
extending functionals on $Q'\subset Q$. In the remaining cycle
$b+s\eta$ the same bound holds, hence also for $\partial b+\eta$.
The span of all such coefficients on homology, together with $1$,
is preserved by the diagonal by the tree argument. The assertion
for $S$ at $i=j$ proves the bound for $x$.

Finally the map
\[
 L\colon B\otimes_K B\longrightarrow B\otimes Q',
 \qquad a\otimes b\longmapsto\sum ab_{(1)}\otimes q'(b_{(2)})
\]
is a filtered isomorphism. Balancing uses $\Delta K\subset K\otimes K$.
On a filtered lift of a basis of $Q'$ this map is triangular with
identity diagonal in the second degree, so its inverse is filtered.
Let $\mathcal D$ denote the injection on differentials above,
suppressing the middle suspension. Write $\ell$ for splitting
off the first letter of a positive word and applying $\pi$ to
its suffix, and $\ell(1)=0$. Put
\[
 T(a\otimes v\otimes b)
    =(a\otimes1)\big((\pi\otimes\ell)\Delta_A v\big)\Delta b ,
\]
with multiplication in the two outside factors. It increases
filtration by at most $g$. On the kernel of multiplication we have
\begin{equation}\label{eq:change}
                    T\mathcal D=(1\otimes\partial)L .
\end{equation}
Indeed apply $\pi\otimes\ell$ to $\Delta_A(d\tilde b)$ for a lift
$\tilde b$ of $b$. Splitting at the first letter contributing a
positive degree in the second slot gives the left side on
$1\otimes b+b\otimes1$, by the counit. Moving $d$ past the
diagonal gives the right side, since $\pi d=0$. These differences
generate the kernel on the left.

The component of $L$ in $B\otimes k$ is multiplication. Hence
on the kernel only positive second factors occur. Expanding in a
filtered basis of the first factor and using injectivity of
$\partial$ proves the bound on the first factors, and the result
already proved for $Q'_+$ bounds the second ones. Apply $L^{-1}$.
For $Db$ use the difference $1\otimes b+b\otimes1$ and project the
first factor to $K$ by a graded right $K$-linear retraction $p$ fixing
$1$. After balancing in $K\otimes_K B=B$ the image is $b+p(b)$.
The correction $p(b)\in K$ has filtration degree zero.
This proves the last assertion.
\end{proof}

\subsection{Adjoining the generators of one degree}\label{alg:letters}
We next show that, after adjoining the homology, one need only
solve linear equations to extend a representation across one
degree of generators. For $1\le j\le g$ put
\[
 W=E_j,\quad B=D_{j-1},\quad P=D_j,\quad K=B\cap H,\quad
 H'=P\cap H,\quad C=\langle B,H'\rangle .
\]
Here $D_0=k$. We use the actual images in $J$ even when the
remaining letters give further relations among these images.
Products of vector subspaces denote spans of products. For $a\in H$
write $a\cdot x=\sum a_{(1)}x S(a_{(2)})$, with $S$ here the
antipode of $H$. Let $G_c^K B$ be spanned by products of elements
$a\cdot x$, $a\in K$, where the $x$ are words in $B$ of total degree
at most $c$ over the product. Define $G_c^K P$ and $G_c^H J$ in the same way.
These filtrations are preserved by the respective adjoint actions
and by the coproduct in total filtration. Indeed
$\Delta(a\cdot x)=\sum a_{(1)}\cdot x_{(1)}\otimes
a_{(2)}\cdot x_{(2)}$ by cocommutativity on $H$.

\begin{proposition}\label{alg:presentation}
Put $X'=H'\cap(B+BWB)$ and
\[
 I_j=\{u=\textstyle\sum_i a_i\otimes w_i\in K\otimes W:
                          r(u)=\sum_i a_i\cdot w_i\in C\}.
\]
Then $C=H' *_K B$ and $H'=\langle K,X'\rangle$.
The algebra $P$ is presented over $C$ by the letters $W$ and the
relations
\begin{equation}\label{eq:relation}
            \sum_i a_i\cdot w_i=r(u),\quad u\in I_j ,
\end{equation}
where on the right $r(u)$ has its value in $C$. There is a constant
$c$ such that every homogeneous $r(u)$ has the form
\begin{equation}\label{eq:decom}
 r(u)=b+h,\qquad b\in G_c^K B,\quad h\in H'\cap G_c^H J .
\end{equation}
Moreover $H'$ is generated over $K$ by elements of
$H'\cap G_c^K P$. In particular $H$ is generated by $H\cap G_c^H J$
for some fixed $c$.
\end{proposition}

\begin{proof}
First, for any Hopf subalgebra $H''$ of $H$ containing $K$,
the natural map $R=H'' *_K B\to J$ is injective. The diagonal
extends to $R$ by the universal property, and each factor embeds
since its composite into $J$ does. Thus $R$ is free on either
side over each factor. Derivations of $R$ vanishing on $H''$ are
precisely derivations on $B$ vanishing on $K$, by extension.
Consequently
\[
 \Omega^1_{R/H''}=R\otimes_B\Omega^1_{B/K}\otimes_B R
                      \lhook\joinrel\longrightarrow R\otimes sE\otimes R
\]
by Proposition~\ref{alg:relative} and freeness. The induced
derivation agrees with $D$ after projection. An element of least
degree in the kernel of $R\to J$ has zero derivative in this display
since both outside degrees are smaller. It must belong to $H''$,
by the free basis argument in Proposition~\ref{alg:relative}.
This proves injectivity, in particular the assertion on $C$.
It proves also that $R\cap H=H''$ inside $J$, since the displayed
injection computes the restriction of $D$ to $R$.

We show that the relations over $C$ are generated by relations
linear in $W$. Let $Q_C'=P/C_+P$ with projection $q'$. The map
$\partial$ induces a right $P$-module injection
\[
 (Q_C')_+\hookrightarrow
 \big((E\otimes C)/\partial C_+\big)\otimes_C P .
\]
Indeed $\partial C_+\subset E\otimes C$, and on $P_+$ the preimage
of $(\partial C_+)P$ is $C_+P$ by Lemma~\ref{alg:first} and
\eqref{eq:intersect}. Put $U=q'(WC)$. Its image lies in the
first factor tensored with $1$. Thus multiplication
$U\otimes_C P\to (Q_C')_+$ is injective by left freeness of
$P$ over $C$, and is onto by reading the first letter. Put
$M_C=(C+CWC)/C$. Lifting a basis of $k\oplus U$ in $C+CWC$
gives a left $C$-basis there. Indeed the coefficient extraction
of \eqref{eq:intersect} applies since $C+CWC$ is a left
$C$-module preserved by $\Delta$. The corresponding right basis
exists as well. Writing $p_V=\sum_{i\ge0}t^i\dim_k V_i$ for the
Hilbert series, we have
\[
       p_{M_C}=p_C p_U,\qquad p_P/p_C=1+p_U p_P/p_C .
\]
For the filtration by the number of letters from $W$, counting
$C$ in degree zero, $T_C(M_C)$ surjects onto $\operatorname{gr}P$.
It has the same series $p_C/(1-p_U)$, so this is an isomorphism.
The algebra defined by just the linear relations has associated
graded a quotient of the same tensor algebra, and therefore maps
isomorphically to $P$.

To identify the coefficients in these relations, take either
$(R,L)=(C,H')$ or $(B,K)$ and put
\[
 M_R=(R+RWR)/R,\quad N_R=\im(LWL\to M_R),\quad
 U_R=\im(RWL\to M_R).
\]
We claim
\begin{equation}\label{eq:linear}
 M_R=U_R\otimes_L R=R\otimes_L N_R\otimes_L R
\end{equation}
by multiplication. The preceding basis argument gives freeness
of $M_R$ on both sides over $R$. Project the first coefficient
of $D$ to $M_R$ on $R+RWR$. This is well defined modulo $R$.
On $xb$ for $x\in U_R$, $b\in R$, it gives $xDb$, since
$DW\subset B\otimes sE\otimes B$ and $DL=0$. Now
$U_R\otimes_L R$ embeds in $M_R\otimes_L R$ by left freeness.
On the kernel of multiplication in the latter module the map
$\sum x_i\otimes b_i\mapsto\sum x_iDb_i$ is injective, by
tensoring the injection on $\Omega^1_{R/L}$ with $M_R$.
This proves the first equality. For the second apply the same
argument to $R\otimes_L N_R\to U_R$ inside $R\otimes_L M_R$,
projecting the last coefficient of $D$ this time. On $b x$
with $x\in N_R$ this gives $(Db)x$, and injectivity uses left
freeness of $M_R$ over $R$.

If the symbol of an element of $H$ is
represented by $\sum x_i\otimes b_i$ in the first equality,
subtract its product tensored with $1$. Both multiplication and
the derivative vanish on the difference, so the symbol lies
in $U_R$. Applying the argument on the left puts it in $N_R$.
In particular
\begin{equation}\label{eq:linearH}
                        X'=H'\cap(B+KWK).
\end{equation}

Suppose $r=\sum h_iw_i h_i'\in C$ with $h_i,h_i'\in H'$.
Then $Dr\in H'B\otimes sE\otimes BH'$. Choose homogeneous right
and left $K$-bases of $H'$ containing $1$, denoted $l_a$ and
$t_b$ respectively. These extend to right and left $B$-bases
of $C$ by \eqref{eq:intersect} with the factors interchanged.
In the formula for $\Omega^1_{C/H'}$ above, expansion in the
outside $B$-bases shows that the inverse image of $Dr$ uses
only $l_a,t_b$, by injectivity on $\Omega^1_{B/K}$.
Thus $1\otimes r+r\otimes1$ in $C\otimes_{H'}C$ is represented
by tensors from $H'B\otimes BH'$. Project the first factor to
$H'$ by a right $H'$-linear retraction fixing $1$. After balancing
we find $r\in H'BH'$. Write
\[
                  \sum l_a r_{ab}t_b=\sum l_a b_{ab}t_b,
                 \qquad r_{ab}\in KWK,\quad b_{ab}\in B ,
\]
expanding the original expression on the left. Applying $D$ and
using the outside bases gives $Dr_{ab}=Db_{ab}$ separately for
each pair. Hence $r_{ab}+b_{ab}\in X'$. This proves that every
linear relation with $H'$-coefficients is induced by one with
$K$-coefficients, and that $KWK\cap C\subset B+X'$.

Put $Z=\im(KWK\to M_C)$. The natural surjection
$H'\otimes_K Z\otimes_K H'\to N_C$ is injective as well.
Indeed, expanding a relation in the bases $l_a,t_b$ as above
shows that each $KWK$ coefficient belongs to $C$ and hence
represents zero in $Z$. By \eqref{eq:linear}
\[
                      M_C=C\otimes_K Z\otimes_K C.
\]
Let $P_0$ be the span in $Z$ of the images of the $K$-adjoints
of $W$. Multiplication induces an isomorphism of right $K$-modules
$P_0\otimes_k K\to Z$. Indeed the diagonal followed
by projection of the first slot modulo $C$ takes each such adjoint
$x$ to $x\otimes1$, by cocommutativity and the antipode identity
in $K$. In a relation on a basis of $P_0$ with coefficients on the
right, projecting to the highest occurring second degree proves
independence. Generation follows from
$a w=\sum(a_{(1)}\cdot w)a_{(2)}$. Already before taking the
quotient, the change of variables
\[
       a\otimes w\otimes b\longmapsto
               \sum a_{(1)}\otimes w\otimes S(a_{(2)})b
\]
is invertible by triangularity in $|a|$. Thus all linear relations
are generated by \eqref{eq:relation}, as claimed.

Let $H''=\langle K,X'\rangle$. This is a Hopf subalgebra since
$X'$ is preserved by $\Delta$. Set $C'=\langle H'',B\rangle$.
The natural map
\[
       C'\otimes_K Z\otimes_K C'\longrightarrow M_C
\]
is injective, using $K$-bases of $C'$ extended to bases of $C$.
Its source identifies with $(C'+C'WC')/C'$. Indeed when an
expression in $C'WC'$ maps to zero, expand the outer coefficients
in these bases. Each $KWK$ coefficient lies in $C$ and thus in
$B+X'\subset C'$.

Using right bases of $C'$ over $K$ and $Z$ over $K$ now gives
a right $C'$-basis of the smaller module extending to a right
$C$-basis of $M_C$. Lift the smaller basis in $C'+C'WC'$.
By the calculation of $\operatorname{gr}P$, words in the lifted
full basis, including the empty word, form a right $C$-basis of
$P$. Words on the smaller list followed by coefficients in $C'$
span an algebra. To multiply, move each such coefficient past
the next lift using $C'+C'WC'$, obtaining terms with at most
one smaller lift and a coefficient in $C'$. This algebra contains
$B,W$, hence all of $P$, while its intersection with $C$ is $C'$.
Thus $C'=C$. Intersecting with $H$ now gives $H''=H'$ by the
first paragraph.

It remains to make the decomposition uniform. For $r(u)=b+h$ as
above, $Db=Dr(u)$ has bounded filtration degree in
$B\otimes sE\otimes B$ for the filtration of Lemma~\ref{alg:bounded},
since $DK=0$ and $DW$ involves only the finitely many lower
letters. Thus $b$ has a bounded number of letters outside
the $K$-factors, counted with their degrees. We show that we can
replace these $K$-factors by adjoint actions. The reduced
coproduct satisfies
\[
             \bar\Delta b+\sum_i a_i\cdot\bar\Delta w_i
                              \in K_+\otimes K_+ ,
\]
by intersecting $B\otimes B$ with $H'\otimes H'$ in positive
bidegrees. Project the second slot of $\Delta b$ to
$B/(K_+B+k1)$. The result has bounded total filtration for
$G^K$ in the first slot and its quotient filtration in the second.
Indeed the sum in the display has total filtration at most $j$,
and $F_aB$ of Lemma~\ref{alg:bounded} and $G_a^K B$ induce
the same filtration on the quotient. Indeed, moving all $K$-factors
left gives $F_aB=K G_a^K B$ by the identity
$x a=\sum a_{(1)} (S(a_{(2)})\cdot x)$.
Use a left $K$-basis of $B$ filtered for $F_aB$,
choosing nonunit lifts in $G^K$ at their quotient degrees.
Extract the coefficients of $b$ at the greatest nonunit basis
degree as in \eqref{eq:intersect}. Each coefficient has $G^K$
filtration bounded by the total bound minus the filtration of
its basis vector. Subtracting these terms preserves the bound
on the projected diagonal. Descend and absorb the coefficient
at $1$ into $h$. As $r(u)\in G_j^K P$, the new $h$ lies in
$G_c^K P\subset G_c^H J$ for a common $c\ge j$. This proves
\eqref{eq:decom}. By
\eqref{eq:linearH} and the description of the relations,
$X'$ is contained in the span of $K$ and the resulting elements
$h$ times right $K$-coefficients. This proves both generation
claims by induction on $j$.
\end{proof}

\subsection{Cycle representatives}\label{alg:cycles}
Use the filtration of Lemma~\ref{alg:bounded} on the full $J$,
with $H$ in filtration degree zero. For a nonnegatively filtered right $J$-module
$N$, consider
\[
 Z_N=N\otimes_H J,\quad \mu_N(x\otimes b)=xb,\quad
 \Phi_N(x\otimes b)=xDb\in N\otimes sE\otimes J .
\]
The formula is balanced since $DH=0$. The maps $\mu_N,\Phi_N$
are jointly injective, and bounds on the filtration degrees of
their two values give a uniform bound on their argument. Indeed
the map $L$ in the proof of Lemma~\ref{alg:bounded} and its inverse
are filtered left $J$-linear maps. Tensor them with $N$.
Projecting the second factor of $L_N$ to degree zero gives
multiplication, $(1\otimes\epsilon)L_N=\mu_N$. On the other components
\eqref{eq:change} becomes
\[
                 T_N\Phi_N=(1\otimes\partial)L_N ,
\]
with the middle suspension suppressed. The identity also holds
on $x\otimes1$, where both sides vanish. Expanding in a filtered
basis of $N$ gives the assertion by Lemma~\ref{alg:bounded}.
The argument applies to modules graded just by parity.

For $t\ge0$ let $C_t\colon A\to J\otimes(E\otimes J)^{\otimes t}$
be the sum over ways of retaining
$t$ letters in their order, applying $\pi$ to the $t+1$ words
between and outside them. Use $C_0=\pi$. Give the retained letters
filtration degree zero.
\begin{lemma}\label{alg:cuts}
One may choose homogeneous cycle representatives $x_h$ linearly
in $h\in H$, with $x_1=1$, so that for every fixed $t$ the
filtration degrees of $C_t(x_h)$ are bounded independently of
the degree of $h$.
\end{lemma}
\begin{proof}
First lift to words without the cycle condition. By
Proposition~\ref{alg:presentation} each $H\cap D_j$ is generated
over $H\cap D_{j-1}$ by expressions with uniformly bounded total
degree of letters outside $H\cap D_{j-1}$. In a product at most
$t$ expressions contain a retained letter. The others project
to $H$. Recurse on the factors in $H\cap D_{j-1}$ containing a
retained letter. There are at most $t$ at each step, so this
gives all the bounds for a fixed choice of word expansions.
It follows also that elements of bounded filtration degree in
$J$ admit lifts with these bounds. Such bounds are preserved by
products of a fixed number of factors and by $d$. Indeed, in
$C_t(dx)$ at least one retained letter must occur in the
differentiated word $dv$, since $\pi(dv)=0$. Use $C_i(x)$,
$i\le t$, replacing one retained $v$ by the corresponding
expression for $dv$. The filtration degree increases by at most $g$.

Choose a filtered free left $H$-basis $\{1,b_i\}$ of $J$. The sum
$\sum x_i Db_i$ in $N\otimes sE\otimes J$ determines all $x_i$.
A bound on its filtration degree bounds those of $x_i$ and of
$b_i$ for $x_i\ne0$. Apply the preceding joint estimate to
$\sum(x_i\otimes b_i+x_ib_i\otimes1)$, which has product zero,
and use the direct sum filtration in the chosen basis. Applying
this from the right repeatedly, with $N$ a tensor product over
$J$ of copies of $J\otimes sE\otimes J$, gives the same assertion
for $\sum x_{i_1\cdots i_l}Db_{i_1}\cdots Db_{i_l}$. Adjacent
outside factors are multiplied in this notation.

Take a cycle $x$ for $h$ and a word lift $x_1'$ as above. At
step $l\ge1$ suppose $x+x_l'\in I^l$. Write modulo $I^{l+1}$
\[
               x+x_l'=\sum\tilde a_{i_1\cdots i_l}
                       d\tilde b_{i_1}\cdots d\tilde b_{i_l},
\]
where tildes denote lifts to $A$. For $l=1$ this follows from
the identification of $I/I^2$ with the shifted relative
differentials. For larger $l$ expand the last factor first,
absorbing its initial coefficient in $I^{l-1}$. Changing lifts
does not affect the formula since $dI^l\subset I^{l+1}$.
Differentiate and retain $l+1$ letters. Since $C_t(I^{t+1})=0$,
this gives, with suspensions inserted,
\[
 C_{l+1}(dx_l')=\sum Da_{i_1\cdots i_l}Db_{i_1}\cdots Db_{i_l}.
\]
The left side has bounded filtration for fixed $l$. Thus all
nonzero $Da_{i_1\cdots i_l}$ and the accompanying $b_i$ have
bounded filtration. Lemma~\ref{alg:bounded} bounds the corresponding
$a_{i_1\cdots i_l}$. Where $Da=0$, take a cycle lift of $a\in H$.
Subtract the corresponding boundary from $x$, using the primitive
$\tilde a\tilde b_{i_1}d\tilde b_{i_2}\cdots d\tilde b_{i_l}$.
For the other terms choose word lifts as in the first paragraph,
and add those terms to $x_l'$ to obtain $x_{l+1}'$. This proves
the induction. In each ordinary degree $I^l$ eventually vanishes.
The final representative has the same $C_t$ as $x_{t+1}'$, hence
the required bound. Choose representatives on a homogeneous basis
and extend linearly.
\end{proof}

\subsection{Truncating a coefficient module}\label{alg:mark}
Write $J^{(r)}=J/J_{\ge r}$ with zero differential.
We will use this quotient to treat representations whose underlying
vector spaces may have arbitrarily large dimension.

\begin{lemma}\label{alg:truncate}
Let $b\ge1$ and let $M'$ be a parity graded left $J$-module with
zero differential. Suppose $H_{\ge b}M'=0$. For $r$ sufficiently large, depending
only on $A,b$, the morphism from the regular $A$-module given by
any homogeneous $m\in M'$ factors, with the appropriate shift,
through $J^{(r)}$ in the derived category.
\end{lemma}
\begin{proof}
Take $N$ to be the full linear dual of $M'$, a right $J$-module,
and put all of $N$ in filtration degree zero.
We prove that
\begin{equation}\label{eq:trunc}
              N\longrightarrow H_*(N\otimes_A^{\mathbf L}J^{(r)})
\end{equation}
is injective for all large $r$. This map is induced by $A\to J^{(r)}$.
In this proof suppress the suspension
of the middle letter in $D$, so it lowers degree by one. In
particular $D$ preserves the filtration used in
\S\ref{alg:cycles}. Every element of filtration degree $\le c$
and ordinary degree $>c+(c+1)(b-1)$ kills $N$ on the right,
since at most $c$ letters separate at most $c+1$ factors in $H$.

\smallskip
\noindent\emph{What truncation can lose.}
Use the bimodule resolution of $A$ with terms $A\otimes A$ and
$A\otimes sE\otimes A$. The differential on $sv$ is
$v\otimes1+1\otimes v$ plus the word derivative of $dv$ with
the middle letter suspended. The product rule gives square zero.
Multiplication onto $A$ has a right linear section $x\mapsto1\otimes x$.
The homotopy sending $x\otimes y$ to the suspended word derivative
of $x$ times $y$, and killing suspended terms, contracts the kernel.
After tensoring on the right with $J^{(r)}$ we therefore have a
resolution $P_r$ of this module. It is finite semifree over $A$ on
the left, since $J^{(r)}$ is finite dimensional and the suspended
letters in the differential have smaller degree.

Define right $J$-linear maps on $N\otimes E\otimes J$ by
\[
 \delta(x\otimes v\otimes y)=xv\otimes y+x\otimes vy,\qquad
 \chi(x\otimes v\otimes y)=x(Dv)y.
\]
Writing $\lambda\colon N\otimes J\to Z_N$ for the projection, we have
$\chi=\Phi_N\lambda\delta$ and $\delta\Phi_N=0$ by the product rule
and telescoping, respectively. Moreover
$\Phi_N\colon\ker\mu_N\to\ker\delta$ is an isomorphism of right
modules. Tensor Proposition~\ref{alg:relative} on the left with
$N$ over $J$. The cokernel of the injection there is the kernel
of multiplication $J\otimes J\to J$, projective as a left module.
Both multiplication maps have left linear sections.

Choose a graded left $H$-linear retraction $p\colon J\to H$.
On $\ker\delta$ consider the map to $N$ given by
\[
                     \beta=(1\otimes p)\Phi_N^{-1}.
\]
The tensor $N\otimes_A P_r$ has zero differential on
$N\otimes J^{(r)}$. On the suspended summand the differential
takes $sw$ to $\delta w+s\chi w$ modulo last coefficients
of degree $\ge r$. If $x$ belongs to the kernel in
\eqref{eq:trunc}, lift a primitive of $x\otimes1$ to $sw$ with
last coefficients of degrees below $r$. Over $J$ put
\[
                e=\delta w+x\otimes1,\qquad y=\chi w .
\]
Both errors have last coefficients supported in $[r,r+g]$.
We have $y=\Phi_N\lambda e\in\ker\delta$, $\mu_N\lambda e=x$ and
$\Phi_N^{-1}y=\lambda e+x\otimes1$, where the last expression
belongs to $\ker\mu_N$. If $r\ge b$, the contribution of $e$
to $\beta(y)$ is zero, since $p(J_{\ge r})\subset H_{\ge b}$.
Thus $\beta(y)=x$. It suffices to show that $\beta$ kills all
kernel vectors with last coefficients supported in $[r,r+g]$
for large $r$, uniformly in $N$.

\smallskip
\noindent\emph{Two vanishing criteria.}
First, $\beta$ kills $(\ker\delta)J_{\ge b}$ by right linearity
of $\Phi_N^{-1}$ and $p(J_{\ge b})\subset H_{\ge b}$. Second,
it kills vectors in $\ker\delta$ of bounded filtration degree
with sufficiently high last coefficients. To see this, extend
the inverse of $\partial$ on its image to a homogeneous linear
map $R$ on $E\otimes J$, choosing a filtered
complement and taking zero there. Lemma~\ref{alg:bounded} gives
uniform bounds on its filtration degree on each filtration step.
For $w\in\ker\delta$ we have by \eqref{eq:change}
\[
                \Phi_N^{-1}w=L_N^{-1}(1\otimes R)T_N w .
\]
The missing constant component is zero since we invert in
$\ker\mu_N$. The displayed right-hand side extends to all inputs.
Compute it first on
$1\otimes v\otimes y$ over $J$ and apply $1\otimes p$. The
result has ordinary degree $1+|v|+|y|$ and bounded filtration
degree for bounded filtration degree of $y$. For
$x\otimes v\otimes y$ the same calculation acts on $x$ by this
element, hence gives zero when $|y|$ is large. This proves the
assertion with no bound on $\dim N$.

\smallskip
\noindent\emph{Reduction to these criteria.}
We need a uniform assertion about a homogeneous matrix
$P$ of degree zero between free graded right $J$-modules with basis
degrees in $[0,h]$. Give basis elements filtration degree zero.
Elements in the image of bounded filtration degree have preimages
of uniformly bounded filtration degree, and the kernel is generated
by homogeneous vectors of uniformly bounded filtration degree.
The bounds are independent of the numbers of rows and columns.
The free modules are direct sums, so each column and each vector
has finite support, even when the bases are infinite.

Write $a_i=P e_i$ for the columns, $h_i=|e_i|$ and $h'$ for
the largest basis degree of the source. Induct on the number of
distinct source degrees, starting with the empty matrix.
Let $N'$ be the target divided by the submodule generated by
columns of degrees $<h'$, with its quotient filtration. For
$x=\sum a_i y_i$ of bounded filtration form
$z=\sum\bar a_i\otimes_H y_i$ in $Z_{N'}$. Let $z_0$ be obtained
by writing $x$ on the target basis, projecting each basis vector
to $N'$ and placing its coefficient in the second factor. Extend
$D$ to the target by zero on basis vectors. Then
\[
 \mu_{N'}(z_0+z)=0,\qquad
 \Phi_{N'}(z_0+z)=\sum_i \overline{(Da_i)y_i}.
\]
The sum is obtained from $Dx$ by retaining first degrees strictly
below $h'$ before projection. Indeed $Da_i$ has first degrees
below $h_i$ and $a_iDy_i$ either projects to zero or has first
degrees at least $h'$. The joint estimate bounds $z$, since $z_0$
is bounded. Expand $y_i=\sum_\nu h_{i\nu}b_\nu$ in a filtered left
$H$-basis including $b_0=1$. This writes $z$ on the same basis
with coefficients $\sum_i\bar a_i h_{i\nu}$. For basis vectors above the resulting
filtration bound, $\sum_i a_i h_{i\nu}$ belongs to the earlier
column submodule. Keep the terms on basis vectors within the
bound in the preimage. The remaining image has bounded filtration
and belongs to that submodule, so induction finishes the lifting.

If $x=0$ then $z=0$ by joint injectivity. Work homogeneously,
taking components if necessary. For each $\nu$ lift $\sum_i a_i h_{i\nu}$
on the earlier columns by the assertion just proved. This is
possible with bounded filtration degree since $h_{i\nu}\in H$
and the entries of all columns have ordinary degree at most $h$.
Add the lift to $\sum_i e_i h_{i\nu}$ to get a kernel vector.
Subtracting the sum of these vectors multiplied by $b_\nu$ from
the original vector leaves a relation on the earlier columns.
Induction proves the kernel assertion.

Consequently for any matrix with entries in $J_{\le g}$, all
kernel vectors with coefficients in $J_{[l,l+g]}$ are sums of
products of kernel vectors of bounded filtration degree with
homogeneous right multipliers. Each product still has its
coefficients in this interval. Indeed give each input coordinate
$g+1$ copies, assigning its part of degree $l+i$ to the copy
of shift $2g-i$. Give each output coordinate $2g+1$ copies by
the same rule. Use the component of degree $j-i$ of the matrix
from input copy $i$ to output copy $j$. Apply the homogeneous
assertion in total degree $l+2g$ and sum the copies.
Indeed, for each input copy $i$ all output indices $i,\ldots,i+g$
are present. Summing the outputs therefore gives the original
matrix applied to the sum of the inputs, so each homogeneous
kernel vector yields a kernel vector of the original matrix.

Apply this assertion to $\delta$ using a vector space basis of
$N$. The matrix entries are sums of scalars and letters of degree
at most $g$. Multipliers in degrees $\ge b$ give
zero under $\beta$. The products with the remaining multipliers
have bounded filtration degree. Hence $\beta$ kills all kernel
vectors supported on last coefficients in $[l,l+g]$ for large $l$.
Applying this with $l=r$ proves injectivity in \eqref{eq:trunc}.

Finally, since $P_r$ is finite semifree, the linear dual of
$\Hom_A(P_r,M')$ identifies with $N\otimes_A P_r$, even for
infinite dimensional $M'$. The dual of restriction along
$A\to J^{(r)}$ on derived maps is \eqref{eq:trunc}, because the
quotient map lifts by sending $1$ to $1\otimes1$. A map of vector
spaces with injective full dual is surjective, since the dual
of every nonzero cokernel is nonzero. This proves the factorization.
\end{proof}

\section{Representations of the characteristic algebra and free loops}
\label{sec:detect}

Work on the finite cover of Corollary~\ref{cor:reduction}, still
assuming finiteness of the number of closed geodesic images. Put
$\mathcal A_c=H\cap G_c^H J$, with the filtration of \S\ref{alg:letters}.
We will prove the following theorem.

\begin{theorem}\label{alg:detect}
For all sufficiently large $c$ and every $b\ge1$,
\[
       \sup_h\dim_k\big(H/\langle(\mathcal A_c)_{\ge b}\rangle\big)_h<\infty ,
\]
where the brackets denote the two-sided ideal generated in $H$.
\end{theorem}

For $b>h$ the degree-$h$ part of the quotient is $H_h$, but
the bound may depend on $b$. Thus we do not yet have a uniform
bound on the Betti numbers of $\Omega \widetilde M$. In the proof of
Theorem~\ref{rank:estimate} we associate polynomial variables
$t_1,t_2$ to two hypothetical independent indecomposables of
degrees $d_1,d_2$ (Section~\ref{rank:chars}). We show in
Section~\ref{rank:order} that for a sufficiently large $c$ and
then a sufficiently large $b$ depending on $c$, both independent
of $r$, the distinct monomials $t_1^{d_2 i}t_2^{d_1(r-i)}$, $0\le i\le r$,
would detect $r+1$ linearly independent classes of degree $d_1d_2r$
in the above quotient for every $r\ge1$, contrary to Theorem~\ref{alg:detect}.

The proof proceeds in three steps. In Proposition~\ref{det:test}
we bound the rank of any family of matrix entries of
representations of $J$, provided a fixed high-degree part of $H$
annihilates the finite-rank operators under conjugation. The key
is a single space of subdivided free loops with coefficients.
Its Betti numbers are bounded independently of degree. Each
matrix entry will be read off on one fiber, by a different trace
map out of this same space.

We then apply the bound to quotients of $J$ obtained by making a
Hopf subalgebra of $H$ central. Finally we show that the regular
representation of the quotient in the theorem can be recovered
from a representation of one of these central quotients. Here the
linear equations of Proposition~\ref{alg:presentation} enter.

\subsection{Coefficients at the vertices of a subdivided loop}\label{det:vertices}
We use homotopy colimits and derived tensor products throughout.
Write $\Sph$ for the sphere spectrum localized at two, $O=\Z_{(2)}$
and $HR$ for the Eilenberg--Mac Lane spectrum of a ring $R$.
Homology with a local system of spectra means the homotopy of
the homotopy colimit, after smashing with the indicated coefficient
spectrum. A shift $[a]$ increases homological degrees by $a$.
A local system of spectra on a space is a functor from its fundamental infinity
groupoid to spectra. For systems on $\widetilde M\times \widetilde M$ compose kernels by
\[
 P\star Q=(p_{13})_!\big(p_{12}^*P\wedge p_{23}^*Q\big),
\]
where $p_{ij}$ projects $\widetilde M^3$ to the indicated coordinates, and $!$ is transport by
homotopy colimit. The unit $U$ is the direct image $\Delta_!\Sph$ along the diagonal.
Its fiber $U(x,y)$ is the suspension spectrum with a disjoint basepoint of the path
space from $x$ to $y$. The unit law is the homotopy co-Yoneda formula (concatenate the
intervening paths). Let $K$ be the constant sphere kernel. It is an algebra for
$\star$. Its multiplication forgets the intermediate point of $\widetilde M$, and the unit $U\to
K$ forgets the path. Write
\[
 I=\fib(U\to K),\qquad F_l=\operatorname{cofib}(I^{\star l}\longrightarrow U),\quad l\ge1,
\]
where the arrow uses $I\to U$ in each factor. The map $U\to F_l$ supplies a marked
class at the constant path at every diagonal point. The entire construction is natural
in equivalences of $\widetilde M$, including the deck transformations.

\begin{lemma}\label{det:mark}
The kernels $F_l$ have finite $2$-local spectra as fibers.
They are formed by finitely many suspensions, desuspensions and
cofibers from terms whose ordinary homology has trivial monodromy
after descent by the deck action. If a system $W$ of spectra on
$\widetilde M$ has a filtration with $l$ constant systems as successive
quotients, every fiber map $\Sph[a]\to W(x)$ induces a map
$U(x,-)[a]\to W$ factoring through $F_l(x,-)[a]$.
\end{lemma}
\begin{proof}
The maps $I^{\star(j+1)}\to I^{\star j}$ have cofibers $K\star I^{\star j}$ (take out
the leftmost factor). Each of these is a total fiber of a $j$-cube obtained by
replacing $I$ by $U\to K$. Its vertices are $K^{\star(1+b)}$ for $0\le b\le j$. Such a
vertex is the constant kernel with fiber $\Sigma^\infty_+(\widetilde M^b)$ because there are $b$
intermediate integrations. These are finite up to homotopy, and every deck map acts
trivially on their homology. Successive cones in this finite construction give the
first assertions. The attaching maps between the constant kernels need not be
constant.

Kernels act on local systems by integrating the initial endpoint, writing the system
on the left. A constant local system $T$ admits a $K$-module structure. The map
$T\star K\to T$ integrates the constant value over $\widetilde M$ by the collapse $\widetilde M\to *$. The
composite $T\star I\to T\star U\to T$ is therefore null. If $0=W_0\to\cdots\to W_l=W$
is the filtration, the composite $W_j\star I\to W_j\to W_j/W_{j-1}$ factors through
this zero action on the quotient. It lifts to $W_{j-1}$. Tensoring these lifts by the
remaining $I$'s, and using naturality of the action map, shows that $W\star I^{\star
l}\to W$ is null. At the initial point $x$, insert the given fiber map into this null
composite. This nulls the restriction of $U(x,-)[a]\to W$ to $I^{\star l}(x,-)[a]$ and
yields the asserted factorization. Choices of lifts are allowed separately for each
test. The kernel $F_l$ is fixed.
\end{proof}

\subsection{Finite Hopf quotients}\label{det:hopf}
Let $d$ be the dimension of a finite complex homotopy equivalent
to $\widetilde M$. Since the path spaces are connected, $I$ has fibers
which are $1$-connective. Integration by homotopy colimits
preserves connectivity, so $I^{\star l}$ is $l$-connective.
The construction in Lemma~\ref{det:mark} bounds the top
cohomological degree of the fibers of $F_l$ by $(l-1)d$.
Indeed this bounds the degrees for the vertices of the cubes,
and the bound persists under fibers and extensions. Thus for
$x\in H^t(\Omega \widetilde M;k)$, $t>0$, we can lift $x$ to the cohomology
of $F_{t+1}(x_0,x_0)$ at the basepoint $x_0$, since
$H^t(I^{\star(t+1)}(x_0,x_0);k)=0$. Successive stable operations
$\mathrm{Sq}^{t},\mathrm{Sq}^{2t},\ldots$ on the lift restrict
to successive squares on the path space. Consequently
\begin{equation}\label{det:height}
             x^{2^a}=0\qquad\text{if }2^a>d.
\end{equation}
Thus the map $V$ dual to squaring on $H^\#$, the graded dual
of $H$, has $V^aH=k$ for such an $a$.

For a connected cocommutative graded Hopf algebra $P$ of finite
type write $T_b(P)$ for the quotient dual to the subalgebra
of $P^\#$ generated in degrees $<b$, and $C_b(P)$ for its
Hopf kernel. The map $P\to T_b(P)$ is a Hopf quotient since the coproduct of a
generator uses only degrees $<b$, and the antipode preserves degree.
In general, for a graded Hopf quotient $f\colon P\to T$
we use the convention
\[
       C=\{x\in P:(1\otimes f)\Delta x=x\otimes1\}.
\]
This is a subalgebra. Coassociativity gives
$\Delta C\subset P\otimes C$ and cocommutativity gives the other
inclusion, so $C$ is a connected graded subbialgebra and hence a
Hopf subalgebra. It is normal, since
$(1\otimes f)\Delta(a\cdot x)=(a\cdot x)\otimes1$ for $x\in C$
by the diagonal adjoint identity.
Its annihilator in $P^\#$ is $P^\#(T^\#)_+$ by dualizing the
defining equation. Freeness on both sides by the diagonal
argument of \S\ref{alg:conormal}, first on the dual and then
on $P$, gives $p_P=p_C p_T$ and $T=P/PC_+$.
Conversely a normal Hopf subalgebra is recovered from this
quotient by inclusion and the same series comparison.
For $P=H$ we have $C_b(P)_+\subset P_{\ge b}$ and $T_b(P)$
is finite dimensional by \eqref{det:height}. Indeed the dual
subalgebra contains every degree below $b$ and is generated by
finitely many commuting nilpotents. The same argument applies
to graded Hopf subquotients since the height bound passes to
subalgebras and quotients of the graded dual. Every nonzero homogeneous
primitive of $T_b(P)$ has degree $<b$, by duality with
indecomposables.

\subsection{Cyclic powers of invariant classes}
In order to use traces of matrices over $k$ we need a nonzero
class of large order on a cyclic group which can be lifted over
the base $M$. The following two lemmas give the lift and the
required order, respectively.
Work in the derived category of \(O\)-complexes, including its derived
mapping spaces. A local system \(\mathcal L\) over \(B\) is a functor
from the fundamental \(\infty\)-groupoid of \(B\) to this category.
A degree-\(s\) section is a map \(O[s]\to\mathcal L\) from the
constant system \(O[s]\). Tensor products in the next lemma are
derived over \(O\). Write \(U=C_N\), where \(N\) is a power of two.
Let \(b_s\) generate \(H_s(BU;O)=O/N\) in odd degree \(s>0\).
For \(t\ge1\) set \(a(t)=1+\lfloor\log_2(t)\rfloor\) and \(a(0)=0\).

\begin{lemma}\label{det:section}
Let \(B\) be a connected \(n\)-dimensional CW complex, \(b\in B\),
\(\mathcal V\) a local system of \(k\)-complexes on \(B\), and
\(v\in H_h(\mathcal V_b)\) invariant under monodromy. There are a connective local
system \(T\), an augmentation \(T\to O\), and a map \(T[h]\to
\mathcal V\) taking the generator of \(H_0T=O\) to \(v\).
Fix a splitting of the augmentation at \(b\). For each positive odd
\(s\) there is a degree-\(s\) section of \((T^{\otimes N})_{hU}\) whose value
at \(b\) is the cyclic power of the split inclusion of \(O\)
applied to \(2^l b_s\), where
\[
                l=(n+1)a(s+n)+a(s).
\]
Here homotopy orbits use cyclic permutation with the usual signs.
\end{lemma}
\begin{proof}
Put \(V=\tau_{\ge0}(\mathcal V[-h])\) and form the homotopy
pullback \(T=O\times_{H_0V}V\), using \(1\mapsto v\). The fiber
of \(T\to O\) is \(W=\tau_{\ge1}V\). On one fiber a lift of the
unit exists since \(O\) is free and \(H_0T=O\).
There \(T_b\simeq O\oplus W_b\). The splitting need not extend
over \(B\).

Write \(\mathcal K\) for the fiber of
\((T^{\otimes N})_{hU}\to O_{hU}\). At a point expand the tensor
power of the direct sum, and collect nonempty subsets \(I\) of
\(W_b\)-coordinates by their \(U\)-orbits. The summand belonging
to \(I\) after homotopy orbits is \((W_b^{\otimes j})_{hH}\),
where \(j=|I|\) and \(H\) is the stabilizer. This follows by
induction of modules from \(H\) to \(U\). In particular \(|H|\)
divides \(j\), as \(H\) acts freely on the coordinate set.
Tensor connectivity gives no homology below \(j\).

On the underlying \(O\)-complex, twice the identity of this summand
before taking \(H\)-orbits is nullhomotopic since \(W_b\) is a
\(k\)-complex. Use any one factor. To check the
equivariant conclusion, use a cofibrant \(O[H]\)-complex model.
Its restriction is cofibrant over \(O\). Sum the conjugates of the
ordinary nullhomotopy over \(H\). This is an \(H\)-linear homotopy
from \(2|H|\) times the identity to zero. Consequently
\[
                       2^{a(t)}H_t(\mathcal K_b)=0
                       \quad(t\ge0).
\]
The estimate holds for every choice of splitting.

The obstruction to lifting the constant section \(b_s\) is a class
in degree \(s-1\) of the derived sections of \(\mathcal K\).
The skeletal filtration gives it at most \(n+1\) successive
subquotients of \(H^i(B;H_{s-1+i}\mathcal K)\), \(0\le i\le n\).
The preceding estimate kills each group by \(2^{a(s+n)}\).
Thus \(2^{(n+1)a(s+n)} b_s\) lifts. At the specified fiber the
difference from the lift given by its splitting belongs to the
image of \(H_s(\mathcal K_b)\). Multiplication by \(2^{a(s)}\)
kills this difference, as claimed.
\end{proof}

Put $T=\THH(Hk)$, the realization of the cyclic bar construction
over the sphere, with its circle action.

\begin{lemma}\label{det:unit}
For $s=2q-1$ and $N=2^q$, the image of $b_s$ under the sphere unit in
$H_s(T_{hU};O)$ has order $2^q$.
\end{lemma}
\begin{proof}
Put $p=2$. Write $\Z_p$ for the $p$-adic integers.
By \cite[Corollaries IV.4.10 and IV.4.13]{ns}
there is a circle-equivariant unital map of commutative ring spectra
$H\Z_p\to T$, with trivial action on the source. Thus $T$ is a
local system of $H\Z_p$-modules on $B\T$. In the norm sequence \cite[Corollary I.4.3]{ns}
\[
     \Sigma T_{h\T}\longrightarrow T^{h\T}\longrightarrow T^{t\T}
\]
the two terms on the right have only even homotopy, and the last
map in degree $2i\ge0$ identifies $\Z_p$ with $p^i\Z_p\subset\Z_p$
by \cite[Proposition IV.4.6 and Corollary IV.4.8]{ns}. Taking the cokernel for $i=j+1$
gives
\[
    \pi_{2j}(T_{h\T})=\Z/p^{j+1},\qquad
    \pi_{2j+1}(T_{h\T})=0\quad(j\ge0).
\]
The image of a generator $g_j$ of $H_{2j}(B\T;\Z_p)$ generates
the first group. Indeed the homotopy orbit spectral sequence is
first quadrant and collapses because both indices are even by
B\"okstedt's calculation \cite[Theorem IV.4.4]{ns}. On the top
filtration quotient in degree $2j$ the map is reduction modulo $p$,
so the image generates the cyclic group.

The circle bundle $BU\to B\T$ has Euler class $p^q c_1$ up to sign.
Its Gysin sequence with the above coefficients contains
\[
 \pi_{2q}T_{h\T}\xrightarrow{\ p^q c_1\ \cap\ }\pi_{2q-2}T_{h\T}
   \longrightarrow \pi_{2q-1}T_{hU}\longrightarrow 0 .
\]
Indeed tensor the fiberwise Thom cofiber sequence with $T$ and
integrate over $B\T$. The integral orientation gives the Thom
isomorphism over $H\Z_p$. The first map vanishes since $p^q$ kills $\pi_{2q-2}T_{h\T}$.
By naturality from the same sequence with constant coefficients,
the image of $g_{q-1}$ in $H_{2q-1}(BU;\Z_p)$ maps to a generator
of $\pi_{2q-1}T_{hU}=\Z/p^q$.

Finally $HO\wedge T_{hU}$ retracts onto $T_{hU}$ by the displayed
module structure restricted along $HO\to H\Z_p$. Composing the
sphere unit on $O$-homology with this retraction induces exactly
the map just computed after extension to $\Z_p$. Since
$H_s(BU;O)\to H_s(BU;\Z_p)$ is the isomorphism
$O/p^qO\to\Z_p/p^q\Z_p$, the image of $b_s$ has its full order.
\end{proof}

\subsection{Testing matrix entries}
We identify the derived $\infty$-category of $R$-complexes
symmetrically monoidally with the category of $HR$-modules for
commutative $R$, including its compatibility with associative
algebras \cite[Theorem~7.1.2.13 and Proposition~7.1.4.6]{HA}.
A local system of modules on $\widetilde M$ is equivalently a module with
an action of a loop group of $\widetilde M$, since $\widetilde M\simeq B\Omega \widetilde M$.
Linearizing the group action gives a module over the based
loop chains. More explicitly, the representation is adjoint
to a map from the group to the space of automorphisms of the
fiber. The inverse construction takes the associated bundle.
We write path products in composition order for this left action.
We only need the localized tensor model of \S\ref{alg:conventions}
after taking $k$-chains, where restriction to the actual based
loops gives the same derived module category.

Under this identification the pointwise tensor of two systems
over $k$ is computed by restricting their external tensor along
$\Delta_A$. Indeed the geometric diagonal computes restriction
on loop groups, and the shuffle comparison computes the external
tensor. The derivation homotopy of \S\ref{alg:conventions} gives
equivalent restrictions with identity comparison on underlying
fibers. Explicitly, a homotopy from $f$ to $f'$ with values in
an algebra $D$ is a map into $C^*(\Delta^1;k)\otimes D$ with the
two vertex values $f,f'$ and edge value the homotopy. The cup
product gives exactly the indicated product rule. Tensoring a
$D$-module with these cochains and evaluating at the vertices
gives the two quasi-isomorphisms.

Let $k'/k$ be a finite extension and let $W$ be a parity graded
$k'$-space. No finiteness assumption is made on $W$. A representation
$\rho$ of $J$ on $W$ respecting parity gives a representation
on $V'=W\otimes_{k'}k'[u,u^{-1}]$ for $|u|=2$, with integer
degrees. Give a homogeneous basis of $W$ the degrees $0,1$.
For a map of degree $t$ multiply its entry from $j$ to $i$
by $u^{(t+|j|-|i|)/2}$, interpreting the entry as zero if this
exponent is not integral. Denote the local system of these
periodic modules by $\mathcal V$.

Use the local system
$\mathcal V\otimes_{k'[u,u^{-1}]}\mathcal V^\vee$ of finite
rank operators, with the full internal dual. Its action can
be computed on $J$. Indeed extend the rule
\[
 \iota(v)=-v-\sum \iota(v')v'',\qquad
               \bar\Delta_A v=\sum v'\otimes v''
\]
on letters to an antihomomorphism on $A$. The identity
$\sum \iota(x_{(1)})x_{(2)}=\eps(x)$ follows first on letters
and then on products. Differentiating this identity on $v$
and using it on $dv$, induction on letter degree gives
$d\iota(v)=\iota(dv)$. Thus $\iota$ descends to $J$, restricting
to the antipode on $H$ by uniqueness of the convolution inverse
there. The action $(x\varphi)(z)=\varphi(\rho(\iota x)z)$ makes
evaluation on the internal dual tensored with the module equivariant.
Using the binary diagonal comparison in \S\ref{alg:conventions}
and adjunction gives a map to the internal dual local system
which is an equivalence on the fiber. In particular the action
on the indicated tensor product is
\begin{equation}\label{det:action}
       x\cdot B=\sum \rho(x_{(1)}) B \rho(\iota(x_{(2)})).
\end{equation}
On the fiber a homogeneous operator of finite rank is a matrix
with finitely many nonzero rows. Each row is unrestricted.
This construction uses only evaluation.

\begin{proposition}\label{det:test}
Fix $b\ge1$. Consider all the above representations for
which $H_{\ge b}$ acts by zero on the $k'$-linear finite-rank
operators by \eqref{det:action}. For any finite list of such
representations and any $h>0$, the map from $H_h$ to the product
of their matrix spaces has $k$-rank bounded independently of $h$
and the list.
\end{proposition}
\begin{proof}
Put $a=h\bmod 2$ in $\{0,1\}$. It suffices to bound the ranks
of all finite matrices of values of the functionals
\[
       v\longmapsto
       \operatorname{Tr}_{k'/k}\big(\tr_{k'}(\rho(v)B)\big),
       \qquad v\in H_h ,
\]
where $B$ has finite rank and parity $a$. Indeed rank-one
operators give entries, and we can multiply $B$ by any scalar
and use nondegeneracy of the field trace.

\smallskip
\noindent\emph{The geometric source.}
Use the $k'$-linear finite-rank operators as a parity graded
$J$-module over $k$. By Lemma~\ref{alg:truncate}, the map from the
shifted regular module representing $B$ factors through
$J^{(r)}[a]$ with a common $r$. This factorization also holds in
integer degrees. Indeed for a parity complex $D$ take $D_{\bar\imath}$ in each
degree $i$, with the given differential. An element of $A_t$ acts
from degree $i$ to $i+t$. This construction preserves
quasi-isomorphisms. For the parity reduction by direct sums of an integer graded
module $D_0$ it gives $D_0[u,u^{-1}]$. Restricting the resulting
maps along $A\to A[u,u^{-1}]$ and using the inclusions of the
constant Laurent coefficients gives the required factorization
through $J^{(r)}[a]$.

The descending filtration of $J^{(r)}$ by the submodules of
ordinary degrees $\ge i$ has $r$ steps, with trivial action on
successive quotients. Apply
Lemma~\ref{det:mark} to its underlying system of spectra. The
map from the shifted path kernel specified by $B$ then factors
through $F_r(x,-)[a]$, first mapping to the truncation and then
to the operators. We may now include $k'$-linear finite-rank
operators in $k$-linear ones. Indeed for a $k$-basis $e_i$ of $k'$
with coordinate maps $\lambda_i$ this sends a rank-one tensor
$z\otimes\varphi$ to $\sum_i e_i z\otimes(\lambda_i\circ\varphi)$,
extending the coordinate maps over the Laurent powers. This is
the same operator under restriction of scalars, so it respects
composition and transport. No vanishing hypothesis on the
larger space is needed.

The orientation character is trivial since $G$ has no nontrivial
finite quotient by Corollary~\ref{cor:reduction}.
Choose $q$ large enough that for $s=2q-1$ the integer $l$ of
Lemma~\ref{det:section} is less than $q$. Keep $q$, $N=2^q$
and $U=C_N$ fixed. Put
\[
    P=\cofib(2\colon\Sph\to\Sph).
\]
Recall from Section~\ref{sec:notation} that $\mathcal X=(\La\widetilde M\times\widetilde M)/G$.
At $[\gamma,x]\in\mathcal X$, use the coefficient
\[
       \bigwedge_{i=0}^{N-1}
          \big(F_r(x,\gamma(i/N))[a]\wedge P\big),
\]
which is well defined by naturality of $F_r$ under deck transformations (Section~\ref{det:vertices}).
The group $U$ rotates the loop and permutes the factors.
Let $E$ be the $(n+s+1)$-skeleton of $EU$ in a free model with
finitely many cell orbits per degree. We take $O$-homology over
$E\times_U\mathcal X$. The projection
\[
 E\times_U\mathcal X\to M,\qquad [e,[\gamma,x]]\mapsto[x],
\]
is a fiber bundle with fiber $E\times_U\La\widetilde M$. The bound we need is uniform
in the total homology degree.

Indeed the projection $\mathcal X\to\La_{[1]}M$ forgetting the additional
point has fiber $\widetilde M$ and trivial
homology transport. Proposition~\ref{prop:local} and the homology
spectral sequence give bounded Betti numbers over $\F_2$. The same
holds with the displayed coefficients. To see this, use the
successive cofibers of Lemma~\ref{det:mark} one factor at a time.
For the resulting terms the coefficient homology has finite total
dimension and trivial transport by K\"unneth over $k$. The
coefficient spectral sequence gives the bound for these terms
and the long exact sequences give it for the original system.

Before taking orbits one factor $P$ is a constant smash factor.
Since $HO\wedge P\simeq Hk$, the $O$-homology is killed by two
and has uniformly bounded dimension over $k$ by the same argument
with one $P$ omitted. Filter $E\times_U\mathcal X$ by the skeleta of $E$. Each relative summand is a shift of this
homology, since the cells are free. Thus in every degree the
$O$-homology has uniformly bounded length over $O$, as does every
subquotient.

Consider the bundle $(\widetilde M\times\widetilde M)/G\to M$,
$[y,x]\mapsto[x]$, with fiber $\widetilde M$ and diagonal section $[x]\mapsto[x,x]$. Apply
Lemma~\ref{det:section} to the system over $M$ of $k$-chains on
the based loop spaces of the fibers. All $v\in H_h$ are invariant, since every deck
map is homotopic to the identity and all paths adjusting the
basepoint are homotopic relative to their ends. Write $T_v$ for
the connective system in Lemma~\ref{det:section}. Before insertion into free loops,
the section of the lemma lifts to the truncation of $(T_v^{\otimes N})_{hU}$
obtained by replacing $EU$ by $E$. Indeed the relative complex of the connective
tensor power starts in degree $n+s+2$, so has no sections in
degree $s$ over $M$. Identify the based chains with
$HO\wedge\Sigma^\infty_+\Omega \widetilde M\wedge P$. In each interval
use the based loop as a path between consecutive vertices
and insert the constant path class in $F_r$ at its initial
vertex. This gives a map to the displayed geometric source,
equivariant by rotation. The shift by $h+a$ on each slot is
even, so the shift in $HO$-modules introduces no permutation
sign. We have obtained sections of degree $N(h+a)+s$.

\smallskip
\noindent\emph{The trace on one fiber.}
Fix the lift $x\in \widetilde M$ of the basepoint in $M$. The trace will
be defined on the fiber $E\times_U\La\widetilde M$ over $[x]$, without any compatibility
requirement under deck transformations. We need the integral
trace of a lift only after applying $HO$. The construction
below separates the matrix entries from the cyclic bar factors
without lifting the representation to characteristic zero.

Here all smash products before applying $HO$ are over the
sphere. We give the details allowing infinite matrices. Use
integer-graded spectra with the tensor product adding degrees,
which we call weights in this construction. Let $L$ be the
graded associative Laurent algebra whose weight $2j$ is
$\Sph[2j]$, with zero odd weights. It is formed by the tensor
powers of the invertible double suspension, with inverse for
negative powers. Coherently, a choice of that invertible object
gives the map from the free group on one generator to the
group of invertible spectra by looping the corresponding
based map from the circle to its classifying space.
Use a free right $L$-module $W_s$ on a homogeneous $k$-basis
of $W$ after restriction of scalars,
shifting weight and suspension by the parity of each basis
element. Form the algebra and bimodule
\[
        D_s=\End_L(W_s),\qquad
        B_s=W_s\otimes_L\Hom_L(W_s,L).
\]
In weight $t$, $D_s$ is the product over columns of wedges
over rows of $\Sph[t]$, and $B_s$ is the wedge over rows of
products over columns of $\Sph[t]$, always with the indicated
parities. Smashing with $Hk$ or $HO$ commutes with these products
at fixed weight. In fact both spectra have finite cell approximations
of arbitrarily high connectivity, by attaching cells successively
using finite generation of the stable homotopy groups of finite
spectra. Finite spectra commute with products under smash by
duality. The errors have connectivity tending uniformly to infinity
since each factor is $t$-connective and products preserve a common
lower connectivity bound.

Consequently extension to either coefficient gives the graded
endomorphisms and the evaluation bimodule after extension, with
their composition maps. Taking the direct sum over weights now
gives the periodic endomorphism algebra and finite-rank bimodule.
For the comparison to the ordinary periodic internal Hom, in
each homotopy degree only the matching weight contributes, also
when mapping from an infinite free basis. Over $O$ these are
the complexes of column-finite matrices and of matrices with
only finitely many nonzero rows in each degree, with the
Laurent powers prescribed above and zero differential. This
description respects all products. In a fixed weight $t$ the
objects are ordinary modules shifted by $t$, and the composition
on them is given by evaluation. These modules are torsion free,
hence flat since $O$ is a discrete valuation ring.
The direct sums of shifts of these flat modules with zero
differential are therefore K-flat, so their ordinary tensors
compute the derived tensors. Maps between these tensor products
in a fixed total weight have discrete mapping spaces, since after
the common shift source and target are in degree zero. Thus the
ordinary matrix identities in that weight give coherent maps.

The representation and the map from $F_r[a]$ constructed above
therefore give a map on based loops into $Hk\wedge D_s$ and a
map at each vertex into $Hk\wedge B_s$, using adjunction and
summing the weights. To see explicitly the map on free loops,
choose frames at the $N$ vertices by pulling back the universal
principal bundle of a loop group. In the classifying space model
of $\widetilde M$, the framed interval paths form the homotopy
fiber of the endpoint map over the pair of basepoints. This is
equivalent to the loop group with left and right translations.
Write $g_i$ for the corresponding group elements. Forgetting frames takes the homotopy
quotient for the changes
\[
          g_i\longmapsto h_{i+1}g_i h_i^{-1},\qquad
          B_i\longmapsto\rho(h_i)B_i\rho(h_i)^{-1}.
\]
Here the notation for transport denotes the group action before
passing to homology. The map on the interval is
$(g_i,B_i)\mapsto \rho(g_i)B_i$. On a rank-one tensor this
transports the output vector along the interval and leaves
the functional at its initial vertex. Thus a change at the
common vertex acts on one output and by the inverse on
the next input. To check coherence, consider one interval
with independent changes of frame at its two ends. Their
action on the group coordinate is transitive, with diagonal
stabilizer at the identity. Its action groupoid is therefore
equivalent to the one-object groupoid of that stabilizer.
On the identity fiber the map is just the previously constructed
map from $F_r[a]$ to the finite-rank operators, equivariant
for conjugation. Transport from that fiber gives precisely
the formula above. Restricting to a common change at each
shared vertex gives the map of systems on the entire polygon.

Equivalently, at each common vertex use the two-sided bar
construction to balance the right action on one interval with
the left action on the next. For the action
$(x,y)\mapsto(xh^{-1},hy)$, the identification of the action
groupoid nerve with the two-sided bar in degree $j$ is
\[
 (x,y;h_1,\ldots,h_j)\longmapsto
 (x;h_1^{-1},\ldots,h_j^{-1};h_j\cdots h_1y).
\]
The first face multiplies $x$ by $h_1^{-1}$, and the last
cancels $h_j$ on the final factor. The interior faces agree
since $(h_{i+1}h_i)^{-1}=h_i^{-1}h_{i+1}^{-1}$, and the
degeneracies insert identities.
Making the same choice at all vertices commutes with rotation.
The diagonal of the $N$ directions
computes the joint realization. In degree $j$ it has the $N$
marked bimodule factors and $j$ group factors between any
two successive marks. Apply the representation on all the
intervening factors. Insert $P\to Hk$ extending the unit at
each mark by scalar multiplication. This commutes with the
two module actions. The resulting simplicial spectrum has term
\[
    \big((Hk\wedge B_s)\wedge (Hk\wedge D_s)^{\wedge j}\big)^{\wedge N},
\]
with weights summed and blocks ordered by composition. Each
face retains a finite-rank factor on each interval, and
degeneracies use the unrestricted unit.
Rotation permutes the intervals.

Apply $HO\wedge(-)$ and separate the matrix factors from
the factors $K'=HO\wedge Hk$ by symmetric monoidality of the
free module functor. More precisely, with tensors over $HO$,
the term becomes
\[
 K'^{\otimes N(j+1)}\otimes
 \big((HO\wedge B_s)\otimes (HO\wedge D_s)^{\otimes j}\big)^{\otimes N}.
\]
On the integral matrices take the product
and its graded trace in total weight $N(h+a)$, zero on other
weights. This means the coefficient of $u^{N(h+a)/2}$ in the
supertrace. It defines a simplicial map compatible with rotation.
Indeed for a finite-rank factor $X$ and any homogeneous matrix
$Y'$ the signed trace identity holds by evaluation on rank-one
operators and linearity. For any cyclic list under consideration
at least one of the two blocks of a cyclic permutation contains
such a factor. The retained $K'$-factors form the $N$-fold
subdivision of the cyclic bar of $K'$ over $HO$. Realization
thus gives $HO\wedge\THH(Hk)$ with its $U$-action, shifted by
$N(h+a)$. Indeed, since $K'$ is commutative, the retained object
is the coproduct of copies of $K'$ indexed by the simplicial
circle divided into $N$ edges, in commutative $HO$-algebras.
The marks index the vertices. The $j$ intervening factors index
the $j$ nonconstant maps $[j]\to[1]$ on the edge directed from
the next mark to the present one. Thus the first face acts at
the present mark and the last at the next. Realization
commutes with this construction, as in the proof of
\cite[Proposition IV.2.2]{ns}, so a block permutation acts by
rotation through one edge. Choose the generator of $U$ according
to the order of composition.

\smallskip
\noindent\emph{Evaluation.}
The inclusion $E\hookrightarrow EU$ induces
$E\times_U\mathcal X\to EU\times_U\mathcal X$ over $M$.
On the fiber over $[x]$, Lemma~\ref{det:section} allows us to use the tensor
power of one copy of $O[h+a]$. Indeed at all vertices the
point is $x$, and choosing the same frame puts the insertion in
simplicial degree zero, equivariantly for block permutation.
One factor gives a map from $HO[h+a]$ to $K'\otimes_{HO}(HO\wedge B_s)$.
It factors up to homotopy through a finite sum of weights by
compactness of the source. Its components of matrix
weight $>h+a$ vanish by connectivity of $K'$. In weight $h+a$
the value is $\rho(v)B$ modulo two. Indeed $K'\to Hk$ induces
the identity in degree zero and restores the original
representation and marked map. Reduction modulo two on the
integral matrices with finitely many nonzero rows gives precisely
the corresponding matrices over $k$, by lifting each row
entrywise with the same row support. Thus this component can be
represented by an integral finite-rank lift of $\rho(v)B$
times the unit of $K'$. The replacements are made on the
single factor before taking the cyclic power, which is functorial
in the map and its homotopies. In total weight $N(h+a)$ every
factor must have weight $h+a$. The image of the
section is therefore the graded trace of the $N$th power of
this lift times the common class given by $2^l b_s$ under
the unit of Lemma~\ref{det:unit}. This common class has order
$2^{q-l}$ before multiplication. Modulo two the multiplier
is the desired functional, since on a
finite-dimensional graded space containing the image of the
even matrix the trace of a $2^q$th power is the $2^q$th power
of its trace. The trace after scalar restriction is the field
trace, with values in $k$.

For the dimension bound we return to the bundle
$E\times_U\mathcal X\to M$ and apply the sections to the fundamental class of $M$.
By naturality their values are permanent in the top base
column of the homology spectral sequence. This column identifies
with invariants in the fiber homology by Poincar\'e duality,
and has no incoming differential. Thus these values generate a
submodule of a subquotient of the total homology in degree
$n+N(h+a)+s$. If a minor of size $m$ of the original evaluations
is invertible over $k$, the corresponding multipliers have odd
determinant. The $m$ fiber tests therefore map the span of the
$m$ permanent values onto $m$ copies of the cyclic module
generated by the common class, each of length $q-l>0$.
Our uniform length bound gives the required bound on $m$.
\end{proof}

\subsection{Centralizing a Hopf subalgebra}
Use $U_l=C_l(H)$, $T_l=T_l(H)$ and $d_l=\max\{h:(T_l)_h\ne0\}$.
Let
\[
       L_l=J/\langle [U_l,J]\rangle,\qquad
       P_l=\im(H\to L_l),\qquad V_l=\im(U_l\to L_l).
\]
The diagonal descends by the defining commutations on both
tensor factors, so $P_l$ and $V_l$ are Hopf quotients. On
$L_l$ the adjoint action of $H$ factors through $T_l$ by
centrality. Thus $G_c^H J$ has zero image in degrees above
$c(1+d_l)$, since there are at most $c$ positive words on
which to act. By Proposition~\ref{alg:presentation}, $P_l$
is a finitely generated algebra. It is finite as a module over
the central commutative algebra $V_l$, by lifting a homogeneous
basis of $T_l$ to $H$. Thus $V_l$ is also finitely generated.
Indeed take the subalgebra of $V_l$ generated by coefficients
expressing products of a finite list of module generators,
the unit and the algebra generators of $P_l$ on that list.
The span of the list over this subalgebra is all of $P_l$.
It is a finite module over a Noetherian ring, as is its
submodule $V_l$.

Take a power $Q\ge2$ of two killing all nilpotents of $V_l$,
which exists by Noetherianity, and put $S=\{v^Q:v\in V_l\}$. This is a
reduced central Hopf subalgebra concentrated in even degrees
and $P_l$ is finite over $S$, by reducing exponents on a finite
set of generators. The algebra $L_l$ is free over $S$ by the
diagonal argument. Consequently the maps
\[
                 L_l\longrightarrow L_l\otimes_{S,\xi} k'
\]
over all closed points $\xi$ of $\operatorname{Spec}S$, with
finite residue fields $k'$, are jointly injective. Apply the
Nullstellensatz to each coefficient on a free basis, using
that $S$ is reduced and finitely generated over $k$.
Use left multiplication on these parity-graded specializations.
The adjoint action on their $k'$-linear finite-rank operators
factors through $P_l/S_+P_l$. Indeed, for $s\in S$ the adjoint
action on an operator $B$ is
$\sum\xi(s_{(1)})\xi(\iota(s_{(2)}))B=\eps(s)B$, where
$\iota$ denotes the induced antipode on $P_l$. The quotient is a fixed finite-dimensional Hopf algebra. In each degree,
finitely many of the specializations suffice for injectivity
on $(P_l)_h$ by finite dimensionality. Proposition~\ref{det:test}
therefore gives
\begin{equation}\label{det:Pl}
                          \sup_h\dim_k(P_l)_h<\infty ,
\end{equation}
since evaluation of the operators on $1$ detects the specialized
elements.

\subsection{Extension across the letters of one degree}
\begin{proof}[Proof of Theorem~\ref{alg:detect}]
Choose $c$ large enough for Proposition~\ref{alg:presentation}
in all degrees. Start with the regular action of
$Q_b=H/\langle(\mathcal A_c)_{\ge b}\rangle$. The image of $U_b$ is
central there. Indeed $(U_b)_+$ kills the images of the generators
$\mathcal A_c$ by the adjoint action since $\mathcal A_c$ is stable under this
action and the degrees are at least $b$. Use
$x y=\sum (x_{(1)}\cdot y)x_{(2)}$ to get commutation.

Suppose by induction we have a representation $\rho$ of
$\langle H,D_{j-1}\rangle$ on a vector space $Z$, with image
$L$, which centralizes $U_l$ and kills $(\mathcal A_c)_{\ge a}$ for
some $a,l$. We need no grading on $Z$. Use the notation of
\S\ref{alg:letters}. The algebra generated by $H$ and $P$ is
$H*_{H'}P$ by the first paragraph of the proof of
Proposition~\ref{alg:presentation}. Since $C=H' *_K B$, extension
from $H *_K B$ therefore requires precisely \eqref{eq:relation}.
With $K$ acting by left multiplication on the first factor of
$K\otimes W$ and by the adjoint action on $L$, the $K$-module map
\[
                       \lambda\colon I_j\to L,\quad u\mapsto\rho(r(u))
\]
is supported in bounded degrees. For the first term of
\eqref{eq:decom} the bound is $c(1+d_l)$ since the action
on $L$ factors through $T_l$, and for the second term it is
$a-1$.

Choose $m>l$ larger than these bounds. Put
$R_m=J/\langle(U_m)_+\rangle$, with regular action $\rho_m$.
The diagonal descends and $T_m$ embeds in $R_m$. Indeed the
kernel of $T_m\to R_m$ is a coideal, hence an element of
least degree in a nonzero kernel would be primitive, in degree
$<m$. The ideal in $J$ starts in degree at least $m$.
Write $T$ for the image of $K$ in $T_m$, a finite Hopf algebra.
The diagonal argument makes $R_m$ free over $T$.

Act on $R_m\otimes Z$ by $(\rho_m\otimes\rho)\Delta$ on
the old algebra and propose for $w\in W$ the operator
\[
 \rho_m(w)\otimes1+(\rho_m\otimes\rho)\bar\Delta w+Z(w),
               \qquad Z(w)\in\End_k(R_m)\otimes L .
\]
Here $\bar\Delta w\in B\otimes B$. For $u=\sum a_i\otimes w_i$
in $I_j$ the equation to solve becomes
\begin{equation}\label{det:extend}
                 \sum_i a_i\cdot Z(w_i)=1\otimes\lambda(u).
\end{equation}
Indeed the reduced coproduct of $r(u)$ equals
$\sum a_i\cdot\bar\Delta w_i$ under the diagonal adjoint
action, and $\rho_m$ already satisfies all relations.
The adjoint action on $L$ factors through $T_l$, hence on $K$
through $T$, since $T_m\to T_l$ for $m>l$. Conjugation on
$\End_k(R_m)\otimes L$ is the diagonal action by cocommutativity.
Both sides of \eqref{det:extend} thus use the $T$-action. The right
side descends to the image of $I_j$ in $T\otimes W$ since
the kernel of $K\to T$ starts in degree at least $m$.

The module $\End_k(R_m)$ with adjoint action is injective over
$T$. Maps into it from any $T$-module $X$ correspond to $T$-maps
$X\otimes R_m\to R_m$. Tensoring a short exact sequence
with the free module $R_m$ makes the sequence split, by the
tensor identity identifying the diagonal action on $T\otimes X$
with the action on the first factor alone. The isomorphism from
the latter to the former sends $t\otimes x$ to
$\sum t_{(1)}\otimes t_{(2)}x$, with inverse using the antipode.
Moreover tensoring an injective by $L$ preserves injectivity
here, even in arbitrary dimension. Embed the injective as a
summand of a cofree module $\Hom_k(T,D)$ by the action map.
Since $T$ is finite, tensoring this cofree module by $L$
gives a cofree module $\Hom_k(T,D\otimes L)$ by the dual
tensor identity. Explicitly use the cofree convention
$(t f)(s)=f(st)$ and send $f\otimes y$ to
$s\mapsto\sum f(s_{(1)})\otimes s_{(2)}y$, with inverse
using the antipode. Thus the right side of \eqref{det:extend}
extends to a $T$-linear map on $T\otimes W$. Its values at
$1\otimes w$ solve the equations.

On $U_m$ the new representation is $1\otimes\rho$, hence
central in the image since $U_m\subset U_l$. On $H$ it is
the usual tensor action. It kills $(\mathcal A_c)_{\ge a+d_m}$ since
$\Delta \mathcal A_c\subset \mathcal A_c\otimes \mathcal A_c$ and $H$ acts on the first
factor through $T_m$. Inserting the unit and applying the
augmentation on $R_m$ recover the old representation on its
domain by the counit. This completes the induction, starting
with $l=a=b$. At the last step the representation factors
through some $L_l$, and the original regular action of $Q_b$
is recovered on $H$ by successive insertions and projections.
Hence $\ker(H\to P_l)\subset\ker(H\to Q_b)$, and
\eqref{det:Pl} proves the theorem.
\end{proof}

\section{The complete resolution of the group of order two}\label{tr:core}

The dual Steenrod squares act on $H$. However, an element of
$\mathcal A_c=H\cap G_c^H J$ in Theorem~\ref{alg:detect} is a sum
of products whose factors need not lie in $H$. We therefore construct
a representation of $J$ whose entries on $H$ separate the squares.
We transfer twice, first from chains to a complex of tensors, then
to its homology. The homotopy in the second transfer will recover
a primitive from its square in Lemma~\ref{rank:power}.

\subsection{Transfer and comparison}
Recall $k=\F_2$, $A=T(E)$ and $\pi:A\to J$. Given a differential
graded action $\mu$ of $A$ on $U$, contract $U$ onto $B$ by chain
maps $\iota:B\to U$, $p:U\to B$ and a degree-one map $h$ with
\[
 p\iota=1,\qquad dh+hd=1+\iota p,\qquad h\iota=ph=h^2=0 .
\]
We obtain a differential graded action $X$ on $B$ and a degree-one
map $b_0:A\to\Hom(B,U)$ satisfying, with $\partial$ the differential
on operators,
\begin{equation}\label{tr:recursion}
\begin{aligned}
 b_0(xy)&=b_0(x)X(y)+\mu(x)b_0(y),\\
 \partial b_0(x)&=\mu(x)\iota+\iota X(x)+b_0(dx).
\end{aligned}
\end{equation}
Start with $b_0(1)=0$. In increasing letter degree set
\[
 U_v=\mu(v)\iota+b_0(dv),\qquad X(v)=pU_v,\qquad b_0(v)=hU_v .
\]
Indeed $\partial U_v=\iota X(dv)$ by induction, giving
$\partial X(v)=X(dv)$ and the second identity on $v$. Extend by
multiplication and the first identity. On a retract with zero
differential we have $X(dv)=\partial X(v)=0$ for each
letter $v$, so the action factors through $J$.

We use this construction also for upper triangular actions. Given
two contractions, add an upper entry $m$ of degree $-1$ to the direct sum
differential, with $dm+md=0$. The upper entries for the inclusion,
projection, homotopy and retract differential are respectively
\begin{equation}\label{tr:tri}
 h_1m\iota_2,\qquad p_1mh_2,\qquad h_1mh_2,\qquad
 \eta=p_1m\iota_2 ,
\end{equation}
by direct multiplication. This includes cones with the suspension
in the second summand. If both diagonal retracts have zero
differential, write $\rho,R$ for their actions of $J$ and $B(v)$
for the upper action on a letter. For $z=\pi x$ we have
\begin{equation}\label{tr:compare}
 \eta R(z)+\rho(z)\eta=\sum_{Dz}\rho(l)B(v)R(r),
 \qquad Dz=\sum l\otimes sv\otimes r .
\end{equation}
Indeed the left side is the upper action on $dx$. Expanding at
the unique upper entry gives the right side since $Dz=\nabla(dx)$.

One can prescribe the diagonal actions $X^d$ and homotopies $b^d$
satisfying \eqref{tr:recursion}, for instance by substitution of
words for letters. Regard them as diagonal matrices. At $v$ set
\begin{equation}\label{tr:upper}
 W=U_v+\iota X^d(v)+\partial b^d(v),\qquad
 X_{12}(v)=p_1W_{12},\qquad b_{0,12}(v)=h_1W_{12}.
\end{equation}
Here $W$ is strictly upper triangular and
$\partial W=\iota(X(dv)+\partial X^d(v))$. The contraction
identity thus proves the same recursion.

\subsection{Right coefficients}
Use the bimodule resolution in \S\ref{alg:mark},
$Q=A\otimes(k[\,]\oplus sE)\otimes A$, with $[\,]$ of degree
zero and $s$ extended as a derivation on words. Thus
\begin{equation}\label{tr:resolution}
 d[\,]=0,\qquad d(sx)=x[\,]+[\,]x+s(dx).
\end{equation}
Multiplication, zero on suspended terms, has sections
$x\mapsto x[\,]$ and $x\mapsto[\,]x$. The corresponding homotopies
take $a[\,]x$ to $a(sx)$ and $(sa)x$, respectively, and kill
suspended terms. Put $Q_l=Q\otimes_A J$, $Q_r=J\otimes_A Q$.
These resolve $J$ by semifree left and right $A$-modules
respectively, by ordering generators by degree. Write $h_l$ for
the right $J$-linear homotopy on $Q_l$.

Using $\alpha$ and shuffle as in \S\ref{alg:conventions}, put
\[
 P=S\otimes_A Q_l,\qquad U=S'\otimes_{S^{\otimes2}}P^{\otimes2},
 \qquad S'=C_*(\mathcal G^2;k).
\]
Both changes of coefficients are quasi-isomorphisms on the modules
by filtering by free generators. Thus inclusion by empty generators
gives right module quasi-isomorphisms $J\to P$, $J^{\otimes2}\to U$.
The latter inclusion $\iota_0$ commutes with interchange $T$, as
does the action $\mu$ of $A$ on $U$ via the geometric diagonal.

Choose right linear contractions onto these copies compatibly
with the two projections $U\to P$ (augment the unused factor)
and with the stages $A_i,S_i,\mathcal G_i$ of
\S\ref{alg:tensor} and $D_i$ of \S\ref{alg:conormal}. Indeed, with coefficients $D_i$ via
$A_i\to D_i$, the same argument gives quasi-isomorphisms
$D_i\to P_i$ and $D_i^{\otimes2}\to U_i$ for the corresponding
modules at stage $i$. The spaces of free right generators
$S_i\otimes(k[\,]\oplus sE_{\le i})$ and
$C_*(\mathcal G_i^2;k)\otimes(k[\,]\oplus sE_{\le i})^{\otimes2}$
are nested. Start with the identity projection and zero homotopy
on the distinguished copies. Treat the remaining basis generators
$z$ by increasing degree in their first stage. For the inclusion
$j$ in either construction, $d(z+h\,dz)=jp\,dz$ is a boundary,
hence zero by injectivity on homology. Take $p z$ to represent
the class of $z+h\,dz$ and fill $z+h\,dz+jp z$ by $h z$.
For $U$ the projection is then compatible by uniqueness. Correct
each discrepancy in the projected fillings by inserting that
cycle in its coordinate with the empty unit in the other. Its
positive degree makes the opposite projection zero. Extend right
linearly and replace $h$ by $hdh$ to obtain the side conditions.
Indeed $hj=0$, $phd=p(1+jp)=0$ and $dhd=d$.
On $\ker p$ the operators $dh$ and $hd$ are complementary
projections, so $(hdh)^2=0$ there and hence everywhere.
Write $p_0,h_0$ for the contraction on $U$.

\subsection{The first action}
For a nonnegative complex $B$ with involution $T$ form
$\mathcal T(B)$ with a copy of $B$ in each horizontal position
$r\in\Z$. Throughout Sections~\ref{tr:core}--\ref{rank:order},
position refers to this resolution index, distinct from both
internal and total degree.
Add to the internal differential $d$ the map $\delta=1+T$ from
$r$ to $r-1$, taking in total degree $q$ the product over internal
degrees $j\ge0$ with $r=q-j$. This preserves equivariant
quasi-isomorphisms. In their cones fill total cycles successively
in increasing internal degrees using an internal contraction over $k$.

Contract $\mathcal T(U)$ onto $\mathcal C=\mathcal T(J^{\otimes2})$
by $\iota_0$ and
\[
 R=(1+\delta h_0)^{-1},\qquad p=p_0R,\qquad h=h_0R .
\]
The series is finite in each internal degree, and
$(d+\delta)(1+\delta h_0)=(1+\delta h_0)d+\delta\iota_0p_0$
gives $R(d+\delta)=dR+\iota_0\delta p$ since $\delta\iota_0=\iota_0\delta$.
This proves the contraction identities.

Use \eqref{tr:recursion} to obtain $X$ on $\mathcal C$.
All maps commute with horizontal translation. The internal
degree increases, or \emph{shifts}, of $X(x)$ and $b_0(x)$ are
at least $|x|$ and $|x|+1$ respectively, by induction since
$h$ has shifts at least one. At shift $a$, $X(x)$ is a finite
sum of terms
\begin{equation}\label{tr:left}
 y\longmapsto cT^j y,\qquad |c|=a,\quad j=0,1 .
\end{equation}
Indeed the internal maps are right linear and each interchange
permutes the coefficients. For $x\in A_i$ we have $c\in D_i^{\otimes2}$.

At shift $|x|$ there is no interchange, and the multiplier
defines an algebra map $\Delta_0:J\to J^{\otimes2}$ since
$X(dv)=\delta X(v)+X(v)\delta$ has shifts at least $|v|$.
For a cycle $x$ the recursion identifies the action with
$p\mu(x)\iota_0$ up to the homotopy $p b_0(x)$ of shifts
$\ge |x|+1$. Thus $\Delta_0$ restricts to the coproduct on $H$.
Its projections agree by compatibility with $U\to P$. Writing
$\phi$ for either, $\Delta_0(v)-\phi(v)\otimes1-1\otimes\phi(v)$
has both factors in $D_{|v|-1}$ by degree.

\subsection{The action on horizontal homology}
Fix a homogeneous basis of $J$ containing $1$. In each position
the homology $\mathcal M$ of $\mathcal C$ is a copy of $J$ with
$J_m$ in internal degree $2m$. Use the inclusion $i$ and projection
$\Pi$ on the diagonal basis tensors $u\otimes u$. For each orbit
of off-diagonal basis tensors choose a representative $a$ and set
$\sigma(Ta)=a$ in the next position, with $\sigma=0$ otherwise.
Thus the diagonal coordinates are the coefficients of $u\otimes u$
in this basis. Their projection on arbitrary tensors depends on the basis.
Then $\delta\sigma+\sigma\delta=1+i\Pi$. On cycles the identification
is natural since $y\mapsto[y\otimes y]$ is linear over $\F_2$.

Transfer $X$ by this contraction. The resulting action $\Phi$ of
$J$ and homotopy $b$ have nonnegative shifts and satisfy
\begin{equation}\label{tr:second}
 \begin{aligned}
 b(xy)&=b(x)\Phi(\pi y)+X(x)b(y),\\
 \delta b(x)&=X(x)i+i\Phi(\pi x)+b(dx).
 \end{aligned}
\end{equation}
For a cycle $x$ put $\bar b(x)=\Pi b(x)$. Then
\begin{equation}\label{tr:equal}
 \Phi(\pi x)=\Pi X(x)i,\qquad
 b(x)=\sigma X(x)i+i \bar b(x)+\delta\sigma b(x).
\end{equation}

For $h\in H_d$ set $\theta_t(h)=\operatorname{Sq}^{d-m}_* h\in H_m$
where $2m=d+t$, $t\ge0$, taking zero for nonintegral $m$ or
negative square index. Thus $\theta_0=V$ is dual to squaring.
External Cartan, instability and naturality for multiplication
and the diagonal give
\begin{equation}\label{tr:cartan}
 \theta_t(hh')=\sum_{a+b=t}\theta_a(h)\theta_b(h'),\qquad
 \Delta\theta_t(h)=\sum_{a+b=t}(\theta_a\otimes\theta_b)\Delta h .
\end{equation}

\begin{lemma}\label{tr:steenrod}
On $h\in H_d$ the action $\Phi$ has shifts at least $d$.
At shift $d+t$ it multiplies on the left by $\theta_t(h)$
from position $r$ to $r-t$.
\end{lemma}
\begin{proof}
For a simplicial set $B$ and $C=C_*(B;k)$ with trivial involution,
apply $\mathcal T$ and homology to
\[
 C\xrightarrow{\mathrm{diag}}C_*(B^2;k)
              \xleftarrow{\mathrm{sh}}C^{\otimes2}.
\]
To invert shuffle here use the equivariant diagonal approximation
$P_*\otimes C\to C^{\otimes2}$ of
\cite[Lemma~7.1, Remarks~7.2, Definitions~7.5 and \S8]{trMay}, with $P_*$
the free resolution of $k$ over $k[C_2]$ on $e_t$ in degrees
$t\ge0$, differential $1+T$ in positive degrees. After shuffle
this approximation is equivariantly homotopic to the augmented
geometric diagonal. Indeed precompose with unnormalized chains
and induct on $t$ plus simplex dimension. On $e_t$ and the
universal simplex fill the prescribed cycle on the product of
two standard simplices, contractible with the difference of
the maps of augmentation zero in degree zero. Extend by naturality
and equivariance, then restrict by the natural Moore section of
normalization.

Writing $D_t$ for the component on $e_t$, we have
$dD_t+D_td=(1+T)D_{t-1}$ with $D_{-1}=0$. Thus a cycle $x$
of degree $d$ at $r$ maps to $(D_t x)_{r-t}$, the homotopy
above giving the total boundary after shuffle. At $t=2m-d$
pair with $f\otimes f$ for an $m$-cocycle $f$. This reads
$\langle\operatorname{Sq}^{m-t}[f],[x]\rangle$ by
\cite[(5.1), Theorem~7.9 and Proposition~8.1]{trMay}.
These pairings detect the diagonal coordinates since the tensor
square of any cycle section for $H_*(C)$ is an equivariant
quasi-isomorphism.

Take $B=\mathcal G$. For a basis element $y$ of $J$, acting on
$[\,]y$ gives $S\to P$ inducing $h\mapsto hy$. Its tensor square
followed by $P^{\otimes2}\to U$ is shuffle followed by the action
on the two representatives. Thus the computed operation multiplies
$y$ on the left, and \eqref{tr:recursion}, \eqref{tr:equal}
identify this action with $\Phi(h)$.
\end{proof}

\subsection{Successive representations}
Start with the regular representation $\rho_0$ of $J$ on $M_0=J$
or on a homogeneous algebra quotient, labeling basis vectors by
degree $d_0$. For $j\ge1$ take copies of the previous basis in
positions $r\in\Z$, replacing labels $(d_0,\ldots,d_{j-1})$ by
\[
             (2d_0,\ldots,2d_{j-1},2d_{j-1}+r).
\]
On $M_j$ we use matrices with possibly infinite columns.
For each fixed input and output index, only finitely many terms
contribute to an entry of a composite. For spaces
unbounded below we likewise use the complete resolution with
differential $\delta$ as a matrix on tensor basis elements and
positions. We verify finiteness below.

In \eqref{tr:left} let the two coefficients act by $\rho_{j-1}$
on $M_{j-1}^{\otimes2}$ and interchange the actual factors for
$T$. This gives a differential graded action on its complete
resolution. Indeed one may substitute before collecting terms,
tensoring $U$ on the right with the two representations and
interchanging them at every interchange in $U$. Right linearity
of all internal maps preserves the contraction and action identities.
The second transfer on basis orbits gives $\rho_j$ on $M_j$.

All label shifts are nonnegative and the last is $|z|$ on $z\in J$.
Indeed at shift $a$ the sum of the two previous last labels
increases by $a$, and the horizontal position accounts for the
remaining degree. Every earlier label is nondecreasing up to
permutation. This proves the assertion inductively and justifies
the matrix operations. Between fixed endpoints each intermediate
label in either slot lies between the least input and greatest
output labels of its kind. Each tuple indexes finitely many
vectors, total degree fixes the positions in the finite letter
recursions, and \eqref{tr:left} is finite at each shift.

On $h\in H$ the entry from $r$ to $r-t$ is
$\rho_{j-1}(\theta_t(h))$. Indeed for a fixed input $u$ the
tensor square of $y\mapsto\rho_{j-1}(y)u$ intertwines the
multipliers and interchange, so use \eqref{tr:equal} and
naturality on horizontal homology. Thus the label shifts satisfy
$\delta_0\ge\cdots\ge\delta_j=|h|$. The \emph{excess}
$\delta_0-|h|$ equals $t+2a$ for an entry of excess $a$ on
$\theta_t(h)$ at the previous stage. The positions record each
index separately, and for $M_0=J$ the unit detects all coefficients.

\subsection{Bounds on the operations}
For a graded subalgebra $B\subset H$ count \emph{degree outside $B$}
in products of letters and $B$-factors by the total degree of
the letters, using spans for filtration steps. Put $K_i=V^iH$,
$K=K_1$, and define another multiplicative filtration $w_B$ on
$J$ by the assignments
\begin{equation}\label{tr:weight}
 v\longmapsto |v|\quad(v\in E),\qquad
 \theta_t(h)\longmapsto t/2\quad(h\in B).
\end{equation}
Write $w=w_H$, $w(0)=-\infty$ and $F_l=\{w\le l\}$, so $F_0=K$.

Use total filtration on tensors and twice the filtration on diagonal
coordinates. For a basis adapted to $w_B$ the horizontal maps
preserve filtration. Thus $X,\Phi,b$ at shift $j$ increase it
by at most $j$, by \eqref{tr:left} and the recursion. If $z$
has degree outside $B$ at most $c$, then on $\Phi(z)$
\begin{equation}\label{tr:excess}
 j\ge |z|-c,\qquad
 \text{increase in total filtration}\le j-|z|+c .
\end{equation}
Indeed, by Lemma~\ref{tr:steenrod}, each $B$-factor increases
the filtration by at most the excess of its shift over its degree. Thus if also $z\in H$,
acting on the unit gives $w_B(\theta_t(z))\le(t+c)/2$,
independently of the basis.

\begin{lemma}\label{tr:iterate}
For fixed $i,j,c$, all compositions of $j$ operations $\theta_t$
with $0\le t\le c$ on $K_i$ have uniformly bounded degree
outside $K_{i+j}$.
\end{lemma}
\begin{proof}
Consider any finite tower $k=B_0\subset\cdots\subset B_g$ in $H$
with generators of $B_r$ over $B_{r-1}$ of bounded degree outside
$B_{r-1}$. Each fixed step of $w_{B_r}$ has bounded degree outside
$VB_r$. Induct on $r$. For a new generator and bounded $t$,
\eqref{tr:excess} puts its $\theta_t$ in a fixed step of
$w_{B_{r-1}}$, so induction applies. In products, Cartan leaves
at most $t$ positive indices, all other factors lying in $VB_r$.
This proves the assertion since step $l$ uses at most $2l$
positive indices, each at most $2l$. At $t=0$ the generator
argument also gives the same generation hypothesis for the
tower $VB_r$.

Start with $B_r=H\cap D_r$ by Proposition~\ref{alg:presentation}.
Applying the result to each tower $V^i B_r$ and using
\eqref{tr:excess} at the next operation proves the lemma.
\end{proof}

In particular $F_l$ has bounded degree outside $K$.
Both $\Delta,\Delta_0$ preserve total $w$ by \eqref{tr:cartan}
and degree on letters. Give $L'=J\otimes sE\otimes J$ total
$w$ counting $sv$ by $|v|+1$. Then $D:J\to L'$ is filtered
since $DH=0$ and $Dv=\nabla(dv)$. For $e\ge0$ the space
$W_e=\{z:w(Dz)\le e\}$ has bounded degree outside $H$ by
Lemma~\ref{alg:bounded}, since that degree is at most $w$.
Set $W_e=0$ for $e<0$.

\subsection{Bounds for comparisons}
We record how to use the two transfers on a cone. Suppose the
internal comparison preserves the empty representatives and
the original upper action has shifts at least $|v|+1$ on letters,
ignoring the cone suspension in internal degree. Then the first
transferred upper action has the same bound and the upper homotopy
has shifts at least $|v|+2$. Indeed the inclusion correction
in \eqref{tr:tri} is zero. In \eqref{tr:upper} the two terms
from $\partial b^d(v)$ crossing by the comparison have shifts
at least $|v|+1$, as does the upper entry of $b_0(dv)$ by
induction. Here the comparison has internal degree zero, and
the diagonal bounds persist under degree-preserving substitutions.

For the second transfer assume all first actions at shift $j$
increase total filtration by at most $j$ and the horizontal
contractions and comparison preserve filtration and internal
degree. Then the second actions and homotopies have nonnegative
shifts and the same filtration bound by recursion. With diagonal
actions $\rho,R$ the upper entry $E'(x)$ is the evaluation
\begin{equation}\label{tr:insert}
 l\otimes v\otimes r\ \longmapsto\ \rho(l)E'(v)R(r)
 \qquad\text{on } C_1(x).
\end{equation}
If both diagonal actions satisfy \eqref{tr:excess} for $B=H$
and $C_0(x),C_1(x)$ have bounded degree outside $H$, every
action entry has shifts $\ge |x|-C$ for a uniform $C$.
Through shift $|x|+b$ the filtration increase is bounded for
fixed $b$. Indeed only bounded excess and a bounded shift on
the retained letter remain after the two lower bounds in
\eqref{tr:excess}.

\subsection{The shift of the projected homotopy}
For a cycle $x$ whose first cut has degree outside $H$ at most
$c$ on its coefficients, we claim
\begin{equation}\label{tr:loss}
 \text{every shift of }\bar b(x)\text{ is at least } |x|-g-c,
 \qquad g=\max_{v\in E}|v| .
\end{equation}
This holds for any horizontal basis and applies uniformly to
products of a fixed number of representatives from
Lemma~\ref{alg:cuts}.

Give $\End(\mathcal M)$ zero differential and right action by
composition with $\Phi\pi$. The right linear map
\[
 B(a[\,])=\Pi X(a)i,\qquad B(a(sv))=\Pi X(a)b(v)
\]
on $Q$ satisfies $Bd=0$ and $B(a(sx))=\Pi X(a)b(x)$ by
\eqref{tr:second}. To evaluate $B(sx)$ using the cut, project
by $f:Q\to Q_r$ and lift back as follows.

Take a right $A$-linear chain map $r:Q_r\to A$ inducing projection
onto the unit summand in a homogeneous right $H$-basis of $J$.
Indeed the cycles $y[\,]$ for this basis give a quasi-isomorphism
from a free sum of shifts of $A$. Its semifree cone contracts by
filling on successive generators, giving a homotopy inverse.
Lift $r$ through multiplication $Q\to A$ to a right linear
chain map $R$ by setting on generators
\[
 R(z)=r(z)[\,]+h_Q R(dz),\qquad z=y[\,],\ y(sv),
\]
where $h_Q$ is the left linear contraction homotopy of $Q$.
This works inductively since $R(dz)$ is a cycle of product
$dr(z)$. First coefficients in $R(z)$ have degree at least
$|y|$, as this holds in $dz$ and $h_Q$ leaves them unchanged.

Now $R f([\,])=[\,]$ and $r f(x[\,])+x=da$ for some $a$.
Thus $R f(sx)+sx+a[\,]$ is a cycle, homologous to $c'[\,]$
for its product $c'\in A_{|x|+1}$. Since $B(sx)=\bar b(x)$ and
$B((a+c')[\,])$ has shifts at least $|x|+1$, it remains to
estimate $BR f(sx)$, the evaluation
of $C_1(x)$ by $y\otimes v\otimes z\mapsto BR(y(sv))\Phi(z)$.
The first operator has shifts at least $|y|$, the second at
least $|z|-c$ by \eqref{tr:excess}. This proves \eqref{tr:loss}.

\section{The quotient in positive positions}\label{tr:bounds}

Retaining positions $r\ge1$ leaves all coinvariants at position $r=1$.
The norm detects the off-diagonal pairs there, while the diagonal
coordinates retain information from the homotopy $b$. To work
with arbitrary products in $J$, we realize both parts as a
single entry $\omega_v$ of a representation. We then compare
this representation with the actions obtained by retaining
position zero, differentiating both factors and multiplying
on the right.

\subsection{The induced action on the homology of the quotient}
The quotient $q:\mathcal C\to\mathcal C^+$ by $r\le0$ respects
$X$ by the shift bound. Its target has homology $Z$ with
$(J^{\otimes2})_{C_2}$ at position $r=1$ and diagonal coordinates at positions $r>1$.
Use homogeneous orbit bases adapted to $w$, respecting $H$ for
the contraction of $\mathcal C$. At position $r=1$ project both $a,Ta$ of an
off-diagonal pair onto $[a]$ with representative $a$. The other maps,
including $\sigma(Ta)=a$ from position $1$ to position $2$, are unchanged. This
contracts onto $Z$ and gives an action $\tau$ of $J$.

Use the quotient filtration on coinvariants. On tensors and
homology of both $\mathcal C$ and $\mathcal C^+$, count
$\lambda=w_{\rm tot}+r$ at position $r$, taking the maximum
over positions. Thus diagonal coordinates count twice their $w$.
We have
\begin{equation}\label{tr:positive}
 \lambda(\tau(z)c),\ \lambda(\Phi(z)c)\le\lambda(c)+w(z).
\end{equation}
On a letter $a$, shift $j$ increases filtration by at most $j$
and changes position by $|a|-j$. On $h\in H$ the action is
induced by $X(x_h)$ for the representatives of Lemma~\ref{alg:cuts}.
The component from position $1$ to itself gives $\Delta h$ on coinvariants.
For inputs in positions $r>1$ use Lemma~\ref{tr:steenrod} followed by $q$,
so that drop $t$ acts by $\theta_t(h)$ even when the output is in position $1$.
Thus positions never increase on $H$, and the bounds follow
by filteredness of $\Delta$, \eqref{tr:weight} and multiplication.

Here is the estimate used in all our comparisons. In
\eqref{tr:tri} suppose the differential entry, contractions
and original actions on letters increase $\lambda$ by bounded
amounts. Then so do the transferred upper letter entries, since
\eqref{tr:recursion} uses only finitely many compositions for
the finite list of letters. If the two diagonal actions on $z$
increase $\lambda$ by at most $w(z)+C$, then
\begin{equation}\label{tr:cone-bound}
 \lambda\big((\eta R(z)+\rho(z)\eta)c\big)
          \le\lambda(c)+e+C\qquad(z\in W_e).
\end{equation}
Indeed expand \eqref{tr:compare} with $w(l)+w(r)\le e$.
Here and below $C$ is independent of $e$ and may increase by
fixed constants. For bounds
on fixed filtration steps one need only control the steps
encountered in these finite compositions and the two outside
actions on $F_e$.

For example the cone of $q$ gives $\eta$ carrying each diagonal
coordinate to its class in $Z$ for $r\ge1$, and to zero otherwise.
The hypotheses hold
since $X(a)$ adds at most $|a|$ to $\lambda$ and orbit maps
add at most one. On $W_e$, $\Phi$ increases $\lambda$ by a
constant depending only on $e$, by \eqref{tr:excess}. Thus
\begin{equation}\label{tr:positive-equal}
 \lambda(\tau(z)c)\ \text{is bounded for }z\in W_e
 \text{ and diagonal inputs in $Z$ }c\text{ of bounded }\lambda .
\end{equation}

\subsection{Choices on the resolution}\label{tr:choices}
We need the cut bounds of Lemma~\ref{alg:cuts} on the values
of maps on free generators. For each fixed $t$ the coefficients
of $C_t$ must have uniformly bounded degree outside $H$.

First $d:A\to dA$ admits a homogeneous linear section preserving
these bounds. For the filtered left $H$-basis $1,b_i$ of $J$
choose word lifts $\tilde b_i$ with the cut bounds of
\S\ref{alg:cycles} on each fixed filtration step. For a boundary $z_1$ apply the expansion of that
lemma successively in $I^l$, $I=\ker\pi$,
\[
 z_l\equiv\sum \tilde a_{i_1\cdots i_l}
             d\tilde b_{i_1}\cdots d\tilde b_{i_l}\pmod{I^{l+1}} .
\]
Since the products $Db_{i_1}\cdots Db_{i_l}$ are left linearly
independent over $J$, $C_l(z_l)$ determines the coefficients.
Applying $C_{l+1}$ to $dz_l=0$ gives $Da=0$ for each coefficient
by the same independence with tensor coefficients, so $a\in H$.
Set
\[
 t_l=\sum x_{a_{i_1\cdots i_l}}\tilde b_{i_1}
                d\tilde b_{i_2}\cdots d\tilde b_{i_l},
 \qquad z_{l+1}=z_l+dt_l .
\]
Then $z_{l+1}\in I^{l+1}$ and $\sum_l t_l$ has differential $z_1$,
depends linearly on $z_1$ and is finite in each degree. The joint estimate of
\S\ref{alg:cycles} bounds the occurring $b_i$ in degree outside
$H$ for fixed $l$. Thus $t_l,dt_l$ satisfy the cut bounds by
induction and the product and differential rules there. Only
$l\le t+1$ enter $C_t$ of the answer since $t_l\in I^{l-1}$.

Fix a homogeneous left $H$-linear retraction $\operatorname{pr}:J\to H$.
Choose a left $A$-linear chain map
\[
 u:Q_l\to A,\qquad u([\,]y)=x_{\operatorname{pr}(y)}
\]
satisfying the cut bounds on all $[\,]y,(sa)y$, uniformly in $y$.
More generally one may use $Q_l\otimes N$ for any graded space
$N$ and lift any homogeneous left $H$-linear map $J\otimes N\to H$,
uniformly in its degree and in $N$.

Indeed the comparison on a free $H$-basis in the proof of \eqref{tr:loss}
gives the lift up to homotopy. Adjust it by a homotopy on empty
generators to use the prescribed cycle section. Then treat
$g=(sa)y$ in increasing $|a|$, suppressing $N$. Its required
differential $u(dg)$ satisfies the cut bounds by induction since
the initial $A$ coefficients of $dg$ have bounded degree. Choose
the primitive above plus the chosen cycle for the homology class
of its difference from the current value. This changes the value
by a boundary, so add the Hom boundary of a primitive supported
on this generator, extending $A$-linearly. The same procedure
works for a homotopy with prescribed boundary satisfying the
cut bounds, adding this boundary on $g$ to the required differential.

\subsection{An extension of the homology of the quotient}
Take $v=\Phi(h)1$ for homogeneous $h\in H$, the unit in position
zero. More generally we allow a homogeneous sum $v$ of diagonal
coordinates of $H$ in positions $-t\le0$, with $\lambda(v)\le0$.
In the first case
$v_0=Vh$. For a homogeneous $A$-linear map $p:Q_l\otimes N\to A$
define $B_p(g)=q b(p(g))v$ on free generators and extend
$A$-linearly using $X$. With $\partial$ the differential on maps,
put $f_p=\partial B_p+B_{\partial p}$.
For $dg=\sum a_jg_j$, \eqref{tr:second} gives
\begin{equation}\label{tr:generator}
 f_p(g)=q i\Phi(\pi p(g))v+
             \sum_j q b(a_j)\Phi(\pi p(g_j))v .
\end{equation}
Indeed $qX(p(g))iv=0$ and the terms with $X(a_j)b(p(g_j))$
cancel. In particular $\partial f_p=f_{\partial p}$.

If $p$ satisfies the cut bounds, the values of $f_p$ in
\eqref{tr:generator} have bounded $\lambda$ and use only input positions $-L\le r\le0$ for fixed
$L$. Indeed by \eqref{tr:excess} each $\Phi(\pi p(g))$ increases
position and $\lambda$ by bounded amounts. The same holds for
$b(a_j)$ with bound $|a_j|+1$, since its shifts are nonnegative
and bound the filtration increases. All constants are uniform
in $h$, the terminal coefficients and the adapted bases.

For closed $p$ we have $f_p=\partial B_p$ and $f_p([\,]y)=0$
since $\pi p([\,]y)\in H$. Form
\[
 \mathcal U_p=\mathcal C^+\oplus s(Q_l\otimes N),\qquad
 d(c,sz)=(\delta c+f_p(z),s\,dz)
\]
with direct sum action and suspension of degree $1+|p|+|v|$.
In \eqref{tr:tri} the inclusion and retract differential have
zero upper entry. Write $\Pi^+\colon\mathcal C^+\to Z$ for the
projection and $\sigma^+$ for the homotopy on $\mathcal C^+$.
The other upper entries are
\begin{equation}\label{tr:exit}
                \Pi^+ f_p h_l,\qquad \sigma^+ f_p h_l .
\end{equation}
Transfer to $Z\oplus s(J\otimes N)$. The diagonal actions
are $\tau$ and left multiplication, since the augmentation
$Q_l\to J$ is $A$-linear and kills $h_l$. Write $\mathcal U$,
$\mathcal R_v,\omega_v$ for the cone, action and upper entry
when $p=u$, omitting $v$ for $v=1$. Thus
\begin{equation}\label{tr:rule}
 \omega_v(az)sy=\tau(a)\omega_v(z)sy+\omega_v(a)s(zy).
\end{equation}
For general $p$ the upper entry depends linearly on $f_p$,
which occurs just once by \eqref{tr:exit} and the recursion.

The splitting $(c,sz)\mapsto(c+B_u(z),sz)$ is $A$-linear and
removes $f_u$ from the differential. On homology the representative
of $sy$ changes by $B_u([\,]y)$, so for $a\in H$
\begin{equation}\label{tr:formula}
 \omega_v(a)sy=\tau(a)\gamma_v(y)+\gamma_v(ay),\qquad
 \gamma_v(y)=[q b(x_{\operatorname{pr}(y)})v].
\end{equation}
In particular $\omega_v(a)s1$ consists of the diagonal coordinates in positions $r\ge1$
of the expansion of $\bar b(x_a)v$ and, at position $r=1$, the coinvariant
\begin{equation}\label{tr:free}
                     [\,\sigma(\Delta a\,i(v_0))\,].
\end{equation}
Indeed $\gamma_v(1)=0$ and only the least shift in
$\sigma X(x_a)i$ can reach position $1$ by \eqref{tr:equal}. Thus
\eqref{tr:loss} bounds all positive positions in \eqref{tr:formula}.
Enlarge $L$ to include that loss.

If both orbit bases respect a left ideal $P'\subset J$, the
condition of having a factor in $P'$ is preserved by
\eqref{tr:left} and all orbit maps, with the corresponding
condition on diagonal coordinates. Thus if the relevant entries
of $v$ lie in $P'$, \eqref{tr:generator} and \eqref{tr:exit}
give this condition on $\omega_v(z)sy$.

\subsection{Uniform bounds}
Count only initial $A$ degree on the free resolution, ignoring
terminal coefficients, extra factors and suspensions, and give
suspended homology filtration zero. Use the maximum on sums.
Then $h_l$ does not increase this filtration and $f_p$ adds
a bounded amount by \eqref{tr:generator}. Thus
\eqref{tr:exit} and the finite letter recursion bound the upper
action on letters independently of the suspended input. We claim
\begin{equation}\label{tr:omega}
                  \lambda(\omega_v(z)sy)\le w(z)+C
\end{equation}
also for the analogous entries for all the closed comparisons
$p$ above with uniform cut bounds.

By \eqref{tr:rule} and \eqref{tr:positive}, bounds on generators
with assigned weights at least $w$ extend to products with the sum
of these weights and the \emph{same} additive constant. The suffix only
changes $y$. Use successively $w_{B_i}$ for $B_i=H\cap D_i$,
starting with letters alone. A new generator $a$ over $B_{i-1}$
has degree outside $B_{i-1}$ at most a fixed $b_i$ by
Proposition~\ref{alg:presentation}. Thus
$w_{B_{i-1}}(\theta_t(a))\le(t+b_i)/2$ by \eqref{tr:excess},
computed with a temporary adapted basis. Its value is intrinsic.
For the original action we thus obtain the estimate
$t/2+C+b_i/2$ by induction. Cartan and
the product observation give the assertion for $B_i$, proving
\eqref{tr:omega}.

In particular the diagonal entries of $\bar b(x_a)v$ at $r\ge1$ satisfy
$2w+r\le w(a)+C$ since \eqref{tr:free} has no diagonal basis term.
For $z\in W_e$ the positions in $\omega_v(z)sy$ are bounded by
some $T(e)$ independently of $y$. Expand in bounded degree
outside $H$. At the insertion in \eqref{tr:rule} use the letter
bound or \eqref{tr:formula}. In the prefix only letters outside
$H$ can raise position.

For cycles $x,x'$ we also have
\begin{equation}\label{tr:product}
 \bar b(xx')=\bar b(x)\Phi(\pi x')+\Phi(\pi x)\bar b(x')
                     +\Pi X(x)\sigma X(x')i
\end{equation}
by \eqref{tr:second}, \eqref{tr:equal} since $X(x)$ preserves
boundaries. Through shift $|xx'|$ the last term uses only the
two least shifts at equality. Replacing a fixed number of
multiplied representatives by the chosen one changes the cycle
by $du$ with $\pi u$ of bounded degree outside $H$, by the
section of $d$ above. Below shift $|u|$ the change in $\bar b$ is
$\Phi(\pi u)$ by \eqref{tr:second}, increasing filtration by
a bounded amount by \eqref{tr:excess}.

\subsection{The norm}
Let $\mathcal N:Z\to J^{\otimes2}$ be $1+T$ on coinvariants
and zero at positions $r>1$. Retain position zero as well by using $q_0$
in place of $q$. With $B_0$ defined as $B_u$ for this quotient set
\[
                f_0=\partial B_0+q_0 X(u(-))iv .
\]
The added term is an $A$-linear chain map supported at position $0$.
Thus $f_0$ lifts $f_u$ and has formula \eqref{tr:generator}
with $q_0$, including the uniform bounds. In particular
$f_0([\,]y)=i(V\operatorname{pr}(y)\,v_0)$ at position $0$.

The cone of $f_0$ extends $\mathcal U$ by position zero, with
action $\Delta_0$ there. The induced differential entry is
$\mathcal N$ on $Z$ and $i(V\operatorname{pr}(y)\,v_0)$ on
$sy$ by the unchanged representatives. Denote the transferred
upper letter entry by $B(a)$. For $z\in J$, $t\in H$,
\eqref{tr:compare} on $st$ gives
\begin{equation}\label{tr:norm}
 \mathcal N\omega_v(z)st
 = i(V\operatorname{pr}(zt)\,v_0)+\Delta_0(z)i(Vt\,v_0)
        +\sum_{Dz}\Delta_0(l)B(a)\mathcal R_v(r)st .
\end{equation}
For $z\in W_e$ the sum has total filtration at most $e+C$.
Indeed \eqref{tr:cone-bound} applies by \eqref{tr:omega} and
filteredness of $\Delta_0$. The new differential terms use
$1+T$ and $f_0$, and actions with output in position $0$ obey the same shift
estimate as on tensors in $\mathcal C^+$. Thus the filtration degree of $B(a)c$ is at most
$\lambda(c)+C$ for $c\in Z$, and that of $B(a)sy$ is at most
$C$ for every $y$.

\subsection{Differentiating the factors}
First lift $D$ to a left $A$-linear chain map
$L_0:Q_l\to Q_{L'}=Q_l\otimes sE\otimes J$ with
\begin{equation}\label{tr:lift}
 L_0([\,]y)=[\,]D(y),\qquad L_0((sa)y)=(sa)D(y)+u_a y .
\end{equation}
Here the first coefficient of $D(y)$ acts on the right and
the other factors are appended. The map to $L'$ sending
$[\,]y\mapsto Dy$, $(sa)y\mapsto1\otimes sa\otimes y$ is a
chain map by \eqref{tr:resolution} and $D(\pi a)=\nabla(da)$.
Thus in increasing $|a|$ we may fill $L_0(d(sa))$ by contraction
in the kernel of $Q_{L'}\to L'$. Add the empty representative
of $1\otimes sa\otimes1$ to obtain $u_a$. The chain identity
extends to all coefficients by $L_0(zy)=L_0(z)y+zD(y)$.
In particular $|u_a|=|a|+1$ and $L_0$ adds bounded initial
$A$ degree.

Apply $L_0$ in both factors before extending scalars to $S,S'$,
obtaining $\Lambda:U\to U_{L'}$ commuting with the geometric
action and interchange. The target carries one extra $sE\otimes J$
per slot, unchanged by the internal contraction. On representatives
$\Lambda$ is $D^{\otimes2}$. Transfer its cone on complete
complexes as in \eqref{tr:tri}, obtaining an action $X_2$ on
\[
 \mathcal C_{L'}\oplus s\mathcal C,\qquad
 \mathcal C_{L'}=\mathcal T((L')^{\otimes2}),\qquad m=D^{\otimes2}.
\]
The diagonal entries are $X$ with the respective coefficients,
acting on first factors and interchanging full slots. The upper
entry has shifts at least $|x|+1$ on $x$ by \eqref{tr:upper},
so no entry increases position.

At shift $j$ the filtration increase is at most $j$. Indeed
expand at the unique occurrence of $\Lambda$ in an upper term.
Before it the maps are right linear up to permutation. By
\eqref{tr:lift} and Leibniz, each variable input passes through
or is acted on by $D$, preserving degree and the filtration
bound. Afterwards the extra factors are only carried along or
interchanged. The fixed coefficients and inserted letters
therefore have total ordinary degree $j$.

Applying $L_0$ in just one slot \emph{before} introducing the
horizontal differential gives the sharper estimate
\begin{equation}\label{tr:slot}
 w_{\rm tot}((D\otimes1)\Delta_0 z),\
 w_{\rm tot}((1\otimes D)\Delta_0 z)\le e\qquad (z\in W_e).
\end{equation}
Indeed in \eqref{tr:compare} on the tensor unit the differential
kills the input and both diagonal actions use $\Delta_0$.
The upper letter entry increases filtration by at most $|a|+1$, its exact shift,
by the preceding coefficient calculation. This gives the bound
without additive loss, hence $\Delta_0 z\in W_e^{\otimes2}$ by
intersecting the two inverse images.

Transfer $X_2$ by \eqref{tr:tri} on horizontal orbits using a
filtered basis of $L'$. Write $i_2,\Pi_2$ for inclusion and
projection, $\Psi,b_2$ for the action and homotopy. The induced
differential entry is $D$ by naturality on diagonal coordinates.
Both diagonal actions satisfy \eqref{tr:excess}, since on $H$
the multipliers $\theta_t$ act on first coefficients also for
$L'$ by substitution. Thus \eqref{tr:insert} and its bounds
apply to the upper entry $E'(x)$.

For a cycle $x$ and diagonal input $y\in H$ we obtain through
shift $|x|$
\begin{equation}\label{tr:dk}
                         D(\bar b(x)y)=E'(x)y .
\end{equation}
Indeed $\Psi(x)=\Pi_2 X_2(x)i_2+\partial(\Pi_2 b_2(x))$.
On $sy$ the inclusion correction vanishes since the basis
respects $H$. The upper action has too large a shift, and at
equality the projection correction kills $\Delta(\pi x)i(y)$
in $H^{\otimes2}$ by \eqref{tr:tri}. Since $Dy=0$, only
$D$ on the projected lower homotopy remains. Thus on inputs in
$H$ of bounded $w$, the coordinates of $\bar b(x_a)$ through shift
$|a|$ have derivatives of uniformly bounded $w$, also after
left multiplication by an element of $H$ of bounded $w$.

\subsection{The derivative in positive positions}
We claim
\begin{equation}\label{tr:positive-D}
 \lambda(D^{\otimes2}\omega_v(z)s1)\le e+C\qquad(z\in W_e),
\end{equation}
using the induced map on $Z$, a single $D$ on
diagonal coordinates in positions $r>1$. To compare with the extension
of $Z$, repeat \eqref{tr:generator} on the cone. Indeed
$sv$ is a cycle, $i_2sv=siv$, and $qX_2(x)i_2sv=0$ for the
quotient by $r\le0$ in both summands. Set $B_2(sg)=q b_2(u(g))sv$
on generators and extend $A$-linearly. Then $f_2=\partial B_2$
has lower component $s f_u$ and
\begin{equation}\label{tr:second-gen}
 f_2(sg)=q i_2\Psi(u(g))sv+
                  \sum_j q b_2(a_j)\Psi(u(g_j))sv .
\end{equation}
These values have bounded $\lambda$. In fact \eqref{tr:insert}
bounds the loss of shift on $\Psi(u(g))$, and for positive output
the shift can exceed $|g|$ by at most the extra suspension.
In the sum $|g|-|g_j|=|a_j|+1$ is bounded, so only bounded shifts
of $b_2(a_j)$ and a fixed range of input positions enter. The
filtration bound of \eqref{tr:insert} now applies.

The cone of $f_2$ extends $s\mathcal U$ by $\mathcal C_{L'}^+$.
The induced differential entry $\eta$ on $sZ$ is $D^{\otimes2}$.
On $s^2y$ it is represented by the upper part of
\eqref{tr:second-gen} for $s[\,]y$, hence bounded in $\lambda$
and zero for $y=1$. Apply \eqref{tr:cone-bound}. The new entries
use $f_2$, the filtered $D^{\otimes2}$ and the upper action of
$X_2$, adding at most $|a|+1$ to $\lambda$ on a letter.
The diagonal bounds follow from \eqref{tr:omega} and
\eqref{tr:positive}, unchanged for $L'$ by the same multipliers
on first coefficients. Evaluating at $s^21$ bounds
$D^{\otimes2}\omega_v(z)s1+\eta(s^2z)$, proving \eqref{tr:positive-D}.

Consequently the diagonal coordinate $a_r$ of $\omega_v(z)s1$
at $r>1$ satisfies
\begin{equation}\label{tr:higher}
                         2w(Da_r)+r\le e+C .
\end{equation}
At position $r=1$ the class has a representative in
\begin{equation}\label{tr:bottom}
 W_{e'}^{\otimes2}+\{w_{\rm tot}\le e+C\},\qquad
 e'=\max\{e,(e+C)/2\}.
\end{equation}
Indeed in \eqref{tr:norm} with $t=1$ the first term is in
$H^{\otimes2}$ and the second in $W_e^{\otimes2}$ by
\eqref{tr:slot} and $v_0\in K$. In a temporary basis adapted
to $w,W_e$, invert the norm on off-diagonal pairs. This gives
\eqref{tr:bottom} with $e$ for that part. Its image under
$D^{\otimes2}$ has filtration at most $e$ separately or $e+C$
in total. Hence the diagonal projection in a filtered basis of
$L'$ has single filtration at most $e'$. By \eqref{tr:positive-D}
the same holds for the remaining diagonal part. There the map is
$D$ since exchanged terms cancel in coinvariants. This proves
\eqref{tr:bottom} without changing the contractions.

\subsection{Right multiplication}
We finish with the comparison
\begin{equation}\label{tr:right}
 \lambda\big(\omega_v(z)st+\omega_{\Phi(t)v}(z)s1\big)\le e+C,
                       \qquad t\in H,\quad z\in W_e .
\end{equation}
The left linear retraction $\operatorname{pr}$ need not respect
right multiplication. Its defect factors through $D$.
Indeed $D:J/H\hookrightarrow L'$ splits over $H$ on the left.
By Proposition~\ref{alg:relative} the injection of
$\Omega^1_{J/H}$ splits over $J$ on the left since its cokernel
is a shift of the kernel of $J\otimes J\to J$, a direct summand
of a free module. In the left $J$-basis $Db_i$ for its image, coming from a
left $H$-basis $1,b_i$ of $J$, the subspace $D(J)$ consists
exactly of vectors with coefficients in $H$. Apply
$\operatorname{pr}$ to these coefficients.

Write $R_t$ for right multiplication on $Q_l$. The comparison
$c(g)=u(gt)+u(g)x_t$ induces a left $H$-linear map zero on
$H$. By the splitting and free comparison choose a chain map
$a:Q_{L'}\to A$ and homotopy $S_0$ with
\begin{equation}\label{tr:right-h}
 c+aL_0=\partial S_0,\qquad S_0([\,]1)=0 .
\end{equation}
Indeed lift the resulting map $L'\to H$ to $a$. The difference
induces zero, so is nullhomotopic by the free comparison.
Subtract $u$ followed by right multiplication by the original
value at $[\,]1$, a cycle, to normalize the homotopy. The choices
on the resolution above give the cut bounds for $a,S_0$ uniformly
in $t$, retaining this zero value, since \eqref{tr:lift} has
bounded initial coefficients.

Suppressing $v$ in the subscripts, we have
\begin{equation}\label{tr:right-f}
                f_c=f_u R_t+f_{u,\Phi(t)v}.
\end{equation}
Indeed $B_{uR_t}=B_u R_t$. On a generator $g$ we have
\[
 q b(u(g)x_t)v=B_{u,\Phi(t)v}(g)+X(u(g))q b(x_t)v .
\]
The last term defines a closed map since $q b(x_t)v$ is a cycle.

For $L_0(g)=\sum l_i g'_i$, define
\[
 G=f_{S_0}+B_{aL_0}+B_a L_0,\qquad
 G(g)=f_{S_0}(g)+\sum_i q b(l_i)\Phi(\pi a(g'_i))v .
\]
Then $\partial G=f_c+f_aL_0$ by \eqref{tr:right-h} and
$\partial f_{S_0}=f_{\partial S_0}$. Also $G([\,]1)=0$ and
$G$ has bounded $\lambda$ on generators by the estimate for
\eqref{tr:generator}, since the $l_i$ have bounded degree.
Thus there is an $A$-linear chain map
\[
 \mathcal U_c\longrightarrow\mathcal U_a,\qquad
               (x,sy)\longmapsto(x+G(y),sL_0 y)
\]
with both suspension shifts $1+|t|+|v|$. It induces the identity
on $Z$ and takes $sy$ to $([G([\,]y)],sDy)$, hence kills $s1$.

Apply \eqref{tr:cone-bound} to its cone. The new entries add
bounded filtration by the bounds on $G,L_0$, and both diagonal
actions satisfy \eqref{tr:omega}. Evaluating at $s1$ gives in
$Z$ the upper action for $c$ at $s1$ plus $[G([\,]z)]$.
The latter is bounded. By linearity in $f_c$ and
\eqref{tr:right-f} the former is the sum in \eqref{tr:right},
since $R_t$ commutes with the contraction and left action.
This proves the estimate. By \eqref{tr:excess} on $H$,
$\Phi(t)$ increases neither $\lambda$ nor position. Thus
$\Phi(t)v$ is admissible and the fixed input range through position $-L$
still suffices.

\section{A quotient of the Pontryagin algebra}\label{rank:quotient}

Retain $k=\F_2$, $H=H_*(\Omega \widetilde M;k)$ and $K_i=V^i H$ in output degrees, so $V$ divides
degrees by two. Put $K=K_1$. Assume $H$ is infinite dimensional and let $j$ be the
last index with $K_j$ infinite dimensional, which exists by \eqref{det:height}.

\begin{theorem}\label{rank:estimate}
Assume the hypotheses of Theorem~\ref{alg:detect}. For arbitrarily large $m$ there are
a normal Hopf subalgebra $C\subset H$ of finite index, starting in positive degrees at
least $m$, and a Hopf ideal $I\subset HC_+$ with $V^jI=0$, such that the image of $C$
in $H/I$ has at most one indecomposable generator. If $j=0$ we may take $C=C_b(H)$ for
all sufficiently large $b$, and $I=0$.
\end{theorem}

We count indecomposables in all degrees together. The proof will associate a
polynomial variable to each of two hypothetical independent indecomposables. Their
monomials would contradict the dimension bound of Theorem~\ref{alg:detect} once the
corresponding action kills the subspace in that theorem. Section~\ref{rank:chars}
constructs the action and Section~\ref{rank:order} proves this vanishing.

To realize the variables we need to recover a primitive from its square, even modulo
brackets. We use the homotopy of \S\ref{tr:core} for this purpose. We first choose $C$
and $I$ so that the errors in this calculation disappear, retaining control of $V^j$
and other operations needed in \S\ref{rank:after}.

\subsection{Filtrations}\label{rank:filters}
Use the filtrations $F_l=\{w\le l\}$ and $W_e=\{z:w(Dz)\le e\}$
of \S\ref{tr:core} for $l,e\ge0$.
Both are $K$-bimodules since $K=F_0\subset H=\ker D$. For $z\in W_e$ both the counital
diagonal $\Delta z$ and the action at minimum shift $\Delta_0 z$ lie in $W_e^{\otimes
2}$ and have total filtration at most $e$ after applying $D$ in either slot. For
$\Delta_0$ this is \eqref{tr:slot}. For $\Delta$ cut the corresponding slot in the
diagonal of the differentiated word. A cut in the diagonal of $v$ consumes at most
$|v|+1$ including the suspension, and the remaining coefficients use the filtered
diagonal.

We recall the basis argument for a Hopf subalgebra $P\subset H$. Homogeneous lifts of
a basis modulo $JP_+$ form a right $P$-basis of $J$ by degree induction and
coefficient extraction. Indeed in $(q\otimes1)\Delta$, with $q$ the quotient, the
highest basis degree in the first slot gives exactly the independent residue classes
tensored with their coefficients. If the diagonal preserves total filtration and right
multiplication is filtered, lifts at the quotient filtration degrees give a filtered
basis. Extract coefficients and subtract their products in decreasing basis degree.
For a right submodule with diagonal in its tensor square one can take lifts in the
submodule on its projected image by the same extraction. Their filtration degrees are
attained there by applying the argument to the associated graded inclusion with
induced filtration. The left version is identical.

We also use this argument on $J/H$ with the first component of the diagonal projected
to $J/H$. There are two filtrations on this right module, given by $w$ and by $w(Dz)$,
with the same coefficient filtration $w$ on $P$. Choose a basis of the quotient modulo
$P_+$ adapted to both projected filtrations, by successive complements in their
intersections. The lifts can be taken at both prescribed degrees. Indeed let $x,y$ be
two lifts at the required degrees $i,j$, respectively. Expand $x-y$ on the earlier
lifts $b_t$ of lower ordinary degrees, with positive coefficients. At the largest
basis degree the above extraction puts each coefficient in
\[
 P\cap(F_{i-i_t}+F_{j-j_t}),
\]
where $i_t,j_t$ are the two filtration degrees of $b_t$. Since the steps are nested we
can subtract that term from $x$ or add it to $y$ and retain the bounds. Descend to get
a common lift. This proof also works for two different coefficient filtrations
$\mathcal D,\mathcal E$ if
\begin{equation}\label{rank:intersection}
 P\cap(\mathcal D_a+\mathcal E_b)
   =(P\cap\mathcal D_a)+(P\cap\mathcal E_b)
\end{equation}
for every $a,b$, by decomposing each coefficient. Negative steps are zero throughout.

\subsection{Construction of the subalgebra}
Use $\bar b(x)=\Pi b(x)$ and the linear cycle representatives $x_h$ of
Lemma~\ref{alg:cuts}, with $x_1=1$. Choose the following bounds in order. Let $L$
cover the loss of shift in \eqref{tr:loss} on these representatives and the negative
positions needed in \eqref{tr:generator}, including \eqref{tr:right}. Let $A_0$ cover
the additive constants of \S\ref{tr:bounds}, including the filtration bounds for inputs $\Phi(h)1$
through position $-L$ and the two outer actions through excess $L$. Take $e\ge A_0+2L+2$
and $T\ge e$ above the positions needed for $\omega_{\Phi(h)1}(z)s1$ on $W_e$. Take an
integer $d\ge T$, $d>A_0+2$, above all fixed filtration errors depending on $e,T$ in
this section, including \S\ref{rank:product}. None of these choices depends on $m$.

We use $C_b(P)$ and $T_b(P)$ as in \S\ref{det:hopf}. The quotient is finite since the
finitely many positive generators of its dual are nilpotent. We will use
\begin{equation}\label{rank:Vb}
 V^i C_b(H)=C_b(K_i).
\end{equation}
Indeed, by the Borel structure theorem \cite[Theorem~7.11]{rankMM}, the connected
graded commutative algebra $H^\#$ of finite type over the perfect field $k$ has
homogeneous generators with only truncation relations at powers of two. The
annihilator of $C_b(H)$ is the ideal generated in strictly positive degrees below $b$,
by dualizing coinvariance. Intersect this ideal with $(H^\#)^{2^i}$, the image of the
dual of $K_i$. The monomials in the intersection are exactly those having a factor
from a generator of degree below $b$ with all exponents divisible by $2^i$. This
proves \eqref{rank:Vb}, with degrees divided by $2^i$ on the right.

Fix large $m$, $b>2^jm$ and $B=C_b(H)$. For each normal Hopf subalgebra $C\supset B$ let
\begin{equation}\label{rank:R}
 R=\big\langle \ad(a)\theta_s(c)\mid a\in K,\ c\in C_+,\ 0\le s\le T\big\rangle .
\end{equation}
It is a Hopf algebra stable under $K$ adjoints by \eqref{tr:cartan} and the adjoint
coproduct formula. Put $R_{+,f}=R_+\cap F_f$ and
\begin{align}
 E_0&=HR_++R_+H+
 \sum_{0\le f\le e}(W_{e-f}R_{+,f}+R_{+,f}W_{e-f}),\label{rank:E}\\
 S_l&=E_0+F_l\qquad(l\ge d).\nonumber
\end{align}
The sum uses half-integers. The diagonal of $E_0$ has an $E_0$ factor in every term,
by the two estimates for $W$ and the coproduct of $R$. Moreover $E_0$ is a
$K$-bimodule, since a coefficient from $K$ can be moved past $R$ by the adjoint
identity without increasing $w$.

\begin{lemma}\label{rank:C}
One can arrange simultaneously that $C_+$ starts in degree at least $m$, $R\subset C$
and $H\cap E_0\subset HC_+$.
\end{lemma}
\begin{proof}
Start at $C=B$. At each stage divide $H$ by the ideal generated by $C_+$, the
indicated $\theta_s(C_+)$ and $H\cap E_0$, and take the Hopf kernel as the next $C$.
The ideal is a coideal by the Cartan formula and the assertion for $E_0$, using the
quotient $J\to J/E_0$ in the two factors to intersect with $H\otimes H$. The quotients
are finite, and the increasing kernel ideals stabilize. At stabilization
$\theta_s(C_+)\subset C$ by coinvariance, since every positive second component in its
coproduct has zero image in the quotient. Normality then gives $R\subset C$.

It remains to control the least positive degree. Use the successive representations
$\rho_i$ of \S\ref{tr:core}, starting with the regular module of $J$. Let $Q$ bound
the ordinary degree outside $H$ in expressions for all members of $W_e$. Take $a_0=0$
and $a_{i+1}\ge T+2(a_i+Q)$ for $0\le i\le j$. On a homogeneous positive $h$ impose
the condition that if $|h|<2^i m$, all entries of $\rho_i(h)$ of excess at most $a_i$
vanish. Here excess means the shift of the initial degree label minus $|h|$. These are
linear conditions in each degree and are preserved under multiplication on either side
by $H$, since the other factors have nonnegative excess. At $i=0$ the condition
excludes all nonzero elements below $m$.

For $B_+$ the requirements hold through $i=j$ by degree. At $j+1$ vanishing through
$a_{j+1}$ holds on all degrees at least $m$ when $m$ is large, since $K_{j+1}$ is
finite and the corresponding iterated operations have bounded ordinary degree outside
$K_{j+1}$. Indeed in a product with outside degree at most $q$ one needs at most $q+1$
intervening factors by combining neighbors. Now an entry of $\rho_i(\theta_s h)$ of
excess $a$ occurs at excess $s+2a$ in $\rho_{i+1}(h)$. For a nonzero output the
ordinary degrees satisfy
\[
 |\theta_s h|<2^i m\quad\Longrightarrow\quad
 |h|=2|\theta_s h|-s<2^{i+1}m .
\] Hence \eqref{rank:R} satisfies the stronger conditions with $a_i+Q$ through $i=j$. This holds also after taking adjoints and products. In \eqref{rank:E} the factor in $W_e$ can lose at most $Q$ by nonnegativity of the shifts on letters. Thus $H\cap E_0$ satisfies all the original conditions, using the representations on $J$ before intersecting with $H$. Induction proves the result for the final kernel.
\end{proof}

\subsection{Construction of the ideal}\label{rank:saturate}
Let $t_d$ be the top degree of $H//C$ and set $n_d=1$. For integers $l>d$ in
increasing order choose $b_l$, then $n_l$, with
\begin{equation}\label{rank:cut}
 b_l>\max(t_d,2n_{l-1}),\qquad
 n_l>\max\{b_l,l(t_l+t_d+n_{l-1})\},
\end{equation}
where $t_l$ is the top degree of $T_{b_l}(H)$. We impose further lower bounds on $b_l$
in Lemma~\ref{rank:excess}. Thus $t_l$ and $n_{l-1}$ are both $o(n_l)$.

Begin at $I_0=0$. Given $I_r\subset HC_+$ set $C_{d,r}=C$ and for $l>d$ let $C_{l,r}$ be the Hopf kernel of
\[
 H\longrightarrow T_{b_l}(H/I_r).
\]
This quotient is a quotient of $T_{b_l}(H)$ by duality and maps onto $H//C$ since
$b_l>t_d$. Thus $C_{l,r}\subset C$. Let $I_{r+1}$ be generated by $I_r$ and
\begin{equation}\label{rank:iter}
 \big(C_{l,r}\cap(I_r+S_l)\big)_+,\qquad l\ge d .
\end{equation}
These are Hopf ideals in $HC_+$, since the diagonal of each $S_l$ has a factor in
$S_l$ and we can intersect with $C_{l,r}^{\otimes 2}$ by passing to the quotient by
$I_r+S_l$ in both factors. Choose the lower bounds on $b_l$ described next.

\begin{lemma}\label{rank:excess}
Put $I=\bigcup_r I_r$. We have $V^j I=0$. More generally, fix $i\ge 0$, a graded ideal
$L'\subset J$ such that $K_{i+1}$ maps into a finite-dimensional space in $J/L'$, and
a bound $p_0\ge0$. By imposing further lower bounds on $m$ and each $b_l$, we may
require every entry through excess $p_0$ of $\rho_i$ to vanish on $I$, starting the
transfers with the regular module of $J/L'$.
\end{lemma}
\begin{proof}
On a fixed $F_l$ these entries vanish in all sufficiently large degrees. Indeed its
members are sums of products of bounded ordinary degree outside $K$, with a bounded
number of $K$ factors. On each such factor one needs only bounded excess, since the
loss on all letters together is bounded by their total degree. On $K$ the operations
obtained at level $i$ have bounded degree outside $K_{i+1}$ by Lemma~\ref{tr:iterate}.
Their values have degree at least the input degree divided by $2^i$, so high values
vanish in $J/L'$ by combining neighboring $K_{i+1}$ factors. This proves the assertion
on $F_l$ even before intersecting with $H$.

As in the proof of Lemma~\ref{rank:C}, let $Q$ bound the ordinary
degree outside $H$ on $W_e$. Take $m$ above these thresholds for $F_d$ through excess $p_0$ and $F_T$ through
excess $p_0+Q$. Each positive generator for $R$ lies in $C_+\cap F_T$, and any
remaining homology factors have nonnegative excess. Thus the assertion holds on $E_0$
by the definition of $Q$. Take $b_l$ above the threshold for $F_l$ through $p_0$. In
\eqref{rank:iter} for $l>d$ a generator below degree $b_l$ already lies in $I_r$, by
injectivity below $b_l$ of the quotient of $H/I_r$. All others are covered by these
bounds and induction on $r$. The case $l=d$ uses the lower bound $m$. This proves the
assertion since homology multipliers have no loss. Always include the case
$(i,L',p_0)=(j,0,0)$, whose leading term on $H$ gives $V^j$.
\end{proof}

Write $U=H/I$, $C'=\im(C\to U)$. Since the generators of $R$ belong to $C_+\cap F_T$,
we have $R_+\subset I$ and $VC'_+=0$. For linear tests put
\[
 \mathcal S=S_d+\sum_{l>d}(F_l)_{\ge n_l}.
\]

\begin{lemma}\label{rank:ideals}
We have
\[
 H\cap E_0\subset I,\qquad (H\cap S_l)_{>t_l}\subset I,\qquad
 C_+\cap(I+\mathcal S)\subset I .
\]
Moreover $W=\im(H\cap S_d\to U)$ is a subcoalgebra containing $VU$, and the projection
$q:U\to H//C=U//C'$ is injective on $W$.
\end{lemma}
\begin{proof}
The inclusion \eqref{rank:iter} in $I$ holds with $I_r=I$ on the right. Indeed in each
fixed degree the ideals stabilize, and for each fixed $l>d$ the subalgebra of the dual
generated below $b_l$ stabilizes as soon as the pieces below $b_l$ have stabilized.
Extend $H\to H//C$ linearly to $J$ killing $E_0$ by Lemma~\ref{rank:C}. For $h\in
H\cap E_0$, expand $h$ on a left $C$-basis lifting this quotient. All coefficients are
positive. Apply $1\otimes q$ to $\Delta h$ and extract the largest basis degree in the
second factor. The corresponding coefficients are in $C_+\cap E_0$ and hence in $I$.
Subtract their products with the basis vectors and continue, now using
$C_+\cap(I+E_0)\subset I$. This proves the first assertion. The same proof for $h\in
H\cap S_d$ killed by $q$ uses $\Delta F_d\subset F_d^{\otimes 2}$, and proves
injectivity on $W$ and the asserted inclusion above $t_d$.

For $l>d$ use $H\to T_{b_l}(U)$ and its Hopf kernel in the same argument. The
extension killing $E_0$ exists by the first assertion. This proves the inclusion above
$t_l$. In any degree $\mathcal S$ is either $S_d$ or the largest active $S_l$ with
that degree at least $n_l$, proving the third inclusion. Finally $U$ embeds in
$J/(I+E_0)$, and $W$ is the intersection with the image of $F_d$. Intersect the tensor
squares in this embedding to prove the coproduct assertion. The containment $VU\subset
W$ follows from $K\subset F_d$.
\end{proof}

If $j=0$, each fixed $F_l$ is finite dimensional since $K$ is. Thus one can choose
$C=B=C_b(H)$, $R=k$, and $I=0$ directly, with $b$ larger than twice the top degree of
$F_d$. Indeed $\theta_s(B_+)=0$ for $s\le T$ by its degree and filtration, and
\eqref{rank:iter} adds nothing on taking $b_l$ above the top degree of $F_l$.

\subsection{An inverse to squaring on primitives}\label{rank:inverse}
In what follows $i(y)$ denotes the linear inclusion of diagonal basis tensors, $\Pi$
their projection and $\sigma$ the horizontal homotopy on $\mathcal C$. Write $[z]_a$
for the component in horizontal position $a$. Define
\[
 \kappa(c)=[\bar b(x_c)1]_1,\qquad c\in H ,
\]
with input in position $0$. Thus $\kappa(c)$ has degree $|c|/2$ and is zero if $|c|$
is odd. We choose the orbit basis for $\mathcal C$ adapted to $w,H,C,I,JR_+$. To see
that this is possible, $I=H(I\cap C)$ since its generators are in $C$ and $I\cap C$ is
stable under adjoints by $H$. Use a filtered right $C$-basis of $H$ containing $1$. In
these coordinates $I$ and $HR_+$ are given by $I\cap C$ and $CR_+$, respectively,
which are nested. Use a filtered basis adapted to these subspaces in $C$. A filtered
right $R$-linear projection $J\to H$ from \S\ref{rank:filters} splits $JR_+$ with its
intersection $HR_+$. Adapt the remaining basis to its kernel and the part of $JR_+$
there. The contraction of $\mathcal C^+$ need only respect $w$ and $JR_+$.

We will use
\begin{equation}\label{rank:right}
 W_e\cap(JR_++F_d)\subset E_0+F_d .
\end{equation}
Indeed in $J/H$ use the common right $R$-basis for $w$ and $w(Dz)$ from
\S\ref{rank:filters}. The scalar coefficient part of an element of the intersection
belongs to the image of $F_d$, and the positive coefficient terms belong to the image
of $\sum_f W_{e-f}R_{+,f}$. Lift on the kernel of the preceding projection, which
preserves $w$ and does not affect $D$. The $H$ part lies in $HR_++F_d$. This also
proves \eqref{rank:right} with $F_d$ replaced throughout by zero.

We keep the unit in the vector space
\[
 \bar J=J/(I+\mathcal S_+)
\]
to use the same calculation in Section~\ref{rank:order}. For
homogeneous $g\in H$ define a map $P_g$ from the
homology $Z$ of Section~\ref{tr:bounds} to its component in position $1$.
Write $\delta(a)=[a\otimes a]$ in the coinvariants. Put
\[
 P_g(c)=(Vg\otimes Vg)c_1+
           \sum_{r>1}\delta\big(\theta_{r-1}(g)c_r\big),
 \qquad T_{g,h}(z)=P_g(\omega_v(z)s1),\quad v=\Phi(h)1 .
\]
Here $c_r$ for $r>1$ is the coordinate in $J$ under the diagonal identification. We take
the image of $T_{g,h}$ in the coinvariants of $\bar J^{\otimes 2}$.
Here $\bar J$ is only a vector space quotient. Unlike the choice
of representatives $i$, the class $\delta(a)$ is independent of
the basis, since the two cross terms cancel in the coinvariants.
The map $\delta$ is linear and injective also on $\bar J$, by
expansion in a basis. For fixed $g$ the map $P_g$ is linear in
$c$. It agrees with $[\tau(g)c]_1$ on all inputs in positions $r>1$ and
on diagonal classes in position $1$, by cocommutativity and the definition
of $V$. For arbitrary coinvariants in position $1$ we deliberately use
$Vg\otimes Vg$. This preserves the filtration since $Vg\in K$, whereas
the filtration increase of $\Delta g$ on an off-diagonal pair
need not be bounded.
In particular $P_g$ does not increase $\lambda$, by
\eqref{tr:weight} for the higher inputs.

\begin{lemma}\label{rank:power}
For $z\in I$,
\begin{equation}\label{rank:outer}
 [\Phi(g)\bar b(x_z)\Phi(h)1]_1\in I+\mathcal S_+ .
\end{equation}
Moreover $T_{g,h}(E_0)=0$. For $a,b'\in C_+$,
\begin{equation}\label{rank:product-test}
 T_{1,1}(ab')=[\Delta a\,\sigma\Delta b'\,1] .
\end{equation}
If their images in $C'$ are primitive, then in $\bar J$
\[
       \kappa([a,b'])=0,\qquad \kappa(a^2)=a .
\]
Consequently if a sum of squares of primitives in $C'$ is a sum of brackets of
primitives, the sum of the roots is zero.
\end{lemma}
\begin{proof}
Work in total degree $N=|g|+|z|+|h|>0$. For $z\in I$, $T_{g,h}(z)$ is the diagonal
class of the left side of \eqref{rank:outer}. Indeed \eqref{tr:formula} gives the
diagonal entries of $\bar b(x_z)v$ at $r\ge1$, together with $\sigma\Delta z\,i(Vh)$ at
position $1$. The latter retains an $I$ factor under $Vg\otimes Vg$ since the basis
respects $I$ and $I$ is an ideal of $H$. On diagonal entries in position $r$ the final
action uses $\theta_{r-1}(g)$. In particular \eqref{rank:outer} is equivalent to
$T_{g,h}(z)=0$.

\emph{Products.} The internal shift in \eqref{rank:outer} is $N$, so the excesses of the two outer actions sum to at most $L$. The coefficient of $\bar b$ has derivative filtration bounded by $e$, including these operations, by \eqref{tr:dk}. In products of up to three representatives we may use \eqref{tr:product} since the resulting error has bounded filtration degree and lies in $F_d$.

Suppose \eqref{rank:outer} holds for $z\in I$ with all outer factors. Expand it for
$lzr$, $l,r\in H$. Terms containing $\sigma$ use only least shifts, hence retain an
$I$ factor from $\Delta z$ or $Vz$ by the adapted basis. The term with $\bar b$ on $z$
vanishes by hypothesis. For $\bar b$ on $r$ the left multiplier comes from $glz\in C_+H$.
At excess $t\le T$ it lies in
\begin{equation}\label{rank:multipliers}
          \sum_{s\le t}R_{+,s/2}F_{(t-s)/2}
\end{equation}
by Cartan. This gives an $E_0$ term by the derivative bound, with the filtration increases from all
outer factors included in $e$. For $\bar b$ on $l$ the inputs from $zrh\in HC_+$ are in
$HR_+$ in the required range. The action and homotopy for $\mathcal C$ preserve the
$JR_+$ condition by left multiplication, permutation and the orbit basis. Apply
\eqref{rank:right} after the final multiplier. Thus \eqref{rank:outer} passes to
products on both sides even though $\mathcal S$ is only a subspace.

The generators of $R$ satisfy \eqref{rank:outer} by their bounded $w$ and
\eqref{tr:omega}. Thus $T_{g,h}$ vanishes on $HR_++R_+H$. For $ab'$ as in the
statement, the two terms with $\bar b$ on a single factor vanish by the same multiplier
arguments. Thus the two diagonal projections in \eqref{rank:product-test}, taken in
the original basis before passage to $\bar J$, agree modulo $I+\mathcal S_+$. The
norms agree too, since $\Delta(ab')$ differs from each norm only by tensors with an
$I$ factor, using $Vb'\in R_+$. As the basis respects $I$, the norm first identifies
all off-diagonal coefficients modulo $I$ in each factor. Passing then to $\bar J$ and
using the comparison of diagonal coefficients proves \eqref{rank:product-test}.

\emph{Products with bounded derivative.} To finish $E_0$, take $r\in R_{+,f}$, $y\in W_{e-f}$. For $ry$ use \eqref{tr:rule}. The term $\omega_v(r)sy$ has bounded filtration including position, so disappears after the test. In $\tau(r)\omega_v(y)s1$, first consider the component of $\tau(r)$ from position $1$ to itself. Up to bounded total filtration, inversion of the norm with a temporary basis adapted to $w,W_{e-f}$ gives both factors of the off-diagonal part in $W_{e-f}$ by \eqref{tr:bottom}. A positive multiplier from $\Delta r$ then gives an $E_0$ factor. The diagonal part has derivative filtration at most $\max\{e-f,(e-f+A_0)/2\}\le e$. On its class $\Delta r$ acts by multiplication by $Vr\in R_{+,0}$ on the diagonal coordinate. These bounds persist under $Vg$ on both slots by the
$K$-bimodule property. From position $a>1$ the combined
multiplier is $\theta_{a-1}(gr)$ by \eqref{tr:cartan},
including passage through position $1$. Indeed the term reaching position $1$
from $a>1$ under $\tau(r)$ is diagonal, so $P_g$ acts on it by
$Vg$ on its diagonal coordinate. Use \eqref{rank:multipliers} since $gr\in C_+H$. A
homology input gives $R_+H$. Otherwise its derivative filtration plus the multiplier
filtrations is at most $(e-f+A_0-1)/2$ by \eqref{tr:higher}, giving $E_0$.

For $yr$, \eqref{tr:right} replaces $\omega_v(y)sr$ by $\omega_{\Phi(rh)1}(y)s1$ up to
bounded filtration. Since $rh\in HC_+$, the needed inputs have an $HR_+$ factor, hence
the output has a $JR_+$ factor. This uses the full prescribed negative range since
$\Phi(r)$ cannot raise position. In $\tau(y)\omega_v(r)s1$ the off-diagonal term of
\eqref{tr:free} has a $JR_+$ factor since $R_+K\subset KR_+$, preserved by the
contraction of $\mathcal C^+$. The diagonal terms have bounded filtration and position
by \eqref{tr:omega}, hence bounded images by \eqref{tr:positive-equal}.

Independently $yr\in W_e$, so \eqref{tr:bottom} gives representatives in
$W_e^{\otimes2}$ modulo bounded errors in position $1$, also after $Vg\otimes Vg$
since $W_e$ is a $K$-bimodule. Divide each slot by $(F_d)_+$, killing bounded errors
since $N>0$. In these coinvariants the class vanishes on further quotient by $JR_+$.
Splitting the vector spaces shows that its representatives in $W_e^{\otimes2}$ may be
taken with one factor in $W_e\cap(JR_++(F_d)_+)$. This is killed by
\eqref{rank:right}. In positions $a>1$ use the same intersection on the diagonal
coordinate after the final multiplier, which preserves $JR_+$ and gives derivative
filtration at most $e$ by \eqref{tr:higher}. This proves $T_{g,h}(E_0)=0$.

\emph{Passage to $I$.} On $F_l$ the output in position $1$ has total filtration at most $l+A_0$ by \eqref{tr:omega} and the filtration bound on $P_g$. For $l=d$, or $l>d$ and $|z|\ge b_l$, only tensors with a unit can survive. Indeed two positive surviving factors each have filtration greater than $d$, so each has filtration at most $l-1$. For $l>d+1$ the larger degree is at least $b_l/2\ge n_{l-1}$, killing that factor. For $l=d,d+1$ use $F_d$ directly. Thus on $I\cap S_l$ in this range the class is both diagonal and supported on pairs with a unit, hence zero. Induct in \eqref{rank:iter} using the product assertion, since each new generator differs from an element of $I_r$ by one of $I\cap S_l$ in this range.

Finally return to this diagonal projection for primitive images. Modulo $I$ each
coproduct in \eqref{rank:product-test} has only the two singleton terms. Inverting the
norm on $\Delta b'$ can use either singleton since their difference is a boundary
preserved by $\Delta a$. The diagonal projection is therefore $\Pi(a\otimes b')$,
symmetric in $a,b'$ and equal to $a$ for $a=b'$. This proves the formulas for
$\kappa$. Apply \eqref{rank:outer} to a lifted relation and Lemma~\ref{rank:ideals} to
the sum of its roots in $C_+$.
\end{proof}

\subsection{The diagonal of the coefficient}\label{rank:product}
To prescribe a Hopf map on $C'$ we must also control the coproduct of a root. We
compare the homotopy with its counterpart for the product of the loop group with
itself, then test in positive bidegrees.

\begin{lemma}\label{rank:kappa}
If $c\in C_+$ has primitive image in $C'$, then $\kappa(c)\in W_e$ and its image in
$J/(I+(S_d)_+)$ is primitive for the induced binary diagonal.
\end{lemma}
\begin{proof}
The derivative bound is \eqref{tr:dk}. Take a minimal tensor model $A'$ of the product
with a surjective quasi-isomorphism $r:A'\to A\otimes A$ extending the pure
inclusions. Indeed start with their free product and kill a basis of the homology
kernel in each successive degree. Products give surjectivity on homology. Subtract the
pure projections of the attaching cycles and of their chosen fillings under $r$, since
those projections of the cycles are boundaries. Thus no pure linear term occurs, and
independence of the previous attaching classes excludes other linear terms. The
generators are finite since their suspensions compute positive $\Tor$, finite by
tensoring the two resolutions of $k$. Use $r$ followed by the comparisons to chains
and shuffle as product comparison.

The product model has its own counital diagonal by the
construction of \S\ref{alg:conventions}, so the estimates
for cutting words apply to it. We require no compatibility
of the following lift with the diagonal of $A'$.
Lift the given chain diagonal through $r$ to a map $F:A\to A'$ by induction on the
generators, using acyclicity of $\ker r$. Write $f$ for the geometric diagonal on
chains of the simplicial group, $\alpha,\alpha'$ for the comparisons to chains, and
$u:J\to J'$ for the induced map of characteristic algebras. Set $l=f\alpha$ and
$m'=\alpha' F$. Since $rF=\Delta_A$, the derivation homotopy of
\S\ref{alg:conventions} gives a degree-one map $P$ with
\[
 \partial P=m'+l,\qquad P(xy)=m'(x)P(y)+P(x)l(y).
\]
We use the same homotopy on the resolutions and on their cone. Here $\partial$ denotes
the differential on maps. Write $r$ also for $J'\to J\otimes J$, so that $ru=\Delta$.
Use on $J'$ the filtration pulled back by $r$ from total $w$. It is bounded by
ordinary degree, and $u$ preserves the filtrations by Cartan on the $\theta_s$ and
degree on letters. Use an orbit basis over the tensor basis of $J\otimes J$ together
with a basis of $\ker r$, lifting both pure factors by their chosen copies and lifting
products of homology basis vectors in homology. This is possible since $r$ restricts
to an isomorphism on homology.

We claim that for the chosen cycles $x$ the discrepancy in coinvariants
\begin{equation}\label{rank:diagonal}
 [b'(Fx)1]_1-u^{\otimes 2}[b(x)1]_1
\end{equation}
has bounded total filtration. Primes indicate the product actions. First compare the
resolutions before tensoring, using $f$ on the left and $u$ on the right. With $o$ the
target empty generator, $\sigma_F(x)=s(Fx)$ and $r_0=u\pi$, the map $\sigma_F$ is an
$(m',r_0)$-derivation with $\partial\sigma_F(x)=m'(x)o+o r_0(x)$. To change $m'$ to
$l$, define maps $T,B$ of degrees one and two by
\[
\begin{aligned}
 B(v)&=0,\qquad T(v)=\sigma_F(v)+P(v)o+B(dv),\\
 B(xy)&=B(x)r_0(y)+m'(x)B(y)+P(x)T(y),\\
 T(xy)&=T(x)r_0(y)+l(x)T(y).
\end{aligned}
\]
The recursion uses earlier letters, and the product rules are associative by that for $P$. We have
\[
 T=\sigma_F+P(-)o+\partial B,\qquad
 \partial T(x)=l(x)o+o r_0(x).
\]
Indeed the first identity on letters gives the second by induction on $dv$. On
products use the derivation rule for the second identity. For the first the mixed term
of $\partial B(xy)$ contributes
$(m'+l)(x)T(y)+P(x)(l(y)o+o r_0(y))$, giving exactly the product rule for $T$. Thus
$sv\mapsto T(v)$ and $[\,]\mapsto o$ give the desired chain map. Tensoring twice and
extending scalars gives an equivariant comparison $g$ for the first transfer
restricting to $u^{\otimes 2}$ on empty representatives.

On the cone of $g$ use the target action through $F$ and the suspended source action
below. Let $\mu$ be the action by the geometric diagonal in the target. For the upper
entry take $U(x)=\mu(P(x))g$. Indeed $g\mu_{\rm src}(x)=\mu(l(x))g$ gives
\[
 \partial U(x)=\mu(m'(x))g+g\mu_{\rm src}(x),\qquad
 U(xy)=\mu(m'(x))U(y)+U(x)\mu_{\rm src}(y).
\]
These are the differential and multiplication laws for the upper entry.

Transfer first to the cone of $u^{\otimes 2}$ on horizontal complexes and then to that
of $u$ on diagonal coordinates. Prescribe the diagonal actions and homotopies by
\eqref{tr:upper}, using substitution by $F$ on the target. The hypotheses for
\eqref{tr:insert} hold. Indeed $g$ preserves representatives and the original upper
entry raises internal degree by $|x|+1$. At shift $j$ the first upper action increases
filtration by at most $j$, since by right semilinearity it uses multipliers and
permutations after $u$. Horizontal maps preserve filtration, counting it twice on
diagonal coordinates. The target diagonal action satisfies \eqref{tr:excess} after $u$
by Cartan on homology and degree on letters. Thus through shift $|x|$ the second upper
action on the unit has bounded filtration by the first cut estimate.

Now apply the second transfer homotopy identity to $x$ and the suspended unit. In
position one the first upper action has too large a shift, and the upper part of the
inclusion on the input is zero. The other inclusion correction uses only $V[x]$ and
has bounded filtration. The upper action just estimated is bounded there and the
horizontal boundary dies in coinvariants. The two remaining terms are the diagonal
homotopies composed with the cone differentials $u^{\otimes 2}$ and $u$, giving
\eqref{rank:diagonal}.

Take $x=x_c$ and write $\Delta c=\sum c_1\otimes c_2$. With $x_1,x_2$ in the
respective pure copies, $Fx_c+\sum x_1x_2$ is a boundary since $rF=\Delta_A$ and $r$
is a quasi-isomorphism. The cut bounds of Lemma~\ref{alg:cuts} persist under $F$ since
each cut opens at most one substituted word of bounded length and uncut intervals
project by $u$, which preserves homology. Thus the section of $d$ in
\S\ref{tr:choices} gives $dz=Fx_c+\sum x_1x_2$ with $\pi'z$ of bounded degree outside
$H_*(A')$. In position one on the unit, \eqref{tr:second} gives
\[
                 [b'(dz)1]_1=[i'\Phi'(\pi'z)1]_1
\]
in coinvariants. Indeed the horizontal boundary is a norm and $X'(z)$ would require
shift $|z|-1$, below its minimum $|z|$. By \eqref{tr:excess} the right side has
bounded total filtration, using Cartan on homology after $r$ and degree on letters.
Thus we may replace $Fx_c$ by $\sum x_1x_2$ in \eqref{rank:diagonal}.

Take the vertical contractions on the product compatible with both pure inclusions.
Modulo the units the two spaces of free resolution generators are independent, also
after extending right coefficients. Extend the two contractions to the other
generators in increasing degree by acyclicity, as in \S\ref{tr:core}. The first action
of each pure copy then multiplies only the corresponding coordinates after $r$, with
possible permutations.

Test both product slots by $a\otimes a'$ for positive homogeneous linear forms killing
$I+S_d$, of degrees summing to $|c|/2$. Increase $d$ in advance above all fixed
filtration errors of this comparison. On the source side the free orbit part of
$[b(x_c)1]_1$ is the singleton class of $c$ modulo terms with an $I$ factor. This
follows by applying $\sigma$ to $\Delta c$ in the adapted basis. The singleton is
killed since $(a\otimes a')\Delta$ kills $1$, and this functional factors through
$J/(I+(S_d)_+)$. The test therefore gives
\[
 \big((a\otimes a')\Delta\kappa(c)\big)^2.
\]
On a pure product use
\[
 b'(x_1)\Phi'(c_2)1+X'(x_1)b'(x_2)1.
\]
In the first term only bounded negative positions $-t$ of $\Phi'(c_2)1$ matter. On
diagonal components this is the bound on the loss of $\bar b(x_1)$ on arbitrary inputs. On
free orbits the homotopy formula through shift $|x_1|$ uses the least shift of
$X'(x_1)$ only at equality, modulo boundaries. The repeated second entry thus has
bounded filtration, coming from $\theta_t(c_2)$. Expand it in the chosen basis. The
horizontal orbit maps and first-coordinate multiplications preserve each repeated
second basis entry after projection by $r$. Hence $a'$ kills it. In the second term
use the homology of $\mathcal C^+$. For the component from position $1$ to itself the
first coordinates give $(a\otimes a)\Delta c_1=a(Vc_1)^2=0$. From position $r'>1$ the
first multiplier is $\theta_{r'-1}(c_1)$ on diagonal coordinates, still killed by $a$
since $r'$ is bounded by the homotopy loss on the second cycle. This proves zero for
every split. The tests separate all positive bidegrees of the quotient, proving the
assertion.
\end{proof}

\section{Polynomial-valued maps on the Pontryagin algebra}\label{rank:chars}

In this section and the next, high degree refers to sufficiently
large ordinary degree with the filtration bounds fixed.

Fix $C,I$ as above and suppose $C'$ has two independent homogeneous indecomposables of
degrees $d_1,d_2$. We will send primitive representatives to primitive variables
$t_1,t_2$ under a Hopf map $\chi:C'\to P=k[t_1,t_2]$. Regard $\chi$ also as a
character of $C$. For a perfect field $k'$ containing the fraction field of $P$
consider the induced right module
\[
                       M_\chi=k'_\chi\otimes_C H .
\]
Its dimension over $k'$ is finite. Yet in degree $d_1d_2 r$ the image of $H$ acting on
the unit contains $r+1$ independent vectors over $k$, obtained by acting by the lifts
of those representatives with exponents $d_2 j',d_1(r-j')$, $0\le j'\le r$. Thus to
contradict Theorem~\ref{alg:detect} it suffices to arrange that the high part of
$\mathcal A_c$ acts by zero for one sufficiently large $c$.

We will detect this action by a coalgebra map $\psi:H\to P$. In high degrees we
prescribe $\chi$ recursively by the square root formula of Lemma~\ref{rank:power}.
This forces a vanishing at position one of $\mathcal C^+$. The induction below
converts it into vanishing of $\psi$ on the required subspaces using the gaps between
possible degrees of primitive polynomials.

\subsection{Primitives and a retraction}
Since $VC'_+=0$, all positive elements of $(C')^\#$ square to zero. Choose homogeneous
representatives $f_i$ of a basis of its indecomposables and dual primitives $x_i$ in
$C'$. Squarefree products of the $f_i$ span by degree induction. They pair by the
identity matrix with ordered squarefree words of the same length in the $x_i$, and
longer products pair to zero. Testing the shortest length proves independence, so the
ordered words also form a basis.

Thus indecomposables have primitive representatives. A linear map on primitives to
primitive polynomials extends to a Hopf map exactly when it kills brackets and
respects squares. Indeed the bracket and square relations reduce every word to ordered
squarefree words, by decreasing length or the number of inversions. Their independence
excludes further relations.

There is a graded coalgebra retraction $\pi_C:U\to C'$ which is left $C'$-linear and
kills $W_+$ from Lemma~\ref{rank:ideals}. Choose a left $C'$-basis of $U$ containing a
basis of $W$ starting with $1$, possible by injectivity under $q$. Construct an
algebra section $s:(C')^\#\to U^\#$ of restriction on the generators $f_i$ in
increasing degree. Set their lifts to zero on all positive basis members. Prescribe
\[
 s(f)(c y)=\sum f_{(1)}(c)\,s(f_{(2)})(y)
\]
for positive $c\in C'$ and basis members $y$, using the coproduct dual to
multiplication. Only lower degrees are needed. Coassociativity gives this formula on
all $y$, and the product formula for the coproduct extends it to products of the
lifts. Each lift squares to zero since it kills $VU\subset W$. All positive products
vanish on $W$ since it is a subcoalgebra. Dualize to obtain $\pi_C$.

Write $q$ also for $H\to H//C$ and $B_0=t_d$. For any such $\chi$ put
\begin{equation}\label{rank:theta}
       \psi(h)=\chi\pi_C(h\bmod I),\qquad \Theta=(\psi\otimes q)\Delta .
\end{equation}
Both are coalgebra maps by cocommutativity. Moreover $\psi$ is left $C$-linear via
$\chi$ and kills $I+(H\cap S_d)_+$. In a left $C$-basis lifting the quotient,
$\Theta(x)=0$ exactly when all coefficients have zero character. Indeed the highest
surviving basis degree in the second slot extracts the corresponding characters by
left linearity. Thus $h$ acts by zero on $M_\chi$ if $\Theta(yh)=0$ for all basis
members $y$, of degrees at most $B_0$. Also $\psi(xt)$ factors linearly through
$\Theta(x)$ for any $t\in H$, so $\Theta(x)=0$ implies
\begin{equation}\label{rank:rightslots}
 \sum \psi(x_{(1)}t_1')\otimes\psi(x_{(2)}t_2')=0
\end{equation}
for any $t_1',t_2'\in H$ in each bidegree of $\Delta x$, by applying both factorizations to $\Delta\Theta(x)$.

\subsection{The induction}\label{rank:induction}
In $G_a^L$ and $F_a^L$ below we replace the ordinary letter degree
of \S\ref{alg:letters} by the weight $\nu(v)=2|v|-1$. The filtration
$F_l=\{w\le l\}$ without a superscript is unchanged.
For a Hopf subalgebra $L\subset H$ let $G_a^L$ span products of $L$ adjoints on words
of total weight at most $a$, and $F_a^L$ words of this weight outside $L$. Thus
$F_a^L=LG_a^L=G_a^LL$ by the Hopf identities, using either adjoint by cocommutativity
and the antipode. Both $\Delta$ and $\Delta_0$ preserve total filtration since
splitting a letter into $r$ positive letters uses $2|v|-r$.

Let $D_i$ be generated by letters of degree at most $i$, and $L_i=\langle K,H\cap
D_i\rangle$ for $0\le i\le i_{\max}=\max\{t:E_t\ne0\}$.
Thus $L_0=K$ and $L_{i_{\max}}=H$. These subalgebras are stable under $\theta_s$.
Indeed $\operatorname{Sq}_*^r V=V\operatorname{Sq}_*^{2r}$ by Cartan on squares. On
$H\cap D_i$ use the first transfer compatible with $D_i$ and an adapted orbit basis. A
lift in $A_i$ preserves the diagonal coordinates from $D_i$, while a cycle lift in $A$
identifies the same action with the squares by Lemma~\ref{tr:steenrod}, since it
factors through $J$. Use Cartan on products.

At stage $i\ge1$ write $L=L_i$, $R'=L_{i-1}$, using $R'$ to distinguish the previous
stage from \eqref{rank:R}. Put
\begin{equation}\label{rank:ordered}
 Y_b=G_b^{R'}K,\qquad X_{a,b}=G_a^L Y_b,\qquad
 \mathcal E_M(r)=\sum_{Ma+b\le r}X_{a,b}
\end{equation}
for a positive integer $M$. Each $Y_b$ is contained in $F_b^{R'}$. Every fixed $F_l$
lies in a fixed $Y_b$, since the words outside $K$ of bounded degree admit this
description. The diagonal respects both indices separately in the sense of total
filtrations. The $Y$ filtration is multiplicative. Also
\begin{equation}\label{rank:Emult}
 (L\cap\mathcal E_M(r))\mathcal E_M(s)+
 \mathcal E_M(r)(R'\cap\mathcal E_M(s))\subset\mathcal E_M(r+s).
\end{equation}
For the first term move the $L$ multiplier to the right across $G^L$ by adjoints,
expand its remaining factor in $\mathcal E_M(r)$ and multiply the two $Y$ terms. For
the second move the final $K$ past the $R'$ multiplier first, using stability under
$K$ adjoints, then move the resulting $R'$ factor left across $G^{R'}$ and expand it
in $\mathcal E_M(s)$. The retained coefficients have the required bounds by the
filtered coproduct. All these assertions concern the indicated ordered products, and
require no multiplicativity of $\mathcal E_M$ on $J$.

Each $L_i$ is generated by $L_i\cap Y_g$ for a fixed $g$, by doubling the degree
bounds in Proposition~\ref{alg:presentation} through stage $i$. This space is a
subcoalgebra. Fix $\delta\ge2B_0$ with $F_e\subset Y_\delta$. Order finitely many
pairs $(i,c)$ first by $i=1,\dots,i_{\max}$ and then by $c=1,\dots,c_i$. For pair number $p$ put
\[
 \mathcal X_p=W_e\cap X_{c,b(p)},\qquad Z_p=\sum_{a\le p}\mathcal X_a,\qquad Z_0=0 .
\]
Each $\mathcal X_p$ has diagonal in its tensor square by intersection. We shall prove,
for every fixed $\varepsilon>0$,
\begin{equation}\label{rank:indgoal}
 \psi\big((H\cap(Z_p+S_l))_u\big)=0
 \qquad(u\ \text{sufficiently large},\ u\ge\varepsilon n_l),
\end{equation}
uniformly in $l\ge d$. For $p=0$ this follows from Lemma~\ref{rank:ideals} since
$t_l=o(n_l)$. This range is preserved on passing to any fixed positive fraction of
$u$, with a smaller $\varepsilon$.

Choose the pairs backwards. Fix a sufficiently large value $c_{\rm det}$ of
$c$ in Theorem~\ref{alg:detect} and take $c_{i_{\max}}\ge2c_{\rm det}+2B_0$,
allowing $2B_0$ for a prefix. At $(i,c)$ take
$b=b(p)\ge\delta$, then $D_*\ge\max(b,g+2B_0)$ covering the lower filtration bounds in
\S\ref{rank:suspended}, independently of $M$ and all degree thresholds. Take
$M>D_*+\delta$ and set
\[
           \mathcal E=\mathcal E_M,\qquad r_*=M(c-1)+D_* .
\]
Require the preceding pair to contain $W_e\cap X_{c-1,Mc+b}$ in $\mathcal X_{p-1}$.
For $c>1$ increase $b(p-1)$. For $c=1$ increase $c_{i-1}$ since
$X_{0,a}=G_a^{L_{i-1}}K$. At $i=c=1$ this space lies in a fixed $F_l$ since $R'=K$, so
use the initial case instead. These choices terminate.

\subsection{Construction of the character}\label{rank:normalize}
Construct $\chi$, $\psi$ and a linear extension $\lambda_0:J\to P$ of $\psi$ in
increasing degree. Up to a cutoff above $d_1,d_2$, prescribe zero on brackets,
$\chi(x)^2$ on each square of a primitive $x$, and $t_i$ on the chosen primitive
representatives. Extend by zero on a complement. Consistency follows from independence
modulo decomposables and Lemma~\ref{rank:power} on sums of squares. Above the cutoff
prescribe on each primitive lifted by $c\in C$
\begin{equation}\label{rank:normal}
 \chi(\bar c)=\lambda_0(\kappa(c))^2 .
\end{equation}
This uses only half the current degree. If $\lambda_0$ kills $I+\mathcal S_+$,
Lemma~\ref{rank:power} gives independence of lifts and the required bracket and square
identities. To ensure primitive values by Lemma~\ref{rank:kappa}, require $\lambda_0$
in high degrees to carry the inverse image in $W_e$ of primitives of $J/(I+(S_d)_+)$
to primitives.

In degree $u>0$ let $l$ be largest with $n_l\le u$. Extend $\psi$ killing $I+(S_l)_+$
and the largest possible $Z_p$ subject to this primitive condition when imposed. We
verify that $p=0$ is feasible, and that \eqref{rank:indgoal} through $p$ guarantees
\[
             \lambda_0(Z_p)=0\qquad\text{in high degrees}.
\]
Indeed in high degrees agreement on the intersection follows from \eqref{rank:indgoal}
with $\varepsilon=1$. A forced value on the indicated inverse image has argument
$h+z$, $h\in H$, $z\in Z_p+S_l$, absorbing $I$ in $h$. Modulo $I+E_0$ each positive
bidegree of $\Delta h$ consists of terms with an $F_d$ factor and terms in the tensor
square of the image of $Z_p+F_l$. In the larger degree extend $\psi$ killing the image
of $Z_p+F_l$ by \eqref{rank:indgoal} with $\varepsilon=1/2$, and in the other kill
$F_d$. Thus $\psi(h)$ is primitive. Extend by zero on a complement in this inverse
image and then linearly. For $p=0$ only Lemma~\ref{rank:ideals} and the retraction are
needed, also giving agreement in small degrees without the primitive condition. Start
\eqref{rank:normal} above twice the fixed exceptions for $p=0$. Thus the later
induction will certify additional zeros of a fixed extension.

With the original contraction of $\mathcal C^+$ put
\[
 \beta_t(z)=(\lambda_0\otimes\lambda_0)[\omega(z)st]_1,\qquad t\in H,
\]
multiplying the two values in $P$. Then
\begin{equation}\label{rank:beta}
           \beta_1(I)=0,\qquad \beta_1(C)=0
           \quad\text{in high degrees}.
\end{equation}
For $I$ use \eqref{rank:outer} and the $I$ factor in \eqref{tr:free}. For $c\in C$
primitive modulo $I$, the singleton contributes $\chi(\bar c)$ and the diagonal term
contributes $\lambda_0(\kappa(c))^2$. These cancel by \eqref{rank:normal}. For a
product $ab'$ in $C_+^2$ use \eqref{rank:product-test}. Both factors of $\sigma\Delta
b'\,1$ lie in $C$, and $(\chi\otimes\chi)\Delta a=\chi(Va)^2=0$ after multiplication.

\subsection{Extension of a linear functional}\label{rank:extend}
Fix pair $p$ and assume \eqref{rank:indgoal} through $p-1$. In the norm calculation we
can change $\lambda_0$ off $W_e$. We need scalar multiplication only on the left
$L$-module $V'=H+L\mathcal E(r_*)$.

\begin{lemma}\label{rank:lambda}
For sufficiently large $a$, $P_0=C_a(H)\cap L\subset C$ acts by scalars on $M_\chi$.
There is a linear functional $\lambda:J\to k'$ agreeing with $\lambda_0$ on $W_e$ such
that
\begin{align}
 \lambda(zx)&=\chi(z)\lambda(x) &&(z\in P_0,\ x\in V'),\label{rank:scalar}\\
 \lambda(Lx)&=0 &&(x\in\mathcal E(r_*)\text{ of sufficiently high degree}).\label{rank:van}
\end{align}
In particular \eqref{rank:van} holds on $X_{c-1,D_*}$.
\end{lemma}

\begin{proof}
By the choice of the preceding pair, $\psi$ kills $H\cap Y_{g+2B_0}$ in high degrees,
using a fixed $F_l$ at the first pair. Every high element $h$ of $L\cap Y_g$ therefore
acts by zero on the induced module. In fact $\Theta(yh)=0$ on each basis prefix $y$ of
degree at most $B_0$, since surviving second components have degree at most $B_0$ and
the first components are high in $H\cap Y_{g+2B_0}$. The adjoint action of such $h$ on
endomorphisms also vanishes, since the generating space is a subcoalgebra and $Y$ on
$H$ is preserved by the antipode by its connected recursion.

Since $I=(I\cap C)H$, $M_\chi$ is a $U$-module. Moving a primitive of $C'$ left past
basis members by the adjoint formula gives its scalar plus a strictly triangular
matrix. Indeed positive adjoint indices lower the remaining basis degree and normality
keeps the modified element in $C'$. Its commutator therefore strictly decreases the
filtration of endomorphisms by output minus input basis degree. Since primitives
generate $C'$, sufficiently high powers of $C'_+$ act by zero under the adjoint
action. Every element above degree $B_0$ lies in $C'_+U$, so by normality any
sufficiently long product of such elements also acts by zero. The surviving generators
of $L$ for this action have bounded degrees by the preceding paragraph. Split a high
word into enough blocks of degrees above $B_0$. Thus the adjoint action vanishes on
high degrees of $L$.

For large $a$ the Hopf exchange formula now shows that $P_0$ commutes with every
matrix unit, using the left action via the antipode. Evaluation on the unit identifies
the original right action with $\chi$. Hence $\chi$ is invariant under $L$ adjoints on
$P_0$.

As $r_*+\delta<Mc$, the preceding pair and \S\ref{rank:normalize} give vanishing of
$\lambda_0$ on high degrees of $W_e\cap\mathcal E(r_*+\delta)$. Take $a$ above that
threshold. Choose a left $L$-basis $z_j$ of $J$ filtered for $\mathcal E$ and adapted
to $H$, by \eqref{rank:Emult} and \S\ref{rank:filters}. For $x\in W_e\cap V'$ the part
of its expansion on basis members outside $H$ lies in $\mathcal E(r_*+\delta)$. Indeed
project the second factor of $\Delta x$ to $(J/H)/L_+(J/H)$. The first factor has
$w\le e$ by the derivative bound and $\ker D=H$, thus $\mathcal E$-degree at most
$\delta$. The second has $\mathcal E$-degree at most $r_*$ by the expansion defining
$V'$. Extract the coefficients in decreasing order of basis degree, subtracting each
product without increasing the total bound by \eqref{rank:Emult}. This proves the
claim. The outside part is still in $W_e$.

On $H$ use $\psi$. On the outside part of $V'$ take the $P_0$-basis $u_i z_j$ with
$u_i$ an $\mathcal E$-filtered left $P_0$-basis of $L$ and $z_j$ outside $H$ of
filtration at most $r_*$. Prescribe $\lambda_0$ on these basis members through the
preceding threshold, zero above it, and extend by \eqref{rank:scalar}. This agrees on
$W_e\cap V'$ since all positive $P_0$ coefficients of its outside part lie in
$P_0\cap\mathcal E(r_*+\delta)$ and are killed by $\chi$. In smaller degrees there are
no such coefficients.

This defines $\lambda$ on $V'+W_e$, and we extend linearly to $J$. For
\eqref{rank:van} a high outside $z_j$ is killed after any $L$ prefix by construction.
For bounded $z_j$ the coefficient in $L\cap\mathcal E(r_*)$ is high, so its expansion
on the finite $u_i$ has high $P_0$ coefficients in $\mathcal E(r_*)$. Their characters
vanish and invariance moves them through the prefix. For high $h\in H\cap\mathcal
E(r_*)$ expand $L$ over $C\cap L$ using lifts $y$ of its image in $H//C$. By the Hopf
kernel formula $|y|\le B_0$, so $yh\in H\cap\mathcal E(r_*+\delta)$ and $\psi(yh)=0$.
Left $C$-linearity gives $\psi(Lh)=0$.
\end{proof}

\subsection{Degrees supporting a nonzero value}\label{rank:support}
The degrees of positive primitives of $P$ belong to
\[
              \Sigma=\{2^a d_i\mid a\ge0,\ i=1,2\} .
\]
More generally, if a homogeneous polynomial of degree $u>4a$ has zero coproduct in
bidegrees with both entries greater than $a$, each monomial contains a binary power
$t_i^{2^s}$ of degree at least $u-a$. Indeed every partition of the binary powers in
its exponents gives a term with coefficient one, unique to that monomial. If all
powers have degree at most $a$, add them until just exceeding $a$ to get a forbidden
split. A larger power must have complement of degree at most $a$.

Apply this to $\psi$ on two subspaces. On $H\cap\mathcal E(Mc+b)$ every split has one
side of filtration less than $Mc$ since $M>b$, using a filtered basis adapted to $H$.
There $\psi$ vanishes in high degrees by the preceding pair. The high degrees
supporting a nonzero value thus lie in $\Sigma+[0,a]$ for fixed $a$. Successive gaps
in $\Sigma$ tend to infinity since the ratios to the preceding power of two range over
a finite set. Hence for each fixed $A'$ and large $N\in\Sigma$,
\begin{equation}\label{rank:gap}
 \psi\big((H\cap\mathcal E(Mc+b))_{N-j'}\big)=0
                    \qquad(1\le j'\le A').
\end{equation}

The same support and gap conclusions hold on $H\cap(Z_p+S_l)$ in the range of
\eqref{rank:indgoal}. Work modulo $I+E_0$. In splits with both degrees large extend
$\psi$ killing $Z_{p-1}$ on both sides and $F_l$ on the larger side, possible by
induction since this degree is at least $u/2$. In $\Delta \mathcal X_p$ one factor
lies in $W_e\cap X_{c-1,b}$ by splitting the first filtration and intersecting with
$W_e$ in both slots. At the first pair include its fixed $F$ bound in both extensions,
increasing $l$ if needed. The tensor of the extensions therefore kills the coproduct
in these bidegrees, giving $a$ independent of $l$.

Thus it suffices to prove \eqref{rank:indgoal} in degrees
\begin{equation}\label{rank:N}
             N\in\Sigma,\qquad N\ge\varepsilon n_l
\end{equation}
for each fixed $\varepsilon>0$ and all sufficiently large $N$. Indeed the intersection
has subcoalgebra image in $U$ by intersecting in $J/(I+E_0)$ as in
Lemma~\ref{rank:ideals}. A surviving monomial gives a nonzero coproduct component at
$N\in\Sigma$, $N\ge u-a$, allowing a unit complement. This contradicts the asserted
vanishing with $\varepsilon$ halved.

\section{The norm on the quotient in positive positions}\label{rank:order}
Fix pair $p$ in \S\ref{rank:induction} and assume \eqref{rank:indgoal} through $p-1$.
Let $P_N$ select terms of total degree $N$ with first degree greater than $N/2$. For
large $N\in\Sigma$ we will prove
\begin{equation}\label{rank:test}
 \beta_t(z)=(\lambda_0\otimes\lambda_0)P_N\big(\Delta_0(z)i(Vt)\big)
\end{equation}
for homogeneous $z\in \mathcal X_p$, $t\in H$ with $|t|\le B_0$ and $|z|+|t|=N$,
multiplying the two values. Applied to homology this recovers the primitive part
needed to exploit \eqref{rank:beta}. At each step we first prove \eqref{rank:test} for
all such $t$ and then deduce \eqref{rank:indgoal} for the current pair $p$. Since
$Z_p=\sum_{a\le p}\mathcal X_a$, this deduction also uses \eqref{rank:test} on each
$\mathcal X_a$ with $a<p$, as proved in the preceding steps.

Two obstacles arise. The norm loses diagonal tensors, and for $z$ outside $H$ it
includes a derivative term. To recover the test from the norm we show that only terms
using all $c$ units of letter filtration matter. In these terms each letter acts on
one tensor factor. Pairing the assignments of letters with their exchanges introduces
the norm. We then discard the derivative term using $z\in W_e$ and \eqref{rank:gap}.

The main preparation is to preserve vanishing below filtration $c$ through the
horizontal homotopies. On a finite sequence of quotients high homology multipliers
give arbitrarily high divisibility by the sum of two shifts. We choose a new
contraction of $\mathcal C^+$ losing only bounded divisibility, keeping the
contraction of $\mathcal C$ fixed.

\subsection{A finite sequence of quotients}\label{rank:sequence}
First note a consequence of Lemma~\ref{rank:lambda}. For $0\le a\le r_*$,
\begin{equation}\label{rank:suffix}
 \mathcal E(r_*-a) F_a^{R'}\subset V',\qquad
 \lambda(Lx F_a^{R'})=0\quad
 (x\in\mathcal E(r_*-a)\text{ of high degree}).
\end{equation}
Write $x$ in $K G_j^L G_l^{R'}$, $Mj+l\le r_*-a$, moving the final $K$ left. Move the
leading $R'$ coefficient of $F_a^{R'}=R'G_a^{R'}$ left through both factors
$G_j^L,G_l^{R'}$. Right adjoints preserve their individual bounds and never lower
degree. Thus the remaining product lies in $\mathcal E(r_*)$ and is killed by
\eqref{rank:van} if the original adjoint product was high. Otherwise the leading $K$
coefficient is high. Expand it over $P_0\cap K$ of finite index. The resulting high
coefficients have zero character by \eqref{rank:van} and pass any $L$ prefix by
invariance and \eqref{rank:scalar}.
Indeed for $z\in P_0$, $l\in L$, $y\in V'$,
\[
 \lambda(lzy)=\sum\chi\big(\ad(l_{(1)})z\big)\lambda(l_{(2)}y)
             =\chi(z)\lambda(ly),
\]
since $V'$ is a left $L$-module. This proves both assertions.

Use $t$ temporarily as a stage index and abbreviate $F_a^{L_t}$ by $F_a^t$. Use
integers $d_i'=c-1$ and $d_t'$ for $t<i$ sufficiently large, specified below in
descending order. For $0\le t\le i$ and $0\le a\le d_t'$ in lexicographic order put
\begin{align*}
 V_{t,a}&=F_a^t F_{d_{t-1}'}^{t-1}\cdots F_{d_0'}^0,&
 T_{t,a}&=F_{d_i'}^i\cdots F_{d_{t+1}'}^{t+1}F_{d_t'-a}^t .
\end{align*}
Use the ground field for an empty product. Extend scalars to $k'$, checking formulas
involving squares on inputs over $\F_2$ before linear extension. Require $D_*\ge
b+\sum_{t<i}d_t'$. Let $M_{t,a}$ be the image in each degree of
\[
           V_{t,a}\longrightarrow\prod_{u\in T_{t,a}} k',
                 \qquad x\longmapsto(\lambda(ux))_u .
\]
The $V_{t,a}$ form an increasing flag in $J$, as do the kernels
of these evaluation maps since $T_{t,a}$ decreases. The resulting
maps between the images $M_{t,a}$ need not be injective.
Left multiplication by $F_j^t$ acts from $(t,a)$ to $(t,a+j)$
when $a+j\le d_t'$.

Each $M_{t,a}$ is finite over $L_t$. Indeed
\[
 T_{t,a}V_{t,a}\subset
 L G_{c-1}^L G_{d_{i-1}'}^{R'}\cdots G_{d_1'}^{L_1}F_{d_0'}^0
 \subset L X_{c-1,D_*}\subset V' .
\]
Move each $L_s$ coefficient left across the preceding products of adjoints as in
\eqref{rank:suffix}. Write $V_{t,a}$ in this form starting at $t$. High suffixes after
the initial $L_t$ factor vanish in every test by \eqref{rank:van}, since collecting
the leading factors leaves these suffixes untouched. At $t=0$ keep the entire $F_a^0$
as suffix, including its final $K$. Thus $M_{0,a}$ is finite dimensional.

Take $P_1=C_{a'}(H)$ with $a'$ still larger than $a$ in Lemma~\ref{rank:lambda} and
above the threshold in \eqref{rank:van}. A homogeneous $z\in P_1\cap L_t$ acts on
$M_{t,a}$ by multiplication of the vector of test values by $\chi(z)$ and shifting its
degree by $|z|$. To see this write $u$ with the leading $L$ coefficient on the left.
Move $z$ left through the remaining $G$ factors by right adjoints. Any positive
component acting on one of them raises its degree by at least $a'$. Moving the leading
factors of $x$ left does not lower this degree, so \eqref{rank:van} kills the result.
For the remaining term use invariance of $\chi$ on $P_0$ and \eqref{rank:scalar} to
pass the initial $L$ coefficient.

If $\chi$ vanishes on $(P_1\cap L)_+$ all quotients are finite dimensional by finite
index. Otherwise let $t_*$ be the first stage with homogeneous $z\in(P_1\cap
L_{t_*})_+$, $\chi(z)\ne0$. To obtain a common shift of degree one put $q=|z|$ and
replace $J$ by
\[
                 \widetilde J_n=\bigoplus_{j=0}^{q-1}J_{n+j} .
\]
Enlarge the $V_{t,a}$ likewise and sum the test vectors over the copies. The new
images, still denoted $M_{t,a}$, remain finite over $L_t$ and finite dimensional
before $t_*$. From $t_*$ on, the shift $s$ repeats the test vector one degree higher,
represented by
\[
          (x_1,\ldots,x_{q-1},zx_0/\chi(z)).
\]
This is well defined by the scalar calculation. Forward maps and allowed
multiplications commute with $s$ by precomposition on tests. Homogeneous members of
$P_1\cap L_t$ act by their scalars times the corresponding powers of $s$. Thus these
images are finite over $k'[s]$ by finite index. In the entirely finite-dimensional
case keep the original space.

\subsection{Choice of horizontal contraction}
On tensor squares of the quotients with shifts, use the $\mathfrak a$-adic
order $\sup\{j\ge0:x\in\mathfrak a^j A\}$ of an element $x$ of a module $A$,
where
\[
        \mathfrak a=(s_1+s_2)\subset\mathcal D=k'[s_1+s_2,s_1s_2] ,
\]
with $s_1,s_2$ acting separately. These squares are finite over $\mathcal D$ since
both shifts satisfy a monic quadratic there. The differential $1+\mathrm{exchange}$ is
$\mathcal D$-linear.

\begin{lemma}\label{rank:horizontal}
Retain just the last level $a=d_0'$ at $t=0$. The complex $\mathcal C^+$ for the
enlarged $J$ admits a graded contraction to homology respecting each $V_{t,a}^{\otimes
2}$ and its kernel under projection to $M_{t,a}^{\otimes 2}$. On these tensor
quotients with shifts its maps lower order by at most a constant. On any fixed finite
range of $w$ in the two factors it can use ordinary orbit splittings preserving $w$,
provided $d_0'$ is sufficiently large.
\end{lemma}
\begin{proof}
Take ordinary orbit splittings in a homogeneous basis adapted to the two flags of
spaces and kernels. This gives natural graded linear sections on the quotient
sequence, lifting boundaries under the differential and representing homology by
cycles. We improve both on the sequence with shifts.

For a submodule $B$ of a finite graded $\mathcal D$-module $A$, intrinsic and induced
orders differ by a bounded amount. Indeed $\bigoplus_l(B\cap\mathfrak a^l A)X^l$ is a
submodule of the finite Rees module over $\mathcal D[\mathfrak a X]$. Read the
contributions of generators of bounded $X$-degree. Quotients have exactly the quotient
filtration, so any graded module map has a linear section on its image of bounded loss
by lifting a filtered basis.

We show that a surjection of finite sequences admitting a natural graded linear
section admits one of bounded loss. In the target $A_0\to\cdots\to A_m\to0$, at node
$u$ let $F$ be the preceding image and $K_v$ the kernel of the map to $v+1$, $u\le
v\le m$, with $K_{u-1}=0$. Lift a filtered basis of
\[
                 K_v/(K_{v-1}+F\cap K_v)
\]
in $K_v$ with bounded loss and propagate from $u$ through $v$. These vectors form
bases with bounded loss in reading coordinates relative to their original orders.
Indeed at node $j$ filter by images from $u\le j$. The successive quotient
$A_u/(F+K_{j-1})$ is filtered by the images of $K_v$, $v\ge j$, with exactly the
displayed successive quotients. These are module identifications. Descend through both
finite filtrations, subtracting lifts, losing bounded order by the submodule estimate
at each step. Now lift each starting vector in the source kernel of the map to $v+1$.
The original natural section guarantees existence, and the kernel map admits bounded
lifts by the same estimate. Propagation gives the desired section.

Apply this to both sections, for the bottom and the repeating differential. Retain the
originals in bounded degrees covering the earlier finite quotients, with bounded loss of order
since the modules are bounded below. In the adapted basis,
each orbit has nonzero image in the tensor quotients on an
interval of indices, possibly empty. Lift the difference on a
boundary or homology basis element at its first index, using
only orbits with nonzero image there, into cycles or boundaries
respectively. Components surviving past its last index vanish
by naturality. This lift therefore works throughout and
preserves spaces and kernels. Leave orbits with zero image in
every quotient unchanged. Splitting into boundaries, homology representatives
and lifts of outgoing boundaries gives the contraction, including projections of
bounded loss by the submodule estimate.

For the last assertion precede the space flag starting at $V_{0,d_0'}$ by the required
$w$ steps on the copies. They fit by Lemma~\ref{tr:iterate}. In high degrees their
tensor squares project to zero already at $M_{0,d_0'}^{\otimes2}$, so all their basis orbits
have zero image in every quotient. In bounded degrees we retained the original splittings.
\end{proof}

\subsection{Estimates for the action}\label{rank:estimates}
Use Lemma~\ref{rank:horizontal}. Extend the first action to shifted copies by letting
multipliers act on each copy and permuting labels with factors. This is the transfer
on a sum of shifted free modules by right linearity before interchange. Keep the
resolution comparison in the original copy. The homology formulas extend linearly from
$k$, with the diagonal summand interpreted as the Frobenius twist since $y$ gives
$y\otimes y$ modulo norms. They hold also for bases mixing copies.

On finite levels, order tending to infinity means eventual zero after projection. On
levels with shifts let $\Lambda$ multiply the two $\lambda$ values summed over copies.
It kills positive orders since the test $u=1$ evaluates both shifts at one. We use the
same functional on finite levels.

\emph{Homology factors.} At position $r=1$, $h\in L_t$ acts by $\Delta h$, preserving order before coinvariants. The order gained tends to infinity with $|h|$ uniformly at each level $(t,a)$. Indeed for homogeneous positive $z\in P_1\cap L_t$ over $\F_2$ the action is
\[
      \sum_{(z)}\chi(z_{(1)})\chi(z_{(2)})
           s_1^{|z_{(1)}|} s_2^{|z_{(2)}|}.
\]
At $s_1=s_2=s$ exchanged terms cancel, leaving $\chi(Vz)^2s^{|z|}=0$. In fact $Vz\in
C_{a'}(K)\subset P_1\cap K$ by \eqref{rank:Vb} and functoriality, so \eqref{rank:van}
applies in degree at least $a'$ if $Vz\ne0$. Substitution has kernel $\mathfrak a$ in
$\mathcal D$ since $s_1s_2\mapsto s^2$. Thus we gain one power, also for every high
$h$ by finite index.

For unbounded gain expand $L_t$ in a finite $Y$-filtered left $(P_1\cap L_t)$-basis. A
high member of $L_t\cap Y_g$ has only high coefficients in $Y_g$, hence acts by zero
by \eqref{rank:van}. Its coproduct acts by zero too since each term has such a high
factor. Thus the image is generated in bounded degrees. If these degrees are at most
$D$ and degree $A$ suffices to gain one power, cut each word as soon as the current
block reaches degree $A$. Each complete block has degree at most $A+D$, so a word of
degree $n'$ gains at least $\lfloor n'/(A+D)\rfloor$ powers. This absorbs any fixed
loss of order.

In positions $r>1$ the ideal $\mathfrak a$ annihilates homology, since applying
$s_1+s_2$ to a diagonal tensor gives a norm. With bounded drop $l$ the multiplier is
$\theta_l(h)\in L_t$, natural on quotients, taking the diagonal class also when the
output is in position $1$. It vanishes there for high $h$ by the preceding basis
argument with $w$ replacing $Y$, since $\theta_l(h)\in F_{l/2}$.

\emph{Letters.} For a letter $v$ acting from position $r$ to $r'$ expand the horizontal transfer formula. For each multiplication count the larger of the two $\nu$ filtrations on its factors in ordinary words, and sum these bounds over the multiplications. This sum is at most
\begin{equation}\label{rank:charge}
                \nu(v)+2(r-r') .
\end{equation}
Indeed the total internal shift on multipliers is $|v|+r-r'$. Each multiplication in
the expansion has positive shift $a$ and consumes at most $2a-1$. Two multiplications,
two positive factors in one multiplication or a word with at least two letters in the
only positive factor save at least one from \eqref{rank:charge}. At a direct first
action with shift greater than $|v|$ a single letter is excluded by compatibility with
$D_{|v|}$ in \S\ref{tr:core}. Smaller shifts are impossible in the direct action. Thus
starting at position $r=1$ we can retain the full bound only on the two single-factor
multiplications that preserve this position. We group these, including their
decomposable terms, as multiplication by
\[
               \phi(v)\otimes1+1\otimes\phi(v),
 \qquad \phi=(1\otimes\epsilon)\Delta_0 .
\]
The two projections agree by the compatible contractions of \S\ref{tr:core}, and
$\phi$ is the identity on $H$.

Lemma~\ref{rank:horizontal} requires both factors at the same
level through the last horizontal map. At each multiplication
advance by the larger of the two bounds, using forward inclusion
on the other factor for the difference. These maps commute with
the shifts, so their tensor product preserves order. Permutations
also preserve order, and horizontal maps lower it by at most a constant.
After the last horizontal map the factors may advance separately.
Indeed even a tensor of maps with different target levels
intertwines $s_1+s_2$, and the two final tests each evaluate
their shift at one. For a bounded number of letters and bounded initial positions the
losses and positions stay bounded, since homology never raises position and each
letter uses a finite recursion. Combine adjacent homology actions.

Along a path through a word in $F_a^t$ from position $R$ to
position $r'\ge1$, let $j$ be the sum of the position drops on
homology factors. The drops on letters then sum to $R-r'-j$.
By \eqref{rank:charge} the sum of the level increases is at most
\[
                    a+2(R-r')-2j\le a+2(R-1).
\]
Since all level increases are nonnegative, the last bound also
suffices at every intermediate step. For $R=1$, equality with
$a$ requires equality on each letter and no drop on homology
factors. Thus only single-factor terms from position $1$ to
itself can give equality.

\subsection{The suspended input}\label{rank:suspended}
For $h\in L_t$ the terms of $\omega(h)sy$ have bounded position and projected orders
tending to infinity with $|h|+|y|$. At position $r=1$ we use $V_{t,0}$, and at
positions $r>1$ the stronger bound $V_{t-1,a}$ for fixed $a$. Whenever the stage is
zero use $V_{0,d_0'}$ instead. Here $s$ on inputs denotes suspension.

At stage zero there is only one retained level. Perform the
entire stage on representatives and project only at the end.
This convention applies also to the derivative calculation
when $i=1$. The initial $\omega$ on $K$ or on a letter has
bounded position and $w$, uniformly in $y$, by \eqref{tr:omega}.
Here we only need \eqref{tr:omega} on fixed steps $w(z)\le A$.
Its proof uses the original orbit splittings on a fixed range
of $w$ for such inputs. Indeed in passing from $B_i$ to $B_{i-1}$
in Section~\ref{tr:bounds}, a weight $t/2\le A$ requires the bound
$(t+b_i)/2$ at the preceding stage. There are finitely many stages,
and factors of weight zero belong to $H$ and do not increase
$w_{\rm tot}+r$ on $Z$. Thus this range can be prescribed before
choosing the shifted copies and estimating the loss of divisibility.
At position one a $K$ block uses $\Delta K\subset K^{\otimes2}$.
In positions $r>1$ a bounded drop $l$ increases $w$ by at most $l/2$,
also for a block from $L_1$. Each of the boundedly many
letter operations requires only a fixed enlargement of the
$w$ range by its finite recursion. Include these ranges in
Lemma~\ref{rank:horizontal}, using Lemma~\ref{tr:iterate} to
pass from fixed $w$ to bounded degree outside $K$.
The final projection is therefore defined and vanishes
in high total degree by finite dimensionality. At later
stages all levels are retained, including any finite-dimensional ones.

For the induction expand $h$ in generators over $L_{t-1}$ in a fixed $F_{g_t}^{t-1}$
by Proposition~\ref{alg:presentation}. Use
\begin{equation}\label{rank:insertion}
 \omega(xx')sy=\tau(x)\omega(x')sy+\omega(x)s(x'y)
\end{equation}
to insert $\omega$ at one generator and absorb the suffix into $y$. Expand that
generator into letters and $L_{t-1}$ blocks. At the insertion use induction or the
letter bound. Apply the rest of the generator at stage $t-1$ by \eqref{rank:charge}
with extra allowance for bounded initial position. A block of sufficiently large degree gives arbitrarily high
order or zero projection by \S\ref{rank:estimates}.

One whole $L_t$ prefix remains. At position $r=1$ pass to $(t,0)$ and apply it without
increasing level. For inputs in positions $r>1$ it uses only $\theta_l$ with bounded
$l$. These have bounded $w$, so act at the preceding stage. A high such multiplier
vanishes there, since it has bounded degree outside $K$ and thus a high $K$ factor
killed by the filtered basis argument. At stage zero these operations preserve a fixed
$w$ bound and we project at the end. At least one of the insertion with suffix, the
bounded number of intervening blocks and the whole prefix has large degree as the
total grows. This proves the assertion.

The same expansion applies to $y'\in F_b^{i-1}$ at stage $i-1$, including $Y_b$. Allow
one $L_i$ prefix as above. Before first reaching position $1$, a bounded number of
further letters and $L_i$ blocks can still act at stage $i-1$, including the operation
reaching position $1$. Indeed for inputs in positions $r>1$ the blocks use bounded $w$
multipliers.

Two comparisons are needed. The letter entry $B(v)$ of \eqref{tr:norm} has bounded
total $w$ on suspended inputs. On inputs from $Z$ of bounded position it lowers order
by at most a constant and increases the level by at most a fixed amount at stage
$i-1$. Indeed the recursion uses only boundedly many first actions and horizontal
maps, including the norm from position $1$ to position $0$. There is no return to the
resolution, the homotopy vanishes at position $0$ and shifts are bounded by initial
position plus a letter constant. Thus \S\ref{rank:estimates} applies on the actual
tensors in position $0$.

Return to $t\in H$ as the terminal argument. For $z\in W_e$, changing the contraction
of $\mathcal C^+$ changes $\omega(z)st$ by bounded $w$ including position. Apply
\eqref{tr:cone-bound} to the inclusion of the original cone $\mathcal U$ in the
enlarged one, identity on the resolution. On homology this is inclusion on $Z$ and
identity on the suspended summand by the representatives. The differential entry
preserves the bounds, and \eqref{tr:omega} on fixed steps suffices for the two outside
actions on $F_e$. Thus only the prescribed fixed range of ordinary orbit splittings is
needed here too.

\emph{Choice of bounds.} Set $d_i'=c-1$. First bound the
positions by the letter recursions and the generator expansions.
At stage $i-1$ allow $a+2(R-1)$ for a block of letter weight $a$
starting at position $R\ge1$ up to and including the first step
reaching position $1$. Include the bounds for the $\theta_l$
multipliers above position $1$, the generator expansions at stage
$i$, the comparison $B(v)$ down to position $0$ and a further $b$
for $F_b^{i-1}$ multipliers. Choose the $d_t'$ in descending
order, adding the generator bounds at each stage. Enlarge $d_0'$
for the fixed $w$ ranges of letters, inputs and comparisons.
Take $D_*\ge\max\{g+2B_0,b+\sum_{t<i}d_t'\}$ large enough also
for the conversions from these $w$ steps. For \S\ref{rank:error}
include $b$ plus the bound for all lower filtrations following
the projected multiplier.

These choices precede the choice of $M>D_*+\delta$, the copies
and the contractions of Lemma~\ref{rank:horizontal}. Once these
are fixed, the bounded number of horizontal maps in each term
gives a bound on the total loss of $\mathfrak a$-adic order.
A gain exceeding this loss suffices since $\Lambda$ kills
positive order. The degree threshold for this gain may depend
on the copies and contractions.

\subsection{Taking the norm}\label{rank:norm}
In $\beta_t(z)$ for $z\in \mathcal X_p$ first replace $\lambda_0$ by $\lambda$, then
use the new contraction. Indeed \eqref{tr:right} reduces to input $\Phi(t)1$ on $s1$,
giving factors in $W_e$ up to bounded errors by \eqref{tr:bottom}. The second change
uses the comparison above. In either case one factor of any bounded error has high
degree, hence is killed by $\lambda_0$ on the original copy and by $\lambda$ on every
copy by \eqref{rank:van}. The copy shifts only increase the sum of unshifted degrees.

For $Dy=\sum f\otimes sv\otimes r$ rewrite \eqref{tr:norm} as
\begin{align}
 U_t(y)&=\mathcal N\omega(y)st+i(V\operatorname{pr}(yt))\nonumber\\
       &=\Delta_0(y)i(Vt)+\sum_{Dy}\Delta_0(f) B(v)\mathcal R(r)st ,
                              \label{rank:U}
\end{align}
with the suspended comparison in the unshifted copy. Since $Dh=0$ for $h\in H$, $U_t(hy)=\Delta h\,U_t(y)$.

Expand $z=\sum g y$ with $g\in G_c^L$, $y\in Y_b$. Expand each product of adjoints
defining $g$, obtaining words
\[
                  h_0 v_1 h_1\cdots v_m h_m y ,
 \qquad h_j\in L,\quad\sum_j\nu(v_j)\le c .
\]
Keep $\omega(h_m y)st$ together in \eqref{rank:insertion}. Any earlier insertion
leaves a prefix of letter filtration at most $c-1$, giving zero test. Indeed either
the insertion with suffix is high or a remaining $L$ block is high. This gives
unbounded order with only bounded losses, using stage $i-1$ until position $1$ is
first reached and then at most $c-1$ level increases. Positive order is killed by
$\Lambda$.

For $\omega(h_m y)st=\tau(h_m)\omega(y)st+\omega(h_m)s(yt)$ the same proof applies if
the prefix has weight less than $c$. Otherwise $m>0$. If we start in position $r>1$,
we use at least the letter $v_m$ before or upon reaching position $1$, again leaving
at most $c-1$. From position $1$ only the single-factor terms can retain full weight
by \eqref{rank:charge}. Denoting their sum on $v$ by $L_v$, it remains to test
\begin{equation}\label{rank:remain}
 \Delta h_0 L_{v_1}\Delta h_1\cdots \Delta h_{m-1} L_{v_m}
                [\omega(h_m y)st]_1 .
\end{equation}

Assign each letter to one of the two factors. Exchange $T$
acts freely on assignments since $m>0$. If $D_\alpha$ denotes
the operator for an assignment with $v_m$ in the first factor,
the other in its orbit gives $TD_\alpha T$ since the intervening
diagonals commute with $T$. On a representative $u$ the two
tests therefore sum to $\Lambda D_\alpha(1+T)u$, independently
of the representative. By \eqref{rank:U} the input now is
\[
                i(V\operatorname{pr}(h_m yt))+\Delta h_m U_t(y).
\]
The first term gives zero. After $v_m$ both factors are in a fixed $w$ range, and the
remaining letters have total weight at most $c-1$. If $h_m y$ is high the projection already
vanishes there. Otherwise one of the remaining homology blocks is high and gives
unbounded order within the remaining allowance $c-1$.

For the second term sum back over the adjoints. Conjugating the assigned words by a
diagonal acts by adjoints on the two words separately, by cocommutativity and the
antipode identity. An empty word uses the counit. If both factors receive letters,
each multiplier lies in $G_{c-1}^L$. As $|y|$ tends to infinity,
the order of the entire tensor $U_t(y)$ at the preceding stage
tends to infinity by the first line of \eqref{rank:U}. Indeed
the norm commutes with $s_1+s_2$, and the diagonal term lies in
$K^{\otimes2}$ and projects to zero in high degrees already at
$M_{0,d_0'}^{\otimes2}$. In the finite-dimensional case the
projection itself is eventually zero. Both multipliers fit at
stage $i$, so the test vanishes. For bounded $y$ some multiplier is high, followed by a fixed
$F^{i-1}$ step, so \eqref{rank:suffix} applies. The same reasoning gives zero for
lower total weights, which we can therefore include in the remaining assignment of all
letters to the first factor. We obtain
\begin{equation}\label{rank:single}
                   \beta_t(z)=\sum \Lambda\big((\phi(g)\otimes1)U_t(y)\big).
\end{equation}

\subsection{The derivative term}\label{rank:error}
We prove that $U_t(y)$ can be replaced in \eqref{rank:single} by $\Delta_0(y)i(Vt)$.
We need a homogeneous right $R'$-linear projection
\[
 \pi':J\longrightarrow F_{c-1}^L F_b^{R'}
 \quad\text{preserving }\mathcal E .
\]
To construct it, use the second filtration
\[
 \mathcal D_a'=\sum_{(u-c+1)_++(v-b)_+\le a} F_u^L F_v^{R'}
\]
where $x_+=\max(x,0)$. This is filtered for the total diagonal since the sum of the
excesses after a split cannot exceed the original excess. It is stable under right
$R'$ multiplication and $\mathcal D_0'$ contains $R'$. Thus \eqref{rank:intersection}
holds with $P=R'$, using also \eqref{rank:Emult}. Take the common filtered right basis
of \S\ref{rank:filters}, retaining just its members in $\mathcal D_0'$.

Before applying $B(v)\mathcal R(r)st$ consider the sum
\begin{equation}\label{rank:sum}
       \sum_{g,y}\sum_{Dy}(\phi(g)\otimes1)\Delta_0(f)\otimes sv\otimes r .
\end{equation}
We claim that the first factor of the \emph{sum} lies in
$F_{c-1}^L F_b^{R'}$. An individual term may still have
first filtration $c$. Replacing $\phi(g)\otimes1$ by $\Delta_0(g)$ changes the sum
only by terms of the asserted bound. Indeed after collecting the adjoints, the only
term retaining all the letter filtration on the first factor assigns every letter
there, with the other factor a unit by the adjoint formula. After replacement use
\[
                    \sum g\,Dy=Dz+\sum(Dg)y .
\]
In $Dz$ the first coefficient has $w\le e$, included in $F_b^{R'}$. In $Dg$
differentiating one letter replaces it by the cut of its differential, strictly
lowering the first filtration. Homology factors have zero derivative. This proves the
assertion, so $\pi'$ can be inserted in the first factor of \eqref{rank:sum}.

Now use the word expressions for $y$. In each cut within an $R'$ adjoint the
coefficient $f$ is a product of preceding whole adjoints, an $R'$ factor and an
ordinary prefix, including the prefix of the cut differential. Move that $R'$ factor
to the right of the prefix by left adjoints. Thus $f$ is a sum of products $f' r_0$
with $f'\in G_b^{R'}$, $r_0\in R'$, and $r\in F_b^{R'}$. By right linearity take the
final $\Delta r_0$ outside the projection, on the right. Before that diagonal the
projected first multiplier $x$ belongs to
\begin{equation}\label{rank:small}
          F_{c-1}^L F_b^{R'}\cap\mathcal E(Mc+b),
\end{equation}
and the other multiplier belongs to $G_b^{R'}$. This uses preservation of $\mathcal E$
and the filtered diagonal on products of adjoints.

For $i=1$, as in \S\ref{rank:suspended}, we perform all operations at stage zero
on representatives before projecting.
If $r$ is high, $\omega(r)st$ has unbounded order at the preceding stage since $r\in
F_b^{R'}$. This persists through $B(v)$, and the direct term on $s(rt)$ has bounded
$w$ and hence zero projection. If $r_0$ is high the same gain follows from $\Delta
r_0$ at that stage. The remaining multipliers fit by \eqref{rank:small}, first using
the further $b$ at stage $i-1$, then $c-1$ at $i$. There are no further horizontal
maps, so we can use the separate bounds on the two factors. This eliminates high $r$
and $r_0$ after the test. A high second multiplier in $G_b^{R'}$ is killed by
\eqref{rank:suffix}. Thus in remaining terms
\[
                       1\le N-|x|\le A'
\]
for some fixed $A'$, since the middle degree $|v|+1$ is positive. The copy shifts
occur only in the later operations.

Expand $x$ in an $\mathcal E$-filtered left $L$-basis. Every term $hu$ satisfies
\[
            h\in L\cap\mathcal E(Mc+b),\qquad
            u\in\mathcal E(M(c-1)+b).
\]
The coefficient bound follows by filtered freeness from \eqref{rank:small}. For the
basis bound use the first space there, moving the leading $L,R'$ coefficients left
before expanding the remaining adjoint products. The subsequent factors lie in
$F_a^{R'}$ for $a=\sum_{t<i}d_t'$, since they act at stages below $i$. As $b+a\le
D_*$, \eqref{rank:suffix} kills high $u$ and places the product in $V'$. For bounded
$u$ expand $h$ on a finite $\mathcal E$-filtered left $P_0$-basis of $L$. Its
coefficients belong to $L\cap\mathcal E(Mc+b)$ at bounded positive distances below
$N$. Their characters vanish by \eqref{rank:gap}, increasing $A'$ by a fixed amount.
Now \eqref{rank:scalar} on $V'$ kills these terms too.

We now have \eqref{rank:single} with $\Delta_0(y)i(Vt)$ in place of $U_t(y)$. Its
second factors belong to $Y_b$ in an adapted basis and high ones are killed by
\eqref{rank:van}. Hence we can insert $P_N$. Replacing $\phi(g)\otimes1$ by
$\Delta_0(g)$ adds only terms of first filtration at most $c-1$ followed by $Y_b$,
killed in the selected high first degree. The sum is now $P_N(\Delta_0(z)i(Vt))$. Its
factors belong to $W_e$ by the one-factor derivative estimate and $Vt\in K$. Replacing
$\lambda$ by $\lambda_0$ proves \eqref{rank:test}.

\subsection{Completion of the induction}
Return to the original contraction of $\mathcal C^+$, which respects $w$ on all steps.
We extend \eqref{rank:test} to $W_e\cap S_l$ in the range \eqref{rank:N}. By the
derivation rule $E_0\subset W_e$. On $E_0$ the left side vanishes by \eqref{tr:right}
and $T_{1,t}(E_0)=0$ in Lemma~\ref{rank:power}. On the right $\Delta_0$ gives an $E_0$
factor by \eqref{tr:slot} and the coproduct of $R$, preserved by $Vt\in K$.

On $W_e\cap F_l$ both sides have total filtration at most $l+A_0$ before testing. As
in Lemma~\ref{rank:power}, only tensors with a unit survive since $N/2\ge n_{l-1}$ for
$l>d$ and large $N$ by \eqref{rank:cut} and \eqref{rank:N}. Their coinvariant
coefficient is read by taking the norm and selecting second factor $1$. In
\eqref{tr:norm} the diagonal term does not contribute and derivative terms have
bounded filtration by $W_e$, proving \eqref{rank:test}.

Take $h\in H\cap(Z_p+S_l)$ of degree \eqref{rank:N}. In $U$ the unit coefficient of
$h$ in our left $C'$-basis has the form
\begin{equation}\label{rank:unit}
                c'=h+\sum h't,\qquad 0<|t|\le B_0 ,
\end{equation}
where each $h'$ lifts into this same intersection. Indeed the first coordinates of
$(1\otimes q)\Delta h$ are in its image subcoalgebra. To solve for the coefficients
compare in decreasing second basis degree. Each step has identity diagonal, and the
successive right factors have total degree the difference of the two basis degrees, at
most $B_0$. This proves the formula, choosing lifts in $H$.

By \S\ref{rank:support} all degrees a fixed positive distance below $N$ have zero
$\psi$ on the intersection for large $N\in\Sigma$. Consequently $\psi(h)$ is
primitive, since the coproduct was already shown there to vanish after applying $\psi$
to both factors when both degrees are large. Also $\Theta(h')=0$, as the second factor
surviving $q$ has degree at most $B_0$. Apply \eqref{rank:test} on the summands of
$h,h'$ using respectively the terminals $1,t$. The earlier pairs have the formula from
their own steps, and the remaining $F_l$ summands are in $W_e$ by subtraction. On
$h,h'$ the resulting diagonals are the actual coproducts. Thus the selected primitive
term gives $\beta_1(h)=\psi(h)$, and \eqref{rank:rightslots} on the two factors of
$i(Vt)$ gives $\beta_t(h')=0$.

It remains in \eqref{rank:insertion} for $\beta_1(h't)$ to test $\tau(h')\omega(t)s1$.
The free orbit term in position $1$ has representatives in $H^{\otimes 2}$ from
$\sigma(\Delta t)$ in \eqref{tr:free}, and is killed by \eqref{rank:rightslots}. On
diagonal terms the multipliers $Vh'$ in position $1$ and $\theta_{a-1}(h')$ from
position $a>1$ are high with bounded $w$, since $t$ is bounded. Their products with
the bounded input coordinates are killed by $\lambda_0$. Therefore $\beta_1(h't)=0$.
Lift $c'$ to $C$ and apply \eqref{rank:beta} to it and the discrepancy in $I$ in
\eqref{rank:unit}. This gives $\psi(h)=0$, proving \eqref{rank:N} and hence
\eqref{rank:indgoal} at the current pair.

\begin{proof}[Proof of Theorem~\ref{rank:estimate}]
At the last pair $L=H$. For high $h$ in the subspace of Theorem~\ref{alg:detect}, the
filtered coproduct gives $\Theta(yh)=0$ for every basis prefix $y$ as in
Lemma~\ref{rank:lambda}, since the final weight bound includes $2B_0$ for this prefix.
By the criterion following \eqref{rank:theta}, $h$ acts by zero on $M_\chi$. The
action therefore factors through the quotient of Theorem~\ref{alg:detect}, so the
images of the homogeneous components of $H$ have uniformly bounded dimension over $k$.
However, in degree $d_1d_2r$ the monomials at the start of Section~\ref{rank:chars}
give $r+1$ independent vectors on evaluation at the unit, a contradiction.
\end{proof}

\section{The homology of the universal cover}\label{rank:after}
We now apply the rank estimate. We are in the situation of Corollary~\ref{cor:reduction}.

\begin{theorem}\label{rank:conclusion}
Let $M$ be a closed connected non-aspherical Riemannian manifold with infinite
fundamental group. If $M$ has only finitely many closed geodesic images, its universal
cover $\widetilde M$ has the $\F_2$-homology of a sphere of odd dimension $d\ge3$.
\end{theorem}

Pass to the finite cover in Corollary~\ref{cor:reduction} and keep the notation $M$.
Its universal cover is still $\widetilde M$, and the finiteness hypothesis persists since each
periodic geodesic downstairs has only finitely many lifts up to iteration. The
positive homology of $\widetilde M$ over $k$ is nonzero since $\chi(\widetilde M)=0$. In particular $H$ is
infinite dimensional. Otherwise in the homology spectral sequence of the based path
fibration the term at the last nonzero base and fiber degrees would have neither
incoming nor outgoing differentials, contradicting contractibility of the total space.
Let $j$ again be the last index for which $K_j$ is infinite dimensional.

\subsection{Two central classes}
We first observe that $H$ cannot contain two homogeneous central elements of positive
degree algebraically independent over $k$. Indeed consider $\operatorname{ev}_0\colon\La_{[1]}M\to M$.
Choosing a lift $\widetilde x$ of $x\in M$ identifies the fiber over $x$
with $\Omega_{\widetilde x}\widetilde M$. The local system of its homology is constant since deck transformations are
homotopic to the identity and paths of basepoints in $\widetilde M$ with prescribed endpoints are
unique up to homotopy. By \cite[Theorems~4.1 and 4.6]{charMeier} the shifted homology
spectral sequence is multiplicative, with
\[
 E^2_{-s,t}=H^s(M;k)\otimes H_t,\qquad
 0\le s\le n,\qquad
 E^2\ \Longrightarrow\ H_{n-s+t}(\La_{[1]}M;k) .
\]
Here $H_t$ denotes the degree $t$ part of $H$. The assertion on this component follows
by restricting the external product and the Gysin map over the base diagonal to the
open and closed subbundle of contractible loops, and then concatenating two
contractible based loops. Poincar\'e duality over $k$ gives the displayed indexing
with the cup product and the Pontryagin product on the second page.

Each central element in column zero has square a cycle since every differential is a
derivation. The square remains central on the next page and there are no incoming
differentials to column zero. Hence the $2^{n-1}$st powers of the two elements
generate a polynomial algebra in $E^\infty_{0,*}$. For these two algebraically independent powers of
degrees $a,b$ the monomials with exponents $b l,a(r-l)$, $0\le l\le
r$, give $r+1$ independent vectors of degree $abr$. Since the filtration is finite,
$\dim_k H_{n+abr}(\La_{[1]}M;k)\ge r+1$, contradicting the uniform bound in
Proposition~\ref{prop:local}.

\subsection{The last infinite image}
Assume $j>0$. Use Theorem~\ref{rank:estimate} with $B=C_b(H)\subset C$, as in
Lemma~\ref{rank:C}. The image $V^j C$ contains $C_b(K_j)$ by \eqref{rank:Vb}, so it is
infinite dimensional by finite index. As $V^j I=0$, the image $C'$ maps onto $V^j C$.
A connected graded algebra with at most one indecomposable is generated by one
homogeneous element, by degree induction. In the infinite-dimensional case no nonzero
polynomial relation is possible. Its generator is primitive by minimal positive
degree. Thus $C'\to V^j C$ is an isomorphism after rescaling degrees, and
\begin{equation}\label{rank:kernel}
             C\cap\ker V^j=C\cap I .
\end{equation}
Fix one such choice and let $x$ be the primitive generator of $V^j C$. Then $K_j$ is
finite over $k[x]$. We can make new choices in \eqref{rank:kernel} without changing
this $x$.

We isolate the consequence of the transfer that we need. It
turns the estimate on indecomposables into control of commutators.

\begin{lemma}\label{rank:adjoints}
Suppose $j>0$, $i\ge0$, and $L'$ is a graded ideal in $J$ such that
the image of $K_{i+1}$ in $J/L'$ is finite dimensional.
For each homogeneous primitive $z$ of $H$ and all homogeneous
$a\in K_i$ of sufficiently large degree,
\begin{equation}\label{rank:ad}
                    \ad(a)z\in H\cap L' .
\end{equation}
\end{lemma}
\begin{proof}
Put $S=\sum_t\operatorname{Sq}^t_*$ on the ungraded direct sum
$H$. This is a Hopf algebra automorphism by Cartan and naturality,
since $S-1$ strictly lowers degree. Take a homogeneous lift
$V^ih=a$ with $|h|=2^i|a|$. By instability and the top square
formula $a$ is the component of least degree in $S^ih$ for
$a\ne0$. Hence $\ad(a)z$ is the component of degree
$r=|a|+|z|$ in
\[
                  S^i\bigl(\ad(h)S^{-i}z\bigr)=\ad(S^i h)z .
\]

Use a new choice in \eqref{rank:kernel}, imposing
Lemma~\ref{rank:excess} for $i,L'$ and $p_0=2^i|z|$.
By cocommutativity each homogeneous component $p$ of
$\ad(h)S^{-i}z$ is primitive. Its degree is $|h|+e$ with
$0\le e\le |z|$. For $|h|\ge b$ it belongs to
$C_b(H)\subset C$ by primitivity, and $V^jp=0$ since $j>0$.
Thus $p\in I$. Each sequence of squares contributing to
$(S^i p)_r$ is an entry of the successive representations
of \S\ref{tr:core} applied to the initial unit in $J/L'$.
The successive positions record the separate indices, and
the excess is
\[
                  2^ir-|p|=2^i|z|-e\le p_0 .
\]
For $i=0$ the entry is just multiplication by $p$.
All the entries vanish by Lemma~\ref{rank:excess}, proving
\eqref{rank:ad}.
\end{proof}

\subsection{Central powers}
Write $D_v$ for commutation with $v$ in an algebra. If $D_v$ on $H$ is a coderivation
and is locally nilpotent on primitives, it is locally nilpotent on $H$. Indeed induct
on the degree of the argument. Its reduced coproduct involves only smaller positive
degrees, so a high iterate of $D_v\otimes1+1\otimes D_v$ kills it. The corresponding
iterate on the argument is primitive and further iteration kills it.

\begin{lemma}\label{rank:powercentral}
If $D_v$ for a homogeneous $v\in H$ is locally nilpotent on $H$, some $v^{2^s}$ is central in $H$.
\end{lemma}
\begin{proof}
Choose a cycle $U$ for $v$ in $A$. Process the finitely many letters in increasing
degree. With $W=U^{2^r}$ maintain a derivation $K'$ on $A$ of degree $|W|+1$ such that
$\partial K'=D_W$ on the algebra of earlier letters, where $\partial K'=dK'+K'd$.
Start with $r=0$ and $K'=0$. On the next letter $t$ the defect $f=(\partial
K'+D_W)(t)$ is a cycle, since $dt$ uses only earlier letters.

To square $W$, define $B'$ by applying $K'$ to two distinct letters of a word in all pairs of positions, so
\[
 B'(ab)=B'(a)b+a B'(b)+K'(a)K'(b).
\]
On the earlier algebra $D_W K'+\partial B'$ is a derivation because the two cross
terms from its first summand are repeated by the second. Give a new derivation $K''$
these values on letters. Thus $K''=D_W K'+\partial B'$ on earlier words and on $t$.
Consequently there
\[
               \partial K''+D_{W^2}=D_W(\partial K'+D_W)
\]
by $D_W^2=D_{W^2}$ and $\partial^2=0$. The new defect is $D_W f$. After $q$ such steps
its homology class is obtained by applying the $2^r(2^q-1)$st iterate of $D_v$ to
$[f]$. Eventually it is a boundary. Correct the value of the current derivation on $t$
by a filling of that boundary and proceed. At the end commutation with the final $W$
is null homotopic on $A$, proving the lemma.
\end{proof}

Take $i=j$, $L'=0$ in \eqref{rank:ad}, with $a=x^r$. As $x$ is primitive, $\ad(x)=D_x$
is a coderivation. Thus $D_x$ is locally nilpotent on primitives and then on $H$. By
Lemma~\ref{rank:powercentral} choose a central power $u=x^{2^s}$. It is primitive and
regular since $H$ is free over the polynomial Hopf subalgebra $k[u]$. We claim
\begin{equation}\label{rank:contract}
                     H\cap JuJ=Hu .
\end{equation}
Choose a cycle $U$ for $u$ and adjoin to $A$ a free letter $t$ of degree $|u|+1$ with
$dt=U$, obtaining $A'$. Its characteristic algebra contains the original letters with
$u$ set to zero. Every element on the left of \eqref{rank:contract} dies there, hence
in $H(A')$ by \cite[Theorem~1.1]{rankDR}, since ordinary degree again supplies a
strictly decreasing action filtration.

Consider the cone of right multiplication by $U$ from the appropriately shifted free
left $A$-module to $A$. Its homology as a left $H$-module is $H/Hu$ by regularity.
Left multiplication by $U$ acts by zero there by centrality, and so is null homotopic
as a map of complexes over the field. Sending $t$ to that homotopy extends the action
to $A'$. Thus the action of $H$ on $H/Hu$ factors through $H(A')$. Evaluation on the
unit class gives \eqref{rank:contract}. Furthermore every primitive in $Hu$ belongs to
$k[u]$. Apply the coproduct and reduce the first factor modulo $Hu$. A primitive $p\in
Hu$ gives $1\otimes p$, whereas any positive basis degree in its expansion on a right
$k[u]$-basis beginning with $1$ would give nonzero coefficients in the greatest such
degree in the first factor.

\subsection{Excluding a positive last index}
We now use $u\in K_j$ to obtain a second central element.
The key is that $u$ is primitive and belongs to $V K_{j-1}$.
Consequently we can choose its preimage $y$ under $V$ with
\begin{equation}\label{rank:liftcentral}
             \Delta y=1\otimes y+y\otimes1+u\otimes u .
\end{equation}
Here is a way to make this choice without adjusting the coproduct
of an arbitrary lift. Put $P=(K_{j-1})^\#$ and give $t$ degree
$|u|$. A primitive $u$ defines the algebra map
$P\to k[t]/(t^2)$ given by $f\mapsto\eps(f)+u(f)t$.
Lift it to
\[
                   P\longrightarrow k[t]/(t^3)
\]
by sending each homogeneous generator $g$ in the Borel presentation
\cite[Theorem~7.11]{rankMM} to $u(g)t$. Indeed the only relations
are truncations at powers of two. Higher truncations hold
automatically, and writing $u=Vw$ with $w\in K_{j-1}$ gives
$u(g)=w(g^2)=0$ whenever $g^2=0$. The coefficient of $t^2$ is a functional
$y\in (K_{j-1})_{2|u|}$ by finite type. Testing products gives
\eqref{rank:liftcentral}, and testing squares gives $Vy=u$.

Centrality of $u$ now implies that $D_y$ is a coderivation.
The antipode takes $y$ to $y+u^2$, so
$\ad(y)z=yz+uzu+z(y+u^2)=D_yz$.
Apply \eqref{rank:ad} with $i=j-1$ and $L'=JuJ$, which is
possible since $K_j$ is finite over $k[u]$. For each primitive
$z$ and all large $r$, the element $D_y^r z=\ad(y^r)z$ is a
primitive in $Hu$ by \eqref{rank:contract}. Thus it belongs to
$k[u]$, and one more commutator kills it. This proves local
nilpotence on primitives and hence on $H$.

By Lemma~\ref{rank:powercentral} some $y^{2^q}$ is central.
But $u,y$ are algebraically independent. In a polynomial
relation $\sum_r u^r f_r(y)=0$, applying $V$ gives $f_0(u)=0$
since $Vu=0$ and $Vy=u$. Thus $f_0=0$. Divide by $u$ using
regularity and repeat. The two algebraically independent central elements
$u,y^{2^q}$ give the required contradiction. Hence $j=0$.

\begin{proof}[Proof of Theorem~\ref{rank:conclusion}]
For $j=0$ Theorem~\ref{rank:estimate} applies directly to $C_b(H)$, without an ideal.
This subalgebra is infinite dimensional of finite index, hence polynomial on one
generator. Each member of a finite homogeneous module generating list for $H$
contributes at most one vector in any one degree. Thus the Betti numbers of $\Omega \widetilde M$
over $k$ are bounded. By \cite[Theorem~1]{rankSan} the algebra $H^*(\widetilde M;k)$ is singly
generated. Indeed $\widetilde M$ is simply connected of finite CW type, the cohomology of its
loop space is of finite type, and there is positive cohomology of $\widetilde M$.

Let $a$ be a homogeneous generator of degree $d\ge2$. Since $\chi(\widetilde M)=0$, $d$ must be
odd, so $d\ge3$. The top square and the Adem relation for this odd index
\cite[Theorem~7.9(ii),(vii) and \S8]{trMay} give
\[
             a^2=\operatorname{Sq}^d a
                =\operatorname{Sq}^1\operatorname{Sq}^{d-1}a=0 ,
\]
because $2d-1$ is not a multiple of $d$. This proves the assertion.
\end{proof}

\section{The based loops of the universal cover}\label{sec:sphere}
Throughout the rest of the proof we make the following assumptions.
There are finitely many closed geodesic images on $M$. The universal
cover $\widetilde M$ has finite CW type and the $\F_2$-homology of an odd
sphere of dimension $d\ge3$. The deck transformations are homotopic
to the identity. These assumptions follow after a finite cover from
Corollary~\ref{cor:reduction} and Theorem~\ref{rank:conclusion}
if Theorem~\ref{main} fails. We shall deduce a contradiction.

Write $s=d-1$, $k=\F_2$, and fix $o\in \widetilde M$.
Lifting from $o$ identifies $\Omega_o \widetilde M$ with the fiber of
$\operatorname{ev}_0\colon\La_{[1]}M\to M$ over the image of $o$.

\begin{lemma}\label{char:generator}
There is a map $S^d\to \widetilde M$ inducing an isomorphism on
$\F_2$-homology. As a Pontryagin algebra,
$H_*(\Omega_o \widetilde M;k)=k[T]$, where $|T|=s$. The class $T$ is primitive.
\end{lemma}
\begin{proof}
An integral homology summand of even order would give two
consecutive nonzero $\F_2$-homology groups by the universal coefficient
theorem. Thus $H_*(\widetilde M;\Z_{(2)})=H_*(S^d;\Z_{(2)})$.
Since $\widetilde M$ is simply connected, localization at 2 localizes both
integral homology and homotopy groups
\cite[Theorems~6.1.1 and 6.1.2]{charMP}. The integral Hurewicz
theorem applied successively to $\widetilde M_{(2)}$ gives
$\pi_d(\widetilde M_{(2)})\cong H_d(\widetilde M_{(2)};\Z)=\Z_{(2)}$.
An odd multiple of a generator comes from $\pi_d(\widetilde M)$, proving
the first assertion.

In the homology spectral sequence of paths starting at $o$
and evaluated at the other end, there are only columns $0,d$.
The total space is contractible. Hence the differential
from column $d$ to column zero is an isomorphism onto all
positive degrees there. It commutes with prepending based loops,
by the exterior product and naturality. Thus it is multiplication
by the image $T$ of the fundamental class in bidegree $(d,0)$.
This gives the algebra, and the coproduct assertion follows by
degree. The proof applies to $S^d$ and gives an isomorphism also
on based loop homology for the map just constructed.
\end{proof}

Here is the obstruction we will use. For lengths between $2^j a$
and $2^j c$ with $c/a>1$ sufficiently close to one, consider the
pair of sublevels with the additional point and coefficients of
Section~\ref{ins:family}. Under the endpoint conditions of
Proposition~\ref{finish:vanishing}, its relative cohomology
splits into pairs of classes interchanged by reversal and
$o(2^j)$ one-dimensional summands. One cannot apply
this estimate directly to the whole space. The maps of a long
exact sequence can have images which are lines in such pairs.

The polynomial algebra of Lemma~\ref{char:generator} suggests a
way to compare all the intervals at once. Its dual algebra is
generated by the classes dual to $T^{2^a}$, $a\ge0$. In high
degrees divisible by a large power of two one sees the beginning
of a free module on any fixed finite list of these generators.
After quotienting by the generators one at a time, there will
be a class in degree zero, measured from the chosen degree.
On the whole space it will support all powers of the generator of
$H^1(B\langle\rho\rangle;k)$. For a single interval, after taking the reduced product
along the chosen sequence of degrees, the quotient will still
consist of pairs interchanged by reversal, and that generator will act by zero
on equivariant cohomology. Since the length filtration in the
chosen degrees involves only a bounded number of intervals,
some fixed power of the generator must then act by zero on
the whole space, a contradiction.

We first construct finite coefficients and operations which
compare the two orientations on one interval. The passage to
the quotient requires a further argument. We will make the
based loop cochains act by including the choice of a pointed
homotopy equivalence of the localized fiber with $S^d_{(2)}$.
This allows us to take a derived tensor product, preserving the
exact triangles of the filtration. The main point in
Section~\ref{sec:powers} will be to show that this tensor product
on each interval really computes the ordinary quotient, with its
action of reversal.

\section{Coefficients for a family of pointed spaces}\label{ins:family}

We continue to assume that $\widetilde M$ has finite CW type and the
$\F_2$-homology of $S^d$, where $d=s+1\ge3$ is odd. We assume also that the
deck transformations preserve the orientation in
$H_d(\widetilde M;\Z_{(2)})$. Put
\[
 N_0=(\widetilde M\times \widetilde M)/G.
\]
Recall from Section~\ref{sec:notation} that $\mathcal X^{<l}=(\La^{<l}\widetilde M\times\widetilde M)/G$, where $G=\pi_1 M$.
Write $e,b\colon N_0\to M$
for the first and second projections. View $N_0$ as a family over
$b$, pointed by the diagonal. On $\mathcal X^{<l}$ we have the two
marks given by the initial point of the loop and the additional point.
They define a map $\mathcal X^{<l}\to N_0$, $[\gamma,x]\mapsto[\gamma(0),x]$.
We use $b$ also for the projection $\mathcal X^{<l}\to M$, $[\gamma,x]\mapsto[x]$.

We shall insert a family of based loops at the first mark. If the
family over $b$ were trivialized, the class $T$ of
Lemma~\ref{char:generator} on the sphere would give the required
insertion. There need be no such trivialization. We first use all
the pointed equivalences with a model fiber, thereby introducing
coefficients of infinite total dimension. We then reduce their
dimension while preserving a finite list of maps and homotopies.
For this reduction it is important to use the algebra on the
homology of the space of equivalences given by \emph{composition}.

Use $k=\F_2$. We use systems of chain complexes, with transport
along paths and all higher homotopies. Differentials lower degree,
and $D[h]_j=D_{j-h}$. Tensor products, maps, limits and colimits of
complexes and systems are derived unless otherwise specified. Thus
an equality of maps means a homotopy. When we need a choice of the
homotopy we include it in the data. For an involution $\tau$,
$D^{h\tau}$ denotes the complex of homotopy fixed points. The
class $v$ in $H^1(B\langle\tau\rangle;k)$ acts in homological
degree $-1$.

Let $z\in H^d(N_0;k)$ be the orientation class relative to the
section, viewed in absolute cohomology. In fact the relative fiber
cohomology has just one line in degree $d$, and the section splits
restriction to itself. Thus for $1\le h\le d$ there are unique classes
$\alpha_h\in H^h(M;k)$ such that
\begin{equation}\label{ins:alpha}
                \operatorname{Sq}^h z=z\, b^*\alpha_h .
\end{equation}
The orientation lifts over $\Z_{(2)}$, so $\alpha_1=0$.
We use $z$ also for the pullback by the two marks. To see the
difference from evaluation on a sphere, let $u$ generate $H^d(\widetilde M;k)$.
On $\widetilde M\times \widetilde M$ the pullback of $z$ is
$u\otimes1+1\otimes u$. Indeed it gives $u$ on the first factor
and vanishes on the diagonal. Fixing a lifted loop and varying
the additional point therefore gives $u$ on this copy of $\widetilde M$.
In particular one cannot argue that $z$ vanishes near a critical
orbit by restricting it to a circle downstairs.

\begin{proposition}\label{ins:coeff}
There exists a system $B$ over $M$ of finite total fiber homology
in degrees $[0,a_0]$ for some $a_0$, with $H_0(B)=k$ and trivial
monodromy on homology. Write $C=B^\vee$, without shift, and let
$i\colon k\to C$ be the inclusion by truncation in degree zero.
The following assertions hold.
\begin{enumerate}
\item There is an equivariant map $f\colon B\to B\otimes B$, for the
trivial action on the source and interchange on the target. There
is an equivariant map in the opposite direction of degree $-m_0$
whose two composites with $f$ are multiplication by $v^{m_0}$,
for some $m_0\ge0$. The transpose $m\colon C\otimes C\to C$ is
symmetric and $m(i\otimes i)=i$.
\item Over $N_0$ there is an equivalence $e^*C\simeq b^*C$ restricting
to the identity along the diagonal.
\item Multiplication by each $\alpha_h$ on $B$ and on $C$ is
nullhomotopic.
\end{enumerate}
The system can be chosen to admit the operations of
Proposition~\ref{ins:operations} below.
\end{proposition}

Here is the construction in outline. Start with chains on the
space of pointed equivalences. To obtain finite coefficients
we successively kill high powers of polynomial generators in
homology by taking mapping cones, and finally separate a finite
summand. The choice of powers serves three purposes. We must
retain the maps and homotopies used for insertion, compare the
two pullbacks when the marked point moves, and extend a diagonal
map equivariantly. In each case we know an equality of actions
on fiber homology. Lemma~\ref{ins:powercompare} promotes it,
after taking powers, to the equality of maps needed at that
stage. The exponent depends on the number of cones already
taken.

\subsection{Localization of the family}
We give some details concerning the passage to a sphere, since the
point of the family is subsequently varied. Write $Z_r=S^r_{(2)}$
for $r\ge2$. Lemma~\ref{char:generator} and localization give
$\widetilde M_{(2)}\simeq Z_d$. Localization may be applied to the family,
including the section. Indeed for a simply connected local target
restriction of mapping spaces along a $\Z_{(2)}$-homology equivalence
of simply connected spaces is an equivalence. For Eilenberg--Mac Lane
targets this follows by applying cochains to free, bounded below
$\Z_{(2)}$-chains. Apply this to the Postnikov tower, using the fiber
description of each stage by its $k$-invariant and taking the limit.
The same proof applies to pointed mapping spaces. Thus localization
has the universal mapping property on spaces of maps, giving the
functorial comparison on diagrams.

Put
\[
 \mathcal G_r=\operatorname{Aut}_*^1(S^r),\qquad
 \mathcal G'_r=\operatorname{Aut}_*^1(Z_r)
\]
for the monoids of pointed self-equivalences of degree one. For $Z_r$
the degree is taken over $\Z_{(2)}$. The localized pointed family
over $M$ is classified by a map to $B\mathcal G'_d$. Indeed its
pointed identifications with $Z_d$ preserving a fixed orientation
form a torsor for $\mathcal G'_d$ up to homotopy. Restricting maps
to $S^r$ identifies $\mathcal G'_r$ with the component of the unit
$S^r\to Z_r$ in $\Omega^r Z_r$. In particular both monoids are
connected. The natural map
\begin{equation}\label{ins:aut}
                    \mathcal G_r\to\mathcal G'_r
\end{equation}
induces an isomorphism on $\F_2$-homology. After restriction this
is the map on loop space components induced by the localization
unit. The components are simple by translation and the $H$-space
property. The map on positive homotopy groups is localization, so
the assertion follows from \cite[Theorems~6.1.1 and 6.1.2]{charMP}.
Suspending the unit again gives a localization, by the homology
criterion in the same theorems. Thus \eqref{ins:aut} is compatible
with suspension, including composition.

For a space $P$ write $k[P]=C_*(P;k)$. On a connected space $P$,
systems of complexes are equivalent to modules over $k[\Omega P]$.
To recall this description, induction from one point takes a complex
to its tensor product with chains of paths from that point to the
variable point. Evaluation back at the point gives tensor product
with $k[\Omega P]$. The simplicial resolution by these induced systems
is the bar resolution for the action of this algebra. Its augmentation
is an equivalence, as is checked by the extra degeneracy at the chosen
point. This also reconstructs a system from a module. Restriction
along a quasi-isomorphism of the algebras is an equivalence by
derived extension, first on free modules and then on their bar
resolutions. In particular we can construct systems on
$B\mathcal G'_r$ after restricting to $B\mathcal G_r$. Restriction
preserves tensor products with diagonal actions. The orientation
and \eqref{ins:alpha} pull back from the universal pointed family
and are preserved in this comparison by naturality.

\subsection{The composition algebra}
We use Milgram's calculation \cite[Theorem~C and \S6]{insMilgram} in the stable
form recorded by Miller and Priddy \cite[pp.~332--334]{insMiPr}.
For the image under suspension we use the loop sum calculation
of Cohen. Throughout we take the component of degree one
for composition. Put $A=k[\mathcal G_d]$,
$H=H_*(A)$, and let $\mathcal G_\infty$ denote the degree-one
component of the stable sphere equivalences.

\begin{lemma}\label{ins:composition}
With multiplication given by composition,
\[
    H=\La_k(e_1,\ldots,e_s)\otimes P,\qquad |e_i|=i ,
\]
where $P$ is a polynomial algebra on positive-degree variables,
finitely many in each degree. Under suspension the lists of exterior
and polynomial generators are nested, also in the stable algebra.
In particular the latter and $H_*(\mathcal G_{d+2};k)$ are free over $H$.
\end{lemma}

\begin{proof}
In the union of components denote the product for loop sum by $*$,
and the generator in degree zero on component $a$ by $[a]$. For
upper Dyer--Lashof indices write $I=(i_1,\ldots,i_l)$ with
\begin{equation}\label{ins:indices}
 i_j>0,\qquad i_j\le2i_{j+1}\ (j<l),\qquad
 i_1>\sum_{j=2}^l i_j,\qquad i_l\le s .
\end{equation}
For loop sum in component zero the image in stable homology is
polynomial on $Q^I[1]*[-2^l]$, $l\ge1$, for these lists. Here we
use \cite[III, Theorems~1.1, 1.3 and 3.2, \S2 and Corollary~3.3]{insCLM} applied
to $S^0$, and injectivity of stabilization at two
\cite[IV, Remark~1.5, p.~356]{insCLM}. The stable lists for the two products
are given in \cite[pp.~332--334]{insMiPr}.

We explain the upper bound in \eqref{ins:indices}.
In the free algebra description for $d$-fold loops the
index on a class of degree $q$ is at most $q+s$, including the
top operation. In the notation of \cite[III, pp.~217, 220]{insCLM}
one has $n=s$, the strict bound below the top operation on
p.~220 and the additional operation with index $q+n$ by
Theorem~1.3(1). This also explains the direction of the
inequality we use here, since the bracketed inequality before
Lemma~3.8 on p.~227 is printed in the opposite direction.
Browder brackets vanish on stabilization since the
space of ordered binary operations becomes contractible
\cite[III, Theorem~1.2(1), p.~215]{insCLM}. The
restrictions at two become the top operations. Thus after group
completion the image is generated by products of the indicated
iterations on $[1]$ and component translations. Inverting the
group-like elements suffices, as the antipode on positive degrees
is obtained recursively by the Hopf identity.

In straightening $Q^aQ^b$ on degree $q$ with $a>2b$, a nonzero
Adem term $Q^{a+b-t}Q^t$ has
\[
 0\le 2t-a\le t-b-1,\qquad t\le a-b-1\le q+s-1 ,
 \qquad a+b-2t-q\le b-q\le s .
\]
This uses the coefficient $\binom{t-b-1}{2t-a}$. Thus straightening
preserves the bound and terminates by increasing lexicographic
order read from the right for a fixed total and length. An index
equal to the input degree gives a square, and a smaller one gives
zero. In an admissible list the differences
$i_j-\sum_{r>j}i_r$ are nondecreasing. Removing outer squares leaves
precisely the positive excess condition, and conversely each list
in \eqref{ins:indices} is allowed at the given stage.

In component one the stable presentation for composition has
exterior generators $Q^i[1]*[-1]$, and polynomial generators
\[
 Q^iQ^i[1]*[-3],\qquad Q^I[1]*[1-2^l]\quad(l>1),
\]
with no final upper bound. Take $1\le i\le s$ and impose
\eqref{ins:indices} on $I$. These elements belong to the image,
the first polynomial family using loop squares. They satisfy just
the indicated relations by the stable calculation. The Hilbert
series agrees with that for loop sum by translation of components
and
\[
              \frac{1+t^i}{1-t^{2i}}=\frac{1}{1-t^i}.
\]
The lists are finite in each degree, hence these generators suffice.
The omitted monomials in the additional variables, with exterior
exponents at most one, give the asserted free module bases.
\end{proof}

\subsection{A right action on the regular module}
We next realize the polynomial action on chains. The calculation of
homology alone would give the individual multiplications, whereas
we need to take their successive cofibers.

\begin{lemma}\label{ins:right}
The regular left $A$-module admits a right $P$-action in left
modules, inducing the indicated multiplication on homology.
\end{lemma}

\begin{proof}
Write $x_j$ for the variables of $P$. Resolve $P$ by the free
differential graded associative algebra $F$ with a generator $t_S$
for every finite nonempty set of indices, where
\[
 |t_S|=\sum_{j\in S}(|x_j|+1)-1,\qquad
 \partial t_S=\sum_{D\amalg E=S}t_Dt_E .
\]
The decompositions are ordered with both parts nonempty. The map
to $P$ takes the singletons to the variables and all other
generators to zero. To see the quasi-isomorphism, take the exterior
coalgebra on the suspended variables and map it into the reduced
bar construction of $P$ by summing the bar words in every order.
Internal products cancel in pairs. This compares the Koszul and
bar free resolutions, lifting the identity on $k$, hence is a
quasi-isomorphism after tensoring over $P$ with $k$. The cobar
construction preserves this comparison by the word filtration,
finite degreewise by positivity. On the exterior coalgebra it
gives $F$. The cobar of the bar resolves $P$, as is seen by
filtering by the total number of inputs. For more than one input
the choices of cuts form an acyclic complex contracted by toggling
the first possible cut. Infinite lists follow by filtered union.
Making each $t_S$ primitive gives a coproduct, since the mixed
terms on its differential cancel in pairs.

Put $A_\infty=k[\mathcal G_\infty]$. Its multiplication is a
map $A_\infty\otimes A_\infty\to A_\infty$ of derived associative
algebras with unit restrictions homotopic to the identity. Indeed
stable equivalences form an infinite loop space for composition
\cite[p.~332]{insMiPr}, and chains preserve the symmetric monoidal
structure up to coherent equivalence.

On a finite list of variables, a map to $A_\infty$ defined on all
letters of size at most $j$ extends up to homotopy to $F$ on that
list. We verify this claim. Start with the unit map through $k$ on
all of $F$, and match the prescribed map in order of increasing
sizes. At each step arrange agreement on the smaller sizes by
homotopy extension for free attachments. The two images of a new
letter differ by a cycle. An arbitrary cycle can be prescribed on
that letter, with zero on all other letters, to give a second map
on the entire algebra, since each differential involves disjoint
nonempty subsets. Combine the current map with this second one by
the primitive coproduct and the derived multiplication. On the
smaller sizes nothing changes up to the unit homotopy. The change
on the given letter is the prescribed homology class, by the other
unit restriction.

Here are details concerning the relative homotopy in this argument.
For an attachment $\partial t=w$, once the lower map is fixed, a
lift is a primitive for its value on $w$. The set of lifts up to
homotopy relative to the lower map, when nonempty, is a torsor for
homology in degree $|t|$. This follows by using interval cochains,
with a primitive of a boundary on the edge. Transport along a
homotopy of lower maps preserves differences, since a constant
cycle can be added throughout. Homotopy extension holds by the
same calculation, specifying the primitive at only one end of the
interval. A derived multiplication represented using a surjective
quasi-isomorphism onto the tensor product gives the same differences.
Indeed lift both maps through this quasi-isomorphism, agreeing on
the lower letters, successively using acyclicity of its kernel.
The difference before multiplication represents $1$ tensored
with the prescribed class. This proves the claim, also for all
letters of the same size successively.

Now choose cycles in $A$ for the $x_j$. Extend over the larger
letters by induction. For $t_S$ the obstruction is the homology
class of the image of $\partial t_S$. It vanishes in $A_\infty$
by the claim on the finite list $S$, hence in $A$ by
Lemma~\ref{ins:composition}. Thus $F\to A$ exists. Use right
multiplication by $F$ followed by derived extension of scalars
along $F\to P$. The underlying left module remains equivalent
to $A$, as required.
\end{proof}

\subsection{Choosing the variables}
We explain at this point why a fixed finite list suffices. Write
\[
        h_0=n+1+2+\cdots+s,\qquad
        P=P_{\le h_0}\otimes P_{>h_0},
\]
where the partition is by the degrees of the variables.
Transport the regular module and the action to $B\mathcal G'_d$
using \eqref{ins:aut}, and pull back to $M$. As a right $P$-module
its fiber is a sum $D$ of shifts of $P$ by the degrees of exterior
monomials. Indeed choose cycles representing that free basis and
extend on the right. Write $D_0$ for the corresponding sum over
$P_{\le h_0}$. Extension of scalars induces isomorphisms on
homotopy groups through degree $n$ of the spaces of right module
equivalences of $D_0$ and $D$. A degree-$j$ map on these free modules
has matrix entries of degrees at most $j+\sum_{i=1}^s i$, including
for inverses when $j=0$. This gives the assertion by computing the
mapping complexes on free modules. After delooping, cellular
obstruction theory on $M$ therefore lifts the classifying map of
the right module system. Thus the right module system comes by
extension from $P_{\le h_0}$.

Order the variables of $P_{\le h_0}$ by nondecreasing degree. Take
successive cofibers of right multiplication by $x^{q_x}$, one for
each such variable, where the $q_x$ are powers of two to be chosen.
At the end the pullback to $M$ splits as
\begin{equation}\label{ins:split}
                         B_\infty\simeq B\otimes P_{>h_0}.
\end{equation}
In fact these cofibers are extension of scalars from the same
construction over $P_{\le h_0}$. The fiber homology of $B$ has the
exterior basis multiplied by the monomials in $P_{\le h_0}$
with exponent of each $x$ less than $q_x$, by regularity. It is finite dimensional and has one
line in degree zero. Its monodromy is trivial since $B$ is a
retract of a system from the simply connected $B\mathcal G'_d$.
The cutoff $h_0$ used only the original exterior basis.

\subsection{Preserving maps and homotopies}
We give a criterion for choosing the powers. Work first over
$B\mathcal G_d$, in left $A$-modules. At the stage of $j$ cofibers
write $D$ anew for the resulting left module, and $X_x$ for the
right action of the next variable $x$. Its homology is
\[
       H_*D=H/(x_1^{q_1},\ldots,x_j^{q_j}).
\]
The following observation will be used three times. It allows
us to compare two operations on maps out of $D$ by comparing
their values on the unit of $A$.

\begin{lemma}\label{ins:powercompare}
Let $D_0=A,D_1,\ldots,D_j=D$ be the successive cofibers above,
and write $X_r$ for the right action of a fixed monomial $x^b$
on $D_r$. Suppose $Z$ is an endomorphism of the same degree
of a left $A$-module $T$, inducing left multiplication by $x^b$
on $H_*T$. For every graded map $g\colon D\to T$ of left
modules we have
\[
                  Z^{2^j}g=gX_j^{2^j}
\]
up to homotopy. The exponent is independent of $T$ and $g$.
\end{lemma}

\begin{proof}
On the graded groups of maps from $D_r$ to $T$ let
$\mathcal D_r(g)=Zg+gX_r$. Evaluation at the unit identifies
the groups for $r=0$ with $H_*T$, and precomposing with right
multiplication then acts by left multiplication. Thus
$\mathcal D_0=0$. The triangle defining $D_r$ is a triangle
of right $P$-modules in left $A$-modules, so in the long exact
sequence of maps the operators $\mathcal D$ commute with all
arrows. If $\mathcal D_{r-1}^a=0$, then $\mathcal D_r^a g$
restricts to zero on $D_{r-1}$. It therefore factors through
the connecting map to a shift of $D_{r-1}$. Applying the same
power once more kills it. Induction gives
$\mathcal D_j^{2^j}=0$. Precomposition and postcomposition
commute, so the assertion follows in characteristic two.
\end{proof}

\begin{lemma}\label{ins:lifting}
Suppose that on the regular module we are given finitely many maps
from shifts of the module to $W\otimes A$, for fixed systems $W$,
and homotopies of equalities between composites of these maps,
tensor permutations and maps on the fixed factors. Each composite
in a prescribed homotopy also has source a shift of $A$ alone
and target of the form $W\otimes A$, up to shifts and permutation
of factors. The variable module occurs once on each side.
Suppose every positive-degree homogeneous element of $H$ acts
nilpotently on the homology of every fixed target factor, including
those in the equalities. Then these data can be retained through
the successive cofibers. At each step, once earlier choices are
fixed, any sufficiently large power of two works.
\end{lemma}

\begin{proof}
Add the maps one at a time, then the specified homotopies one at
a time. At a map stage the category of objects with this additional
map is the homotopy pullback of the arrow category along the functor
giving its two endpoints. At a homotopy stage take the difference
of the two words and require a path to the zero arrow with those
endpoints. This is again a homotopy pullback. These categories are
stable, with cofibers calculated on the underlying objects. Indeed
both endpoint functors are exact, and the difference of the words
is a natural transformation on the category with the maps already
given. Its arrow functor is exact by the endpoint criterion.

Let $a$ be a graded endomorphism of $D$ preserving the data up to
one of these stages. The obstruction $\partial a$ to preserving
the next map is the difference of the two composites, in the
homology of
\[
                  \operatorname{RHom}_A(D,W\otimes D)
\]
with degree adjusted for the shifts. For a specified homotopy the
obstruction lies one degree higher. In fact conjugate the naturality
square for the discrepancy by the given nullhomotopy at both
ends. This gives a square between zero arrows with prescribed
vertical maps. The remaining datum is a loop in the mapping space,
and lifting amounts to contracting it. Pasting squares gives in
both cases
\[
             \partial(ab)=(1\otimes a)\partial b+(\partial a)b .
\]
If $L,R$ are postcomposition by $1\otimes a$ and precomposition
by $a$, then for a power of two $q$,
\[
                    \partial(a^q)=(L+R)^{q-1}\partial a .
\]

Start with $X_x$ on the underlying module and suppose $a$ lifts a
power $X_x^b$, with $b$ a power of two, through the preceding
data. For a sufficiently large power of two $q$ the action
of $1\otimes a^q$ on $H_*(W\otimes D)$ is left multiplication
by $x^{bq}$. Indeed expand $\Delta(x^b)$ and raise to the
$q$th power. Commutativity of $H$ and nilpotence on $H_*W$
kill all terms with a positive first degree. On $H_*D$ right
and left multiplication agree. Apply Lemma~\ref{ins:powercompare}
to $T=W\otimes D$ and $Z=1\otimes a^q$. It gives
$(L+R)^{q2^j}=0$ on all the obstruction groups.
Thus $a^{2^i}$ lifts for sufficiently large $i$. Repeating over the finite list gives a map whose cofiber
has all the required data. Transport them to the prescribed
underlying cofiber. We only lift one right multiplication at a
time.
\end{proof}

For example, the scalar maps \eqref{ins:alpha} are defined already
over $B\mathcal G_d$ by the universal relative orientation. For
$h\ge2$ take the fiber $W_h$ of $\alpha_h\colon k\to k[h]$.
The projection $W_h\to k$ splits over one point. Inducing from the
point gives a splitting after tensoring with the regular module.
Explicitly, transport a chosen section along the path indexing
each summand of the induced system before taking its colimit.
Lemma~\ref{ins:lifting} retains that map and its projection
homotopy, since $W_h$ has bounded homology. Restrict to $M$ and
include and project the summand $B$ corresponding to $1$ in
\eqref{ins:split}. The splitting persists, so $\alpha_h$ acts by
zero, and the same holds on the dual.

\subsection{Comparison of the two projections}
Let $A'=k[\mathcal G_{d+2}]$. Give the regular left $A'$-module
the right polynomial action induced along $A\to A'$ by extension
of scalars on the left. Denote the corresponding object after
the same $j$ cofibers by $D'$. After restriction to $A$, we can
maintain an equivalence
\[
                     \bigoplus_\mu D[|\mu|]\longrightarrow D',
\]
where $\mu$ ranges over the complementary monomial basis of
Lemma~\ref{ins:composition}. At the start use the inclusion followed
by right multiplication by cycles lifting $\mu$. For the next variable the right action
on $D'$ induces left multiplication by its image on homology,
since the algebra in dimension $d+2$ is commutative.
Lemma~\ref{ins:powercompare} gives a common power of two
intertwining the two actions on every basis map, uniformly
in the shifts. They extend to the cofibers. Their homology
maps are prescribed by the previous ones since the projections
surject on homology by regularity. This proves the assertion and
again allows increasing the current power.

Transport this construction to the localized monoids by
\eqref{ins:aut}. The system for $D'$ depends only on the oriented
\emph{unpointed} family. Indeed take the unreduced suspension and mark one
pole. Collapsing the arc of the old basepoint gives a pointed
equivalence to the reduced suspension, natural on well-pointed
models. Suspend once more. All the right maps on $D'$ were maps
for the full left action in dimension $d+2$. Over $N_0$ both
unpointed pullbacks describe the same third variable in $\widetilde M^3/G$,
with the same comparison on the diagonal. This gives an equivalence
of the two pullbacks of the final $D'$, restricting to the identity
there. Include $B$ using \eqref{ins:split} and the basis element
$1$ at the first mark and project to it at the second mark.
The composite is an equivalence along the diagonal, hence everywhere
by connectedness of $N_0$. Duality gives assertion (2) of
Proposition~\ref{ins:coeff}.

\subsection{An equivariant diagonal}
For this construction use the actual homotopy fixed points
\[
                     \mathcal T(D)=(D\otimes D)^{h\tau}
\]
for interchange $\tau$. On one fiber split $D$ as a complex over
$k$ and use the resolution with one free $k[\langle\tau\rangle]$-cell
in each nonnegative degree and differential $1+\tau$ in positive
degrees. For each homogeneous basis element $c$ of $H_*D$ there
are classes $v^i Q(c)$, $i\ge0$, where $Q(c)$ is the square in
resolution index zero. For each unordered pair of distinct elements
there is a transfer $\tr(c,c')$ represented by the sum of the
two orders in index zero, annihilated by $v$. In a fixed total
degree allow a product over resolution indices. This description
is natural on maps using
\[
                Q(c+c')=Q(c)+Q(c')+\tr(c,c')
\]
for classes of the same degree. Indeed the tensor square of
a quasi-isomorphism is an equivariant quasi-isomorphism. Applying
this also to a cylinder projection shows that the induced map
depends only on the underlying homotopy class.

The spatial diagonal of $\mathcal G_d$ gives a left module map
$f_0\colon A\to\mathcal T(A)$. For homogeneous $x\in H_h$, $h>0$,
\begin{equation}\label{ins:triangular}
 f_0(x)=\tr(x,1)+v^hQ(x)+\text{terms with both degrees in }(0,h).
\end{equation}
To see this, lift $x$ to a finite simplicial complex or simplicial
set of dimension $h$ carrying a cycle for $x$. This can be done
by using the faces of a finite singular cycle. Forgetting the
action gives the ordinary coproduct and determines the transfers.
The diagonal terms have degrees in each slot at most $h$. For
the terms with degree $h$, collapse the lower skeleton, which
is injective on top homology, and project to each sphere. Under
the spatial diagonal the square of a degree-$h$ functional pulls
back to
\begin{equation}\label{ins:steenrod}
              \sum_{i=0}^h v^{h-i}\operatorname{Sq}^i .
\end{equation}
Here the expression acts on the functional. Indeed the component
in resolution degree $j$ of the equivariant chain diagonal paired
with two copies of the cocycle is its cup-$j$ square, the defining
formula for $\operatorname{Sq}^{h-j}$, see
\cite[VII, Definitions~3.2 and~6.1, and VIII, proof of Theorem~1.5]{insSE}. Thus the top coefficient on the sphere
is one by $\operatorname{Sq}^0=1$. This proves
\eqref{ins:triangular}, including for the original unbounded
target, by naturality from the finite source.

Suppose inductively that $f_D\colon D\to\mathcal T(D)$ extends
$f_0$ along the projection $A\to D$ in the sense of a commutative
square. For the next variable $x$ of degree $h$ let $X=X_x$
and define a degree-$h$ endomorphism of $\mathcal T(D)$ by
\[
               Z=\tr(X,1)+v^h(X\otimes X).
\]
Here the first term is the transfer of the ordinary single-factor
map, with source and target carrying interchange. For every
power of two $q$,
\begin{equation}\label{ins:transfer}
               Z^q=\tr(X^q,1)+v^{hq}(X^q\otimes X^q).
\end{equation}
Indeed the terms commute. Composing transfers amounts to composing
one with the sum of translates of the other and then transferring,
by the diagonal and fold of the free two-element set. In squaring
the first term the mixed term is the transfer of $X\otimes X$,
zero since this is already equivariant and the index is two.
This proves \eqref{ins:transfer} by induction.

On $H_*\mathcal T(D)$, the left action of $x^q$ equals $Z^q$
for all sufficiently large powers of two $q$. We give details because
the action on the homotopy fixed points includes the diagonal
coefficient of \eqref{ins:triangular}. The action factors through
$f_0$ followed by the pairing
\[
        \mathcal T(A)\otimes\mathcal T(D)\to\mathcal T(D).
\]
Indeed write $A$ as the colimit of the constant $k$ over
$\mathcal G_d$. At each point the action on the square is
the tensor square of translation. Pairing with the spatial
diagonal of that point gives this same map by the resolution
diagonal for homotopy fixed points. This comparison is natural
in the translating point, hence gives the asserted factorization
on the colimit. The same description gives the product on
$\mathcal T(A)$ and makes $f_0$ multiplicative.

The products of index-zero squares and transfers are computed in
the two ordered tensor factors. Two squares give the square of
the product, a square times a transfer gives the corresponding
transfer, and two transfers give the sum of the two transfers
from the two matchings. These formulas follow on cycle
representatives by the resolution diagonal. Hence the terms of
\eqref{ins:triangular} commute on homology by commutativity of $H$,
and $v$ is central. Likewise a square acts by the square of the
ordinary action, and a transfer by the transfer of the two actions.
The formulas extend over products of resolution indices by computing
through each fixed index, since these actions preserve the
resolution filtration. Thus the $q$-th power can be taken termwise.
Every positive class of degree less than $h$ acts nilpotently on
$H_*D$, since the lower variables have already been truncated and
the exterior generators square to zero. Raising to a common
power of two therefore kills the lower terms in their action. The two
remaining terms act as in \eqref{ins:transfer}, since ordinary left
and right multiplication by $x$ agree on homology.

Apply Lemma~\ref{ins:powercompare} with target $\mathcal T(D)$,
endomorphism $Z^q$ and monomial $x^q$. Replacing $q$ by
$q2^j$ gives
\[
                       f_D X^q=Z^q f_D .
\]
Let $l\colon D\to D_{\rm new}$ be the cofiber projection of $X^q$.
Then $\mathcal T(l)Z^q=0$. The transfer term uses $lX^q=0$ on
one factor, and the other term uses the equivariant tensor square
of the null map. These nullhomotopies are taken in left modules.
Thus $\mathcal T(l)f_D$ extends across $l$ by the cofiber triangle.
This completes the induction.

\subsection{Passage to the finite summand}
At each step we may impose all preceding requirements and any
additional ones of Lemma~\ref{ins:lifting} simultaneously, since
each only requires the current power of two to be sufficiently large.
The diagrams are separate on the same underlying cofiber. We do
not require their maps to intertwine one another.

Restrict the final diagonal to $M$ and include $B$ on the source
and project to $B$ on both factors of the target. By adjunction
we obtain the equivariant $f$ of Proposition~\ref{ins:coeff}.
The projection to each cofiber is surjective on fiber homology.
Thus \eqref{ins:triangular} holds after the projections, by lifting
a homogeneous element of $H_*B$ to $H$. At degree zero we have
the ordinary diagonal of $1$. Consequently after inverting $v$
the map on homotopy fixed points on each fiber is an isomorphism,
by triangularity, with diagonal entries $v^h$. The transpose is
symmetric, and $m(i\otimes i)=i$ follows from degree zero. Indeed
maps $k\to C$ over the base are determined in degree zero by their
fiber values since $C$ has no positive homology.

For a uniform inverse let $V$ be the equivariant cofiber of $f$.
On one fiber $V_o$ we have
$H_*(V_o^{h\tau})[1/v]=0$. Every complex of finite total homology
over $k[\langle\tau\rangle]$ is built by finitely many triangles
from shifts of $k$, by truncation and composition series, since
$k$ is the only simple module. Applying maps into $V_o$ and
localizing gives $v^b\id_{V_o}=0$ for some $b$. By connectedness
the same exponent works on each fiber. Cover $M$ by $n+1$ open
sets, each a disjoint union of contractible stars, by coloring
vertices of a barycentric subdivision by the dimension of the
corresponding simplex. Lift $v^b\id_V$ to a relative endomorphism
class for each set and compose by relative cup product. The result
is relative to $M$, giving $v^{b(n+1)}\id_V=0$. Thus $f$ has
an inverse after localizing the groups of maps by $v$. Clear
denominators of this inverse and of the two equalities of
composites. This proves (1) of Proposition~\ref{ins:coeff}.
Assertions (2) and (3) were proved above. We specify next the
additional conditions imposed at the same steps for its last
assertion.

\section{Single and paired insertions on the sphere}\label{ins:sphere}

A single family for insertion has to serve two purposes. We use
its interaction with cap products on the ordinary groups, and we
apply localization for the half-turn to insertions at opposite
points of the loop. To compare the latter operation with rotation
on the ordinary groups, we shall also have to move the second
insertion \emph{inside} the first one. We keep the homotopy for
interchanging the insertions in this calculation.

\subsection{A functor on complexes}
For an involution $\tau$ write $K_r$ for the free resolution
through its first $r$ cells, in degrees $0,\ldots,r-1$, with
differential $1+\tau$. When $\tau$ exchanges the two copies of
a complex $D$, put
\[
 \begin{aligned}
 V(D)&=\operatorname*{colim}_{J\to D}\mathcal T(J),&
 \Phi(D)&=V(D)[1/v],\\
 W(D)&=\operatorname{RHom}_{\langle\tau\rangle}(K_2,D\otimes D).
 \end{aligned}
\]
Here $J$ ranges over perfect complexes, that is, complexes equivalent
to bounded complexes of finite-dimensional vector spaces. We have
natural maps $V(D)\to\mathcal T(D)\to W(D)$. The first functor
$V$ is chosen to commute with filtered colimits. The indexing
category is filtered by taking finite colimits of the sources over
$D$, and the sources are compact. Equivalently one can exhaust a
chain model by finite subcomplexes, since maps and finite diagrams
of homotopies out of perfect complexes factor through some stage.

\begin{lemma}\label{ins:phi}
For every $D$ the forgetful map and localization induce an injection
\[
            H_*V(D)\longrightarrow H_*(D\otimes D)\oplus H_*\Phi(D).
\]
The functor $\Phi$ is exact and preserves colimits. For a space
$P$ there is a natural equivalence
\begin{equation}\label{ins:space}
               k[v,v^{-1}]\otimes k[P]\longrightarrow\Phi(k[P])
\end{equation}
given by the spatial diagonal. The corresponding statement holds
for relative chains.
\end{lemma}

\begin{proof}
On a finite complex use the calculation of $\mathcal T$ in
\S\ref{ins:family}. The transfers are detected on forgetting the
action, and all diagonal summands survive localization. Pass to
the filtered colimit. For exactness, let $J\to D$ be a map of
perfect complexes with cofiber $E$. Between $J\otimes J$ and
$D\otimes D$ insert
\[
           (J\otimes D)\coprod_{J\otimes J}(D\otimes J).
\]
The cofiber in the first step is $J\otimes E\oplus E\otimes J$
with exchange, whose homotopy fixed points vanish upon localization,
since it is induced. The second cofiber is $E\otimes E$ with
exchange. This follows by taking the tensor product of the two
cofiber diagrams with the same nullhomotopy on both factors.
Homotopy fixed points and localization are exact on equivariant
complexes, proving the assertion for this arrow. Every arrow is a
filtered colimit of such arrows. Exactness and preservation of
filtered colimits give preservation of sums and then all colimits,
by skeletal realization of simplicial replacements. Applying this
to $k[P]$, the colimit over $P$ of the constant $k$, gives
\eqref{ins:space}. Its description follows at the individual
points. On a pair take the cofiber. In particular the composite
with the natural map to $\mathcal T(k[P])[1/v]$ is the usual
localized spatial diagonal. The construction has only used the
comparison to the latter complex in this direction.
\end{proof}

\subsection{Sections and their operations}
For a simply connected space $P$ let
$\mathcal Q_P(x)=k[\Omega_xP]$, and write $\mathcal S^+(P)$
for the complex of sections of $\mathcal Q_P$. Let $\mathcal S(P)$
be the kernel of the map $\mathcal S^+(P)\to\Gamma(P;k)$
induced by the fiberwise augmentation. The constant loops split this map. At present we can use continuous loops. First
take $P=S^d$ and suppress it from the notation. All these objects
have an action of $\mathcal G_d$ by change of the space. Here the
change of the variable $x$ and of its based loops are taken
together. In particular there is a natural equivalence
\begin{equation}\label{ins:phiS}
                   \Phi(\mathcal S)\simeq k[v,v^{-1}]\otimes\mathcal S .
\end{equation}
Indeed $\Phi$ commutes with the limit computing sections by finite
cell attachment on the sphere and exactness. Apply
\eqref{ins:space} on the fibers.

Use the constant-loop section $\eta\colon k\to\mathcal S^+$ and
a map $Y_1\colon\mathcal S\to\mathcal S^+$ of degree $-s$. For
$Y_1$ take the diagonal on the full loop chains and on one copy
project away the constants and then onto $k[s]$ by truncation.
This is well defined on systems since the reduced based chains
are $s$-connective and their lowest homology line is canonically
identified with $k$ by $T$. The other copy, with all its chains,
gives the output.

There is also a natural map of degree one
\[
                         H_1\colon W(\mathcal S)\to\mathcal S^+ .
\]
We describe the map including the edge of the resolution. Given
a first loop $a$ at $x$, evaluate the second section at $a(r)$,
$0\le r\le1$, and for a loop $b$ there form
\begin{equation}\label{ins:sweep}
                       a[0,r]\,b\,a[r,1]
\end{equation}
with the original starting point $x$. In complexes, pull the
second section back along $(r,a)\mapsto a(r)$, apply the displayed
map on the family of fibers and take the colimit over $(r,a)$
for each $x$. At the two endpoints these are the two orders of
concatenation. They glue under exchange. The glued parameter gives
chains of the free antipodal circle tensored over $\langle\tau\rangle$
with $\mathcal S\otimes\mathcal S$. By the two-cell free complex
this is $W(\mathcal S)[1]$. Thus for entries $e_0,e_1$ with
$\partial e_1=(1+\tau)e_0$ we take the sweep of $e_0$ and add
the initial concatenation on $e_1$. This construction uses the
evaluation cones of sections and the symmetry of their tensor
product. It is natural under equivalences of spaces.

For a coefficient system $D$ over $B\mathcal G_d$ we ask for maps
\begin{equation}\label{ins:maps}
\begin{split}
 u&\colon D[s]\to\mathcal S\otimes D,\\
 e_2&\colon D[2s]\to V(\mathcal S)\otimes D,\\
 u_3&\colon D[s]\to
 \operatorname{RHom}_{\langle\rho\rangle}(K_3,\mathcal S)\otimes D
\end{split}
\end{equation}
where $\rho$ reverses one loop. In addition we ask for homotopies
\begin{equation}\label{ins:relations}
\begin{aligned}
    u_3|_0&=u,                 &Y_1u&=\eta\otimes\id_D,\\
    e_2|_0&=(1\otimes u)u,     &e_2|_{\Phi}&=v^{-s}u,\\
    H_1(e_2|_W)&=0 .
\end{aligned}
\end{equation}
Here $|_0$ denotes restriction to the vertex, and operations on
the fixed factors are tensored with the identity. We use
\eqref{ins:phiS} for the middle equality on the right. In
particular the second map of \eqref{ins:maps} is linear in the
coefficient object. Its restriction at the vertex is prescribed
by the \emph{ordered} composite of two single maps.

\begin{lemma}\label{ins:point}
Over one point, with $D=k$ and without the $\mathcal G_d$-action,
the data \eqref{ins:maps}--\eqref{ins:relations} exist.
\end{lemma}

\begin{proof}
We recall
the homology of $(\La S^d,S^d)$ with integral coefficients.
The based homology calculation of Lemma~\ref{char:generator}
works integrally for $S^d$. In the fibration of all paths over
the two endpoints the differential out of either degree-$d$
factor on $T^j$ is, up to sign, $T^{j+1}$. Indeed restrict to
one fixed endpoint and act by based loops at that endpoint.
The two signs at $j=0$ are opposite since restriction along the
diagonal admits a section, and remain opposite for all $j$ since
$|T|$ is even. Thus the free loop spectral sequence collapses by
pullback along the diagonal. Its relative homology is free abelian,
with the two series of degrees $js$ and $js+d$, $j\ge1$, after
removing constants.

The corresponding two columns for sections therefore survive,
by Poincar\'e duality on $S^d$ with the reduced based chain system.
Thus there is a unique class $u\in H_s\mathcal S$ evaluating to $T$,
since the only other possible fiber degree $s+d=2s+1$ is absent.
In particular $\rho u=u$. For $s>2$, $H_{s+1}\mathcal S=0$ by
the same columns, since neither $s+1$ nor $2s+2$ is a multiple of
$s$. For a representative $t$ of $u$ choose $t'$ with
$\partial t'=(1+\rho)t$. Then $(1+\rho)t'$ is a cycle of
degree $s+1$, hence bounds. This gives the three reversal cells.
For $s=2$ make the three choices first on the based loops of
$S^3$ at the identity, where $H_3=0$, and translate them by
left multiplication of unit quaternions.

Also $H_0\mathcal S=0$, since the
only possible fiber degrees are $0,d$ and the constants were
removed. Thus the cap equation follows from its augmentation.
Choose a cycle for $u$ and use its exterior square for $e_2$.
The edge entry can be zero on that tensor square. The obstruction
$H_1(e_2|_W)$ has degree $2s+1$, with possible fiber degrees
$2s+1,3s+2$, both absent for $s>2$. When $s=2$, take the cycle
on $\Omega S^3$ at the identity and translate on the left by
unit quaternions. In \eqref{ins:sweep} the family is then itself
left translated from one based cycle of degree five, which bounds.
This gives the required homotopy also in this case.

It remains to check the coefficient on localization. Capping sections with the fundamental class gives
\[
                \mathcal S[d]\simeq k[\La S^d,S^d] .
\]
This is Poincar\'e duality with the reduced based chain system.
One may check the comparison on the two columns using ordinary
duality on fiber homology. It is compatible with \eqref{ins:phiS}
and \eqref{ins:space} under the exact suspension isomorphism.
In detail, the map evaluates the sections on a fundamental cycle
and takes the colimit of the fiber evaluations. The tensor pairing
on $\Phi$ is induced by the exterior product on homotopy fixed
points. Under \eqref{ins:space} on two spaces it is the ordinary
exterior product times multiplication on Laurent coefficients,
by preservation of colimits separately and evaluation at pairs
of points. For the fundamental cycle use the reduced sphere,
obtained by successive suspension cofibers from $S^0$. Its class
has zero augmentation and maps by the exact suspension comparison
to the ordinary fundamental class. Applying the tensor pairing to
the evaluation cones now gives the claimed compatibility. This
argument only uses exactness and the natural pairing on $\Phi$.

For a cycle of degree $m$ in relative chains its exterior square
is $v^{-m}$ times the exact suspension comparison on the source
$k[m]$. Indeed the localized group in degree $2m$ of this line
is one-dimensional and the square is nonzero. In the coordinates
of \eqref{ins:space} the leading ordinary component is therefore
$v^{-m}$ times the original class, with possible terms in lower
ordinary degrees. To see the bound and the leading term directly,
factor through a finite simplicial pair of dimension $m$ and
collapse its lower skeleton as in \eqref{ins:triangular}.
For the duality image of $u$, $m=s+d=2s+1$. The only possible
lower relative degrees are $2s,s$. Test the square by applying
$\Phi$ to a functional of the indicated lower degree $h$.
On the exterior square the result is zero by naturality since
the original cycle maps to zero in homology. On the spatial
diagonal this test is \eqref{ins:steenrod}. For $h=2s$ the
contribution from above is $\operatorname{Sq}^1$, zero by integral
lifting. Thus the degree-$2s$ component vanishes. For $h=s$ the
remaining contribution from above is $\operatorname{Sq}^{s+1}$,
zero by instability. The coefficient at degree $s$ vanishes as
well. Undoing the suspension by $d$ gives $v^{-s}u$ for the
square of the section, as claimed.
\end{proof}

\begin{lemma}\label{ins:through}
The data \eqref{ins:maps}--\eqref{ins:relations} can be imposed at
all the cofibers of \S\ref{ins:family}.
\end{lemma}

\begin{proof}
First induce the data of Lemma~\ref{ins:point} from a point to
$B\mathcal G_d$. This gives the required structure on the regular
module. All the fixed factors are transported along the same path
indexing each summand of the induced system. Thus the two factors
of an ordered composite are transported along that path, and
induction preserves its equality with the restriction of $e_2$.

We check the nilpotence in Lemma~\ref{ins:lifting}. For a homogeneous
$a\in H$ of positive degree, $aT$ in based loop homology is
primitive by the diagonal and invariance of the unit. The primitives
of $k[T]$ are spanned by $T^{2^i}$ by the binomial formula. If
$aT\ne0$ then $|a|=(2^i-1)s$, $i\ge1$, and $a^2 T$ has degree
$(2^{i+1}-1)s$, impossible for a nonzero primitive. Thus $a^2$
annihilates $T$ for every such $a$. Expanding the iterated coproduct
of $a^2$ gives squares of the terms for $a$, by commutativity of
$H$. Each has a positive square among its factors, so $a^2$ kills
every power of $T$.

For sections the kernel of evaluation at the fixed basepoint
is the other column in the two-column calculation. Under
fundamental class duality it is the image of inclusion of based
loops in free loops, shifted down by $d$. Indeed on the two
columns duality takes the top cohomology column to the bottom
homology column, and both columns survive by the free loop
calculation. Inclusion and evaluation are equivariant.
Fundamental class duality is equivariant as well, since the
top homology of sphere chains gives a natural inclusion by
truncation in degree $d$, and evaluation and passage to colimits
are natural under equivalences. Thus $a^2$ kills both the kernel
and the image of evaluation. Consequently $a^4$ kills
$H_*\mathcal S$ and $H_*\mathcal S^+$.

The same nilpotence follows on tensor products by the coproduct,
and on $W(\mathcal S)$ and the three reversal cells by their
finite filtrations. It follows on $\Phi(\mathcal S)$ by
\eqref{ins:phiS} and on $V(\mathcal S)$ by the injection of
Lemma~\ref{ins:phi}. All targets in \eqref{ins:relations} have
therefore been covered. Apply Lemma~\ref{ins:lifting}.
\end{proof}

\subsection{Comparison with the original cover}
We explain why these unfiltered constructions give maps on the
actual family with fiber $\widetilde M$. For $P=S^d,\widetilde M$ let $g\colon P\to P_{(2)}$
be the localization. There are equivalences
\begin{equation}\label{ins:loc}
 \mathcal Q_P\simeq g^*\mathcal Q_{P_{(2)}},\qquad
 \mathcal S^+(P)\longrightarrow
 \Gamma(P,g^*\mathcal Q_{P_{(2)}})\longleftarrow
 \mathcal S^+(P_{(2)}),
\end{equation}
where $\Gamma$ denotes sections and both arrows are equivalences.
Indeed $\Omega g$ is an $\F_2$-homology equivalence by the same
localization argument as \eqref{ins:aut}, now on connected loop
spaces. Restriction of systems along $g$ is an equivalence by
the based chain algebra description of \S\ref{ins:family}.
Sections are maps from the constant unit. The comparison
\eqref{ins:phiS} extends over these equivalences. The natural
map from $\Phi$ of sections to sections of $\Phi$ is an equivalence
first on $S^d$ by finite cellular limits, then on $Z_d$ by
\eqref{ins:loc} and the natural spatial diagonal on loop fibers,
and then on $\widetilde M_{(2)}$ and $\widetilde M$ in the same way.

The unit, reversal, squares and cap correspond in \eqref{ins:loc}.
For the last assertion use the bottom projection by connectivity
on the reduced based chains. For \eqref{ins:sweep} compare the
first section on $P$ with its image and use for the second a
section on $P_{(2)}$ and its restriction. Evaluation at $g(a(r))$
is the evaluation of this restriction at $a(r)$, and applying
$g$ to the insertion gives the insertion of the images. The
comparison on parameter colimits is induced by applying $g$ to
$a$. At both endpoints use the same comparisons of the two
section factors, so that interchange interchanges the comparisons.
Equivalently take the diagonal path of the square of the two
change-of-factor homotopies. This identifies the glued maps,
including their edge terms. These arguments are natural on
pointed families, so via \eqref{ins:aut} we get
\eqref{ins:maps}--\eqref{ins:relations} on the original family
over $M$. No lengths on localized spaces enter this argument.

\subsection{The intermediate coefficients}
On $M$, include and project the summand $B$ of \eqref{ins:split}
at each linear operation. In the equation for $e_2|_0$ a further
summand must be retained. In fact the map $u$ on input $B$ factors
up to homotopy through $\mathcal S\otimes D_1$ for a finite sum
$D_1$ of monomial summands of $B_\infty$ containing $B$. Maps
out of $B$ over $M$ commute with filtered colimits, by taking
fiber duals followed by sections on a finite CW complex. Use
the actual components
\[
   a_0'\colon B[s]\to\mathcal S\otimes D_1,\qquad
   b_0'\colon D_1[s]\to\mathcal S\otimes B
\]
of the ambient $u$. The omitted component on input $B$ is
nullhomotopic by the factorization, so the projected vertex of
$e_2$ is homotopic to $(1\otimes b_0')a_0'$. If $i_1,p_1$ are the
inclusion and projection of $B$ in $D_1$, the projected single
map is $p_1a_0'=b_0'i_1$, suppressing the identities on sections.
Capping $a_0',b_0'$ gives $\eta\otimes i_1,\eta\otimes p_1$
respectively by projection. All other relations are linear
in the maps, in particular the relation on the entire edge
involving $H_1$.

For a map $P\to Z\otimes Q$ with finite coefficient objects $P,Q$
we may transpose just these indices to get
$Q^\vee\to Z\otimes P^\vee$ with the same operation degree.
Put $E'=D_1^\vee$, and denote the resulting maps by
\[
 \begin{gathered}
 a=(b_0')^t\colon C[s]\to\mathcal S\otimes E',\quad
 b_1=(a_0')^t\colon E'[s]\to\mathcal S\otimes C,\\
 \iota=p_1^t\colon C\to E',\qquad p=i_1^t\colon E'\to C.
 \end{gathered}
\]
Contraction of the shared index reverses the order of the two
operations. Thus transpose the projected $e_2$ and apply $\tau$
on its section factors. On $V(\mathcal S)$ the latter operation
is naturally homotopic to the identity. On a perfect complex
it is induced by the interchange on the free resolution, a lift
of the identity on $k$, hence homotopic to the identity by
comparison of resolutions. The homotopy is independent of the
complex, so passes to the filtered colimit. Restrict that homotopy
through the edge before applying $H_1$. It transports both the
nullhomotopy of the sweep and the localized equality.

We continue to denote the resulting maps on $C$ by $u,e_2,u_3$.
We have \eqref{ins:relations} with the equation for the vertex
of $e_2$ replaced by
\begin{equation}\label{ins:mixed}
 \begin{split}
 e_2|_0&=(1\otimes b_1)a,\qquad u=pa=b_1\iota ,\\
 Y_1a&=\eta\otimes\iota,\qquad Y_1b_1=\eta\otimes p .
 \end{split}
\end{equation}
In particular $E'$ is a finite sum of shifts of $C$. All indices
transposed here have finite total homology.

\section{Insertions with a uniform bound on length}\label{ins:filtered}

For $0<a<c$ let $D=D(a,c)=(\mathcal X^{<c},\mathcal X^{<a})$,
$D[h]=D(a+h,c+h)$ and $D/2=D(a/2,c/2)$. In this notation $[h]$
on a pair increases both bounds. Use $b^*C$ on chains and its
dual $b^*B$ on cochains. Denote ordinary and circle-equivariant
cohomology by $O_D,E_D$ respectively. Write $O'_D$ for the ordinary
cohomology using $E'$ of \eqref{ins:mixed} on chains. Denote by
$\delta,\delta'$ the slant products of rotation with the fundamental
class of $\T$. In particular $\delta$ has degree $-1$. Put
$y=\delta z$ using scalar coefficients.

An operator of bounded increase $h$ on cohomology has source at
$D[h]$ and target at $D$, naturally in both bounds. Any larger
increase is allowed by restriction. In a composite we add the
increases. In equations we take the same increase on both sides,
writing $1$ for restriction. In particular we use fixed increases
when the two bounds of the pair tend to infinity.

\begin{proposition}\label{ins:operations}
With the choice of Proposition~\ref{ins:coeff}, the following maps
exist with bounded increases independent of $a,c$.
\begin{enumerate}
\item There are ordinary operations
\[
 t\colon O\to O,\qquad t_1\colon O\to O',\qquad
 t_2\colon O'\to O
\]
of degree $-s$. With $p^*\colon O\to O'$ of degree zero they satisfy
\begin{equation}\label{ins:ordinary}
 \begin{aligned}
       t&=t_2p^*,&  [t,z]&=0,& [t,y]&=1,\\
       t_1z&=zt_1,& yt_1+t_1y&=p^*,& [\delta,z]&=y .
 \end{aligned}
\end{equation}
Here $z,y$ also denote the multiplications, and $z^2=y^2=0$
as operators on both systems.
\item $[\delta,t]z$ has a lift through the first three cells for
reversal. That is, on cochains it extends to an equivariant map
with $K_3$ tensored into the source, giving the indicated operation
at the vertex.
\item There is a $k[U]$-linear operation $R\colon E_{D[h]}\to E_D$ of degree
$-2s-1$, where $U\in H^2(B\T;k)$ is the generator. It descends
to the quotient by $k[U]$-torsion. In the coordinates on the
halved pairs of \eqref{eq:coord} below it acts after inverting
$U$ by
\begin{equation}\label{ins:localized}
                         U^{-s/2}[\delta,t].
\end{equation}
The increase for $R$ can be chosen twice that used on the halved
pairs. For restriction $q^*$ from circle-equivariant cohomology to ordinary
cohomology we have
\begin{equation}\label{ins:modU}
         q^*R=(t_2\delta't_1+t_2t_1\delta)q^* .
\end{equation}
Thus on the image of $q^*$ in ordinary cohomology, the
formula modulo $U$ is given by the mixed ordinary operations.
\end{enumerate}
\end{proposition}

We first show that the section operations can be taken with a
uniform bound. In particular, this bound will be independent of
the distance of the two marks. We then prove the three assertions
of the proposition.

\subsection{Sections on the lifted triangulation}
Choosing a lift of $x\in M$ identifies the fiber of
$b\colon\mathcal X^{<l}\to M$ over $x$ with $\La^{<l}\widetilde M$. Changing the lift translates all the data.
We construct complexes of sections on $\widetilde M$ with the action of $G$,
so they give systems over $M$. We use $H^1$ loops for bounded
length. At infinite length their comparison with continuous loops
is an equivalence, by polygonal approximation on compact families
using sufficiently fine subdivisions and short geodesics. The
homotopies on $H^1$ families can use pointwise shortest geodesics
between uniformly close loops, which vary continuously in $H^1$.

Take successive subdivisions of a triangulation of $M$, fine
enough that the closure of each new vertex star lies in an old
open star. Lift all stars to $\widetilde M$ and choose these assignments
equivariantly. Use as labels $U$ the nonempty intersections of
open stars at one stage. Their closures are compact contractible
closed stars. Assign a finer intersection $V$ to the intersection
$rV$ of the assigned older stars, composing for several refinements.
In particular $\overline V\subset rV$. We take a sequence with
mesh tending to zero.

For $L>0$ let $\mathcal A_L(U)$ be the space of continuous
families $x\mapsto a_x$ of based $H^1$ loops at $x\in\overline U$
of lengths $<L$, with the compact-open topology. Use
$S_L(U)=k[\mathcal A_L(U)]$ with restriction maps. Take the
normalized complex for the limit, with a term in $S_L(U_j)$
shifted down by $j$ for each strict flag
\[
                         U_0\supset\cdots\supset U_j .
\]
The differential is the internal differential plus the alternating
face coboundary, restricting to $U_j$ for the last face. Keep
families of entries taking only finitely many values up to deck
translation for each flag type on the quotient. Pull back under
refinement by applying $r$ to a flag, taking zero on degeneracies,
and restricting the result to the last closure. Denote the
filtered colimit over the subdivisions by $\mathcal S_L^+$, and
the kernel of its fiberwise augmentation by $\mathcal S_L$.
The splitting is again given by constant loops.

We have an equivariant equivalence
\begin{equation}\label{ins:limit}
            \operatorname*{colim}_{L}\mathcal S_L^+\simeq
                                    \mathcal S^+(\widetilde M) .
\end{equation}
At $L=\infty$, evaluation compares $S_\infty(U)$ to the sections
of the based chain system on $U$. This is an equivalence since
evaluation at any one point on each side is an equivalence by
contractibility and transport. The comparison respects restriction,
and the limit over the cover computes sections, by subdivision
or the contractible nerve of labels containing each point. To
impose the finiteness of values use the filtration by flag length,
at most $n$. On each column every family of homology classes has
finitely many representatives up to translation, since each fiber
homology in a fixed degree is finite \emph{as a set}. If the
entries of a finite list are boundaries, we need only finitely
many primitives. Thus the subcomplex gives the same column
homology. Finally every finite list of singular simplices of
$\mathcal A_\infty(U)$ has a common length bound by compactness.
The same proof works with reversal and with the reduced summand.

For later use, the complexes with finitely many values also admit
a description by finite diagrams. Partition each type of flag
into finitely many parts. Include in the type the relative
translations of its faces, of which there are finitely many.
Starting at dimension zero refine the partitions to make all
face maps descend, by taking inverse images of the partitions
already chosen. This stops by dimension $n$. The resulting
finite semisimplicial diagrams have one copy of the value complex
per part, with face maps given by restriction and the prescribed
relative translations. Their totalizations consist precisely
of the arrays constant on each part in these coordinates.
Refinement repeats the entries and respects the evaluation maps.
The filtered union of these totalizations is the complex just
described. Translation permutes the diagrams,
and no finite invariant partition of $G$ is required. We can
therefore apply the limit pairing on each such diagram, and use
exactness of $\Phi$ for its comparison with these limits.

\subsection{Evaluation at varying points}
For a mark $m\colon P\to \widetilde M$ on an input space resolve $k[P]$
by the colimit of $k[m^{-1}U]$ over inclusions. Its augmentation
is an equivalence by open-cover subdivision, since the labels
containing a small simplex have contractible nerve by intersection.
On this resolution the evaluation is the actual map
\[
                    (p,a)\longmapsto(p,a_{m(p)}).
\]
It pairs the limit of sections with the colimit of inputs by the
restriction cones and is natural for maps of marked spaces.
In particular it applies to both bounds of a relative pair.
For two marks use two independent resolutions and the symmetric
tensor pairing before concatenation. At equality of the marks use
the diagonal from one resolution to both. This induces the identity
on the augmented input, so gives the comparison also in complexes
with interchange, where averaging would be unavailable.

We give details for the moving mark in \eqref{ins:sweep}. Start
with the second section on one subdivision and take the first
on finer ones. For a fine intersection $V$ and a coarse one $U$ put
\[
 \begin{split}
 P(V,U)=\{(r',a)\in[0,1]\times\mathcal A_L(V):
              a_x(r')\in U\text{ for every }x\in\overline V\},\\
                 P(V)=\operatorname*{colim}_{U} k[P(V,U)] .
 \end{split}
\]
These sets are open by compactness, covariant in inclusions of
$U$ and admitting restrictions as $V$ shrinks. Only finitely many
$U$ occur for each $V$, since $L$ is bounded and the lifted cover
is locally finite on compact sets in the complete Riemannian
cover. The augmentation of $P(V)$ to the chains of the union is
an equivalence by the same intersection argument.

On taking the sections in $V$ as above and passing to the colimit
over finer subdivisions, the inclusions of these unions induce
an equivalence to $C_*([0,1];k)\otimes\mathcal S_L^+$. In fact a
finite list up to translations of simplices of the latter complex
uses compact parameter sets times old closures. The evaluations
$(r',a,x)\mapsto a_x(r')$ are uniformly continuous there. After
refinement every new closure maps into a coarse star for each
parameter value, by a uniform Lebesgue number on the compact
quotient and its lifted stars. The star may depend on the parameter,
which is why we took the union. Thus in the filtered colimit all
these chains belong to the subcomplex. Inclusions are injective
on chains before passage to that colimit. For the augmentation
from $P(V)$ use the finite flag filtration, choosing primitives for
finite lists as for \eqref{ins:limit}. This works on the diagram
including both endpoints.

For $b\in\mathcal A_{L'}(U)$ form at $x\in\overline V$
\[
               a_x[0,r']\, b_{a_x(r')}\, a_x[r',1] .
\]
This is a family in $\mathcal A_{L+L'}(V)$. Retain the durations
of the parts of $a_x$, give $b$ one unit, and rescale the total.
Continuity in $H^1$ follows in local coordinates by continuity of
translations in $L^2$ on derivatives extended by zero. The norm
on a shrinking subinterval tends to zero since its time scale
stays fixed. These assertions hold on compact families as well.
Pair with the second section on $P(V)$ and take sections in $V$.
The number of possible coarse flags relative to $V$ is finite,
as are the lists of values of both inputs, so the finiteness
condition is preserved. Refining the coarse subdivision uses
$P(V,U_{\rm new})\subset P(V,rU_{\rm new})$ and restriction of
the second section.

\subsection{The endpoints of the sweep}
At either endpoint the labels for $V$ are the coarse $U$
containing $\overline V$. They include $rV$ and have a least
element by intersection. Thus the endpoint augmentation is
an equivalence already as a diagram in $V$. The choice of
this vertex alone does not give a natural transformation, since
the inner colimit uses inclusions while the outer limit uses
restrictions. On a flag $V_0\supset\cdots\supset V_j$ take the
degree-$j$ component from $S_L(V_0)$ to the endpoint of $P(V_j)$
given by restriction to $V_j$ followed by the colimit simplex
\begin{equation}\label{ins:reverseflag}
                 [rV_j\subset\cdots\subset rV_0] .
\end{equation}
Use zero on degeneracies. All labels contain $\overline V_j$.
Deleting an internal vertex omits that flag vertex. Deleting the
first colimit vertex applies inclusion into the next label. This
agrees with restriction of the preceding flag from $V_{j-1}$ to
$V_j$, giving the family on $V_j$ with label $rV_{j-1}$. Deleting
the last vertex uses restriction of the source to $V_1$. These
are exactly the identities for a coherent natural transformation
by the simplicial boundary formula. Augmentation is the identity
on vertices and kills higher components. Thus this is an inverse
to the endpoint augmentation, compatible with composition of
refinements. It agrees up to homotopy with the endpoint of
the inverse used for the interval after refinement. Indeed
composition with the augmentation is an equivalence on mapping
spaces, so the space of lifts of the identity with the given
augmentation homotopy is contractible.

The flag used for the second section in \eqref{ins:reverseflag},
read in section order, is $rV_0\supset\cdots\supset rV_j$.
More explicitly, for section entries $a,b$ sum over $0\le k\le j$
the pointwise pairings of
\[
 a[V_0,\ldots,V_k]\big|_{\overline V_j}
     \quad\text{and}\quad b[rV_k,\ldots,rV_j]\big|_{\overline V_j}.
\]
The prefix supplies the first entry by restriction from $V_k$.
On the suffix \eqref{ins:reverseflag} supplies the colimit simplex
$[rV_j\subset\cdots\subset rV_k]$ read in reverse by the second
entry. Thus the endpoint pairing is
restriction to the finer subdivision followed by the ordered
diagonal for the product of limit cochains. This represents the
canonical map from the tensor product of the limits to the limit
of the pointwise tensors, given by the evaluation cones.

For the exchange homotopy use the diagonal of the common flag
resolution into the two independent resolutions. Before passing
to tensor chains this diagonal is strictly symmetric. On tensor
chains take the Alexander--Whitney diagonal with the first
section on the prefix, and its cup-one homotopy to the transpose.
Here is why this gives the same comparison as at a common mark.
On every flag simplex the two diagonals and their homotopies
are carried by the tensor square of the chains of that simplex.
Write $\delta_0,\delta_1$ for the diagonals and $h_0,h_1$ for
the homotopies, so $\partial h_i=(1+\tau)\delta_i$ in the
mapping complex. We need comparisons $c,c'$ satisfying
\[
       \partial c=\delta_0+\delta_1,\qquad
       \partial c'=h_0+h_1+(1+\tau)c .
\]
The second right-hand side is a cycle by the first identity.
For each equation extend from the faces by adding the already
assigned value on the boundary and filling the resulting cycle.
The two diagonals have the same augmentation, and the augmented
tensor square is acyclic.
For the fillings use coning $h$ to the first vertex and
$h\otimes1+\iota\epsilon\otimes h$ on the tensor square,
where $\iota\epsilon$ projects to that vertex by augmentation.
These formulas commute with order preserving surjections of
simplices and with deck translation. This
proves independence up to homotopy with the specified endpoint
comparisons. It applies also to the comparison obtained by
shuffling into chains of the product and using the ordinary
diagonal there, since the product of the two simplices is
contractible. Every subflag restricts to the last label of the
original flag, so all these fillings preserve the length bounds.
Explicitly, write $S$ for the sweep and $M_0,M_1$ for its
ordered endpoint maps. The exchange homotopy $D$ gives
\[
     \partial S=M_0+M_1,\qquad \partial D=M_1+M_0\tau .
\]
Thus $\partial(S+D)=M_0(1+\tau)$. On the vertex and edge
entries of the resolution the glued map of degree one is
\[
     H_1\colon W(\mathcal S_L)\longrightarrow\mathcal S^+_{2L},
     \qquad (e_0,e_1)\longmapsto(S+D)e_0+M_0 e_1 .
\]

To compare with two actual successive insertions, resolve the
external marked space $P$ by $m^{-1}V$. Over $m^{-1}V\times P(V,U)$
the map
\[
           (p,r',a)\longmapsto(p,r',a_{m(p)})
\]
lands in the $U$ term of the resolution at the next mark on the
first inserted loop. It respects both sets of arrows. On this
diagram the two evaluations give the same loop, including at the
two ends. There the flags are \eqref{ins:reverseflag} or their
images in the common resolution of the two marks. This is also
the comparison used at the coincidence of independently moving
marks. After augmentation this proves the equality for the
iterated evaluation with its endpoint homotopies. Taking $x\in V$
as external parameter gives the comparison to the unbounded
map \eqref{ins:sweep}, since on $P(V,U)$ the second mark factors
through $U$.

\subsection{The cap and the localized comparison}
For the bounded cap use the diagonal of $\mathcal A_L(U)$,
retaining one copy in $S_L(U)$ and applying on the other
\[
       S_L(U)\longrightarrow S_\infty(U)\longrightarrow
       S_\infty(U)_{\rm red}\longrightarrow k[s].
\]
The last map is the projection by connectivity on the unrestricted
system. It agrees after evaluation with the suspension of the
relative orientation. Indeed both functionals kill constant
loops and evaluate to one on $T$, by transgression in the based
path fibration. This determines the map of systems to $k[s]$
on the $s$-connective reduced chains by truncation. Apply the
comparison first to unrestricted families and then precompose
with the bounded ones. The loop diagonal commutes with evaluation,
so this compares the entire bounded output of the cap.

For $\Phi$ use \eqref{ins:space} on the spaces $\mathcal A_L(U)$.
The finite totalizations and filtered union above give
\[
          \Phi(\mathcal S_L)\simeq k[v,v^{-1}]\otimes\mathcal S_L
\]
naturally on the evaluation cones. At a repeated input use both
marks along the diagonal of the same resolution. Let $P_0$ be its
input chains, with trivial action of half rotation. For any complex
$D_0$ with involution the natural map
\[
 P_0\otimes(D_0^{h\tau}[1/v])\longrightarrow
                       (P_0\otimes D_0)^{h\tau}[1/v]
\]
is induced by adjunction before localization. Compose with the
comparison from $\Phi$ to actual localized homotopy fixed points.
On chains of spaces the resulting map is induced by the spatial
diagonal, as follows by evaluation at points in \eqref{ins:space}.
Both inserted loops on this diagonal are identical, and joining
them at the two marks is repetition of the single join. We use
the full loop chains at the joins, even for sections taken in
the reduced summands. The coefficient $C$ at the additional point
is a single extra factor throughout.

After taking colimits over the input resolution and over the
additional point, use the natural map from the colimit of homotopy
fixed points to the homotopy fixed points of the colimit. This
suffices for the cohomology identity. Indeed compose with any
equivariant cohomology class of the output and evaluate on
ordinary repeated input cycles. With trivial action on those
cycles and coefficients over a field this detects each Laurent
coefficient. Thus the localized comparison still refers to the
actual spatial diagonal. No commutation of a completed resolution
with an infinite limit of section entries has been used.

\subsection{Choice of one length bound}
Return to the maps \eqref{ins:maps} after
\eqref{ins:mixed}. The operations used there pass to the colimit
in \eqref{ins:limit}. For the finite tensor products and the
finite resolutions this follows immediately. For $V,\Phi$ it
follows by construction. For the bounded cap and the sweep, with
an increase from $L$ to $2L$ for the latter, we have just proved
the comparisons. Maps out of the shifts of $C,E'$ over $M$
commute with this filtered colimit, since they are computed by
fiber duals and sections over a finite complex. Choose the maps
at a finite stage, and choose the finitely many homotopies of
\eqref{ins:relations} and \eqref{ins:mixed} at some larger finite
stage. The primitive of the sweep may require such a larger stage.
The equality in $\Phi$ is imposed before comparison with actual
localized homotopy fixed points, and uses the full exchange
resolution.

All evaluations and their homotopies are made on the lifted
families, compatibly with translation. Passing to the colimit
over the additional point gives maps with coefficients on the
total space. The lengths at every join are at most the sums of
the respective lengths, naturally for both open bounds of a pair.
Thus one fixed increase suffices for these operations and
homotopies on every input pair. In the computations below we
increase it a finite number of times for compositions.

\subsection{The ordinary relations and reversal}
On chains put the inserted loop before the old loop and keep
the initial point. Use $a,b_1$ of \eqref{ins:mixed} for the two
maps, denoting the operations by $I_a,I_b$. Dually set
$t_1=I_b^*$ and $t_2=I_a^*$, and let $t$ be dual to insertion
of $u$. The equation $u=b_1\iota=pa$ gives $t=t_2p^*$. The
initial mark has not changed, so these insertions commute with
multiplication by $z$. Pinching the traversal circle at the
two joins splits $y$ into the suspensions on the two loops.
Consequently the commutator with capping by $y$ is insertion
of the capped section. The bounded comparison above and
\eqref{ins:mixed} give $yt_1+t_1y=p^*$ and $yt+ty=1$,
since the unit section gives the ordinary comparison by erasing
a constant interval. The rotation formula gives $[\delta,z]=y$
by the product rule.

By \eqref{ins:alpha}, $z^2=z\,b^*\alpha_d$. Apply
$\operatorname{Sq}^s$ to the pullback of $z$ under rotation,
which is $z+\theta y$ with $\theta$ the generator on the time
circle. Comparing the coefficients of $\theta$ gives
$y^2=y\,b^*\alpha_s$ by the Cartan formula. Both squares thus
vanish as operators by Proposition~\ref{ins:coeff}(3), also on
the finite sum of shifts. This proves \eqref{ins:ordinary} and
the square assertions.

For reversal start the output at the midpoint of the inserted
loop. Give the two halves of the insertion duration $1/4$ each,
with the old loop of duration $1/2$ between them. This join is
equivariant for reversal of both loops. Use $u_3$ and at the
vertex rotate back to recover $t$. An equivariant chain operation
with $K_3$ tensored into its source gives the analogous cochain
operation by evaluating the output cochain on the chain operation,
with the same parameter. Rotation slant lifts too, since the
fundamental class of the circle is the top truncation inclusion
equivariantly for reflection over $k$. The mark defining $z$
is reversal fixed. Compose the lifts using the parameter diagonal
on $K_3$, for instance the cellular diagonal on the antipodal
two-sphere. This proves assertion (2).

\subsection{Insertions at opposite points}
Now $\tau$ acts on loops by half rotation. At the beginning of
each half insert one section factor of $e_2$. Use equal durations
for the two insertions and equal durations for the old halves.
This is equivariant when rotating the input and exchanging the
two factors. Using $V\to\mathcal T$ the map $e_2$ gives an
equivariant operation, hence on half-turn cohomology a $k[v]$-linear
map of degree $-2s$. For the circle bundle $D_{h\langle\tau\rangle}\to D_{h\T}$
associated to the line of weight two, $v$ restricts to the generator
of $H^1(\T/\langle\tau\rangle;k)$ on each fiber, so
\[
              H^*_{\langle\tau\rangle}(D;b^*B)=E_D\oplus vE_D,
                         \qquad v^2=U .
\]
See \eqref{eq:half} below. Apply the operation to the first
summand and take the coefficient of $v$ in this decomposition.
This gives the $k[U]$-linear map $R$ of degree $-2s-1$, preserving
torsion by linearity.

After inverting $v$ restrict to repeated loops. On the whole
half-turn group the operation there is $v^{-s}t$, by the
localized comparison and \eqref{ins:relations}. In the coordinates
of \eqref{eq:coord}, the circle summand is given by
$J(x)=x+v\delta x$ on the ordinary groups of the halved pairs,
extended over $k[U,U^{-1}]$. Now $\delta^2=0$ and
\[
             tJ(x)=J(tx+U\delta t\delta x)
                           +vJ\big((\delta t+t\delta)x\big).
\]
Since $s$ is even this gives \eqref{ins:localized}. Enlarge the
original increase if necessary so its half covers all comparisons
on the halved pairs.

\subsection{The coefficient modulo \texorpdfstring{$U$}{U}}
Restrict the exchanged operation to the first two resolution
cells, using the free antipodal circle. Over its quotient circle
trivialize the input by rotating through $r$, $0\le r\le1/2$,
and the output by rotating back through $r$. Under these
trivializations classes from circle-equivariant cohomology become constant,
since the trivialization uses the circle action itself. Equivalently
the extending principal circle bundle has been trivialized by
this rotation. The class $v$ integrates to one over the quotient
circle. Thus $q^*R$ is obtained by dualizing this path operation
and applying it to $q^*$ of the input. The operation includes
the edge of $e_2$.

We spell out the path comparison. Give each of the inserted loops
and the original loop $\beta$ duration one, so the output has
period three. The durations in successive insertions can be
adjusted to these values by a homotopy through positive durations
preserving length. For the two insertions, now called $a,b$, use
coordinates
\[
       (r,h,w)\in\mathbb R/\Z\times[0,1]\times\mathbb R/3\Z .
\]
Insert at $\beta(r),\beta(r+h)$ and start the output at $w$
measured from just before $a$. At $h=0,1$ the collision retains
the indicated order. Exchanging $a,b$ changes coordinates by
\[
                    (r,h,w)\longmapsto(r+h,1-h,w-1-h).
\]
The path above is $(r,1/2,-3r)$ with exchanged endpoints.
Another path from $P=(0,0,0)$ to its exchange consists of
\[
 \begin{array}{ll}
    p_0=(0,0,w),&0\le w\le1,\\
    c_0=(0,h,1+h),&0\le h\le1.
 \end{array}
\]
In coordinates $r+h/2,w-h/2$ the exchange translates by
$(1/2,-3/2)$ modulo the periods and reflects $h$. Retract $h$
to $1/2$ in these coordinates. In the plane of the two lifted
coordinates the displacements of the two paths are
$(1/2,-3/2)$ and $(1/2,3/2)$. They therefore agree up to one
full output rotation, after which linear interpolation gives
a homotopy through paths with exchanged endpoints. With $\Delta$
denoting ordinary rotation on chains the extra rotation contributes
$\Delta I_b I_a$. At $P$ the two inserted loops occur in
the order $a,b$, whereas composition $I_b I_a$ inserts them
in the order $b,a$ before the original loop. To compare these
orders use the endpoint maps $M_0,M_1$ and the exchange homotopy
$D$ constructed above. For the vertex and edge entries $e_0,e_1$
of the paired insertion we have
\[
  \partial(D e_0+M_0e_1)
   =(M_1+M_0\tau)e_0+M_0(1+\tau)e_0
   =(M_1+M_0)e_0 .
\]
Here $\partial e_0=0$ and $\partial e_1=(1+\tau)e_0$.
Concatenating with the original loop and applying the rotation
cycle therefore gives the same extra term in either order.

In $I_b\Delta I_a$ the part of the rotation on $\beta$ is $c_0$.
On the other part, $b$ is inserted inside $a$ at time $r'$ and
the output starts just before $b$, at $w=r'$. This part together
with $p_0$ has exchanged endpoints. Contract $w$ on both parts
simultaneously to zero. Indeed at $r'=1$ the value is the end
of $p_0$ throughout the contraction, and at $r'=0$ it is the
exchange of the beginning of $p_0$. This leaves precisely
\eqref{ins:sweep} inserted at the old mark. The two occurrences
of $p_0$ in the comparison cancel over $k$.

We now track the edge entry of $e_2$ throughout the homotopy.
Each path with
exchanged endpoints uses $e_0$ on the path and $e_1$ at its initial
point. The boundary of the latter cancels the endpoint discrepancy.
During a homotopy of paths use the same correction on the path
of initial points. This cancels the two side terms by the same
formula. Taking the opposite cellular diagonal changes $e_1$ by
$(1+\tau)e_1$, a boundary by the next resolution cell of $e_2$.
Changing the vertex by a homotopy $g$ replaces the edge by
$e_1+(1+\tau)g$, by the differential of the two-cell complex.
Thus the homotopy in \eqref{ins:mixed} allows use of the actual
mixed ordered composite as vertex throughout. The two corrections
at $P$ cancel. For the contracted path, $P$ has order $a,b$,
so it corresponds to the final endpoint $M_1$ of the sweep.
With the correction there, the reversed sweep gives
$(S+D\tau)e_0+M_1e_1$, since $\partial(D\tau)=M_0+M_1\tau$.
Let $\epsilon_2$ be the entry of $e_2$ on the next resolution
cell, so $\partial\epsilon_2=(1+\tau)e_1$. Then
\[
 \big((S+D\tau)e_0+M_1e_1\big)+\big((S+D)e_0+M_0e_1\big)
       =\partial(D e_1+M_0\epsilon_2).
\]
Thus the contribution of the contracted path is homotopic to
$H_1(e_2|_W)$, which is nullhomotopic by \eqref{ins:relations}.
The endpoint comparisons
of \eqref{ins:reverseflag} apply to these collisions and to the
moving mark within $a$.

The chain operation therefore reduces to the sum of the two rotation terms
$I_b\Delta I_a+\Delta I_b I_a$, with the middle rotation on
the intermediate coefficients in the first summand. Duality
gives \eqref{ins:modU}. In this cohomological formula the term
$t_2t_1\delta q^*$ vanishes since $\delta=q^*q_!$ and $q_!q^*=0$
by the Gysin sequence. This proves Proposition~\ref{ins:operations}
and completes the construction required in
Proposition~\ref{ins:coeff}.

\section{Circle-equivariant cohomology at two consecutive scales}\label{sec:circle}

We now estimate $\dim(\ker(1+\rho)/\im(1+\rho))$ on the ordinary
cohomology of a pair of length sublevels. We
will use only the ordinary local bounds and Propositions~\ref{ins:coeff}
and~\ref{ins:operations}. The additional point stays fixed
throughout the circle calculation.

\subsection{Pairs and restriction maps}
For $0<a<c$ put $D(a,c)=(\mathcal X^{<c},\mathcal X^{<a})$ and
$D(a,c)/2=D(a/2,c/2)$. Write $D[h]=D(a+h,c+h)$ when
$D=D(a,c)$. The cohomology in this and the following sections
uses $b^*B$ on cochains, dual to $b^*C$ on chains. Put
\[
        O_D=H^*(D;b^*B),\qquad E_D=H^*_{\T}(D;b^*B)
\]
using the Borel construction, and omit the subscript when
the pair is understood. Reversal acts on ordinary cohomology.
For a regular pair both endpoints are regular for $F$. We
also use energy sublevels at the corresponding squared cuts,
by the comparison of Proposition~\ref{prop:local}. The projection
$D(a,c)\to(\La_{[1]}^{<c}M,\La_{[1]}^{<a}M)$ forgetting the additional point
is the pullback of $e\colon N_0\to M$ by $\operatorname{ev}_0$.
It has fiber $\widetilde M$ and trivial homology monodromy.
The relative Serre spectral sequence adds at most $d$ to the degree
range and at most a factor two to the total dimension for
a crossing. The finite filtration of $B$ adds bounded shifts
and a fixed factor by Proposition~\ref{ins:coeff}. Thus all
ordinary bounds continue to hold with a larger constant.
In particular a crossing of length $l$ contributes in
\begin{equation}\label{eq:bands}
                   |i-l/\lambda|\le C_0,\qquad
                   \lambda\in\mathcal R ,
\end{equation}
with uniformly bounded total dimension. Regular pairs have
finite total dimension and uniformly bounded dimension per
degree. These statements have no extra range near degree zero
because zero mean index circles have zero local homology
in $\La_{[1]}M$ under our finiteness assumption.

We specify also the pairs which select some of the oriented
circles at one critical length $l$. Work with energy $E$ on
the Hilbert manifold downstairs, and write $H'=l^2$.
Choose disjoint invariant tubes of the finitely many oriented
critical circles, exchanged in pairs by reversal. The circles
are distinct from their reversals, since equality up to a
shift would give zero velocity at a reflection fixed time.
Take smooth invariant functions $0\le\theta_i\le1$ supported
on the tubes and identically one on smaller tubes, also
exchanged by reversal. One can use squared distance to the
compact smooth orbit in the ambient $H^1$ space of a Euclidean
embedding, giving bounded derivatives. For a subset $S$ use
\[
 V_S=\{E+2\epsilon\textstyle\sum_{i\notin S}\theta_i
                     < H'+\epsilon\},\qquad
 V_-=\{E<H'-\epsilon\}.
\]
Pull these sets back with the additional point. For sufficiently
small $\epsilon>0$, $V_-\to V_\varnothing$ is an equivariant
homotopy equivalence relative to any fixed lower outer cut.
In fact on a small closed band outside the smaller tubes
the gradient norm has a positive lower bound by Palais--Smale.
For the induced strong $H^1$ metric this follows directly by
taking a uniformly and weakly $H^1$ convergent subsequence and
testing the first variation on the tangent projection of
$\gamma_j-\gamma$. The derivative of the projection gives an
error bounded by a constant times
$\|\gamma_j-\gamma\|_\infty E(\gamma_j)$, so
$\int\langle\dot\gamma_j,\dot\gamma_j-\dot\gamma\rangle\to0$.
The negative gradient divided by one plus its squared norm
is bounded in the complete metric. Cut it off just below the
band. It decreases all the perturbed functions there away
from critical points, since the perturbing derivatives have
support outside the smaller tubes. Above $H'-\epsilon$ in
$V_\varnothing$ those tubes are absent. Flow for a common
time into $V_-$, lifting with the additional point unchanged.

Because the supports are disjoint, intersections and unions
of the $V_S$ correspond to intersections and unions of the
sets of labels. Open excision therefore gives a direct sum
over the selected labels relative to $V_\varnothing$, with
restriction given by projection, also on Borel constructions.
In particular all the ordinary estimates follow from those
for the full crossing, since each selection is a summand.
We need only \eqref{eq:bands} for the union of the listed
intervals at a crossing. We do not need to identify an
individual summand with a prescribed local model.

\subsection{Localization and rotation}
Let $\tau$ be half rotation. Write $U$ and $v$ for the polynomial
generators on $B\T$ and $B\langle\tau\rangle$, with degrees
two and one, respectively, so $U$ restricts to $v^2$. For the circle bundle
$q\colon E\T\times D\to D_{h\T}=E\T\times_{\T}D$, put
\[
 \mathcal T=\operatorname{tors}_{k[U]}E_D,\quad F_D=E_D/\mathcal T,
 \quad L_D=q^*E_D,\quad T'=q^*\mathcal T,\quad Z=\ker(U:E_D\to E_D).
\]
Since $E_D$ is bounded below, lifts
of a homogeneous basis of $E_D/UE_D\subset O_D$ generate it by degree
induction. Thus $E_D$ is finitely generated with only $U$-primary
torsion by grading. The Gysin sequence and freeness of $F_D$ give
\begin{equation}\label{eq:gysin}
 L_D=E_D/UE_D,\quad O_D^i/L_D^i\simeq Z^{i-1},\quad
 T'=\mathcal T/U\mathcal T,\quad W:=F_D/UF_D=L_D/T'.
\end{equation}
All Gysin maps have pulled back coefficients since the additional
point stays fixed. Rotation slant is $\delta=q^*q_!$ by pulling
the circle bundle back to its total space, and $\delta^2=0$.

We use $E\T$ also as a model for $E\langle\tau\rangle$. The projection
$E\T\times_{\langle\tau\rangle}D\to E\T\times_{\T}D$ is the
unit circle bundle of the line of weight two, with fiber $\T/\langle\tau\rangle$. Its Euler
class is zero over $k$ and $v$ restricts to the generator on
its fiber, by the nontrivial double cover. Hence
\begin{equation}\label{eq:half}
           H^*_{\langle\tau\rangle}(D;b^*B)
                  = E_D\oplus v E_D=k[v]\otimes_{k[U]}E_D .
\end{equation}
The fixed space is $D/2$ by repetition. A deck transformation
identifying the half rotation with the original lift must fix
the additional point, hence is the identity. In particular the
root must close on $\widetilde M$. Restriction to the fixed space gives
\begin{equation}\label{eq:fixed}
      (E_D\oplus v E_D)[1/v]\ \cong\ O_{D/2}[v,v^{-1}].
\end{equation}
Indeed for a full cut the energy replacement by polygons in
Proposition~\ref{prop:local} with an even number of edges is
equivariant for the half rotation, and lifts with the additional
point fixed. Off the fixed submanifold in this finite-dimensional
manifold the action is free. The Borel spaces there and on the
intersection with an invariant tube have bounded cohomological
dimension, also with the finite coefficient filtration. The tube
retracts equivariantly to the fixed set. Mayer--Vietoris after
inverting $v$, then the exact sequence of the pair, gives
\eqref{eq:fixed}. For selections, use the direct sum decomposition
just proved, also on fixed points, and naturality on the whole
crossing. The restriction is then an isomorphism on each summand
after localization. The triple with the preceding regular cut
then gives the assertion for the whole selected pair.
The fixed selections are precisely the
induced selections on the roots, with $\epsilon$ divided by four.
One chooses tubes of circles with no such root disjoint from
the projected fixed set, which is closed since restriction to
the first half is continuous on repeated loops and the
contractible component is closed.

In \eqref{eq:fixed} the image of $F_D[1/U]$ has the coordinates
\begin{equation}\label{eq:coord}
      x\longmapsto x+v\delta x,\qquad x\in O_{D/2},
\end{equation}
extended over $k[U,U^{-1}]$. To verify this, integrate along
the weight two circle bundle and restrict back. On $E_D\oplus v E_D$
this operator extracts the coefficient of $v$. On the fixed
space the operator is slant product with the residual circle
in the pullback by its action. Indeed pulling the circle bundle
back along itself identifies its two projections with projection
and action. Write $\theta$ for the generator of the cohomology
of the residual circle in degree one. The pullback of $x$ is
$1\otimes x+\theta\otimes\delta x$, since doubling identifies
this circle with the rotation circle of the root. The pullback
of $v$ is $1\otimes v+\theta\otimes 1$. Its restriction to an
orbit classifies the double cover of the residual circle by the
original circle. Thus integration followed by pullback sends
$x$ to $\delta x$ and $vx$ to $x+v\delta x$.
Its kernel in \eqref{eq:fixed} is exactly \eqref{eq:coord}
since $\delta^2=0$. This proves the assertion, naturally for
restrictions and exact triangles. In particular
$\rank_{k[U]} F_D=\dim O_{D/2}$.

\subsection{A uniform bound for the torsion}
\begin{lemma}\label{circle:torsion}
There is an integer $b_0$ independent of the two regular cuts
such that $U^{b_0}\mathcal T=0$.
\end{lemma}
\begin{proof}
The idea is to cut a loop into two equal time intervals.
On a product of two loop spaces the involution simply
interchanges the factors. Passing between the two problems
requires equalities of marked points. The error in imposing
those equalities will be a single class on a space of
dimension $3n$, independent of both cuts.

First take
$P=((\mathcal X^{<c/2})^2,(\mathcal X^{<a/2})^2)$
with exchange and exterior coefficients $B\boxtimes B$ at
the two additional points. Enlarge the lower space to the
union where at least one factor belongs to $\mathcal X^{<a/2}$.
Relative to the old lower space the two pieces are exchanged
and their intersection is the old lower space. By open
excision their relative complex is induced from the trivial
subgroup. Thus the map from the equivariant cohomology of the
enlarged pair to that of $P$ has kernel and cokernel killed
by $v$. For the enlarged pair the relative cochains are the
exchanged tensor square of ordinary cochains of $D/2$, by
the symmetric exterior product and K\"unneth with finite
total cohomology. Split the latter ordinary complex over $k$
and tensor the splitting with itself. Equal basis tensors
give free $k[v]$-summands. Unequal ones give induced modules,
so all torsion here is killed by $v$. Consequently $v^2$
kills torsion for $P$. Indeed $v$ times a torsion class lifts,
and the lift is torsion since the kernel is killed by $v$.

For each $t=a/2,c/2$ let $Z_t\subset\mathcal X^{<2t}$ be the
open subspace where both half lengths are $<t$. Let $D'_t$
be the pairs in $(\mathcal X^{<t})^2$ with the same image in
$N_0$ under the two marks. We have equivariant closed embeddings
\[
                  (\mathcal X^{<t})^2\xleftarrow{i} D'_t
                            \xrightarrow{j} Z_t
\]
where $j$ concatenates in two equal time slots. Its image is
equality in $\widetilde M$ of the lifted initial point and midpoint.
The two embeddings are pullbacks of diagonals under submersions,
since $H^1$ fields supported near different marks move their
values independently, and the additional point varies freely.
With $\xi$ the sign line and $x,y$ the projected initial
and additional points, their normal bundles are
\[
             \nu_i=(T_xM\oplus T_yM)\otimes\xi,\qquad
             \nu_j=T_xM\otimes\xi .
\]
For both pairs the Thom maps use cochains with support on
the submanifold, excision to a tube and then forgetting
support. An invariant tube can have variable radius.
Use one Thom class with supports on the upper space and
its restriction on the smaller open cut. Excision allows
the radius to shrink over this cut. In particular cup product
with a representative of that class and its restriction gives
a map of the two restriction diagrams before taking cones. Thus
the self-intersection and projection formulas from the
zero section and the relative cup product apply to the
relative cones, also with the coefficient maps and over
finite approximations to the classifying space.

Let $\iota$ include the $Z$ pair into $D$ and $r$ be centered
arclength reparametrization as a map from $D$ to this pair.
Then $\iota r$ is equivariantly homotopic to the identity,
with the additional point unchanged. Use the coefficient
maps $\alpha,\beta$ on the common additional point, where
$\alpha$ is the map called $f$ in Proposition~\ref{ins:coeff}(1)
and $\beta$ is its inverse up to $v^{m_0}$. The two maps
\[
        f=i_!\alpha j^*\iota^*,\qquad
        g=r^*j_!\beta i^*
\]
go from the half rotation group of $D$ to the exchange
group of $P$ and back. Writing $e_i$ for the equivariant Euler class of
$\nu_i$, use $i^*i_!=e_i$, the identity $\beta\alpha=v^{m_0}$
and the projection formula for $j$ to obtain
\begin{equation}\label{eq:gf}
                   gf(x)=v^{m_0}r^*(j_!e_i)\,x .
\end{equation}
Here the multiplier uses absolute cohomology of the upper
space, acting on the pair. 
To compute this multiplier put $L_0=\widetilde M^3/G$ with the first two
points interchanged, and let $\Delta\colon N_0\to L_0$ send
$[x,y]$ to $[x,x,y]$. This is the fixed locus since the
last point has trivial deck stabilizer. Write $\epsilon$ on $N_0$
for the equivariant Euler class of
$(e^*TM\oplus b^*TM)\otimes\xi$, using the two projections
of \S\ref{ins:family}. Evaluation at the two ends of the
first half and at the additional point pulls $\Delta$ back
transversely to $j$, and $\epsilon$ pulls back to $e_i$.
Hence $j_!e_i$ is the pullback of $\Delta_!\epsilon$.

The difference $\Delta_!\epsilon-v^{3n}$ is nilpotent uniformly.
On an invariant tube it restricts along the zero section to
$\epsilon\,e(\nu_\Delta)-v^{3n}$, which has positive ordinary
base degree since the two leading Euler terms are $v^{2n}$
and $v^n$. Its $(2n+1)$st power is zero there. Off the
diagonal its $(3n+1)$st power is zero by the dimension of
the free quotient. Relative cup product for the two open sets
shows that the $(5n+2)$nd power vanishes globally.

For a power of two $Q\ge5n+2$ we now have
$(gf)^Q=v^{Q(m_0+3n)}$. On torsion $v^2gf=0$ by the product
calculation. Raising this equality to the $Q$th power and
using \eqref{eq:half} proves the claim with
$2b_0\ge Q(m_0+3n+2)$.
\end{proof}

\subsection{Changing a regular cut}
We record two consequences of the lemma. Consider the exact
triangle from changing one regular cut to another. The comparison
depends only on a gap in ordinary degrees. The strip between
the cuts may have arbitrary width. Suppose
the ordinary group of the intervening strip vanishes throughout
a sufficiently large fixed neighborhood of a degree. By
\eqref{eq:gysin}, $U$ is an isomorphism on the equivariant
group of the strip in a slightly smaller neighborhood. Its
torsion there vanishes after allowing $b_0$ more steps of
degree two. The arrow between the other two terms is an
isomorphism on torsion farther inside. In fact a torsion
class lifts since its next image is torsion and hence zero.
The $U^{b_0}$ multiple of the lift comes from the strip.
Divide its preimage there by $U^{b_0}$ and subtract its image
from the lift to obtain a torsion lift. For injectivity divide
a preimage of a kernel class in the strip by $U^{b_0}$.
The image of this divided class is torsion since its
$U^{b_0}$ multiple is torsion. That multiple is therefore zero.
This argument allows the degree shift of a connecting map.
The ordinary comparison and \eqref{eq:gysin} now give the
isomorphisms on $L_D,T',W$, using the kernel of integration
for $L_D$. Filter by successive powers to get the same result
on $F_D/U^p F_D$ for every prescribed fixed $p$. Change two
ends by first increasing the upper bound and then the lower
one. For bounded changes of the cuts the assertions therefore
apply away from fixed neighborhoods
of the degrees in \eqref{eq:bands} at the two ends.

In a triple at a regular intermediate cut, the kernel of
each arrow on free quotients is the saturation of the preceding
image, that is, the set of elements with some $U$-power in that
image. It is a graded summand and its $U^{b_0}$ multiple is
in the image. Indeed lift an element of the kernel to the
original module. Its next image is torsion, so multiplication
by $U^{b_0}$ and exactness give the assertion. The splitting
follows by lifting a homogeneous basis of the free outgoing
image. In particular a submodule between a graded summand
and its $U^{b_0}$ multiple has generators only in degrees
within $2b_0$ above generator degrees of that summand. Otherwise
every element in the degree in question is divisible in the
summand by $U^{b_0+1}$ and hence divisible in the submodule
by $U$.

\subsection{The quantity to be estimated}
For a finite-dimensional space $V$ with $N^2=0$ write
$h_N(V)=\dim H_N(V)$. For reversal we take $N=1+\rho$.
Thus $h_N$ counts the one-dimensional blocks of the involution.
A direct summand $W\oplus\rho W$ contributes zero, since
its fixed subspace consists of the vectors $w+\rho w$.

Fix $0<a<c$ with $c/a$ smaller than every ratio of successive
distinct elements of $\mathcal R$ in increasing order. If
$|\mathcal R|\le1$ there is no restriction. Choose the ends regular
simultaneously for all
\[
        D_j=D(2^j a,2^j c),\qquad j\ge0 ,
\]
excluding only countably many values of each endpoint. Then $D_j/2=D_{j-1}$
for $j>0$. By \eqref{eq:bands} the ordinary cohomology of $D_j$
is supported in the intervals
\begin{equation}\label{circle:intervals}
       [2^j a/\lambda-C_0,\,2^j c/\lambda+C_0],
                         \qquad\lambda\in\mathcal R ,
\end{equation}
whose mutual distances grow at least linearly in $2^j$.
All fixed shifts and bounded changes of cuts below are
therefore allowed away from fixed neighborhoods of the ends.

\subsection{A count of generators}
Use $t,z,y,\delta$ and $R$ as in Proposition~\ref{ins:operations}.
Here $z$ has degree $d$, $s=d-1$, $y=\delta z$ as a scalar
class, and $[\delta,z]=y$ on cohomology, where brackets are
graded commutators. In characteristic two all signs are positive.
In particular
\begin{equation}\label{circle:ops}
       z^2=y^2=0,\qquad [t,z]=0,\qquad [t,y]=1,\qquad |t|=-s .
\end{equation}
In identities involving $t$ we always use an enlarged pair
as source, and $1$ means restriction. Choose one increase
$h_*>0$ large enough for $R$, including its localization
homotopy, the ordinary formulas, the intermediate coefficient
maps and the reversal lift, and large enough for $[\delta,t]$
with increase $h_*/2$. Use also two successive increases for
composites. All further finite lists of ordinary identities
can be computed with finitely many bounded increases and then
identified in the interiors. Enlarge the constant to avoid
critical ends in all these comparisons, including their
halves. It is independent of $j$.

Let $b_j=\dim O_{D_j}$, and let $r_j,t_j$ count free and
torsion generators of $E_{D_j}$, respectively. For $j\ge1$,
by \eqref{eq:gysin} and \eqref{eq:coord},
\[
                  b_j=r_j+2t_j,\qquad r_j=b_{j-1}.
\]
Multiplication by $y$ takes $L_{D_j}$ into $T'$. Indeed on the
absolute upper space $q_!z$ is killed by $U$ and restricts
to $y$. By the projection formula multiplication on $L_{D_j}$
therefore factors through $Z$ followed by $q^*$. Among
summands $k[U]/U^r$ only those with $r=1$ contribute to
this last image. Consequently $p_j=\dim(T'/yL_{D_j})$ is at
least the number of summands with $r>1$. By \eqref{eq:gysin}
and \eqref{circle:ops},
\[
        b_j/2-O(1)\le\rank(y:O_{D_j}\to O_{D_j})
                              \le 2t_j-p_j .
\]
For the lower bound lift an element of $\ker y$ to the
enlarged pair away from the ends. Its lift is still in the
kernel by ordinary comparison in the shifted degree. The
commutator expresses the original class as $y$ times another
class. The fixed end intervals have bounded total dimension.
For the upper bound count the image on $L_{D_j}$ and then allow
$\dim O_{D_j}/L_{D_j}=t_j$ more. We get
\[
          b_j\ge 2b_{j-1}+2p_j-O(1),\qquad
          \sum_j 2^{-j}p_j<\infty ,
\]
by telescoping and $b_j=O(2^j)$ from \eqref{eq:bands}.

We call a set of degrees $\mathcal E_j$ exceptional in this
section if $\sum_j2^{-j}|\mathcal E_j|<\infty$. We may add
any fixed finite list of translates, including the shifts
of the finite sum of coefficient systems in
Proposition~\ref{ins:operations}. Discard the end intervals,
the degrees contributing to $p_j$, and the degrees of all
torsion summands of length greater than one, with the shifts
needed in \eqref{eq:gysin}. By Lemma~\ref{circle:torsion}
these sets are exceptional. Off these sets restriction
identifies $Z$ with $T'$, and
\begin{equation}\label{circle:ordinary}
       L_{D_j}=\ker\delta,\qquad T'=\im\delta=yL_{D_j},\qquad
       W=\ker\delta/\im\delta .
\end{equation}
These formulas persist on the enlarged pairs by the regular
cut comparisons, and on any required fixed neighborhood
after enlarging the exceptional sets.

\subsection{The two values of the reduced operation}
Work in such neighborhoods, taking the equalities in each
degree with their indicated shifts. We have $y\delta=\delta y=0$
by $yL_{D_j}=T'$, $y^2=0$ and $[\delta,y]=0$. Also
\[
                \im y=\ker y=T'\oplus zT'.
\]
Indeed $[\delta,z]=y$ gives the containment in the sum, and
$[t,y]=1$ gives equality of image and kernel. The two summands
are contained in the image by $T'=yL_{D_j}$. If $c'=yl$ and
$zc'=yl'$ with $l,l'\in L_{D_j}$, then $zl+l'\in\ker y$ is
killed by $\delta$, whence $c'=0$. This proves directness
and injectivity of $z$ on $T'$. Applying $y$ to $tc'$ and
$ztc'$ now gives $c'$ and $zc'$. Thus the four coordinates of
ordinary cohomology, parametrized by $c'\in T'$, are
\begin{equation}\label{circle:four}
                  c',\qquad tc',\qquad ztc',\qquad zc'.
\end{equation}
Since $\delta ztc'+z\delta tc'=c'$, directness gives
$\delta tc'=0$ and $\delta ztc'=c'$. Therefore $W$ has
coordinates $[tc'],[zc']$. Put
\[
                  A=[\delta,t],\qquad \Pi=Az .
\]
Then $A$ kills $c',tc'$, since $t^2$ commutes with $y$ and
therefore takes $c'$ to $\im y$. Also $[A,z]=1$, so $A$
takes $ztc',zc'$ to $tc',c'$ respectively. In particular
$A^2=0$ and $\Pi$ projects onto $\mathcal V=\ker A$ along
$z\mathcal V$.

Write $\bar R$ for the map induced by $R$ from
$F_{D_j[h_*]}/UF_{D_j[h_*]}$ to $W=F_{D_j}/UF_{D_j}$,
identifying the source with $W$ in the interior by restriction.
We claim that, up to further exceptional degrees,
\begin{equation}\label{circle:R}
               \bar R[zc']=[tc'],\qquad \bar R[tc']=0 .
\end{equation}
Use the intermediate maps $t_1,t_2,p^*$ of
Proposition~\ref{ins:operations}, writing $\delta'$ on the
intermediate system. The mixed cap identity gives
$\delta't_1 zc'=p^*c'+z\delta't_1c'$. Both the left-hand side and $p^*c'$ lie in $\im\delta'$. Their difference lies
also in $z\im\delta'$ and vanishes by directness applied to
the finite sum of shifts. Thus the ordinary formula for $R$
on $\delta$-cycles gives $[t_2p^*c']=[tc']$.

For the other value take $j\ge1$ and the two arrows $R$ from $D_j[2h_*]$
through $D_j[h_*]$ to $D_j$. After localization their composite
is $U^{-s}A^2$ in the coordinates \eqref{eq:coord} at the
halved cuts. The rank over $k(U)$ is therefore bounded by a
constant times $1+|\mathcal E_{j-1}|$, with the fixed translates
included. Indeed $A^2=0$ in every remaining ordinary degree
there, and the other degrees have uniformly bounded dimension.
In homogeneous free bases reduction modulo $U$ has rank at
most this rank, by minors. Distinct degrees of nonzero image
contribute independently since the map is homogeneous. Discard
these additional degrees and the required translates. They
are exceptional, and the first formula on the first arrow
now gives the second formula on the second arrow. This count
uses no restriction at an intermediate length.

\section{Restriction at an intermediate length}\label{sec:restriction}

Define the following quantities for $2^j a<h<2^j c$ at
distance at least a fixed $H$ from both ends. In comparing
two scales require distance $2H$, so that the halved cut
also has margin $H$. Put $D=D_j$, $P=D(2^j a,h)$ and
$G'=D(h,2^j c)$. We use regular intermediate cuts, and
also allow $P$ to end at a selection at length $h$ as in
\S\ref{sec:circle}, using the corresponding complementary
pair for $G'$. A subscript $0$ on a comparison below refers
to the halved cuts, including the induced selection. In
particular the intermediate length there is $h/2$.

Write
\[
 K=\ker(O_D\to O_P),\qquad H'=\im(F_D\to F_P),\qquad
 q'=\dim\coker(O_D\to O_P).
\]
Let $\ell$ be the rank from $K$ to $O_D/K$ induced by $A$.
More precisely we use the source $O_{D[h_*]}$ of $A$,
identified with $O_D$ in fixed neighborhoods of the degrees
$h/\lambda$ for $\lambda\in\mathcal R$. Take $H$ large enough
that these neighborhoods, with all fixed shifts below, avoid
the ends of \eqref{circle:intervals} both here and at half scale.
This is possible since $\mathcal R$ is finite and the distances
in degree from the respective ends are at least $H/(2\lambda)$.
Only these neighborhoods can contribute. In each interval \eqref{circle:intervals}
well below $h/\lambda$ the restriction to $P$ is an
isomorphism by \eqref{eq:bands}, and well above it the
ordinary target vanishes, allowing the fixed shift $-d$.
These observations also apply to $q'$, so
\[
                            f=q'-\ell
\]
is uniformly bounded, including on the lengths omitted
below. We use the natural restriction diagram of length
pairs at regular cuts and its pullback to the energy model
for selections. The comparison between the two commutes
with restriction and with the actions.

The quantity $q'$ counts classes below the cut which do not
extend. The correction $\ell$ counts independent restrictions
of $Ax$ for classes $x$ which themselves vanish below the cut.
The reason for subtracting exactly this rank will be seen in
\S\ref{sec:finish}. Near a crossing, $A$ and $z$ split the
ordinary group into two copies of $\ker A$, with a degree
shift. In the change of $f$ only the restriction rank on
$\ker A$ and the dimension of the lower group will remain.

To compare two scales we use the free part of circle-equivariant
cohomology. Inverting $U$ reads off the halved cut. Setting $U=0$
instead gives ordinary information at the original cut, with
corrections from torsion. The key point is that the rank of
a matrix over $k[U]$ can only drop on setting $U=0$. We must
choose the image and kernel over $k[U]$ before making this
specialization.

\begin{proposition}\label{comparison:ineq}
Except on a set of lengths of measure $\epsilon_j 2^j$ with
$\sum_j\epsilon_j<\infty$, we have
\begin{equation}\label{eq:f}
                              f\ge f_0 .
\end{equation}
It suffices to omit the end strips of width $2H$ and a
union of bounded intervals about the lengths corresponding
to the exceptional degrees at either scale. At any remaining critical length the inequality holds
for every selection.
\end{proposition}

\begin{proof}
Throughout the proof require the conclusions of
\S\ref{sec:circle} in sufficiently large fixed neighborhoods
of $h/\lambda$ and $h/(2\lambda)$ at the respective scales.
We refer to these as the middle intervals. Each exceptional
degree excludes only bounded length per ratio, which gives
the stated measure estimate. The widths needed below depend
only on the support constant, the torsion bound on regular
pairs and the finite list of shifts of the operators. We may
enlarge each width to include the sum of all shifts in the
formulas using it. We sum dimensions over all degrees unless
an interval is specified.

\smallskip
\noindent\emph{Comparison of ordinary and free ranks.}
Put $W=F_D/UF_D$ and set
\[
\begin{array}{ll}
 N'=K\cap T'_D,& P'=q_!(K)\subset Z_D,\\
 B_0=\im(K\cap L_D\to W),&
 B_1=\ker(W\to F_P/UF_P),\\
 B_2=\ker(W\to H'/UH').&
\end{array}
\]
Both $B_0,B_2$ lie in $B_1$. Use the target degree for
integration defining $P'$. Write
\[
 d'=\dim B_1/B_0,\quad e'=\dim B_1/B_2,\quad
 a'=\dim T'_P/(T'_P\cap\im(L_D\to O_P)).
\]
Then
\[
 \dim K=\dim N'+\dim B_0+\dim P',\qquad
 \dim T'_P-\dim T'_D=-\dim N'+d'+a'.
\]
The first equality is integration and \eqref{eq:gysin}. For
the second pull $T'_P$ back into $L_D$. Its preimage projects
onto $B_1$ with kernel $T'_D$, and the kernel of restriction
in that preimage has dimension $\dim N'+\dim B_0$.

The actual free image $H'$ is graded free, so $B_2$ is the
reduction of the free kernel, a graded summand of $F_D$.
Its dimension is the free kernel rank. The distinction from
$B_1$ is essential. For instance, multiplication by $U$ on $k[U]$
has zero kernel and becomes zero modulo $U$ in the ambient
target, but induces an isomorphism onto $Uk[U]/U^2k[U]$ after
reduction into its image. By \eqref{eq:coord}
the free cokernel rank is $q'_0$. Thus \eqref{eq:gysin}
gives
\begin{align}
 q'-q'_0&=2(\dim T'_P-\dim T'_D)+\dim K-\dim B_2 \notag\\
         &=\dim P'-\dim N'+d'+e'+2a'.\label{eq:diff}
\end{align}

We explain why the differences can be computed in the middle
intervals. For regular $P$ a residue of $x\in F_D$ lies in
$B_2$ if and only if
\begin{equation}\label{eq:saturation}
       U^{b_0}x\in\im(F_{G'}\to F_D)+U^{b_0+1}F_D .
\end{equation}
The forward implication is saturation for a triple.
Conversely subtract $U$ times the corresponding element
of $F_D$ from $x$ and cancel $U^{b_0}$ in $F_P$. Below
the middle in each interval \eqref{circle:intervals} the
elements from $F_{G'}$ in this formula are divisible by
$U^{b_0+1}$ because there are no nearby generator degrees.
Thus $B_2=0$ there. Above the middle $H'$ has no generators
since its saturation is a summand in $F_P$ with no nearby
generator degrees, and $H'$ contains its $U^{b_0}$ multiple.
Hence $B_2=W$ there. For a selection use inclusion between
the two adjacent regular kernels.

Below the middle $B_0=B_1=0$, and $a'$ has no contribution.
For a regular cut use the ordinary and torsion comparisons
across $G'$. For a selection compose with the preceding regular
restriction. Its composite from $D$ induces isomorphisms on
$O,T',W$ there, and the restriction from the selection to that
preceding cut is an ordinary isomorphism. Since it takes
$T'_P$ into the corresponding $T'$ at the preceding cut,
this proves the assertions also for the selection. Above
the middle $O_P=0$ and $B_0=B_1=W$. Finally the upper parts
of $\dim P'-\dim N'$ cancel in total. There $P',N'$ are
$Z_D,T'_D$ respectively, counting at the degree of the
target of integration. Each cyclic torsion summand supplies
one generator and one element killed by $U$. Their degrees
are within $2b_0$ of one another, and a boundary in the
middle interval meets only length-one summands. The gaps
between \eqref{circle:intervals} exceed the shifts. This
proves the asserted cancellation.

\smallskip
\noindent\emph{The calculation in ordinary cohomology.}
For a graded subspace $B'\subset W$ among $B_0,B_1,B_2$,
let $g(B')$ be the rank from $B'$ to $W/B'$ by $\bar R$
in the middle. Include enough degrees on the two sides
where $B'=0$ and $B'=W$, respectively. Outside these ranges
there is no contribution. By \eqref{circle:R} this is a
single fixed linear map followed by projection. Equivalently,
extend it by zero beyond the enlarged intervals for all
three subspaces. If one subspace contains another in
codimension $t$, the ranks differ by at most $t$, since
$g(B')=\dim(B'+\bar R B')-\dim B'$.

Using the $[tc'],[zc']$ coordinates of $W$, let $I'$ denote
the projection of $B_0$ onto the second coordinate and $J'$
its intersection with the first, both recorded in the degree
of $c'$. Identify $P'$ with $\delta K$ by restriction on
$Z_D$ in the middle. Then
\[
                          J'\subset P'\subset N'\subset I'.
\]
Indeed $K$ is closed under both $z$ and $\delta$ since
these are natural for restriction. If $tc'+u'\in K$ with
$u'\in T'_D$, applying $\delta z$ gives $c'$. Also
$zN'\subset K$. These observations prove the inclusions.
The four coordinates \eqref{circle:four} give
\begin{equation}\label{eq:ell}
 g(B_0)=\dim(I'/J'),\qquad
 \ell=\dim(I'/N')+\dim(P'/J').
\end{equation}
For the latter formula $A$ on $K\cap L_D$ gives exactly
$I'$ modulo $N'$. An element of $K$ with $\delta$-value $p$
gives $tp$ in the second coordinate of \eqref{circle:four}.
Modulo the first images this vanishes precisely for $p\in J'$.
For necessity, after subtracting such an image the result
must be in $K\cap L_D$, with second coordinate $tp$ and
fourth coordinate zero. For sufficiency take $tp+u'\in K$
as above. Then $z(tp+u')$ has $\delta$-value $p$ and is sent
back by $A$ to $tp+u'$. This proves \eqref{eq:ell}, including
the case of subspaces mixing the four coordinates. All
dimension sums here are indexed by $c'$ degrees, with the
fixed shifts included at the ends. The contributing quotients
vanish on both sides.

It follows that $\dim P'-\dim N'=\ell-g(B_0)$ in
\eqref{eq:diff}. Since $g(B_0)\le g(B_2)+d'+e'$ we get
\begin{equation}\label{eq:frank}
                       f\ge q'_0-g(B_2)+2a'.
\end{equation}

\smallskip
\noindent\emph{Comparison with the halved cuts.}
We must compare $B_2$ with the reduction of the actual free
kernel when the two outer ends are increased by $h_*$,
keeping the intermediate cut unchanged. For a regular
intermediate cut \eqref{eq:saturation} gives the comparison
in the middle, by the isomorphisms on the reductions modulo
$U^{b_0+1}$ for $G'$ and $D$.

For a selection write $D^+=D[h_*]$ and let $P^+$ have
lower end $2^ja+h_*$ and the same selection at $h$ as $P$.
Write $P_-$ and $P_-^+$ for the corresponding pairs up
to the preceding regular cut. Denote $B_2$ by $B_2(D,P)$
to exhibit its two arguments. Restriction gives
\[
\begin{array}{ccc}
 B_2(D^+,P^+) &\lhook\joinrel\longrightarrow& B_2(D^+,P_-^+)\\
 \downarrow && \downarrow\\
 B_2(D,P) &\lhook\joinrel\longrightarrow& B_2(D,P_-).
\end{array}
\]
In the middle the right arrow is an isomorphism by the
regular comparison. The left arrow is injective there.
For each row the total codimension is the increase of
the free image rank from the preceding cut to the selection,
since the free kernels are summands. This codimension is
concentrated in the middle by comparison with the two
adjacent regular cuts.

By \eqref{eq:coord} the same increase can be computed
using ordinary image ranks at the halved cuts. There the
relative term of the selection is supported in the middle
at half scale. In those degrees all ordinary maps changing
the outer ends are isomorphisms by \eqref{eq:bands}.
Thus the total codimensions in the two rows agree. The
degreewise inequalities in the middle must all be equalities,
so the left arrow too is an isomorphism there.

Apply $R$ from the enlarged free kernel into $F_D$ and
follow it by the map to $H'$. On reduction the middle
submatrix has rank $g(B_2)$ by this comparison since the
target reduction is $W/B_2$. In homogeneous bases this
rank cannot exceed the rank over $k(U)$. By
\eqref{eq:coord} and Proposition~\ref{ins:operations}
the latter is the rank of $U^{-s/2}A$ on the ordinary
enlarged kernel at the halved cuts followed by ordinary
restriction. Below the middle the kernel is zero, and
above it the target vanishes, including the shift $-d$.
In the middle the ordinary kernels identify by support
and the increase $h_*/2$ suffices for $A$. Hence
$g(B_2)\le\ell_0$. Equation~\eqref{eq:frank} gives
\eqref{eq:f}. Notice that we have used $R$ only on outer
pairs, and have retained the actual image $H'$ in forming
its reduction. In particular no torsion bound for selections
was needed.
\end{proof}

\section{The action of reversal on an interval of lengths}\label{sec:finish}

\begin{proposition}\label{finish:vanishing}
For the pairs $D_j$ of \eqref{circle:intervals}, we have
\[
                         \lim_{j\to\infty} 2^{-j}h_N(O_{D_j})=0 .
\]
\end{proposition}

Local cohomology at a critical length is a sum of pairs
exchanged by reversal. It does not follow that the same holds
after passing through several lengths. A connecting map can
have image the diagonal in a pair. We first bound the total
contribution of such images, then use doubling to estimate
that bound.

\subsection{A bound by local dimensions}
Fix $D=D_j$. A crossing means any critical length in this
interval, even if its local cohomology vanishes. For each such $h$
denote the lower pairs just above and below by $P_+,P_-$,
and by $B_{\rm loc}$ the ordinary cohomology between them.
Choose an orientation for each prime image, inducing choices
on its iterates. The selections of \S\ref{sec:circle} give
\[
       B_{\rm loc}=B'\oplus B'',\qquad p',p''\text{ the projections}.
\]
Reversal exchanges the summands.

We use $\Pi=Az$ on the whole interval, with enlarged source
$C^+$ and original target $C_0$ on cochains. Denote its
cohomology map by $\Pi$ also. At every crossing put
\[
 J_{\rm loc}=\iota^{-1}\im\big(H^*(C^+)\xrightarrow{\Pi} O_D
               \longrightarrow O_{P_+}\big),\quad
 \iota:B_{\rm loc}\longrightarrow O_{P_+}
\]
where $\iota$ is the map of the triple. This definition makes
sense even where $\Pi$ need not be a projection. Set
\[
 b(h)=\dim\big((p'J_{\rm loc}\oplus p''J_{\rm loc})/J_{\rm loc}\big).
\]
Thus $b(h)$ measures precisely the failure of $J_{\rm loc}$ to
split by orientation. We claim
\begin{equation}\label{finish:global}
        h_N(O_D)\ \le\ 2\rank H_N(\Pi)+o(2^j)
                      \ \le\ 4\sum_h b(h)+o(2^j).
\end{equation}
For the first inequality, outside the exceptional degrees of
\S\ref{sec:circle} and their required translates, the source
identifies with $O_D$ and $\Pi$ projects onto $\mathcal V=\ker A$
along $z\mathcal V$. The decomposition is equivariant and $z$
identifies the two summands up to the shift $d$. Sum over
degrees, using the uniform dimension bound on the $o(2^j)$
remaining degrees.

For the second inequality restrict a single cochain map
representing $\Pi$ to the cochains $C_P$ of each full lower
pair $P$.
Proposition~\ref{ins:operations} gives
the map on the first three cells of the resolution for
reversal. In particular there are maps $e_i:C^+\to C_0$
of degrees $-i$, $0\le i\le2$, with
\[
          \partial e_0=0,\qquad
          \partial e_i=N e_{i-1}+e_{i-1}N\quad(i=1,2)
\]
in the complex of maps. Indeed the tensor of the three
cells with $C^+$ is filtered by shifts of induced complexes.
Maps out of these into an acyclic complex form an acyclic
complex by adjunction and splitting over the field, so an
actual representative exists. On generators the three values
$a_i$ satisfy $\partial a_i=a_{i-1}+\rho a_{i-1}\rho$ for
$i>0$. Take $e_i=a_i\rho^i$.

Let $f_i$ be the composites with restriction to $C_P$. Form
the cochain cone $M_P$ of $f_0$, with
\[
 \begin{aligned}
 M_P^h&=C_P^h\oplus(C^+)^{h+1},&
 \partial(x,u)&=(\partial x+f_0 u,\partial u),\\
 N_M(x,u)&=(Nx+f_1u,Nu).
 \end{aligned}
\]
The equation for $f_1$ says that $N_M$ is a chain map,
and the one for $f_2$ says that its square is nullhomotopic
by $(x,u)\mapsto(f_2u,0)$. We have a square-zero operator
on cone cohomology, commuting with inclusion from the target,
projection to the shifted source and all full restrictions.

The fiber of $M_{P_+}\to M_{P_-}$ is the ordinary local
complex with its operator $N$. Indeed the inclusion of the
ordinary restriction fiber has contractible quotient given
by the fiber of the identity on $C^+[1]$, and intertwines
the operators. In degree $i-1$ the kernel and cokernel on
cone cohomology are therefore
\[
               (B_{\rm loc}/J_{\rm loc})^{i-1},
                         \qquad J_{\rm loc}^{i},
\]
respectively. To see this use the triangle of the two cones
and their fiber. The kernel of the map from local cohomology
to upper cone cohomology is precisely the inverse image of
the image of $f_0$ in upper ordinary cohomology. This is $J_{\rm loc}$ by definition.

A short exact sequence with square-zero operators gives a
long exact sequence for $H_N$ by repeating the differential.
Factoring restriction through its image thus bounds the
cokernel dimension after applying $H_N$ by
\[
   h_N(B_{\rm loc}/J_{\rm loc})+h_N(J_{\rm loc})
                  =2h_N(J_{\rm loc})\le 2b(h).
\]
Indeed $B_{\rm loc}$ and $p'J_{\rm loc}\oplus p''J_{\rm loc}$
are sums of exchanged spaces and have zero $H_N$.
Use the inclusions of $J_{\rm loc}$ into these two spaces
in turn. They respect $N$ by equivariance of $\Pi$.

Now restrict from $P=D$ all the way to the empty pair.
On cone cohomology this is projection to $H^*(C^+)[1]$
and its image lies in $\ker\Pi$ by exactness. After applying
$H_N$ its image therefore lies in $\ker H_N(\Pi)$, with the
same shift. Hence the cokernel of the restriction on $H_N$
has dimension at least $\rank H_N(\Pi)$. It has dimension at
most $2\sum_h b(h)$ by summing the bounds for the individual
crossings, since the intervening regular restrictions are
isomorphisms. This proves \eqref{finish:global}.

\subsection{The change at a crossing}
We compute $b(h)$ using the function $f=q'-\ell$ of
\S\ref{sec:restriction}. Assume the middle intervals there
satisfy the ordinary identities of \S\ref{sec:circle}. Use
subscripts $+,-$ for the full cuts and primes for the two
selections. We claim
\begin{equation}\label{finish:jump}
                    2b(h)=f_++f_--f'-f'' .
\end{equation}
In these intervals $\Pi$ has image $\mathcal V=\ker A$.
Since $K$ is closed under
$z$, the kernel on $K$ of $A$ modulo $K$ is
\[
                   (K\cap\mathcal V)\oplus z(K\cap\mathcal V).
\]
Indeed if $x,Ax\in K$, write $x=(x+zAx)+zAx$ and use
$A^2=0$ and $[A,z]=1$. Conversely both summands have
the asserted property, and $z$ is injective on $\mathcal V$.
Write $k_i=\dim K^i$, $v_i=\dim(K\cap\mathcal V)^i$ and
let $\ell_i$ count the rank defining $\ell$ with source
in degree $i$. Since $z$ has degree $d$, we have
\[
                 k_i-\ell_i=v_i+v_{i-d}.
\]
Take differences between cuts before summing in $i$.
The differences are supported in the middle intervals
with room for both shifts by \eqref{eq:bands}. Hence the
two sums of differences on the right coincide. Substituting
$q'=\dim O_P-\dim O_D+\dim K$ gives for either a full
crossing or a selection
\[
       \Delta f=\Delta\dim O_P-2\Delta\rank(\mathcal V\to O_P).
\]
Equivalently this is the change in the total dimension
of cone cohomology, by its exact sequence.

For the full crossing the kernel and cokernel just computed
give $f_+-f_-=\dim B_{\rm loc}-2\dim J_{\rm loc}$.
For the first selection the local group is $B'$ and the
corresponding kernel is $p'J_{\rm loc}$. Indeed lift a local
element to $B_{\rm loc}$. If its image downstairs comes from
$\mathcal V$, the discrepancy upstairs from that restriction
lies in the image of the omitted summand by excision and
exactness. Subtract a preimage there. The other inclusion is
naturality. Thus $f'-f_-=\dim B'-2\dim p'J_{\rm loc}$ and
similarly for the other selection. Subtraction proves
\eqref{finish:jump}.

\subsection{Comparison of the sums at consecutive scales}
For $a<t<c$ let $f_j(t)$ be $f$ at the full regular cut
$2^j t$, setting it to zero in the end strips of fixed length
$H$ before rescaling. Ignore the finitely many critical values.
The functions are uniformly bounded and constant between
crossings away from those strips, by deformation and naturality
with a fixed enlarged source. By Proposition~\ref{comparison:ineq},
\[
                   \sum_j\int_a^c(f_{j-1}-f_j)_+<\infty ,
\]
since the rescaled end strips too have summable lengths.
The opposite increments are summable by telescoping.
Integrality gives $|\{f_j\ne f_{j-1}\}|\to0$.

We need equality on both sides of all but $o(2^j)$ crossings.
Their lengths belong to finitely many arithmetic progressions
of positive steps, by finiteness of the prime images. For
two steps of irrational ratio the first $R$ multiples of one
are distinct modulo the other. Take $\eta$ smaller than half
their minimum circular separation. In any block of $R$
consecutive multiples at most one is within $\eta$ of a
multiple of the other step. For commensurable steps distinct
lengths have a common positive lower bound on their separation.
Taking the minimum over the finitely many pairs and steps
leaves at most $O(2^j/R)+O(1)$ lengths with a distinct
neighbor closer than $\eta$, with constants independent of $R$.

Doubling a contractible closed geodesic again gives a
contractible closed geodesic. Thus every crossing at the
preceding scale doubles to a crossing at this scale. Discarding
also $O(1)$ lengths at distance less than $2H+\eta$ from
either end, each remaining length therefore has on either side
an interval of rescaled width $\eta/(3\cdot2^j)$ on which
both functions are constant. These intervals are disjoint.
For fixed $R$ only $o(2^j)$ can have unequal values. Letting
$R$ increase proves the assertion. We also omit the crossings
excluded in Proposition~\ref{comparison:ineq} for this comparison.
There are $o(2^j)$ of these, since each fixed-width interval
contains a bounded number of terms of the progressions.

At every remaining crossing \eqref{finish:jump}, equality
at both full cuts and \eqref{eq:f} for the two selections give
\[
                            b(h)\le b(h/2)
\]
with right side zero when there is no crossing at $h/2$.
For any fixed final scale $j$ take compatible selections at
all scales through $j$. On each finite chain of doublings
restrict the cutoffs from its largest member. The repeated
circles give disjoint cutoffs equal to one near their roots,
and a circle with no root has a neighborhood disjoint from
the next fixed set. The tubes may be shrunk initially to
satisfy all these conditions, since repetition is a closed
embedding. Then choose the perturbation height sufficiently
small for every induced selection in the chain.

Let $S_i$ be the sum of $b(h)$ at scale $i$. Each term is
uniformly bounded by the ordinary local estimate, and the
excluded lengths are independent of these choices. Hence
\[
             S_i\le S_{i-1}+2^i\epsilon_i,\qquad
             \epsilon_i\longrightarrow0 ,
\]
uniformly for the choices through any final scale. Here each
earlier length can occur at most once in the sum. Dividing
by $2^j$ and summing gives $2^{-j}S_j\to0$, since
$\sum_{i=1}^j2^{i-j}\epsilon_i\to0$ and $S_0$ is bounded.
Equation~\eqref{finish:global} proves
Proposition~\ref{finish:vanishing}.\hfill$\square$

\section{Cochains in a sequence of degrees}\label{sec:limits}

We pass from the augmented spaces to $\La_{[1]}M$ and compare the
intervals corresponding to all $\lambda\in\mathcal R$. We
shall use two facts about the coefficient construction. First,
the estimate on a single interval allows additional coefficients
at the additional point. Second, by increasing the powers and the
number of variables in Section~\ref{ins:family}, we can use this
estimate with any prescribed finite number of degrees of the
cochains of the space of pointed identifications.

Use cohomological grading in the remaining sections. A chain
system $B$ as in Proposition~\ref{ins:coeff} is thus in degrees
$[-a_0,0]$, its dual $C$ in degrees $[0,a_0]$, and
$H^i(K[h])=H^{i+h}(K)$. All bounds on complexes refer to their
cohomology. Recall that $\operatorname{ev}_0\colon\La_{[1]}M\to M$ is evaluation at time zero.

\subsection{Additional coefficients}

Fix the system $B$ of Proposition~\ref{ins:coeff}, with the
operations constructed above. Let $B'$ be another such system,
possibly with different cutoffs and powers. In the construction
of $B'$ the cutoff $h_0$ may be replaced by any larger integer.
Indeed the comparison on homotopy groups in the choice of
variables then holds in at least the same range. For each of
the finitely many variables we can prescribe an arbitrary
lower bound on its power before making the successive choices.

\begin{lemma}\label{lim:extra}
For every $a,c$ as in \eqref{circle:intervals}, put
$Q_j=(\La_{[1]}^{<2^jc}M,\La_{[1]}^{<2^ja}M)$. Then
\[
        h_N\big(H^*(Q_j;\operatorname{ev}_0^*(B\otimes(B')^\vee))\big)=o(2^j).
\]
The constants in the proof may depend on $B'$.
\end{lemma}
\begin{proof}
First use $B\otimes(B')^\vee$ at the additional point on the
augmented pairs $D_j$. We check the inputs to
Proposition~\ref{finish:vanishing}. The additional system has
a finite filtration with constant shifted factors, so the support
and dimension estimates are unchanged up to constants. Tensor
the operations and homotopies of Proposition~\ref{ins:operations}
with the identity on the additional coefficients. This is possible
on every correspondence used there since the additional point is
preserved. The relations, including the vanishing of the squares
and the lift through three reversal cells, are preserved. The
localized formula uses the same extra factor on a loop and its
root. In the comparison with the spatial diagonal this factor
is carried along once, as is the original coefficient at the
additional point.

For Lemma~\ref{circle:torsion} let $f,g$ and $f',g'$ denote
the maps in the two directions of Proposition~\ref{ins:coeff}(1).
Use $f\otimes(g')^\vee$ and $g\otimes(f')^\vee$, rearranging
the factors. Duality is available because the fibers are perfect.
The two composites are $v^{m_0+m'_0}$. In \eqref{eq:gf} only
this composite enters. The individual degrees merely shift
the two maps used to compare torsion. This proves the same
uniform torsion bound with $m_0+m'_0$ in place of $m_0$ in
the choice of the exponent. The Gysin sequences and the
restriction and cone arguments in Sections~\ref{sec:circle}--%
\ref{sec:finish} now apply without change.

Finally, by Proposition~\ref{ins:coeff}(2) for both systems, the
coefficients can be moved to the first mark on $\mathcal X$,
with identity on the diagonal. After this identification, pull
back by forgetting the additional point and restrict to the
section where that point is the initial point of the lifted
loop. The composite is the identity. Both maps commute with
reversal. Thus the group in the statement is an equivariant
summand of the group just estimated.
\end{proof}

\subsection{The space of pointed identifications}

Write $Y_x=b^{-1}(x)\subset N_0$ for the copy of $\widetilde M$
pointed by the diagonal, and recall that $Z_d=S^d_{(2)}$.
Let $p:P\to M$ have fiber
$P_x$ the space of pointed equivalences $(Y_x)_{(2)}\to Z_d$
preserving the chosen generator of homology over $\Z_{(2)}$
in degree $d$. These choices of generator are consistent by
the assumption on deck transformations. By
Section~\ref{ins:family}, the fibers $P_x$ are connected
and their homology is finite dimensional in each degree.
Their chains form the regular system used there. Indeed
one can equally use equivalences in the opposite direction,
since inversion identifies the two families of spaces of
equivalences. In the description by a classifying space
these are the two descriptions of its based path fibration
by paths to or from the basepoint.

Set
\[
        \mathcal P(x)=C^*(P_x;k),\qquad \mathcal P_r=\tau_{\le r}\mathcal P
             \quad (r\ge0).
\]
Thus $\mathcal P_r$ is perfect, with trivial monodromy on cohomology.
Its multiplication with $\mathcal P_t$ takes values in $\mathcal P_{r+t}$.
We use this assertion for products with any number of factors.
The untruncated product factors through the indicated truncation
because the sum of the upper bounds is an upper bound on the
tensor product. The universal property gives an equivalence of
mapping spaces out of such a source, hence supplies the product
homotopies as well. This works pointwise on systems and also
with a group action.

\begin{lemma}\label{lim:factor}
For every $r$ the inclusion $\mathcal P_r\to \mathcal P_R$ for some $R\ge r$
factors through $(B'_r)^\vee$ for a choice of $B'_r$ as in
Lemma~\ref{lim:extra}. Moreover, there are maps of systems
\[
             \beta:k\longrightarrow B\otimes \mathcal P_{a_0},
       \qquad \iota:k\longrightarrow C
\]
whose contraction is the unit of $\mathcal P_{a_0}$.
\end{lemma}
\begin{proof}
Choose the cutoff for $B'_r$ at least $r$ and each power so
that $q_x|x|>r$. In homological grading the map
$k[P_x]\to B'_r(x)$ from the regular system to the successive
cofibers and then to the summand of the unit monomial in
\eqref{ins:split} is an isomorphism through degree $r$.
This holds since the cofibers divide the homology by the
prescribed powers and every omitted summand starts above
degree $r$. Dualizing gives a map $(B'_r)^\vee\to \mathcal P$
which is an isomorphism through cohomological degree $r$.
Apply $\tau_{\le r}$ and use its inverse, then include into
$(B'_r)^\vee$. The original map out of $(B'_r)^\vee$ factors
through $\mathcal P_R$ for any upper bound $R\ge r$ on its degrees.
This gives the first assertion by naturality of truncation.

For the second assertion use the same projection from the
regular system, this time to the original $B$. It is always
an isomorphism in degree zero. Its dual $C\to \mathcal P$ factors
through $\mathcal P_{a_0}$ since $C$ is in degrees $[0,a_0]$.
By duality this is the desired $\beta$. Take
$\iota=i$ of Proposition~\ref{ins:coeff}. The composite
$k\to C\to \mathcal P_{a_0}$ is the unit. Indeed it induces the
identity in degree zero, and this determines the map since
$\mathcal P_{a_0}$ has no negative cohomology.
\end{proof}

\subsection{Choice of degrees and intervals}

Write $\mathcal R=\{\lambda_1<\cdots<\lambda_m\}$. For a sufficiently small compact
interval $J$ about $1$ of positive length we can choose disjoint intervals $(a_i,c_i)$ with
\[
           s\lambda_i J\subset(a_i,c_i),\qquad 1\le i\le m,
\]
satisfying the separation and regularity conditions of
\eqref{circle:intervals}. Indeed first choose small neighborhoods
of the $s\lambda_i$ and then take $J$ sufficiently close to $1$.
For the present argument regularity is only needed for the
countable list of scaled endpoints.

Choose integers $k_l$ strictly increasing and positive integers
$j_l$ such that
\[
             j_l/2^{k_l}\in J,\qquad 2^l\mid j_l .
\]
The divisibility condition will be used to compute the quotient
on a single fiber in Section~\ref{sec:global}. We can at the
same time arrange for $H_N$ to vanish on each interval as follows.
For every $1\le i\le m$ set
\[
 Q_{i,l}=(\La_{[1]}^{<2^{k_l}c_i}M,\La_{[1]}^{<2^{k_l}a_i}M).
\]
For $0\le r\le l$ and $|h|\le l$ require
\begin{equation}\label{lim:choices}
 H_N\big(H^{sj_l+h}(Q_{i,l};\operatorname{ev}_0^*(B\otimes(B'_r)^\vee))\big)=0 .
\end{equation}
Indeed, fix $l$ and let $k_l$ increase. For each of these
finitely many conditions the number of excluded values of
$j_l$ is $o(2^{k_l})$ by Lemma~\ref{lim:extra}, since a
nonzero dimension is at least one. The multiples of $2^l$
in $2^{k_l}J$ number $2^{k_l-l}|J|+O(1)$. This proves the
assertion. There is no uniformity requirement on the estimates
as $r$ increases.

Here and below we use the following consequence of
Proposition~\ref{prop:local}. Take a fixed perfect system on
$M$ with constant cohomology groups, pulled back by $\operatorname{ev}_0$, and
a fixed $h\in\Z$. In degree $sj_l+h$, for all sufficiently
large $l$, the relative cohomology of every gap between the
$Q_{i,l}$ vanishes. This includes the absolute group below
the first interval and the relative group from the last
interval to infinity. In fact for each $\lambda_i$ the lengths
permitted by \eqref{eq:support} are at distance at least a
positive multiple of $2^{k_l}$ from the complement of the
corresponding interval. The constants at length zero have
bounded degrees. Truncation triangles of the coefficients add
only a fixed finite set of shifts. For the unbounded gap we can
first pass to the union on chains with the dual coefficients.
The same reasoning shows that changing either endpoint of
a chosen interval by any fixed bounded amount gives an
isomorphism in these degrees by restriction. One may enlarge
the comparison to nearby regular cuts when choosing the fixed
increases in the insertion maps. If $m=0$ the whole space is
one gap.

\subsection{The action of the based loop cochains}

To use the eventual vanishing for each fixed degree shift,
we take the reduced product. For a sequence of complexes $K_l$ write
\[
       \prod\nolimits'_l K_l=\colim_b\prod_{l\ge b}K_l,\qquad
       V=\prod\nolimits'_l k .
\]
This is the product modulo the direct sum. It is exact over
$k$ and commutes with cohomology in every degree. For a sequence
$Q=(Q_l)$ of spaces or pairs in $\La_{[1]}M$, including the constant
sequence $\La_{[1]}M$, set
\begin{equation}\label{lim:definition}
 \mathcal E(Q)=\colim_r\prod\nolimits'_l
                 C^*(Q_l;\operatorname{ev}_0^*\mathcal P_r)[sj_l].
\end{equation}
The order is important. An element in cohomology uses a single
finite bound on the degrees of the coefficient system for the
entire sequence. All our pairs are preserved by reversal,
so these complexes carry its action.

Let $A=C^*(\Omega Z_d;k)$, with its augmentation at the constant
loop and its involution induced by reversal. There is a map
\begin{equation}\label{lim:evaluation}
     P\times_M \La_{[1]}M\longrightarrow\Omega Z_d,\qquad
          (\varphi,\gamma)\longmapsto
                         \varphi\circ g_x\circ\widetilde\gamma .
\end{equation}
Here $x=\operatorname{ev}_0(\gamma)$, the loop $\widetilde\gamma$ is the lift to
$Y_x$ at its distinguished point, and $g_x:Y_x\to(Y_x)_{(2)}$
is localization. The map commutes with reversal and with based
concatenation at a common initial point. It is defined on the
pointed families using the localization comparison of
Section~\ref{ins:family}. In particular it involves no choice
of a section of $P$.

For any space $W\to M$, write $\mathcal P_r,\mathcal P$ also for the pulled back
systems. On unshifted cochains there are natural equivalences
\begin{equation}\label{lim:unshifted}
 \colim_r C^*(W;\mathcal P_r)\ \simeq\ C^*(W;\mathcal P)
                    \ \simeq\ C^*(W\times_M P;k).
\end{equation}
Indeed the cofiber of $\mathcal P_r\to \mathcal P$ starts in degree $r+1$,
as do its sections since the base adds only nonnegative
cochain degrees. Thus the comparison is an isomorphism through
degree $r$ already at that stage. The second equivalence takes
sections first on the fibers, using a fibration for $p$.
The comparisons respect products by the diagonal on the fibers,
and hold also for pairs by taking fibers of restriction maps.

Use \eqref{lim:evaluation} and \eqref{lim:unshifted} for $W=\La_{[1]}M$.
This makes $\mathcal E(Q)$ an $A$-module with compatible
reversal. Explicitly, an unshifted cochain with coefficients
$\mathcal P_t$ acts at every index by restriction and cup product, from
the stage with coefficients $\mathcal P_r$ to that with $\mathcal P_{r+t}$.
We use the natural maps from a tensor product with a product
to the product of the tensor products. They commute with
iteration and restriction to tails. The same construction on
multiple inputs supplies all product coherences by the
truncation property above. Taking both filtered colimits
therefore gives an action of the left-hand side of
\eqref{lim:unshifted}, hence of $A$. All restriction maps and
triangles for triples are $A$-linear and equivariant.

Put
\begin{equation}\label{lim:tensor}
       \mathcal F(Q)=\mathcal E(Q)\otimes_A^{\mathbf L} k .
\end{equation}
We use the right module structure by cup product, or equivalently
the left one by commutativity of cochains up to coherent homotopy.
One can compute this tensor by realizing the two-sided bar
construction with simultaneous reversal on all factors
\cite[Construction~4.4.2.7 and Theorem~4.4.2.8]{HA}.
Tensoring over the field preserves colimits separately in each
variable. Hence \eqref{lim:tensor} preserves exact triangles,
as do all operations in \eqref{lim:definition}.

Write $Q_i=(Q_{i,l})_l$. The gap vanishing proved above first
gives zero for $\mathcal E$ of each intervening pair, and then
for $\mathcal F$ of that pair. Consequently in the category of
complexes with reversal we have triangles
\begin{equation}\label{lim:triangles}
 \mathcal F(Q_i)\longrightarrow L_i\longrightarrow L_{i-1}
         \longrightarrow\mathcal F(Q_i)[1],\qquad
 L_0=0,\qquad L_m\simeq\mathcal F(\La_{[1]}M).
\end{equation}
Here $L_i$ is obtained from the absolute sublevels at $2^{k_l}c_i$
for $i>0$. If $m=0$ we have $\mathcal F(\La_{[1]}M)=0$ directly.

\begin{proposition}\label{lim:free}
For every $i$ and every degree the cohomology of
$\mathcal E(Q_i)$ is free over $k[\langle\rho\rangle]$.
\end{proposition}
\begin{proof}
First add the factor $B$ to the coefficients of
\eqref{lim:definition}. By Lemma~\ref{lim:factor} the change
from $\mathcal P_r$ to $\mathcal P_R$ factors through $(B'_r)^\vee$.
On the reduced product of cohomology groups in a fixed shifted
degree this intermediate group has zero $H_N$, by
\eqref{lim:choices} and exactness of the reduced product.
Thus the transition induces zero on $H_N$ for some $R\ge r$
for every $r$. Filtered colimits are exact, so $H_N$ vanishes
after taking the colimit.

Multiply by the pullback of $\beta$ of Lemma~\ref{lim:factor}
to introduce the factor $B$ and contract with $\iota$ to
remove it. Their composite is the change from $\mathcal P_r$ to
$\mathcal P_{r+a_0}$. These maps commute with reversal since initial
evaluation does. After passage to the colimit this exhibits
the asserted cohomology as a summand. Finally $\ker N=\im N$
characterizes free modules also in infinite dimension, as one
sees by lifting a basis of $\im N$.
\end{proof}

\section{Quotient by the positive divided powers}\label{sec:powers}

Set $\Gamma=H^*(A)$ and let $\Gamma_+$ be its augmentation
ideal. We continue to write $T$ for the generator in based
loop homology on the model $Z_d$. Write $\gamma_j$ for the
class dual to $T^j$, including $\gamma_0=1$. Since $T$ is
primitive,
\begin{equation}\label{pow:divided}
 \gamma_a\gamma_b=\binom{a+b}{a}\gamma_{a+b},\qquad
 \Gamma=\bigotimes_{h\ge0} k[\gamma_{2^h}]/(\gamma_{2^h}^2).
\end{equation}
Indeed, expanding $(1+t)^{a+b}$ by the binary digits of $a+b$
shows that the coefficient of $t^a$ is odd precisely when $a$ and
$b$ have disjoint binary supports. All $\gamma_j$ are fixed by reversal since
the groups in their degrees are lines.

\begin{proposition}\label{pow:relative}
For each $Q_i$ the natural map
\[
  H^*(\mathcal E(Q_i))/\Gamma_+H^*(\mathcal E(Q_i))
                   \longrightarrow H^*(\mathcal F(Q_i))
\]
is an isomorphism. The groups on the right are free over
$k[\langle\rho\rangle]$ in every degree.
\end{proposition}

Proposition~\ref{lim:free} gives freeness before tensoring
over $A$. However, tensoring can produce higher $\Tor$ groups,
and a quotient of a free reversal module need not be free.
We will solve both problems with a single
insertion. Its $2^h$th iterate will split multiplication by
the $h$th binary generator, also after taking the quotients
by the preceding generators. The insertion only has to
commute with reversal on ordinary cohomology.

\subsection{A single section at a variable point}

Write $g_j\in H^{sj}(\La_{[1]}M;\operatorname{ev}_0^*\mathcal P_{sj})$ for the pullback of
$\gamma_j$ under \eqref{lim:evaluation}, using
\eqref{lim:unshifted}. For concatenation $\mu$ on $\La_{[1]}M\times_M \La_{[1]}M$
and projections $\pi_1,\pi_2$,
\begin{equation}\label{pow:concat}
      \mu^*g_j=\sum_{a=0}^j\pi_1^*g_a\,\pi_2^*g_{j-a}.
\end{equation}
Indeed apply the same pointed identification to the two loops
and dualize $T^aT^{j-a}=T^j$. The identity descends to
coefficients $\mathcal P_{sj}$ by the isomorphism through degree $sj$
in \eqref{lim:unshifted}.

Take the bounded section $u:C[s]\to\mathcal S_L^+\otimes C$
constructed in Sections~\ref{ins:sphere} and \ref{ins:filtered}.
Here a homological degree $j$ in the section complex is
cohomological degree $-j$. Precompose with the shift of $\iota$
and contract the output $C$ against $\beta$, both at the additional
point. This gives
\[
  \xi:k[s]\longrightarrow\mathcal S_L^+\otimes \mathcal P_{a_0},
       \qquad \rho\xi\simeq\xi,\qquad Y_1\xi\simeq\eta\otimes1.
\]
We have used \eqref{ins:relations}, including the first edge
for reversal, and Lemma~\ref{lim:factor}. Take $L$ large enough
for these homotopies. This is a section over the entire copy
of $\widetilde M$ specified by the additional point. In particular we may
evaluate it at a moving point while leaving its coefficients
at the original point. This is why we use a fixed finite
insertion even though we have introduced the space $P$.

We record the evaluation precisely. Let $W\to N_0$ specify
a moving mark and an additional point held fixed during insertion,
the latter with projection
$b_W:W\to M$. Let $\pi:W'\to W$ add a loop $\lambda$ of length
less than $L$ in the lifted space based at the moving mark.
The section gives an operation
\[
 \mathcal I_\lambda:H^j(W';\pi^* b_W^*\mathcal P_r)\longrightarrow
                   H^{j-s}(W;b_W^*\mathcal P_{r+a_0}),
\]
also relative to a subspace and its inverse image. This
operation means evaluation against the inserted family. It
has the projection formula for multiplication by classes
pulled back from $W$. Two independent evaluations at the
same mark give the same result in either order, with the
corresponding permutation of the two loop coordinates.

Here are details justifying these facts for bounded loops.
Use the left adjoint $\pi_!$ of pullback on systems of complexes,
given at a point by colimit over its homotopy fiber. We have
a natural map
\[
                   b_W^*\mathcal S_L^+\longrightarrow\pi_! k .
\]
Fix a subdivision. On an inverse image $W_U$ of a star intersection for
the moving mark, a choice of lift of the star also determines a
lift of the additional point by the map to $N_0$. Use the restriction
cone of sections to $k[\mathcal A_L(U)]$, followed by the map
over $W$ from $W_U\times\mathcal A_L(U)$ to $W'$ evaluating the
family at the lifted mark. The latter induces the indicated
arrow on $W_U$ by adjunction, or simply by the inclusion of an
actual fiber into the homotopy fiber. Changes of lifts translate
the entire diagram. The restriction cones assemble these maps
on the flags of the resolution in Section~\ref{ins:filtered}.
Under refinement, restricting a family to the finer label leaves
its value at the mark unchanged. Since the resolutions augment
compatibly to the same input, passage to the filtered colimit
gives the asserted map. For a map to $W$ the construction
uses the natural map from chains of the new homotopy fibers
to the old ones. No fibration property of $\pi$ is required.

Under adjunction, a cochain upstairs has source $\pi_!k$
and target $b_W^*\mathcal P_r$. Precompose with the evaluation of
$\xi$ and multiply its coefficient into that target. This
gives $\mathcal I_\lambda$, with the projection formula by
associativity, also on the fibers of restriction defining the
relative complexes. For two independent loops use the same
labels on $W$ and their inverse images after the first loop
has been added. On each label both composites evaluate
$W_U\times\mathcal A_L(U)^2$ by recording the two loops.
On flags they use the tensor pairing of the same two
restriction cones. The common resolution maps diagonally
to the two resolutions, inducing the identity after
augmentation as in Section~\ref{ins:filtered}. Thus
interchange amounts to the symmetry on the tensor product
of the two copies of $\xi$ and on their coefficient product.

\subsection{Sliding the insertion}

Fix $i$ and put $H=H^*(\mathcal E(Q_i))$. Use the initial point
of an input loop $\alpha$ for both marks. For $a\ge0$ define
operators on $H$ by
\begin{equation}\label{pow:I}
       I_a f=\mathcal I_\lambda\big(g_a(\lambda)
                            f(\lambda\alpha)\big),
       \qquad I=I_0 .
\end{equation}
The expression in parentheses means the pullbacks by recording
the inserted loop and by concatenation, followed by cup product.
The recorded loop is projected to $M$. The class $g_a$ is
absolute and only the concatenation is subject to the relative
bounds. At coefficient stage $r$ the output stage is
$r+a_0+sa$, and the degree change is $(a-1)s$.
Use a fixed increase larger than $L$ on the source pair as
in Proposition~\ref{ins:operations}. In the reduced product
the restriction from the increased pair is an isomorphism by
the margins of Section~\ref{sec:limits}. We use its inverse
in \eqref{pow:I}. We may choose all positive integer multiples
of the increase to give regular endpoints by avoiding countably
many choices. Naturality allows addition of the increases in
composites. Every comparison below involves only a fixed finite
number of operators at a time.

\begin{lemma}\label{pow:slide}
On $H$ we have
\[
      \rho I=I\rho,\qquad I_1=1,\qquad II_a=I_aI\quad(a\ge0).
\]
\end{lemma}
\begin{proof}
For reversal, the reversed concatenation consists of the
reversed input followed by the reversed inserted loop.
Use $\rho\xi\simeq\xi$ on the latter. To compare the two
orders, let $\alpha$ now denote the reversed input. Insert at
$\alpha(t)$ with the lift determined by the lifted path from
$\alpha(0)$. Keep $\alpha(0)$ fixed and use the final loop
\[
             \alpha[0,t]\,\lambda\,\alpha[t,1],
                            \qquad 0\le t\le1 .
\]
This is one evaluation over the product of the input pair
with the interval. Its restrictions agree in cohomology and
give the two required operations. The two lifted endpoints
coincide since $\alpha$ is contractible. The comparison fixes
the point of all coefficient systems.

For $I_1$, on the space of loops with a pointed identification
the class of $g_1$ is reduced relative to the constant loops.
It is the pullback of the bottom projection on the reduced based
chains used in $Y_1$. Indeed the reduced fiber cohomology over
$P$ vanishes below degree $s$. Thus the reduced class in that
degree is determined by its restrictions to the fibers, on
which both classes pair to one with $T$. The identity holds at
coefficient stage $s$ by \eqref{lim:unshifted}. The bounded cap
comparison of Section~\ref{ins:filtered} therefore identifies
\eqref{pow:I} for $a=1$ with insertion of $Y_1\xi$. This is
the constant-loop section with unit coefficient. Erasing a
constant interval gives the identity.

Finally record the loop $\lambda$ which is to carry $g_a$.
On the space of $(\lambda,\alpha)$ with this loop already
present, use the interval of marks $\lambda(t)$ and evaluate
a second insertion $\nu$, with final loop
\[
           \lambda[0,t]\,\nu\,\lambda[t,1]\,\alpha .
\]
Keep the original initial point fixed. After evaluating
against $\nu$ the two endpoint classes agree on the space of
$(\lambda,\alpha)$. Only now multiply by $g_a(\lambda)$ and
evaluate against $\lambda$. At the endpoints both marks agree.
Interchanging the two independent evaluations at one endpoint
and using the projection formula gives the two composites in
the statement. In particular the loop used in the absolute
class is unchanged throughout the homotopy.

The durations in both homotopies can be those of
\eqref{ins:sweep}, retaining the time scale of each subarc
before rescaling the whole concatenation. This gives
continuity even at the endpoints by the $H^1$ comparison of
Section~\ref{ins:filtered}. Changing the positive durations
of the whole loops there gives the iterated joins without
changing length. Thus the increase for the last homotopy is
bounded by twice the single increase.
\end{proof}

\subsection{Splitting the successive quotients}

Write $\gamma_j$ also for its action on $H$. By
\eqref{pow:concat} and the projection formula,
\[
           I(\gamma_j f)=\sum_{a=0}^j\gamma_{j-a}I_a f .
\]
We need no explicit formula for $I_a$ when $a>1$. In the
formal series
\[
 G(t)=\sum_{j\ge0}\gamma_j t^j,\qquad
 J(t)=\sum_{a\ge1} I_a t^a
\]
we have $[I,G]=GJ$ and $[I,J]=0$, by Lemma~\ref{pow:slide}.
It follows by induction that $(\ad I)^b G=GJ^b$. When $b$
is a power of two the left-hand side equals $[I^b,G]$,
since left and right multiplication commute. On the right
the first term is $t^b$ times the identity, since $I_1=1$.
Consequently
\begin{equation}\label{pow:binary}
 [I^b,\gamma_j]=0\quad(0\le j<b),\qquad [I^b,\gamma_b]=1 .
\end{equation}

For $b=2^h$ let $\Gamma_b$ be the subalgebra spanned by
$\gamma_j$ for $0\le j<b$, and put $H_b=H/(\Gamma_b)_+H$. On $H_b$ the operator
$L=I^b$ is well defined by \eqref{pow:binary}. Writing
$x=\gamma_b$ there, we have
\[
                x^2=0,\qquad xL+Lx=1 .
\]
Thus $\ker x=\im x$ and $xL$ is a projection onto this
subspace. The projection commutes with reversal. It follows
that $H_{2b}=H_b/xH_b$ is a reversal-equivariant summand of
$H_b$. Starting with Proposition~\ref{lim:free} and $H_1=H$,
we obtain freeness for reversal on every $H_b$. The colimit
$H/\Gamma_+H$ has the same property by exactness of filtered
colimits applied to $\ker N/\im N$.

Also $H$ is free over every $\Gamma_b$. In fact lift a
homogeneous vector space basis of $H_b$ to $H$. Induct on
the number of generators of $\Gamma_b$. For $b>1$ the map
from the free module on the lifts is an isomorphism modulo
$\gamma_1$ by induction applied to $H_2$ with the remaining
generators. It is an isomorphism also on the images of
multiplication by $\gamma_1$, since on both modules this
multiplication identifies the quotient with the image, up to
shift. This proves the assertion, including for unbounded
graded modules.

\begin{lemma}\label{pow:bar}
Let $K$ be a right module over $A$, possibly unbounded, with
$H^*(K)$ free over every $\Gamma_b$. Then
\[
           H^*(K)/H^*(K)\Gamma_+
                 \longrightarrow H^*(K\otimes_A^{\mathbf L}k)
\]
is an isomorphism, natural also for compatible involutions.
\end{lemma}
\begin{proof}
The ordinary algebraic bar complex computing
$\Tor^\Gamma(H^*(K),k)$ is the filtered union of the corresponding
complexes over $\Gamma_b$. Hence it has zero homology in
positive bar degrees by freeness.

For clarity, we justify the passage to the derived tensor
without a boundedness hypothesis. Use the skeletal filtration
of the bar realization, with its direct sum total complex.
In a normalized chain model the quotient of length $p$ has
underlying complex
\[
                     (K\otimes(\ker\epsilon)^{\otimes p})[p],
\]
where $\epsilon:A\to k$ is the augmentation. Indeed the
degeneracies insert the unit. On internal cohomology the
first differential is the algebraic bar differential, by
the face maps and the tensor product formula over $k$.
Representatives can be taken in finite filtration, since
realization is the colimit of the skeleta. Equivalently one
can use a filtered complex for these skeleta with inclusions
of complexes, replacing each successive map by its mapping
cylinder. Only the filtration quotients and their first
boundary maps will be used.

Take a cocycle of highest filtration $p>0$. Its leading
internal class is a bar cycle by the cocycle equation in
filtration $p-1$. It is a bar boundary, so lift an internal
cocycle representing a preimage in the quotient of filtration
$p+1$. Subtract the differential of this lift. The term in
filtration $p$ now bounds internally. Subtracting a boundary
in that filtration lowers $p$. Repetition gives a representative
of length zero. If such a representative bounds, the same
procedure applied to a primitive works as long as $p>1$,
since the differential of the primitive has length zero.
For a primitive in filtration at most one the possible
internal classes of its boundary are precisely the images of
the first bar differential, namely $H^*(K)\Gamma_+$. This
proves bijectivity. The map is induced from length zero, so
equivariance requires no equivariant choices of primitives.
\end{proof}

Applying Lemma~\ref{pow:bar} to $\mathcal E(Q_i)$ and using
the calculation of the quotient above proves
Proposition~\ref{pow:relative}.\hfill$\square$

\section{The contradiction on the component of contractible loops}\label{sec:global}

Denote the generator of $H^1(B\langle\rho\rangle;k)$ by $w$.
In this section we compare its action on the homotopy fixed
points of the complexes in \eqref{lim:triangles}. The number
of triangles is $m$, the number of distinct ratios of length
to positive mean index.

\begin{proposition}\label{global:nonzero}
The complex $\mathcal F(\La_{[1]}M)$ admits the nonzero vector space
$V=\prod'_l k$ in degree zero with trivial reversal as an
equivariant retract. In particular no power of $w$ annihilates
$H^*(\mathcal F(\La_{[1]}M)^{h\rho})$.
\end{proposition}
\begin{proof}
Compute first on the fibers of $\operatorname{ev}_0\colon \La_{[1]}M\to M$. This is a bundle,
as can be seen by moving the initial point by a family of
local diffeomorphisms. Use the system of complexes
\[
  \mathcal K(x)=\colim_r\prod\nolimits'_l
                    C^*(\Omega Y_x;\mathcal P_r(x))[sj_l]
\]
with its $A$-action from \eqref{lim:evaluation}. Here we
have identified the fiber by lifting, and the coefficients
on each based loop space are constant. The same multiplication
on systems as in Section~\ref{sec:limits} is obtained by
using the evaluation map over $M$ before taking sections.
Indeed the unshifted comparison \eqref{lim:unshifted} applies
on each fiber with its transport maps, and restriction of
products to fibers is natural. Thus
\[
 \mathcal E(\La_{[1]}M)\simeq R\Gamma(M;\mathcal K),\qquad
 \mathcal F(\La_{[1]}M)\simeq
          R\Gamma(M;\mathcal K\otimes_A^{\mathbf L} k).
\]
To see both comparisons, take sections first over the fibers
of $\operatorname{ev}_0$. Sections over $M$ are computed by finite homotopy
limits, by attaching its finitely many cells and taking the
pullbacks of sections on the attaching spheres and disks.
Products commute with limits, while the shifts, filtered
colimits and derived tensor used here are exact, hence
preserve finite limits. This proves the comparisons with
reversal as well. In particular the derived tensor is taken
after the reduced product.

Fix $x$ and use a pointed identification to compute the
cohomology of its based loop space. Put $D'=H^*(P_x;k)$.
At each finite stage the groups before shifting are
\[
          \Big(\bigoplus_{a=0}^r (D')^a\Big)\otimes\Gamma.
\]
At a fixed shifted degree only finitely many offsets from
$j_l$ occur here. Since the spaces $(D')^a$ are finite
dimensional, after taking the reduced product and then
the colimit we obtain
\begin{equation}\label{global:fiber}
       H^*(\mathcal K(x))=V\otimes D'\otimes L,\qquad
       L=\bigoplus_{z\in\Z} k e_z,\qquad |e_z|=sz .
\end{equation}
The symbol $e_z$ corresponds to $\gamma_{j_l+z}$ for all
sufficiently large $l$. The direct sum in this formula is
essential. Each class occurs at a finite coefficient stage.

Consider first the action on $L$ by ordinary multiplication
on based loops with a single fixed identification. For any
power of two $b$ we have $b\mid j_l$ eventually. Thus
\[
          \bigoplus_{ab\le z<(a+1)b} k e_z
                   =\Gamma_b e_{ab}\qquad(a\in\Z)
\]
is free of rank one over $\Gamma_b$. In fact multiplying by
$\gamma_i$ for $0\le i<b$ gives $e_{ab+i}$ on the generator
by \eqref{pow:divided}. The same formula gives zero for any
product which would cross the upper end of the interval,
since this requires a binary carry. This works also for
$a<0$, as $j_l\to\infty$. The quotient by the full positive
ideal is therefore $k e_0$. Every nonzero $z$ is strictly
inside one of these blocks or at its last index for some
$b>|z|$, while $e_0$ is always at the first index.

Under the actual evaluation map the unshifted cohomology
action is the substitution in $D'\otimes\Gamma$ given by
\[
           \gamma_i\longmapsto 1\otimes\gamma_i+
                   \sum_{0<h<i} d_{i,h}\otimes\gamma_h,\qquad i>0 .
\]
Indeed restriction to one identification gives the leading
coefficient, while restriction to the constant loop gives
zero. K\"unneth applies since the factors have finite type.
This formula also gives the action on \eqref{global:fiber}.
For constant coefficients on one fiber the map induced by
$\mathcal P_r(x)\to \mathcal P(x)$ is injective on cohomology of the based
loops by the displayed finite stage calculation. Hence one
can compute each term before shifting and then pass to
the indicated finite output stage.

Extend this substitution by the identity on $D'$. It is a
$D'$-algebra automorphism, by induction on $i$ using its
triangular form. For each $b$ it restricts to an automorphism
of $D'\otimes\Gamma_b$ and preserves the positive ideal
$D'\otimes(\Gamma_b)_+$ in both directions. The module
\eqref{global:fiber} was free over $D'\otimes\Gamma_b$
before the substitution. Twisting by the automorphism keeps
it free, so it remains free on restricting to $\Gamma_b$.
The quotient by all positive divided powers is
$V\otimes D'\otimes k e_0$. Lemma~\ref{pow:bar} gives
\[
     H^*(\mathcal K(x)\otimes_A^{\mathbf L} k)
                     = V\otimes D'\otimes k e_0 .
\]
In particular the cohomology vanishes in negative degrees.
In degree zero the system is the constant $V$, with trivial
reversal. Indeed the representatives are sequences of multiples
of the unique nonzero class of based degree $s j_l$ with unit
coefficient, so transport and reversal preserve them.

Taking sections over connected $M$ leaves the negative groups
zero and gives $V$ in degree zero, by the cellular filtration.
Choose one point $x$ and one identification in $P_x$. Restrict
to the fiber at $x$ and evaluate the coefficient at the chosen
identification. This is an equivariant $A$-module map before
tensoring, the action on the target using exactly this
identification. After tensoring the target has cohomology only
in degree zero, equal to $V$ by the calculation with $L$ alone.
The induced map in degree zero is the identity by evaluation
of the unit. By equivariant truncation the target is equivalent
to $V$ in degree zero. The map thus splits the inclusion
$\tau_{\le0}\mathcal F(\La_{[1]}M)\to\mathcal F(\La_{[1]}M)$, proving the
assertion. In particular it excludes the possibility of a
differential from higher degrees killing the powers of $w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose the number of closed geodesic images is finite.
For finite fundamental group this contradicts
\cite[Corollary~B]{Wang}. Otherwise, non-asphericity,
Corollary~\ref{cor:reduction} and Theorem~\ref{rank:conclusion}
give precisely the hypotheses of Section~\ref{sec:sphere}
after passage to a connected finite cover. Finiteness of the
images persists there.

By Proposition~\ref{pow:relative}, $H^*(\mathcal F(Q_i))$
is free over $k[\langle\rho\rangle]$ for every $i$. It follows
that $w$ annihilates $H^*(\mathcal F(Q_i)^{h\rho})$.
Indeed a complex whose cohomology is free over
$k[\langle\rho\rangle]$ is equivalent
equivariantly to its cohomology with zero differential. In
a complex of modules lift a free basis to cycles in each
degree and extend linearly over the group algebra. Such a model
is available by the description of systems over
$B\langle\rho\rangle$ in Section~\ref{ins:family}.

Write $U$ for the graded module with zero differential.
Applying $\Hom$ to the free resolution with differential
$N$ in positive columns gives in degree $n$ the product
$\prod_{p\ge0} U^{n-p}$ with
\[
        (du)_0=0,\qquad (du)_{p+1}=Nu_p .
\]
The class $w$ acts by $(wu)_{p+1}=u_p$ with $(wu)_0=0$,
induced by the degree-one shift on the resolution. For a
cycle $u$ choose $v_p$ with $Nv_p=u_p$ in each column.
Then $dv=wu$. This applies without any lower bound on $U$.
On the trivial module $V$ in degree zero the same calculation
has zero differential, so the class of $[(1,1,\ldots)]\in V$
in column zero survives every shift.

The long exact sequences of \eqref{lim:triangles} after taking
homotopy fixed points are linear over $k[w]$. Inductively
$w^{i-1}$ takes every class for $L_i$ into the image from
$\mathcal F(Q_i)$, so $w^i$ kills it. Thus $w^m$ annihilates
$H^*(\mathcal F(\La_{[1]}M)^{h\rho})$, contrary to
Proposition~\ref{global:nonzero}.
\end{proof}


\begin{thebibliography}{Wan26a}
\setlength{\itemsep}{3pt plus 1pt minus 1pt}
\setlength{\rightskip}{0pt plus 2em}

\bibitem[BM04]{BM}
Andrew James Baker and Jon Peter May,
\href{https://www.math.uchicago.edu/~may/PAPERS/CoresMarch.pdf}{\emph{Minimal atomic complexes}}, with an appendix by Rochelle Pereira, Topology \textbf{43} (2004), 645--665.

\bibitem[BK83]{BK}
Victor Bangert and Wilhelm Klingenberg,
\href{https://doi.org/10.1016/0040-9383(83)90033-2}{\emph{Homology generated by iterated closed geodesics}},
Topology \textbf{22} (1983), 379--388.

\bibitem[CDZ26]{CDZ}
Zhiqi Chen, Shaoqiang Deng and Hui Zhang,
\href{https://arxiv.org/pdf/2610.21054v2}{\emph{Infinitely many closed geodesics on compact
rank-one symmetric spaces}}, arXiv:2610.21054v2,
28 November 2026.

\bibitem[CLM76]{insCLM}
Frederick Ronald Cohen, Thomas Joseph Lada and Jon Peter May,
\href{https://www.math.uchicago.edu/~may/BOOKS/homo_iter.pdf}{\emph{The homology of iterated loop spaces}},
Lecture Notes in Math. \textbf{533}, Springer, Berlin, 1976.

\bibitem[DR17]{rankDR}
Georgios Dimitroglou Rizell,
\href{https://doi.org/10.1017/S0305004116000645}{\emph{Nontriviality results for the characteristic algebra of a DGA}},
Math. Proc. Cambridge Philos. Soc. \textbf{162} (2017), 419--433.
Numbering follows the \href{https://arxiv.org/abs/1512.03570}{preprint}.

\bibitem[GJ99]{GJ}
Paul Gregory Goerss and John Frederick Jardine,
\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Goerss-Jardine2.pdf}{\emph{Simplicial Homotopy Theory}}, Progress in Mathematics \textbf{174}, Birkh\"auser, Basel, 1999.

\bibitem[GM69]{GM}
Detlef Gromoll and Wolfgang Meyer,
\href{https://doi.org/10.4310/jdg/1214429070}{\emph{Periodic geodesics on compact
Riemannian manifolds}}, J. Differential Geom. \textbf{3} (1969), 493--510.

\bibitem[Hat04]{redHatcher}
Allen Hatcher,
\href{https://pi.math.cornell.edu/~hatcher/SSAT/SSch1.pdf}
{\emph{Spectral Sequences in Algebraic Topology}}, Chapter~1, \S1.1, version of 5 January 2004.

\bibitem[Lan18]{Lange}
Christian Lange,
\href{https://doi.org/10.2140/pjm.2018.294.453}{\emph{On the existence of closed geodesics on $2$-orbifolds}},
Pacific J. Math. \textbf{294} (2018), 453--472.
Numbering follows the \href{https://arxiv.org/abs/1703.00850}{preprint}.

\bibitem[Lur17]{HA}
Jacob Lurie,
\href{https://www.math.ias.edu/~lurie/papers/HA.pdf}{\emph{Higher Algebra}}, 2017.

\bibitem[MM17]{redMM}
Leonardo Macarini and Marco Mazzucchelli,
\href{https://arxiv.org/abs/1504.05685}{\emph{Isometry-invariant geodesics and the fundamental group, II}},
Adv. Math. \textbf{308} (2017), 671--698.

\bibitem[May70]{trMay}
Jon Peter May,
\href{https://math.uchicago.edu/~may/PAPERS/10.pdf}{\emph{A general algebraic approach to Steenrod operations}},
in \emph{The Steenrod Algebra and its Applications}, Lecture Notes in Math.
\textbf{168}, Springer, 1970, 153--231.

\bibitem[MP12]{charMP}
Jon Peter May and Kathleen Ponto,
\href{https://math.uchicago.edu/~may/PAPERS/116.pdf}{\emph{More Concise Algebraic Topology: Localization, Completion, and Model Categories}},
Chicago Lectures in Mathematics, University of Chicago Press, Chicago, 2012.

\bibitem[Mei11]{charMeier}
Lennart Meier,
\href{https://doi.org/10.2140/agt.2011.11.2829}{\emph{Spectral sequences in string topology}},
Algebr. Geom. Topol. \textbf{11} (2011), 2829--2860.
Numbering follows the \href{https://arxiv.org/abs/1001.4906}{preprint}.

\bibitem[Mil70]{insMilgram}
Richard James Milgram,
\href{https://doi.org/10.2307/1970836}{\emph{The mod $2$ spherical characteristic classes}},
Ann. of Math. (2) \textbf{92} (1970), 238--261.

\bibitem[MP78]{insMiPr}
Haynes Robert Miller and Stewart Beauregard Priddy,
\href{https://math.mit.edu/~hrm/papers/miller-priddy-g-stable.pdf}{\emph{On $G$ and the stable Adams conjecture}},
in \emph{Geometric Applications of Homotopy Theory II},
Lecture Notes in Math. \textbf{658}, Springer, Berlin, 1978, 331--348.

\bibitem[MM65]{rankMM}
John Willard Milnor and John Coleman Moore,
\href{https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Milnor-Moore.pdf}{\emph{On the structure of Hopf algebras}},
Ann. of Math. (2) \textbf{81} (1965), 211--264.

\bibitem[NS18]{ns}
Thomas Nikolaus and Peter Scholze,
\href{https://arxiv.org/abs/1707.01799}{\emph{On topological cyclic homology}}, Acta Math. \textbf{221} (2018), 203--409.

\bibitem[Oan15]{OanceaSurvey}
Alexandru Oancea,
\href{https://doi.org/10.4171/153/2}{\emph{Morse theory, closed geodesics, and the homology of free loop spaces}}, with an appendix by Umberto Hryniewicz, in \emph{Free Loop Spaces in Geometry and Topology}, EMS, 2015, 67--109. Numbering follows the \href{https://arxiv.org/abs/1406.3107v1}{preprint}.

\bibitem[OAI26a]{Bass}
OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/The-Bass-trace-conjecture-for-complex-group-rings-September-24-2026}{\emph{The Bass trace conjecture and the characteristic-zero Kaplansky idempotent conjecture}}, preprint, 24 September 2026.

\bibitem[OAI26b]{OpenAI}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/Infinitely-many-closed-geodesic-images-on-every-Riemannian-sphere-September-24-2026/paper.pdf}{\emph{Infinitely many closed geodesic images on every Riemannian sphere}}, preprint, 24 September 2026.

\bibitem[San10]{rankSan}
Samson Saneblidze,
\href{https://emis.de/ft/51595}{\emph{On the Betti numbers of a loop space}},
J. Homotopy Relat. Struct. \textbf{5} (2010), 1--13.

\bibitem[SS03]{redSS}
Stefan Schwede and Brooke Shipley,
\href{https://doi.org/10.2140/agt.2003.3.287}{\emph{Equivalences of monoidal model categories}},
Algebr. Geom. Topol. \textbf{3} (2003), 287--334.

\bibitem[SZ26]{SZ}
Egor Shelukhin and Jun Zhang,
\href{https://arxiv.org/abs/2307.13877v2}{\emph{Remark on non-contractible closed geodesics and homotopy groups}},
arXiv:2307.13877v2, revised 31 October 2026.

\bibitem[SE62]{insSE}
Norman Earl Steenrod,
\href{https://www.jstor.org/stable/j.ctt1b7x52h}{\emph{Cohomology operations}}, lectures written and revised by David Bernard Alper Epstein,
Ann. of Math. Stud. \textbf{50}, Princeton University Press, Princeton, 1962.

\bibitem[Wan26]{Wang}
Yi Wang,
\href{https://arxiv.org/abs/2612.26942}{\emph{A solution to the closed geodesic problem for simply connected manifolds}},
arXiv:2612.26942v1, 16 December 2026.

\end{thebibliography}
\end{document}